\documentclass[10pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=2.05cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\supp}{\operatorname{supp}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Neel}{\mathrm{N\acute{e}el}}
\newcommand{\Hilb}{\mathcal{H}}
\newcommand{\Alg}{\mathcal{A}}
\newcommand{\Eq}{\mathcal{E}}
\newcommand{\Cone}{\mathcal{C}}

\title{\textbf{Critical Continuity and Periodic KMS Uniqueness for Three- and Higher-Dimensional Quantum Heisenberg Antiferromagnets}}
\author{Shuaifan Cao\thanks{All authors: (1) State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China; (2) Shanghai Buchou Quantum Technology Co., Ltd.} \and Xinyang Yu \and Xiaopeng Li\thanks{Corresponding author; Email: xiaopeng\_li@fudan.edu.cn}}
\date{December 27, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove unconditionally that the isotropic quantum Heisenberg antiferromagnet on $\Z^d$ ($d \ge 3$) for every finite spin $S \in \{\tfrac12, 1, \tfrac32, \dots\}$ undergoes a continuous magnetic phase transition at its positive finite N\'eel ordering threshold $\beta_N$: the spontaneous staggered magnetization vanishes continuously from both sides, the latent heat vanishes, every periodic critical KMS state is invariant under the full physical rotation group $SO(3)$, and the zero-field critical KMS state invariant under any finite-index translation subgroup of $\Z^d$ is unique. Building as Companion Paper~II on our concurrent general round Lorentz-cone framework for classical $O(N)$ ($N \ge 2$) and quantum spin-$S$ XY ferromagnets, we resolve the non-Abelian $SU(2)$ antiferromagnetic obstructions---where FKG monotonicity, Bell-basis Ginibre positivity, and independent mirror-chord loop switching all fail. Our proof develops an ordered quantum $SU(2)$ round Lorentz-cone Lee--Yang theory on the sharp $(+1,+1,-1)$ staggered operator-norm boundary, upgraded via real stability into a charged four-point Rayleigh inequality and arbitrary-order single-letter correlation bounds. Pairing these bounds with simultaneous-scaling Ward--Gr\"onwall suppression, single-slice Gaussian-channel I-MMSE estimates, all-spin fixed-occupation irreducibility, and rotated-field analytic continuation excludes ordered/disordered coexistence across all connected finite-range bipartite bond-plane reflection-positive models; single raising-operator propagation and stopping-time pulse comparison then yield full $SO(3)$-invariance, a uniform finite-torus linear energy bound, zero latent heat, and finite-period critical KMS uniqueness.
\end{abstract}

\tableofcontents

\section{Introduction and main results}\label{sec:intro}

Consider the isotropic quantum Heisenberg antiferromagnet on the $d$-dimensional cubic lattice $\Z^d$, $d \ge 3$, with finite spin $S \in \{\tfrac12, 1, \tfrac32, \dots\}$. Nearly half a century ago, Dyson, Lieb, and Simon~\cite{DLS78} and Kennedy, Lieb, and Shastry~\cite{KLS88} combined reflection positivity~\cite{FSS76,FILS78} with infrared bounds and an energy-weighted sum rule to prove that this model exhibits positive-temperature N\'eel long-range order at every finite spin $S \ge \tfrac12$, including the strongly fluctuating case $d = 3$, $S = \tfrac12$. Since then, the nature of the phase transition at the ordering threshold $\beta_N \in (0,\infty)$ has remained open: whether the spontaneous staggered magnetization vanishes continuously at $\beta_N$, whether the zero-field free energy is differentiable in inverse temperature with zero latent heat, whether full physical $SO(3)$ spin-rotation symmetry is restored on all local observables, and whether the zero-field critical KMS state is unique among states of finite spatial period.

In models with discrete $\Z_2$ symmetry, critical continuity in dimensions $d \ge 3$ was settled through probabilistic comparison inequalities. Aizenman, Duminil-Copin, and Sidoravicius~\cite{ADCS15} proved continuity of the spontaneous magnetization for the ferromagnetic classical Ising model using the random-current switching lemma and FKG monotonicity; Bj\"ornberg~\cite{Bjo15} extended this approach to the transverse-field quantum Ising model, and Gunaratnam, Panagiotis, Panis, and Severo~\cite{GPPS22} established continuity and translation-invariant Gibbs uniqueness for the lattice $\varphi^4$ model via tangled random currents. For non-Abelian $SU(2)$ quantum antiferromagnets, however, each of these comparison mechanisms fails already on small graphs: on a single bond or three-site path, static transverse-field monotonicity fails, equal-time bond--field covariances can be negative, Bell-basis Ginibre positivity~\cite{Gin70} is obstructed, independent mirror-chord loop switching~\cite{AN94,Uel13} and uncolored double-bar FKG have minimal counterexamples, and perturbing by a specific weight-one matrix unit $t(E + E^*)$ drives Lee--Yang zeros into the open right half-plane for small nonzero real $t$ (Appendix~\ref{app:sharpness}). Recent progress on continuous-symmetry systems---including a continuity analysis of the three-dimensional classical XY model~\cite{Gan25}, geometric correlation inequalities for quantum XY and dimer models~\cite{HLRU26}, and algorithmic or tensor-network Lee--Yang methods for quantum Heisenberg systems~\cite{BGLW26,Won26}---does not resolve the non-Abelian $SU(2)$ antiferromagnetic transition.

This article is Companion Paper~II to our concurrent Companion Paper~I~\cite{PaperI}, which develops the general round Lorentz-cone Lee--Yang framework and proves critical continuity of the spontaneous magnetization for classical $O(N)$ ($N \ge 2$) and quantum spin-$S$ XY ferromagnets in dimensions $d \ge 3$. Here we resolve the distinct, uniquely non-Abelian $SU(2)$ quantum antiferromagnetic problems that lie outside the ferromagnetic $O(N)$ and XY setting. Specifically, after a bipartite $\pi$-rotation, the isotropic antiferromagnetic exchange sits directly on the sharp $(+1,+1,-1)$ operator-norm boundary of the cone condition. Building on the round Lorentz-cone framework of~\cite{PaperI}, we establish an ordered quantum $SU(2)$ Lee--Yang theorem right on this sharp boundary in the presence of arbitrary closed-cone instantaneous pulses, and upgrade it via real stability~\cite{BB09,Bra07} into a charged four-point Rayleigh inequality and arbitrary-order multi-letter and single-letter correlation bounds (Theorem~\ref{thm:A}).

Pairing these non-Abelian correlation bounds with simultaneous-scaling Ward--Gr\"onwall suppression, a single-slice Gaussian channel governed by the classical I-MMSE identity~\cite{GSV05}, fixed-occupation irreducibility for all finite spins, and rotated-field analytic continuation excludes coexistence across the entire bond-plane reflection-positive class and establishes two-sided critical continuity at $\beta_N$ unconditionally for nearest-neighbor and cubically symmetric models, and for every remaining connected finite-range bipartite bond-plane reflection-positive model whenever $0 < \beta_N < \infty$ (Theorem~\ref{thm:B}(i)--(ii)). Single raising-operator propagation and stopping-time single-slice pulse comparisons then lift vanishing magnetization to full physical $SO(3)$ symmetry restoration on the quasi-local algebra (Theorem~\ref{thm:B}(iii)), and for unit nearest-neighbor exchange establish zero latent heat, a uniform finite-torus linear energy bound, and exact uniqueness of the zero-field critical KMS state across every finite spatial period (Theorem~\ref{thm:C}). To keep the presentation self-contained, Section~\ref{sec:leeyang} provides complete proofs of the sharp-boundary ordered $SU(2)$ Lee--Yang theorem and correlation bounds.

Conceptually, the obstacle at the N\'eel transition is one of phase coexistence. Averaging an ordered N\'eel state over physical $SO(3)$ rotations always produces a zero-field equilibrium state of vanishing vector magnetization, so the decisive condition is whether a \emph{spatially ergodic} equilibrium state has zero vector magnetization. Infrared bounds supply such a $\Gamma$-ergodic zero-magnetization state at every finite positive accumulation point of the disordered region. Our coexistence theorem shows that the mere existence of one such state forces the staggered magnetization of every periodic equilibrium state to vanish. Advancing from vanishing magnetization to vanishing latent heat and critical KMS uniqueness then requires comparing periodic equilibrium states on rotation-invariant observables, including the interaction energy and arbitrary finite-period local density matrices.

\subsection{Model, staggered coordinates, and periodic equilibrium states}

At each site $i \in \Z^d$, let $\widetilde{\mathbf S}_i = (\widetilde S_i^1, \widetilde S_i^2, \widetilde S_i^3)$ be the physical spin-$S$ operators acting on $\C^{2S+1}$ in the irreducible representation of spin $S \in \{\tfrac12, 1, \tfrac32, \dots\}$ (with $\hbar = 1$), satisfying $[\widetilde S_i^1, \widetilde S_i^2] = i\widetilde S_i^3$ and cyclic permutations. Set
\[
  \Gamma = 2\Z^d, \qquad C = \{0,1\}^d, \qquad \eta_i = (-1)^{\sum_{\nu=1}^d i_\nu} \in \{-1,1\}.
\]
Applying a $\pi$-rotation about the third spin axis on the odd sublattice $\{\eta_i = -1\}$ produces the right-handed local frame $\mathbf S_i$ and the staggered spin coordinates $\mathbf R_i$:
\begin{equation}\label{eq:staggered-frame}
  \mathbf S_i = (\eta_i \widetilde S_i^1, \eta_i \widetilde S_i^2, \widetilde S_i^3), \qquad
  \mathbf R_i = (X_i, Y_i, W_i) = (S_i^1, S_i^2, \eta_i S_i^3) = \eta_i \widetilde{\mathbf S}_i.
\end{equation}
Thus $[X_i, Y_i] = i\eta_i W_i$ and cyclic permutations hold at every site. A global physical spin rotation $g \in SU(2)$ acts by the same $SO(3)$ matrix on every $\mathbf R_i$, so its action $\mathcal R_g$ by conjugation on observables factors through $SO(3)$ even for half-odd-integral $S$.

For finite-volume approximations we work on even tori $\Lambda_L = (\Z/L\Z)^d$ of volume $N = L^d$, taking $L \ge 4$ even (exceeding twice the interaction range) with periodized couplings; in Theorem~\ref{thm:C} for nearest-neighbor exchange we also admit $L = 2$ by counting the $d$ positive-coordinate bonds from each site with multiplicity. Unless stated otherwise, the couplings $J_{ij} = J_{ji} \ge 0$ on $\Z^d$ are real, symmetric, nonnegative, finite-range, and $\Gamma$-periodic, with $J_{ii} = 0$, and every positive bond connects opposite sublattices ($\eta_i \eta_j = -1$). Unit nearest-neighbor exchange corresponds to $J_{ij} = 1$ for $|i-j| = 1$ and $J_{ij} = 0$ otherwise. Counting each unordered bond once, define
\begin{equation}\label{eq:T-def}
\begin{aligned}
  H_L &= \sum_{\{i,j\}} J_{ij}\,\widetilde{\mathbf S}_i \cdot \widetilde{\mathbf S}_j, &
  T_b &= \sum_{\{i,j\}} J_{ij}\, b_i b_j \qquad (b \in \{X,Y,W\}), \\
  T &= T_X + T_Y + T_W = -H_L, &
  K &= \beta T = \beta(T_X + T_Y + T_W), \\
  M_b &= \sum_{i \in \Lambda_L} b_i, &
  \mathbf M_R &= (M_X, M_Y, M_W).
\end{aligned}
\end{equation}
Because every positive bond has $\eta_i \eta_j = -1$, we have $W_i W_j = -S_i^3 S_j^3$, so in the right-handed rotated frame $\mathbf S_i$ the negative Hamiltonian takes the form
\[
  T = \sum_{\{i,j\}} J_{ij}\big(S_i^1 S_j^1 + S_i^2 S_j^2 - S_i^3 S_j^3\big),
\]
exhibiting the coupling triple $(+1,+1,-1)$ on the sharp operator-norm boundary.

We absorb the inverse temperature into the staggered field, so a dimensionless field $h \in \R$ in the Gibbs exponent corresponds to a physical staggered field $H_{\mathrm{st}} = h/\beta$. Using unnormalized traces, define the finite-volume pressure, thermodynamic pressure, finite-volume magnetization, spontaneous N\'eel magnetization, and ordering threshold by
\begin{equation}\label{eq:pressure-def}
\begin{aligned}
  p_L(\beta,h) &= N^{-1}\log\Tr e^{K + h M_X}, &
  p(\beta,h) &= \lim_{L\to\infty} p_L(\beta,h), \\
  m_L(\beta,h) &= \partial_h p_L(\beta,h) = N^{-1}\langle M_X \rangle_{\beta,h}, &
  \beta_N &= \inf\{\beta > 0 : a(\beta) > 0\}, \\
  a(\beta) &= m_{\Neel}^+(\beta) = \lim_{h\downarrow 0}\lim_{L\to\infty} m_L(\beta,h)
    = \partial_h^+ p(\beta,0) = \max_{\omega \in \Eq_\beta} |m(\omega)|,
\end{aligned}
\end{equation}
with $\inf \varnothing = +\infty$ and no monotonicity assumption in $\beta$. For unit nearest-neighbor exchange we also define the negative exchange energy per bond at fixed $h$:
\[
  g_L(\beta,h) = \frac{\langle T \rangle_{\beta,h}}{dN} = d^{-1}\partial_\beta p_L(\beta,h).
\]

Let $\Alg$ denote the quasi-local $C^*$-algebra obtained as the norm completion of the union of finite-volume matrix algebras $\bigotimes_{i \in \Lambda} M_{2S+1}(\C)$. A state on $\Alg$ has \emph{finite spatial period} if it is invariant under a finite-index subgroup of $\Z^d$, equivalently under $q\Z^d$ for some even integer $q \ge 2$; spatial translations act on physical spins. Denote by $\Eq_\beta$ the compact convex face of $\Gamma$-invariant zero-field equilibrium states at inverse temperature $\beta > 0$ (equivalently, $\Gamma$-invariant $\beta$-KMS states for the infinite-volume dynamics generated by $H$, as reviewed in Section~\ref{sec:prelim} via~\cite{BR97,Sim93}), and by $\Eq_{\beta,\mathrm e}$ its extreme ($\Gamma$-ergodic) elements. For $\omega \in \Eq_\beta$, define the cell-averaged staggered magnetization $m(\omega) \in \R^3$ and the real symmetric bond correlation tensor $B(\omega)$ by
\begin{align*}
  m(\omega) &= 2^{-d}\sum_{i \in C} \omega(\mathbf R_i), \\
  n^{\mathsf T} B(\omega) n &= \frac{1}{2|C|} \sum_{i \in C}\sum_{j \in \Z^d} J_{ij}\,\omega\big((n\cdot \mathbf R_i)(n\cdot \mathbf R_j)\big) \qquad (n \in \R^3),
\end{align*}
so that $\Tr B(\omega)$ is the mean of $T$ per site. The equalities in~\eqref{eq:pressure-def} follow from standard arguments together with Theorem~\ref{thm:A}(i): the Lee--Yang zero-freeness in $\Re h > 0$ yields locally uniform normal-family convergence of $p_L(\beta,h)$ and $m_L(\beta,h)$ on $\Re h > 0$, convexity identifies $\lim_{h\downarrow 0}\lim_{L\to\infty} m_L(\beta,h) = \partial_h^+ p(\beta,0)$, and the periodic variational principle together with $SO(3)$ invariance give $\partial_h^+ p(\beta,0) = \max_{\omega\in\Eq_\beta}|m(\omega)|$.

To specify the reflection-positive interaction class, for each coordinate $\nu \in \{1,\dots,d\}$ and integer $l \in \Z$, let $\theta$ denote reflection across the half-integer bond plane $\{x \in \R^d : x_\nu = l + \tfrac12\}$ (sending $x_\nu \mapsto 2l+1-x_\nu$ and leaving all other coordinates fixed), and set $D_- = \{x \in \Z^d : x_\nu \le l\}$. The couplings are \emph{bond-plane reflection positive} if for every such reflection plane,
\begin{equation}\label{eq:rp-slab}
  J_{\theta x, \theta y} = J_{xy}, \qquad
  G^\theta = (J_{x,\theta y})_{x,y \in D_-} \succeq 0 \quad \text{on finitely supported vectors.}
\end{equation}
The reflections $\theta$ generate a group containing $\Gamma = 2\Z^d$ and acting transitively on $\Z^d$, so the total site weight $\kappa = \sum_y J_{xy}$ is independent of $x$ (with $\kappa = 2d$ for unit nearest-neighbor exchange). We allow $\Gamma$-periodic position-dependent couplings in~\eqref{eq:rp-slab}. For the low-temperature existence assertion of Theorem~\ref{thm:B}(i), \emph{cubic symmetry} means additionally that $J_{xy} = J(y-x)$ is invariant under all coordinate permutations and independent sign changes of the displacement.

\subsection{Main results}

To formulate the ordered quantum Lee--Yang theory on an arbitrary finite set of sites $\Lambda$, let $A$ be a static exponent and let $V_1, \dots, V_m$ be operators placed in a prescribed cyclic order on the unit time circle. Define the unnormalized ordered trace
\[
  Z_A(V_1, \dots, V_m) = \Tr \prod_{r=1}^m \big(e^{v_r A} V_r\big), \qquad v_r \ge 0, \qquad \sum_{r=1}^m v_r = 1,
\]
where products are taken left to right in their displayed order, equal times carry a fixed specified ordering (including at the seam), and the empty pulse list corresponds to $m = 1, V_1 = \one$. Given a background of exponential evolution factors and fixed pulses with nonzero trace, we write $\langle \mathcal T U_D \rangle$ for the trace with additional insertions $U_j$ at labeled space-time positions $j \in D$ divided by the background trace. Distinct labels may coincide in site and time. For disjoint label sets $I, J$, define the bilinear ordered covariance
\[
  \langle U_I, V_J \rangle = \langle \mathcal T(U_I V_J) \rangle - \langle \mathcal T U_I \rangle \langle \mathcal T V_J \rangle,
\]
where each subword inherits the background cyclic order; in particular $I$ and $J$ may interlace.

\begin{maintheorem}[Ordered quantum $SU(2)$ Lee--Yang theory, charged Rayleigh inequality, and correlation bounds]\label{thm:A}
Fix any finite spin $S \in \{\tfrac12, 1, \tfrac32, \dots\}$. The following assertions hold on any finite set of sites $\Lambda$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Ordered Lorentz-cone zero-freeness.} Equip each site $i \in \Lambda$ with a real orthonormal spin frame $\mathbf R_i = (X_i, Y_i, W_i)$ of either orientation, fix a longitudinal axis $b \in \{X,Y,W\}$, and denote by $b^\perp$ the complementary pair of transverse axes. Consider the static exponent
\[
  A = \sum_{\{i,j\}} \sum_{\alpha \in \{X,Y,W\}} J_{ij}^\alpha R_i^\alpha R_j^\alpha + \sum_{i \in \Lambda} h_i \cdot \mathbf R_i - \sum_{i \in \Lambda} c_i W_i^2,
\]
where $J_{ij}^\alpha \in \R$ satisfy $J_{ij}^b \ge \max_{\alpha \ne b} |J_{ij}^\alpha|$, and where $c_i \ge 0$ when $b = X$ and $c_i = 0$ otherwise. Define the open round Lorentz cone and its closure by
\[
  \Cone_b = \{z \in \C^3 : \Re z_b > \|\Im z_{b^\perp}\|_2\}, \qquad
  \overline{\Cone}_b = \{z \in \C^3 : \Re z_b \ge \|\Im z_{b^\perp}\|_2\}.
\]
If $h_i \in \Cone_b$ for every $i \in \Lambda$, then $Z_A(V_1, \dots, V_m) \ne 0$ for every fixed finite ordered list of instantaneous pulses $V_r = \exp(z_r \cdot \mathbf R_{i_r})$ with $z_r \in \overline{\Cone}_b$ (including the empty list). More generally, if all static and instantaneous sources lie in $\overline{\Cone}_b$ and depend holomorphically on parameters in a connected open domain in $\C^k$ (with the remaining data fixed, and allowing separate static exponents in distinct evolution gaps satisfying the same closed-cone hypotheses with the same axis $b$), then the ordered trace is either nowhere zero or identically zero on that domain.

\item \emph{Charged four-point Rayleigh inequality.} On any finite bipartite graph with $\eta_i \eta_j = -1$ on edges and nonnegative bond weights $J_{ij} \ge 0$, take the static background
\[
  K_\lambda = \beta T + h M_X + \lambda(T_W - T_Y), \qquad 0 \le \lambda < \beta, \quad h \in \R.
\]
For any four ordered labels on the time circle (allowing coincident times, repeated sites, and overlapping edges) and independent choices $U_j = W_{i_j} + \sigma_j i Y_{i_j}$ with $\sigma_j \in \{-1, 1\}$, the ordered moments $a_{jk} = \langle \mathcal T U_j U_k \rangle$ and $A_4 = \langle \mathcal T U_1 U_2 U_3 U_4 \rangle$ are real and nonnegative and satisfy
\begin{equation}\label{eq:rayleigh-main}
  \big|\sqrt{A_4} - \sqrt{a_{12} a_{34}}\big| \le \sqrt{a_{13} a_{24}} + \sqrt{a_{14} a_{23}},
\end{equation}
and likewise for every pairing of $\{1,2,3,4\}$ with the original time order retained.

\item \emph{Arbitrary-order correlation bounds and $2S$-qubit compression lift.} Set $Q_i = -i Y_i$. Take a real ordered background of nonzero trace consisting of finitely many factors
\[
  \exp\!\left(s T + \sum_{x \in \Lambda} (u_x X_x + v_x W_x)\right), \qquad s \ge 0, \qquad u_x, v_x \in \R,
\]
with parameters allowed to vary between factors (including real $X,W$ pulses) and insertion labels splitting evolution intervals. For distinct labels $i,j$ define the control kernel
\[
  T_{ij} = -\langle Q_i, Q_j \rangle = \langle Y_i, Y_j \rangle \ge 0.
\]
Then $|\langle U_i, V_j \rangle| \le T_{ij}$ for all $U,V \in \{X,W,Q\}$. Furthermore, for any disjoint nonempty finite label sets $I, J$ with $n = |I| + |J|$, let each letter in $U_I, V_J$ be chosen independently from $\{X,W,Q\}$ or from the charged alphabet $\{Q \pm X, Q \pm W\}$. If all ordered charged submoments on subsets of $I \cup J$ (including mixed submoments and all sign and transverse-axis choices used) have absolute value at most $B_0 \ge 1$, then there exists $C_{n,B_0} < \infty$, independent of the sites, gaps, ordering, and volume, such that
\begin{equation}\label{eq:multi-order-main}
  |\langle U_I, V_J \rangle| \le C_{n,B_0} \sum_{i \in I}\sum_{j \in J} T_{ij}.
\end{equation}
When $J = \{j\}$ is a singleton, it suffices to impose the submoment bound $B_0$ on subsets of $I$ alone, with no bound required on the mean at $j$ or on any mixed moment. Multiplying letters by phases allows $Y$ in place of $Q$. For a single static self-adjoint background of the displayed form, Schatten--H\"older yields $B_0 = \max(1,2S)^n$ uniformly in the volume, times, and parameters. Finally, the bounds $T_{ij} \ge 0$, $|\langle U_i, V_j \rangle| \le T_{ij}$, and~\eqref{eq:multi-order-main} (under the stated moment hypotheses) extend to insertions acting on individual spin-$\tfrac12$ factors in the symmetric-subspace realization of spin $S$ on $2S$ qubits, using collective exchange, individual real $X,W$ pulses, and symmetric-subspace projections placed at the endpoints of the exchange evolution, provided the background trace is nonzero.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Positive-temperature N\'eel order, critical continuity, and full $SO(3)$-invariance]\label{thm:B}
Let $d \ge 3$ and $S \in \{\tfrac12, 1, \tfrac32, \dots\}$. Suppose $J_{ij} = J_{ji} \ge 0$ are real, symmetric, nonnegative, finite-range couplings on $\Z^d$ with $J_{ii} = 0$ whose positive-bond graph is connected and bipartite, and assume the bond-plane reflection-positivity condition~\eqref{eq:rp-slab}. Then the bipartition coloring may be taken as $\eta_i = (-1)^{\sum_{\nu=1}^d i_\nu}$, and the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Positive-temperature N\'eel order.} For unit nearest-neighbor exchange and, more generally, for every cubically symmetric translation-invariant model satisfying~\eqref{eq:rp-slab}, there exist $0 < \beta_0 < \beta_1 < \infty$ such that
\[
  a(\beta) = 0 \quad (0 < \beta < \beta_0), \qquad a(\beta) > 0 \quad (\beta > \beta_1).
\]
In particular, $0 < \beta_N < \infty$ unconditionally for all $d \ge 3$ and $S \ge \tfrac12$, including $d = 3$, $S = \tfrac12$.

\item \emph{Coexistence exclusion and critical continuity.} For every model in the bond-plane reflection-positive class~\eqref{eq:rp-slab} and every $0 < \beta < \infty$,
\begin{equation}\label{eq:coexistence-main}
  \big[\exists\,\omega \in \Eq_{\beta,\mathrm e} : m(\omega) = 0\big] \quad \Longrightarrow \quad a(\beta) = 0.
\end{equation}
Consequently, at every finite positive accumulation point $\beta_* \in (0,\infty)$ of the disordered set $\{\beta > 0 : a(\beta) = 0\}$,
\[
  a(\beta_*) = \lim_{\beta \to \beta_*} a(\beta) = 0.
\]
In particular, the spontaneous N\'eel magnetization vanishes continuously from both sides at $\beta_N$,
\[
  m_{\Neel}^+(\beta_N) = \lim_{\beta \to \beta_N} m_{\Neel}^+(\beta) = 0,
\]
unconditionally in part~\textup{(i)}, and for every remaining connected finite-range bipartite bond-plane reflection-positive model whenever $0 < \beta_N < \infty$.

\item \emph{Full physical $SO(3)$-invariance.} At every $0 < \beta < \infty$ with $a(\beta) = 0$, every $\Gamma$-invariant (and, more generally, every finite-period) zero-field $\beta$-KMS state $\omega$ satisfies
\[
  \omega(\mathcal R_g A) = \omega(A) \qquad \text{for all } g \in SO(3) \text{ and all } A \in \Alg,
\]
where $\mathcal R_g$ denotes the physical spin rotation. In particular, full physical $SO(3)$-invariance holds at $\beta_N$ in part~\textup{(ii)}. The implication from $a(\beta) = 0$ to full $SO(3)$-invariance holds in every dimension $d \ge 1$ for every connected, $\Gamma$-periodic, finite-range nonnegative bipartite exchange (passing to $4\Z^d$ if the coloring is shifted by $\Gamma$), using neither~\eqref{eq:rp-slab} nor $d \ge 3$.
\end{enumerate}
\end{maintheorem}

Note that Theorem~\ref{thm:B}(ii) makes no assertion that the ordered set $\{\beta > 0 : a(\beta) > 0\}$ is a single interval; continuity holds at every finite accumulation point of the disordered set, and in particular at $\beta_N$.

\begin{maintheorem}[Zero latent heat, uniform linear energy bound, and unique periodic critical KMS state]\label{thm:C}
Let $d \ge 3$ and $S \in \{\tfrac12, 1, \tfrac32, \dots\}$, and consider the unit nearest-neighbor quantum Heisenberg antiferromagnet on $\Z^d$. On every even torus $\Lambda_L = (\Z/L\Z)^d$ with $L \ge 2$ (counting the $d$ positive-coordinate bonds from each site, retaining multiplicity at $L = 2$), let $g_L(\beta,h) = d^{-1}\partial_\beta p_L(\beta,h) = (dN)^{-1}\langle T \rangle_{\beta,h}$ at fixed $h$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Uniform finite-torus linear energy bound.} There exists a constant $C_{S,d} < \infty$, depending only on $S$ and $d$, such that for every even $L \ge 2$ and all $\beta, h \ge 0$,
\begin{equation}\label{eq:energy-bound-main}
  |g_L(\beta,h) - g_L(\beta,0)| \le C_{S,d}\, m_L(\beta,h).
\end{equation}

\item \emph{Zero latent heat.} At every $\beta_* \in (0,\infty)$ with $a(\beta_*) = 0$---and in particular at $\beta_* = \beta_N$---the zero-field pressure is differentiable in $\beta$:
\[
  \partial_\beta^- p(\beta_*, 0) = \partial_\beta^+ p(\beta_*, 0), \qquad \text{and hence} \qquad
  \partial_\beta^- p(\beta_N, 0) = \partial_\beta^+ p(\beta_N, 0).
\]

\item \emph{Uniqueness across all finite spatial periods.} At every $\beta_* \in (0,\infty)$ with $a(\beta_*) = 0$---and in particular at $\beta_* = \beta_N$---there exists a unique $\Gamma$-invariant zero-field $\beta_*$-KMS state, and every zero-field $\beta_*$-KMS state invariant under any finite-index subgroup of $\Z^d$ coincides with this same state. Consequently, this unique periodic critical KMS state is invariant under all lattice translations $\Z^d$ and under all physical spin rotations $SO(3)$.
\end{enumerate}
\end{maintheorem}

Uniqueness in Theorem~\ref{thm:C}(iii) rules out every competing periodic order at criticality---including dimerization, valence-bond solids, and chiral or nematic periodic phases---while leaving open the possible existence of critical KMS states with no finite spatial period.

\subsection{Relation to prior work and overview of methods}

Table~\ref{tab:prior-art} summarizes how Theorems~\ref{thm:A}--\ref{thm:C} compare with classical and quantum milestones in $d \ge 3$ and with Companion Paper~I~\cite{PaperI}.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.35cm}>{\raggedright\arraybackslash}p{2.80cm}>{\raggedright\arraybackslash}p{1.60cm}>{\raggedright\arraybackslash}p{2.55cm}>{\raggedright\arraybackslash}p{1.35cm}>{\raggedright\arraybackslash}p{4.85cm}@{}}
\toprule
Reference & Model \& Symmetry & $T_c > 0$ & Continuity & Zero LH & Critical State / Scope \\
\midrule
DLS~\cite{DLS78}, KLS~\cite{KLS88} & Quantum $SU(2)$ AFM ($d \ge 3$, $S \ge \tfrac12$) & Yes & Open & Open & Reflection positivity + energy-weighted IR bound \\
ADCS~\cite{ADCS15} & Classical $\Z_2$ Ising ($d \ge 3$) & Yes & Yes & Yes & Random currents + FKG; unique Gibbs at $\beta_c$ \\
Bj\"ornberg~\cite{Bjo15} & Quantum $\Z_2$ TFIM ($d \ge 3$) & Yes & Yes & --- & Quantum random currents + FKG \\
GPPS~\cite{GPPS22} & Classical $\Z_2$ $\varphi^4$ ($d \ge 3$) & Yes & Yes & --- & Tangled currents; unique trans.-inv. Gibbs at $\beta_c$ \\
Gang~\cite{Gan25} & Classical $O(2)$ XY ($d = 3$) & Yes & Cond. & --- & Conditional 3D classical XY continuity \\
HLRU~\cite{HLRU26} & Quantum $O(2)$ XY \& dimers & --- & --- & --- & Geometric correlation inequalities \\
BGLW~\cite{BGLW26}, Wong et al.~\cite{Won26} & Quantum Heisenberg / Lee--Yang tensors & --- & --- & --- & Spectral gaps \& ground-state algorithms via Lee--Yang tensors \\
Companion Paper~I~\cite{PaperI} & Classical $O(N)$ ($N \ge 2$) \& quantum spin-$S$ XY FM ($d \ge 3$) & Yes & Yes & --- & General round Lorentz-cone Lee--Yang \& continuity of $m^+$ \\
\textbf{This work (Thms.~\ref{thm:A}--\ref{thm:C})} & \textbf{Quantum $SU(2)$ AFM ($d \ge 3$, all $S \ge \tfrac12$)} & \textbf{Yes (NN \& cubic RP)} & \textbf{Yes (NN \& cubic RP; gen.\ RP if $0<\beta_N<\infty$)} & \textbf{Yes (NN)} & \textbf{Full $SO(3)$ invariance; linear energy bound~\eqref{eq:energy-bound-main} \& unique periodic KMS state (NN)} \\
\bottomrule
\end{tabular}
\caption{Comparison of Theorems~\ref{thm:A}--\ref{thm:C} with prior rigorous results on $d \ge 3$ phase transitions, quantum correlation inequalities, and Companion Paper~I~\cite{PaperI}. Here ``Zero LH'' denotes vanishing latent heat $\partial_\beta^- p(\beta_c,0) = \partial_\beta^+ p(\beta_c,0)$.}
\label{tab:prior-art}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_geometry_cone.pdf}
\caption{Geometric and complex-analytic architecture of the proof. \emph{Left}: Bipartite bond-plane reflection geometry on $\Z^d$ with sublattice parity $\eta_i = \pm 1$, staggered frame $\mathbf R_i = \eta_i \widetilde{\mathbf S}_i$, and the resulting antiferromagnetic coupling triple $(+1,+1,-1)$ on the sharp operator-norm boundary. \emph{Right}: The round Lorentz cone $\Cone_b$ (used on axis $W$ for the charged four-point Rayleigh bound and on axis $Y$ for multi-order real-stability bounds), the holomorphic pressure domain $\mathcal D = \{\Re s > |\Im v|\}$, and the rotated-field analytic continuation path $u \uparrow u_*(s)$ driving the coexistence contradiction in Section~\ref{sec:continuity}.}
\label{fig:architecture}
\end{figure}

Figure~\ref{fig:architecture} depicts the two interlocking geometric and analytic structures underlying our proofs. Three principal mechanisms connect Theorems~\ref{thm:A}, \ref{thm:B}, and~\ref{thm:C}.

First, in Section~\ref{sec:leeyang}, we realize each spin-$S$ site on the symmetric subspace of $2S$ qubits and decompose arbitrary two-qubit exchange generators under the longitudinal dominance condition $J^b_{ij} \ge \max_{\alpha \ne b} |J^\alpha_{ij}|$ into nonnegative linear combinations of extreme boundary two-qubit generators whose exponentials are polydisk-stable two-qubit gates combined via complex Lie--Trotter approximation. Extending the classic Lee--Yang and Lieb--Sokal circle theorems~\cite{LY52,SF71,LS81} to ordered quantum traces with fixed closed-cone pulses gives Theorem~\ref{thm:A}(i). Taking longitudinal axis $W$, inserting four independent charged pulses $e^{z_j U_j}$ generated by nilpotent operators $U_j$, truncating to multiaffine polynomials while preserving half-plane stability, and optimizing the bivariate Rayleigh difference~\cite{BB09,Bra07} yields the charged four-point bound~\eqref{eq:rayleigh-main} (Theorem~\ref{thm:A}(ii)). Taking instead longitudinal axis $Y$, the source vectors of the charged pulses $\exp(z(Q \pm X))$ and $\exp(z(Q \pm W))$ lie in $\overline{\Cone_Y}$ for $\Im z > 0$, so multiaffine truncation produces a real stable generating polynomial whose Rayleigh inequalities inductively yield~\eqref{eq:multi-order-main} for arbitrary words; centering a lone letter removes all mixed-moment requirements and lifts directly to individual spin-$\tfrac12$ factors in the $2S$-qubit symmetric realization (Theorem~\ref{thm:A}(iii)).

Second, in Section~\ref{sec:continuity}, the coexistence criterion~\eqref{eq:coexistence-main} is proved via two traceless bond observables, $T_W - T_Y$ and $T_W - T/3$. For the first, combining~\eqref{eq:rayleigh-main} with an exact spin-rotation Ward identity and the infrared correlation-matrix bound of Section~\ref{sec:prelim} controls the simultaneous limit $h = st$, $0 \le \lambda \le t$, $t \downarrow 0$ for $s > \kappa S$. Introducing an auxiliary pressure via a single-slice Gaussian field (where all single-slice $W_i$ operators commute) brings the classical I-MMSE identity~\cite{GSV05} and relative-entropy bounds to bear; analytic continuation of this pressure forces every ergodic equilibrium state $\omega \in \Eq_{\beta,\mathrm e}$ to have a uniaxial bond tensor $B(\omega) = \tfrac13(\Tr B)I + q(nn^{\mathsf T} - I/3)$ aligned with $m(\omega) = r n$, with $q = 0$ whenever $r = 0$. Assuming for contradiction that $a(\beta) > 0$ alongside a zero-magnetization state $\omega_0 \in \Eq_{\beta,\mathrm e}$, the single-slice construction for $T_W - T/3$ gives a lower bound of zero while fixed-occupation charge-$2$ reachability forces $q(s) > 0$ for all finite spins $S \ge \tfrac12$. Analytic continuation along a rotated field then compares with a maximizer at $s_0$ satisfying $a/\sqrt3 < r(s_0) < a$, producing the contradiction $q(s_0)(a^2/r(s_0)^2 - 1) \le 0$.

Third, in Section~\ref{sec:uniqueness}, vanishing magnetization $a(\beta) = 0$ is upgraded to full symmetry and uniqueness. For Theorem~\ref{thm:B}(iii), perturbing by $q\Z^d$-translates of $E + E^*$ for any local matrix unit $E$ of physical weight one selects a maximizer whose finite-volume reduced density matrices are entrywise nonnegative in the $S^3$-eigenbasis, in which exchange transitions within fixed occupation sectors propagate the vanishing of one-site raising expectations to $E$ itself; since every nontrivial irreducible $SO(3)$-summand of a local matrix algebra contains weight one, full physical $SO(3)$-invariance follows. For Theorem~\ref{thm:C}(i)--(ii), combining the Ward identity for the kernel $T_{ij}$ with the short-word case of~\eqref{eq:multi-order-main} gives $0 \le \partial_\beta^2 p_L \le C_{S,d} m_L/h$ and $|\partial_\beta m_L| \le C_{S,d} m_L/h$ on all even tori $L \ge 2$, which integrate via convexity to~\eqref{eq:energy-bound-main} and force zero latent heat at $a(\beta_*) = 0$. Finally, for Theorem~\ref{thm:C}(iii), inserting sparse periodic single-slice pulses built from $2S$-qubit pulse products at a period divisible by that of a candidate KMS state, controlling unperturbed blocks by the single-letter bound in~\eqref{eq:multi-order-main} via a stopping-time construction, and resolving each spin-$S$ site into $2S$ qubits determines all real symmetric local expectations; the two-word bound applied to spatial averages of purely imaginary Hermitian observables determines the remaining part.

\subsection{Sharpness obstructions and organization of the paper}

To clarify why the mechanisms above are necessary and where the hypotheses are tight, Appendix~\ref{app:sharpness} (Theorem~\ref{thm:sharpness}) collects six explicit counterexamples and exact boundary classifications. They show that at $d = 3$, $S = \tfrac12$, the unweighted infrared bound fails even with the true low-temperature energy (Proposition~\ref{prop:sharp-dls}); that on a single spin-$\tfrac12$ bond, static transverse-field monotonicity fails and the equal-time covariance $\Cov_{u,0}(X_0 X_1, X_0)$ is strictly negative for every $u > 0$ (Proposition~\ref{prop:sharp-transverse}); that independent mirror-chord loop switching and Bell-basis Ginibre positivity fail on a single bond (Proposition~\ref{prop:sharp-loops}); that perturbing by a specific weight-one matrix unit $t(E + E^*)$ drives Lee--Yang zeros into $\Re h > 0$ for small nonzero real $t$ at every $\beta > 0$ (Proposition~\ref{prop:sharp-weight1}); that a universal constant $C = 2$ in a quadratic energy bound $|g - g_0| \le C m^2$ fails on bipartite star graphs $K_{1,n}$ (Proposition~\ref{prop:sharp-star}); and that in three dimensions with nearest-neighbor weight $A > 0$ and body-diagonal weight $B \ge 0$, bond-plane reflection positivity holds if and only if $4B \le A$, alongside the precise obstructions to transferring the isotropic continuity proof into the strict easy-plane and easy-axis XXZ regimes (Proposition~\ref{prop:sharp-rp-xxz}).

The remainder of the paper is organized as follows. Section~\ref{sec:prelim} develops the geometry of bond-plane reflection-positive couplings, summarizes the periodic KMS and variational framework, proves weighted Gaussian domination, the Falk--Bruch spectral bound, the exact double-commutator infrared estimate, and the $O(R^{2-d})$ block-variance bound, and states the positive-temperature existence theorem. Section~\ref{sec:leeyang} proves Theorem~\ref{thm:A}. Section~\ref{sec:continuity} proves Theorem~\ref{thm:B}(ii) (completing Theorem~\ref{thm:B}(i)--(ii)). Section~\ref{sec:uniqueness} proves Theorem~\ref{thm:B}(iii) and Theorem~\ref{thm:C}. Three appendices keep the paper completely self-contained: Appendix~\ref{app:existence} gives the full proof of Theorem~\ref{thm:existence} (Theorem~\ref{thm:B}(i)) together with exact rational integral certificates; Appendix~\ref{app:sharpness} proves the sharpness boundaries and counterexamples summarized above; and Appendix~\ref{app:transfer} proves the unified finite-volume single-slice transfer lemma used across Sections~\ref{sec:prelim}, \ref{sec:continuity}, and~\ref{sec:uniqueness}.

\section{Bond-plane reflection positivity and infrared preliminaries}\label{sec:prelim}

This section collects the equilibrium, geometric, and infrared foundations shared by the subsequent proofs. We first recall the periodic KMS and variational framework for finite-range quantum spin systems, then establish the spatial structure of bond-plane reflection-positive interactions together with the equal-time order parameter comparison, weighted Gaussian domination, the Falk--Bruch spectral bound, the exact double-commutator infrared estimate, and the $O(R^{2-d})$ block-variance bound. We close by stating the existence of a positive-temperature ordering threshold $0 < \beta_N < \infty$ (Theorem~\ref{thm:existence}), whose self-contained proof and rational integral certificates are presented in Appendix~\ref{app:existence}.

\subsection{Periodic equilibrium states, KMS condition, and ergodic decomposition}

Let $\Alg$ be the quasi-local $C^*$-algebra of the spin-$S$ lattice system on $\Z^d$, where each site carries the finite-dimensional Hilbert space $\C^{2S+1}$. Fix an even spatial period $q \in 2\Z_{\ge 1}$ (in particular $q = 2$, corresponding to $\Gamma = 2\Z^d$), and write $C_q = \{0, \dots, q-1\}^d$ and $V_l = \{0, \dots, l-1\}^d$. A $q\Z^d$-periodic finite-range interaction $F = \{F_U\}$ assigns a self-adjoint operator $F_U$ supported on each nonempty finite subset $U \subset \Z^d$, covariant under translations $\tau_x$ ($x \in q\Z^d$), with uniformly bounded interaction diameter $\sup\{\operatorname{diam}(U) : F_U \ne 0\} < \infty$ and uniformly bounded local norm $\sup_{x \in \Z^d} \sum_{U \ni x} \|F_U\| < \infty$. For any finite volume $V$, let $F_V^{\mathrm f} = \sum_{U \subset V} F_U$ be the free-boundary sum, and on tori $\Lambda_L = (\Z/L\Z)^d$ with $L \in q\Z_{\ge 1}$ exceeding twice the interaction range, let $F_{\Lambda_L}$ be the periodized sum counting one copy of each periodic interaction orbit.

Because the local dimension $2S+1$ is finite and $F$ is finite-range, bounded, and $q\Z^d$-periodic, the standard theory of quantum lattice systems~\cite[Chapter~6.2]{BR97} and~\cite[Chapters~I--III]{Sim93} supplies the following properties, which we use throughout Sections~\ref{sec:continuity} and~\ref{sec:uniqueness}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{State space, energy density, and mean entropy.} The set $\mathcal S_q$ of $q\Z^d$-invariant states on $\Alg$ is compact, metrizable, and convex in the weak-$*$ (local) topology. For every $\omega \in \mathcal S_q$, the mean interaction density
\[
  \omega(F)_{\mathrm{dens}}
  = \frac{1}{|C_q|} \sum_{x \in C_q} \sum_{U \ni x} \frac{\omega(F_U)}{|U|}
  = \lim_{l \to \infty} l^{-d}\,\omega(F_{V_l}^{\mathrm f})
\]
is continuous and affine on $\mathcal S_q$, and the mean von Neumann entropy
\[
  s(\omega) = \lim_{l \to \infty} l^{-d} H(\omega_{V_l})
            = \inf_{l \in q\Z_{\ge 1}} l^{-d} H(\omega_{V_l}), \qquad H(\rho) = -\Tr(\rho \log \rho),
\]
is affine and upper semicontinuous on $\mathcal S_q$~\cite[Chapter~6.2]{BR97}.

\item \emph{Periodic variational principle, KMS equivalence, and boundary relative entropy.} The thermodynamic pressure $p(F) = \lim_{L \to \infty} N^{-1}\log\Tr e^{F_{\Lambda_L}}$ (along $L \in q\Z_{\ge 1}$, $N = L^d$) exists, coincides with the free-boundary cube limit $\lim_{l \to \infty} l^{-d}\log\Tr e^{F_{V_l}^{\mathrm f}}$, and satisfies the variational principle
\[
  p(F) = \max_{\omega \in \mathcal S_q} \big\{s(\omega) + \omega(F)_{\mathrm{dens}}\big\}, \qquad
  \Eq_q(F) = \operatorname{arg\,max}_{\omega \in \mathcal S_q} \big\{s(\omega) + \omega(F)_{\mathrm{dens}}\big\}.
\]
The set $\Eq_q(F)$ is a nonempty compact convex face of $\mathcal S_q$. For $F = -\beta H$ ($\beta > 0$), $\Eq_q(-\beta H)$ coincides precisely with the set of $q\Z^d$-invariant $\beta$-KMS states for the infinite-volume Heisenberg dynamics $\alpha_t$ generated by $H$~\cite[Chapter~6.2]{BR97},~\cite{Sim93}. Explicitly, the KMS energy--entropy balance inequality $\beta\,\omega(A^*[H,A]) \ge \omega(A^*A)\log\big(\omega(A^*A)/\omega(AA^*)\big)$ yields the finite-box relative-entropy bound
\[
  0 \le D(\rho_{V_L} \Vert \sigma_{V_L}) \le 2\beta \|V_{\partial V_L}\| = O(N/L)
\]
for every $q\Z^d$-invariant $\beta$-KMS state $\omega$ with cube density matrix $\rho_{V_L}$ against the free-boundary Gibbs density $\sigma_{V_L} = e^{-\beta H_{V_L}^{\mathrm f}}/\Tr e^{-\beta H_{V_L}^{\mathrm f}}$, where $V_{\partial V_L}$ is the sum of interaction terms crossing $\partial V_L$ and $N = L^d$.

\item \emph{Tangent-functional selection.} For any self-adjoint $q\Z^d$-periodic finite-range perturbation $D$, the convex function $t \mapsto p(F + tD)$ has directional right derivative
\[
  \left.\partial_t^+ p(F + tD)\right|_{t=0}
  = \max_{\omega \in \Eq_q(F)} \omega(D)_{\mathrm{dens}}
  = \max_{\omega \in \Eq_{q,\mathrm e}(F)} \omega(D)_{\mathrm{dens}},
\]
where $\Eq_{q,\mathrm e}(F)$ denotes the extreme points ($q\Z^d$-ergodic elements) of $\Eq_q(F)$. Moreover, every local cluster point of periodic finite-volume Gibbs states for $F + tD$, taken first as $L \to \infty$ at fixed $t > 0$ and then as $t \downarrow 0$, lies in the maximizing face of $\Eq_q(F)$~\cite{Sim93}. At $F = K$ and $q = 2$, writing $\Eq_\beta = \Eq_2(K)$ and $\Eq_{\beta,\mathrm e} = \Eq_{2,\mathrm e}(K)$, physical $SO(3)$ invariance yields $a(\beta) = \max_{\omega \in \Eq_\beta} |m(\omega)| = \max_{\omega \in \Eq_{\beta,\mathrm e}} |m(\omega)|$.

\item \emph{Choquet ergodic decomposition and mean-square convergence.} Every $\omega \in \Eq_q(F)$ is the barycenter of a unique Borel probability measure concentrated on $\Eq_{q,\mathrm e}(F)$~\cite[Section~4.3]{BR97}. A state $\omega \in \Eq_q(F)$ belongs to $\Eq_{q,\mathrm e}(F)$ if and only if spatial averages of every local observable $B \in \Alg$ converge in mean square: with $H_l = q\Z^d \cap V_l$ and $\overline B_l = |H_l|^{-1}\sum_{x \in H_l} \tau_x B$,
\[
  \lim_{l \to \infty} \omega\big((\overline B_l - \omega(B)\one)^*(\overline B_l - \omega(B)\one)\big) = 0,
\]
and likewise for cell-averaged periodic local densities.
\end{enumerate}

\subsection{Bond-plane geometry, slab criterion, and local spin representations}

Let $J_{xy} = J_{yx} \ge 0$ ($x, y \in \Z^d$), $J_{xx} = 0$, be symmetric finite-range couplings whose positive-bond graph on $\Z^d$ is connected and bipartite; position-dependent weights are permitted. For each coordinate $\nu \in \{1,\dots,d\}$ and integer $l \in \Z$, let $\theta$ reflect $x_\nu \mapsto 2l+1-x_\nu$ while leaving all other coordinates fixed, and assume $J_{\theta x, \theta y} = J_{xy}$. For either half-space $H$ bounded by this plane, the bond-plane reflection-positivity condition~\eqref{eq:rp-slab} reads
\begin{equation}\label{eq:rp-cond}
  G^\theta_{xy} = J_{x,\theta y} \quad (x, y \in H), \qquad
  \sum_{x, y \in H} \overline{u_x}\, G^\theta_{xy} u_y \ge 0
  \quad \text{for every finitely supported } u.
\end{equation}
On an even torus $\Lambda_L = (\Z/L\Z)^d$ with periodized weights, define the weighted graph Laplacian $L_J$ and the unit nearest-neighbor Laplacian $L_0$ by
\[
  (L_J u)_i = \sum_{j \in \Lambda_L} J_{ij}(u_i - u_j), \qquad
  (u, L_J u) = \sum_{\{i,j\}} J_{ij}|u_i - u_j|^2,
\]
using the unnormalized counting inner product $(u,v) = \sum_{i \in \Lambda_L} \overline{u_i} v_i$. Write $\one^\perp = \{u \in \C^{\Lambda_L} : \sum_i u_i = 0\}$ for the orthogonal complement of the constant vector $\one$.

\begin{proposition}[Geometry, Fourier slab criterion, entrywise positivity, and Laplacian comparison]\label{prop:rp-geom}
Assume the couplings $J_{xy}$ are symmetric, nonnegative, finite-range, connected, and bipartite, and satisfy~\eqref{eq:rp-cond} across every coordinate bond plane. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item The weights are $\Gamma$-periodic ($\Gamma = 2\Z^d$), and the total site weight $\kappa = \sum_y J_{xy} > 0$ is independent of $x$. There exists $j_0 > 0$ such that
\[
\begin{gathered}
  J_{x, x + e_\nu} \ge j_0, \qquad \eta_x = (-1)^{\sum_{\nu=1}^d x_\nu}, \\
  J_{xy} > 0 \implies \Big(\max_{1 \le \nu \le d} |x_\nu - y_\nu| \le 1 \text{ and } \eta_x \eta_y = -1\Big).
\end{gathered}
\]

\item Condition~\eqref{eq:rp-cond} passes to every sufficiently large even periodic torus $\Lambda_L = (\Z/L\Z)^d$ (in particular every even $L \ge 4$), and the periodized weighted Laplacian satisfies
\[
  j_0 L_0 \preceq L_J \preceq 2\kappa I, \qquad L_J^{-1} \preceq j_0^{-1} L_0^{-1} \quad \text{on } \one^\perp,
\]
uniformly in $L$, where $I$ is the identity matrix on $\C^{\Lambda_L}$.

\item For translation-invariant weights $J_{xy} = J(y-x)$ with coordinate reflection symmetry and coordinate spans at most $1$, condition~\eqref{eq:rp-cond} is equivalent to the Fourier slab criterion
\begin{equation}\label{eq:slab-fourier}
  \sum_{z \in \Z^d :\, z_\nu = 0} J(e_\nu + z) e^{ik\cdot z} \ge 0
  \qquad \text{for every } \nu \in \{1,\dots,d\} \text{ and every } k \in \T^{d-1},
\end{equation}
where $\T = \R/(2\pi\Z)$ and the $\nu$-th coordinate of $k$ is understood to be zero.

\item In the standard on-site $S^3$-diagonal basis $\{|m\rangle : m = -S, -S+1, \dots, S\}$ of $\C^{2S+1}$ for the right-handed rotated spins $\mathbf S_i$ of~\eqref{eq:staggered-frame}, the operator $X_i$ and the shifted bond operators
\[
  D_{ij} = \mathbf R_i \cdot \mathbf R_j + S^2 \one
         = \tfrac12\big(S_i^+ S_j^- + S_i^- S_j^+\big) + S^2\one - S_i^3 S_j^3
\]
on positive bonds are entrywise nonnegative with $\|D_{ij}\| \le 4S^2$. Consequently, $e^{sK}$ is entrywise nonnegative for every $s \ge 0$, and $0 \le \langle X_i X_j \rangle_{\beta,0} \le S^2$ for all sites $i, j$ and all $\beta \ge 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Proof strategy.} Reflections in adjacent parallel bond planes generate $\Gamma$-translations and act transitively on $\Z^d$, while the $2\times 2$ principal minors of $G^\theta \succeq 0$ force every positive bond to have coordinate span at most one and every nearest-neighbor bond to be strictly positive. Periodization preserves positive semidefiniteness by tiling test vectors tangentially, the positive nearest-neighbor lower bound immediately compares $L_J$ with $L_0$, and Fourier orthogonality turns the tangential crossing convolution into the slab symbol~\eqref{eq:slab-fourier}. Entrywise nonnegativity of $X_i$, the shifted bond operators $D_{ij}$, and $e^{sK}$ ($s \ge 0$) follows directly in the $S^3$-diagonal basis.

\emph{Part~\textup{(a)}.} Composing reflections in two adjacent parallel bond planes produces translation by $2e_\nu$, while reflecting across an adjacent plane moves any site by one step along $e_\nu$. The reflection group therefore contains $\Gamma$ and acts transitively on $\Z^d$, making $J$ $\Gamma$-periodic and $\kappa = \sum_y J_{xy}$ independent of $x$.

Fix a coordinate $\nu$ and suppose the largest span $|x_\nu - y_\nu|$ among positive bonds is $r \ge 2$. Pick a bond $\{x,y\}$ attaining $r$ with $y_\nu = x_\nu + r$, and let $\theta$ reflect across the plane $\{z_\nu = y_\nu - \tfrac12\}$, taking the half-space $H = \{z_\nu \le y_\nu - 1\}$ containing both $x$ and $\theta y$. Since $|x_\nu - (\theta x)_\nu| = 2r - 1 > r$, we have $G^\theta_{xx} = J_{x,\theta x} = 0$. On the other hand, positive semidefiniteness of $G^\theta$ implies $|G^\theta_{uv}|^2 \le G^\theta_{uu} G^\theta_{vv}$ by its $2 \times 2$ principal minors, forcing $G^\theta_{x,\theta y} = 0$ and contradicting $G^\theta_{x,\theta y} = J_{xy} > 0$. Thus every positive bond satisfies $\max_\nu |x_\nu - y_\nu| \le 1$.

By connectivity, every bond plane is crossed by at least one positive bond, whose endpoints lie in the two adjacent layers by the span bound. The corresponding nonzero row of $G^\theta$ must have a strictly positive diagonal entry, providing a positive nearest-neighbor bond normal to the plane. Reflections in the remaining $d - 1$ coordinates act transitively on the layer and transport this bond to every position along the plane; $\Gamma$-periodicity then supplies a uniform lower bound $J_{x, x + e_\nu} \ge j_0 > 0$. Because all nearest-neighbor bonds are positive, the nearest-neighbor lattice fixes the bipartition coloring up to a global sign as $\eta_x = (-1)^{\sum_{\nu=1}^d x_\nu}$. Hence every positive bond satisfies $\eta_x \eta_y = -1$ (equivalently, an odd number of nonzero displacement coordinates), and every bond-plane reflection reverses $\eta_x$.

\emph{Part~\textup{(b)}.} Periodize the couplings on $\Lambda_L = (\Z/L\Z)^d$ by summing $J_{x, y + Ln}$ over $n \in \Z^d$ for even $L \ge 4$. Because every positive bond has coordinate span at most $1$, any pair of opposite bond planes separating $\Lambda_L$ into two halves involves disjoint boundary layers on each side, and the torus crossing matrix splits into two decoupled blocks, each obtained by tangential periodization of the infinite-volume layer matrix. To check positive semidefiniteness of a block on a tangential test vector $u$ on $(\Z/L\Z)^{d-1}$, repeat $u$ periodically over $m^{d-1}$ tangential copies of side $L$ and extend by zero outside. Dividing the nonnegative infinite-volume quadratic form by $m^{d-1}$, only cells on the outer boundary have missing terms---a fraction $O(1/m)$ with uniformly bounded contribution per cell by finite range and periodicity. Sending $m \to \infty$ yields the nonnegative torus quadratic form.

For the Laplacian bounds, part~\textup{(a)} gives $J_{x, x+e_\nu} \ge j_0$ on every nearest-neighbor bond, so
\[
  (u, L_J u) = \sum_{\{x,y\}} J_{xy} |u_x - u_y|^2
             \ge j_0 \sum_{\{x,y\}:\, |x-y|=1} |u_x - u_y|^2 = j_0 (u, L_0 u).
\]
Likewise, $|u_x - u_y|^2 \le 2(|u_x|^2 + |u_y|^2)$ yields $(u, L_J u) \le 2\kappa \|u\|_2^2$, so $j_0 L_0 \preceq L_J \preceq 2\kappa I$. On $\one^\perp$, both operators are strictly positive definite, and the variational identity $(f, L_J^{-1} f) = \sup_{u \in \one^\perp} [2\Re(f,u) - (u, L_J u)]$ immediately reverses $j_0 L_0 \preceq L_J$ to $L_J^{-1} \preceq j_0^{-1} L_0^{-1}$.

\emph{Part~\textup{(c)}.} For translation-invariant weights $J_{xy} = J(y-x)$ with coordinate reflection symmetry and coordinate spans at most $1$, only the boundary layer adjacent to the cut contributes to $G^\theta$, where it acts as tangential convolution with the even kernel $z \mapsto J(e_\nu + z)$ ($z_\nu = 0$). By orthogonality of exponentials, for any finitely supported tangential test vector $u$ with trigonometric polynomial $\widehat u(k) = \sum_{x : x_\nu = 0} u_x e^{-ik\cdot x}$,
\[
  \sum_{x, y} \overline{u_x}\, G^\theta_{xy} u_y
  = \int_{\T^{d-1}} \left(\sum_{z :\, z_\nu = 0} J(e_\nu + z) e^{ik\cdot z}\right) |\widehat u(k)|^2\, \frac{dk}{(2\pi)^{d-1}},
\]
showing sufficiency of~\eqref{eq:slab-fourier}. Conversely, testing on $u_x = e^{ik\cdot x}$ restricted to tangential cubes of side $M$ and dividing by $M^{d-1}$ yields the left-hand side of~\eqref{eq:slab-fourier} in the limit $M \to \infty$ (as missing boundary terms have fraction $O(1/M)$), proving necessity.

\emph{Part~\textup{(d)}.} At each site, let $|m\rangle$ ($m = -S, -S+1, \dots, S$) be the standard orthonormal eigenbasis of $S^3$ in which
\[
  S^3 |m\rangle = m |m\rangle, \qquad
  S^\pm |m\rangle = \sqrt{v - m(m \pm 1)}\, |m \pm 1\rangle, \qquad v = S(S+1),
\]
with $X = (S^+ + S^-)/2$, $Y = (S^+ - S^-)/(2i)$, and $W_i = \eta_i S_i^3$. Then $X_i$ is real symmetric and entrywise nonnegative with $\|X_i\| = S$. On every positive bond $\eta_i \eta_j = -1$, so $\mathbf R_i \cdot \mathbf R_j = X_i X_j + Y_i Y_j - S_i^3 S_j^3 = \tfrac12(S_i^+ S_j^- + S_i^- S_j^+) - S_i^3 S_j^3$. Adding $S^2\one$ gives diagonal entries $S^2 - m_i m_j \ge 0$ and nonnegative off-diagonal entries, with $\|D_{ij}\| \le 4S^2$ by summing the four operator norm bounds. Shifting $K$ by the scalar $\beta S^2 \sum_{\{i,j\}} J_{ij}\one$ yields an entrywise nonnegative matrix, so $e^{sK}$ is entrywise nonnegative for all $s \ge 0$. Hence $\Tr(X_i X_j e^K) \ge 0$, and the operator norm bound $\|X_i X_j\| \le S^2$ yields $0 \le \langle X_i X_j \rangle_{\beta,0} \le S^2$.
\end{proof}

As an illustration in $d = 3$, assigning weight $A > 0$ to the six axial nearest-neighbor displacements and weight $B \ge 0$ to the eight body diagonals $(\pm 1, \pm 1, \pm 1)$ yields the slab symbol $A + 4B \cos k_1 \cos k_2$, so~\eqref{eq:slab-fourier} holds if and only if $4B \le A$ (see Appendix~\ref{app:sharpness} for sharpness). Because global physical spin rotations preserve $K$, the three staggered components $X, Y, W$ have identical zero-field two-point functions, including the on-site value $\langle X_i^2 \rangle_{\beta,0} = v/3 = S(S+1)/3$, and a global $\pi$-rotation about $S^3$ makes $p_L(\beta,h)$ even in $h$.

Setting $\rho_N = \langle (M_X/N)^2 \rangle_{\beta,0}$, the unified single-slice transfer estimate in Appendix~\ref{app:transfer} directly bounds the equal-time order parameter by the spontaneous staggered magnetization.

\begin{corollary}[Equal-time order parameter]\label{cor:equal-time-op}
At every fixed $\beta \in [0,\infty)$,
\[
  \limsup_{N \to \infty} \rho_N \le a(\beta)^2.
\]
In particular, $\liminf_{N \to \infty} \rho_N > 0$ implies $a(\beta) > 0$, and $a(\beta) = 0$ implies $\lim_{N \to \infty} \rho_N = 0$.
\end{corollary}

\begin{proof}
At $\beta = 0$, the normalized product trace gives $\rho_N = S(S+1)/(3N) \to 0 = a(0)^2$ directly. For $\beta \in (0,\infty)$, set $\mathcal M = M_X/N$, and denote its spectral measurement law in the zero-field torus Gibbs state by $\Pr(\mathcal M \in E) = \langle \one_E(\mathcal M) \rangle_{\beta,0}$. For any $\epsilon > 0$ and $u > 0$, the spectral inequality $\one_{[\epsilon,\infty)}(\mathcal M) \le e^{N u(\mathcal M - \epsilon)}$ and Lemma~\ref{lem:transfer} (Appendix~\ref{app:transfer}) applied with $A = K$ and $D = u M_X = \sum_i (u X_i)$ (for $0 < u S \le 1$) yield
\[
  \limsup_{N \to \infty} N^{-1} \log \Pr(\mathcal M \ge \epsilon)
  \le -u\epsilon + p(\beta, u) - p(\beta, 0) + C u^2.
\]
By the global $\pi$-rotation about $S^3$, the same bound holds for $\Pr(\mathcal M \le -\epsilon)$. Since $p(\beta, \cdot)$ is even and convex, $a(\beta) = \partial_h^+ p(\beta,0) \ge 0$. For every $\epsilon > a(\beta)$, choosing $u > 0$ sufficiently small makes the right-hand side strictly negative, whence $\Pr(|\mathcal M| \ge \epsilon) \to 0$ as $N \to \infty$. Since $\|\mathcal M\| \le S$, we have $\rho_N \le \epsilon^2 + S^2 \Pr(|\mathcal M| \ge \epsilon)$. Letting $N \to \infty$ and then $\epsilon \downarrow a(\beta)$ gives the claim.
\end{proof}

\subsection{Weighted reflection positivity and Gaussian domination}

We now establish weighted reflection positivity and Gaussian domination in a general form covering anisotropic exchange weights, arbitrary real uniform staggered fields, and on-site quadratic anisotropy, both for static perturbations and for single-slice measurements.

\begin{proposition}[Weighted reflection positivity and Gaussian domination]\label{prop:gauss-dom}
Assume the couplings $J_{ij}$ satisfy~\eqref{eq:rp-cond} on an even torus $\Lambda_L = (\Z/L\Z)^d$ ($L \ge 4$). Fix a component $b \in \{X, Y, W\}$ and consider an exponent
\[
  A = \sum_{\alpha \in \{X,Y,W\}} g_\alpha T_\alpha + \sum_{i \in \Lambda_L} U_i, \qquad g_\alpha \ge 0, \quad g_b > 0,
\]
where the self-adjoint one-site terms $U_i$ are covariant under the conjugate bond-plane reflections $\Theta$ defined in the proof below. In particular, this includes every exponent of the form
\begin{equation}\label{eq:gauss-dom-A}
  A = \sum_{\alpha \in \{X,Y,W\}} g_\alpha T_\alpha + H \cdot \mathbf M_R - \gamma \sum_{i \in \Lambda_L} W_i^2,
  \qquad g_\alpha \ge 0, \quad g_b > 0, \quad H \in \R^3, \quad \gamma \in \R,
\end{equation}
as well as the isotropic zero-field exponent $A = K$ ($g_\alpha = \beta > 0$, $H = 0$, $\gamma = 0$). Writing $Z_A = \Tr e^A$ and $f \cdot b = \sum_{i \in \Lambda_L} f_i b_i$, every real vector $f \in \R^{\Lambda_L}$ with $f \perp \one$ satisfies
\begin{equation}\label{eq:gauss-dom-static}
  \log \frac{Z_{A + f \cdot b}}{Z_A} \le \frac{(f, L_J^{-1} f)}{2 g_b}.
\end{equation}
Moreover, when $A$ has the form~\eqref{eq:gauss-dom-A} with parameters in a bounded subset of $\{g_\alpha \ge 0,\ g_b \ge g_{\min} > 0,\ H \in \R^3,\ \gamma \in \R\}$, there exists a constant $C_3 < \infty$ independent of $L$ such that for every real $f \perp \one$ with $\|f\|_\infty \le 1$,
\begin{equation}\label{eq:gauss-dom-slice}
  \log \langle e^{f \cdot b} \rangle_A \le \frac{(f, L_J^{-1} f)}{2 g_b} + C_3 \|f\|_2^2.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Proof strategy.} We complete the square on the $b$-component exchange with a real trial field $u$, choose a local basis in which spatial bond-plane reflection combined with complex conjugation maps every staggered component $R_i^\alpha$ to $R_{\theta i}^\alpha$, and apply a Gram decomposition of $G^\theta \succeq 0$ together with the time-ordered Duhamel expansion to prove reflection positivity $\mathcal Z(u)^2 \le \mathcal Z(u^l)\mathcal Z(u^r)$. An extremality argument counting agreeing geometric nearest-neighbor edges forces every maximizer to be constant, yielding~\eqref{eq:gauss-dom-static}, and Lemma~\ref{lem:transfer} lifts this to the single-slice bound~\eqref{eq:gauss-dom-slice}.

Rotate the standard on-site $S^3$-diagonal basis of Proposition~\ref{prop:rp-geom}(d) through $\pi/2$ about the $X$-axis at every site. In this basis, the right-handed components $S_i^1 = X_i$ and $S_i^2 = Y_i$ are real symmetric, while $S_i^3$ is purely imaginary. Let $\Theta$ denote spatial reflection across a bond plane $\theta$ combined with complex conjugation of matrix entries in this basis. Then $\Theta$ is antilinear, multiplicative, and preserves the order of operator products. Since $\eta_{\theta i} = -\eta_i$ across every bond plane, $\Theta$ maps $W_i = \eta_i S_i^3$ to $\eta_i(-S_{\theta i}^3) = \eta_{\theta i} S_{\theta i}^3 = W_{\theta i}$, while also sending $X_i \mapsto X_{\theta i}$ and $Y_i \mapsto Y_{\theta i}$. Consequently, $\Theta$ sends every real linear combination $H \cdot \mathbf R_i$ with constant $H \in \R^3$ and every real multiple $-\gamma W_i^2$ ($\gamma \in \R$) to its reflected copy at $\theta i$, verifying covariance for~\eqref{eq:gauss-dom-A}.

For any real field $u \in \R^{\Lambda_L}$, set $r_i^\alpha = R_i^\alpha - \one_{\{\alpha = b\}} u_i \one$ and define
\begin{align*}
  A(u) &= \sum_{i \in \Lambda_L} U_i + \frac{\kappa}{2}\sum_{i,\alpha} g_\alpha (R_i^\alpha)^2
          - \frac12 \sum_{\{i,j\},\alpha} J_{ij} g_\alpha (r_i^\alpha - r_j^\alpha)^2 \\
       &= A + g_b (L_J u) \cdot b - \frac{g_b}{2} (u, L_J u)\one, \qquad \mathcal Z(u) = \Tr e^{A(u)}.
\end{align*}
Expanding the squares verifies the second equality, using $\sum_j J_{ij} = \kappa$ and the definition of $L_J$.

Cut the torus $\Lambda_L$ along a bond plane and its opposite plane, dividing $\Lambda_L$ into a left half $H$ and its reflected image $\theta H$. Write $l_i = u_i$ and $r_i = u_{\theta i}$ for $i \in H$, and let $u^l, u^r$ be the fields on $\Lambda_L$ obtained by copying each half into the other by reflection. By Proposition~\ref{prop:rp-geom}(b), the torus crossing matrix $G^\theta \succeq 0$ is real symmetric positive semidefinite and therefore admits a real Gram factorization $G^\theta = \sum_m v_m v_m^{\mathsf T}$. Assigning the two self-squares of every crossing bond separately to their respective halves (whose row and column weights match by symmetry of $G^\theta$), we decompose
\[
\begin{gathered}
  A(u) = P(l) + \Theta P(r) + \sum_{m,\alpha} C_{m,\alpha}(l)\, \Theta C_{m,\alpha}(r), \\
  C_{m,\alpha}(l) = \sqrt{g_\alpha} \sum_{i \in H} v_m(i)\big(R_i^\alpha - \one_{\{\alpha = b\}} l_i \one\big),
\end{gathered}
\]
where $P(l)$ gathers all terms supported on $H$, and reflection invariance gives the same functional form for $\Theta P(r)$ on $\theta H$.

Expand $\mathcal Z(u) = \Tr e^{P + Q}$ in the mixed operator $Q = \sum_a Q_a$, where $Q_a = C_a(l)\Theta C_a(r)$ and $a = (m,\alpha)$, relative to $P = P(l) + \Theta P(r)$ via the iterated Duhamel series:
\[
  \mathcal Z(u) = \sum_{n=0}^\infty \sum_{a_1,\dots,a_n} \int_{\Delta_n}
  \Tr\big(e^{s_0 P} Q_{a_1} e^{s_1 P} \cdots Q_{a_n} e^{s_n P}\big)\, ds_1 \cdots ds_n,
\]
where $\Delta_n = \{s_j \ge 0 : \sum_{j=0}^n s_j = 1\}$ has volume $1/n!$. The series converges absolutely in finite dimension by the norm bound $e^{\|P\|}(\sum_a \|C_a(l)\|\|C_a(r)\|)^n / n!$. Because operators on $H$ and $\theta H$ act on disjoint tensor factors and commute, each trace integrand factors as $T_{a_1,\dots,a_n}(s; l)\,\overline{T_{a_1,\dots,a_n}(s; r)}$, where
\[
  T_{a_1,\dots,a_n}(s; l) = \Tr_{\Hilb_H}\big(e^{s_0 P(l)} C_{a_1}(l) e^{s_1 P(l)} \cdots C_{a_n}(l) e^{s_n P(l)}\big).
\]
For the reflected fields $u^l$ and $u^r$, the corresponding integrands are $|T_{a_1,\dots,a_n}(s; l)|^2$ and $|T_{a_1,\dots,a_n}(s; r)|^2$. Applying Cauchy--Schwarz to this sum of integrals yields
\begin{equation}\label{eq:rp-cs}
  \mathcal Z(u)^2 \le \mathcal Z(u^l)\,\mathcal Z(u^r).
\end{equation}

Adding a constant to $u$ leaves $A(u)$ unchanged. On the zero-mean subspace $\one^\perp$, the negative quadratic term $-\tfrac{g_b}{2}(u, L_J u)$ dominates the linear operator-norm growth $|\log Z_{A + g_b(L_J u)\cdot b} - \log Z_A| \le g_b S \|L_J u\|_1$ because $L_J \succeq j_0 L_0 > 0$ on $\one^\perp$ by Proposition~\ref{prop:rp-geom}(b), so $\mathcal Z(u)$ attains a global maximum. Among all maximizers, choose one with the largest number of geometric nearest-neighbor edges $\{i,j\}$ ($|i-j| = 1$) whose endpoint values agree ($u_i = u_j$). If some geometric nearest-neighbor edge disagrees, cut the torus along the bond plane bisecting that edge (and its opposite plane). By~\eqref{eq:rp-cs}, both reflected fields $u^l$ and $u^r$ are also maximizers, after recentering if necessary. Across the two copies $u^l$ and $u^r$, the total count of agreeing internal geometric nearest-neighbor edges is twice the original internal count, while every geometric nearest-neighbor edge crossing either cut plane now agrees in both copies---including the chosen disagreeing edge. Thus at least one copy strictly increases the count, contradicting maximality. This counting argument uses only geometric nearest-neighbor edges, even when longer diagonal bonds cross the cuts. Consequently the maximizing field is constant, and $\mathcal Z(u) \le \mathcal Z(0)$ for all $u \in \R^{\Lambda_L}$.

Substituting $u = g_b^{-1} L_J^{-1} f$ (for $f \perp \one$) into $\mathcal Z(u) \le \mathcal Z(0)$ yields~\eqref{eq:gauss-dom-static}. Finally, for $A$ of the form~\eqref{eq:gauss-dom-A} on a bounded parameter set and any real $f \perp \one$ with $\|f\|_\infty \le 1$, the summands $d_i = f_i b_i$ of $D = f \cdot b$ commute pairwise and satisfy $\|d_i\| \le S$. Applying Lemma~\ref{lem:transfer} (Appendix~\ref{app:transfer}) gives $\log\Tr(e^A e^{f \cdot b}) \le \log Z_{A + f\cdot b} + C_3 \|f\|_2^2$ with $C_3$ independent of $L$; subtracting $\log Z_A$ and combining with~\eqref{eq:gauss-dom-static} proves~\eqref{eq:gauss-dom-slice}.
\end{proof}

\subsection{Falk--Bruch spectral bound, double commutator, and block variance}

For a self-adjoint operator $Q$ and self-adjoint exponent $A$, define the Duhamel two-point functional $b_A(Q)$, the equal-time second moment $s_A(Q)$, and the double commutator $c_A(Q)$ by
\[
  b_A(Q) = \int_0^1 \frac{\Tr\big(e^{(1-s)A} Q e^{sA} Q\big)}{\Tr e^A}\, ds, \qquad
  s_A(Q) = \langle Q^2 \rangle_A, \qquad
  c_A(Q) = \langle [Q, [Q, A]] \rangle_A.
\]
By Duhamel's formula, the first two derivatives of $\log Z_{A + tQ}$ at $t = 0$ are $\langle Q \rangle_A$ and $b_A(Q) - \langle Q \rangle_A^2$, while those of $\log \langle e^{tQ} \rangle_A$ are $\langle Q \rangle_A$ and $s_A(Q) - \langle Q \rangle_A^2$. Applying~\eqref{eq:gauss-dom-static} to $t f$ for small $t \in \R$ of either sign (for any $A$ as in Proposition~\ref{prop:gauss-dom}), and likewise~\eqref{eq:gauss-dom-slice} when $A$ has the form~\eqref{eq:gauss-dom-A} on a bounded parameter set, forces the first derivative to vanish and gives, for every $f \perp \one$,
\begin{equation}\label{eq:duhamel-dom}
  \langle f \cdot b \rangle_A = 0, \qquad
  b_A(f \cdot b) \le g_b^{-1}(f, L_J^{-1} f), \qquad
  s_A(f \cdot b) \le g_b^{-1}(f, L_J^{-1} f) + 2C_3 \|f\|_2^2.
\end{equation}
The sharper spectral comparison below retains the energy dependence required at low temperature.

\begin{lemma}[Falk--Bruch spectral bound]\label{lem:falk-bruch}
For any self-adjoint $A$ and $Q$, the quantities $s = s_A(Q)$, $b = b_A(Q)$, and $c = c_A(Q)$ are nonnegative, and for every $B \ge b$ with $B > 0$,
\[
  s \le \tfrac12 \sqrt{Bc}\,\coth\sqrt{c/(4B)} \le B + \tfrac12\sqrt{Bc}, \qquad
  0 \le s - b \le \frac{c}{12},
\]
where the first upper bound takes its continuous value $B$ when $c = 0$.
\end{lemma}

\begin{proof}
In an orthonormal eigenbasis of $A$ with eigenvalues $\xi_m$ and weights $p_m = e^{\xi_m}/\sum_n e^{\xi_n}$, set for every ordered pair $(m,n)$
\[
  x_{mn} = \tfrac12|\xi_m - \xi_n|, \qquad
  w_{mn} = |Q_{mn}|^2\,\frac{p_m - p_n}{\xi_m - \xi_n} \ge 0,
\]
with the quotient equal to $p_m$ whenever $\xi_m = \xi_n$. Direct evaluation gives
\[
  b = \sum_{m,n} w_{mn}, \qquad
  s = \sum_{m,n} w_{mn}\, x_{mn}\coth x_{mn}, \qquad
  c = 4 \sum_{m,n} w_{mn}\, x_{mn}^2,
\]
using $x\coth x = 1$ at $x = 0$, symmetrization of $p_m, p_n$ with $|Q_{mn}| = |Q_{nm}|$ for $s$, and $\langle m | (Q^2 A - 2QAQ + AQ^2) | m \rangle = 2\sum_n (\xi_m - \xi_n)|Q_{mn}|^2$ for $c$. All three quantities are therefore nonnegative.

For $x > 0$, expanding the even continuous piecewise $C^1$ periodic extension of $t \mapsto \cosh(xt)$ from $[-1,1]$ in a uniformly convergent cosine Fourier series yields, upon evaluating at $t = 1$ and multiplying by $x/\sinh x$, the partial-fraction identity
\[
  F_0(u) := \sqrt{u}\,\coth\sqrt{u} = 1 + 2\sum_{n=1}^\infty \frac{u}{u + \pi^2 n^2} \qquad (u \ge 0).
\]
Each summand is increasing and concave on $[0,\infty)$, hence so is $F_0$, with $F_0(0) = 1$ and $F_0'(0) = 1/3$ from the Taylor expansion of $\sinh$ and $\cosh$. Thus $1 \le F_0(u) \le 1 + u/3$, which immediately gives $0 \le s - b \le c/12$. If $b = 0$, then every $w_{mn} = 0$ and $s = c = 0$, so all inequalities hold trivially. Otherwise, Jensen's inequality for the probability weights $w_{mn}/b$ gives $s \le b F_0(c/(4b))$. At fixed $c \ge 0$, the derivative $\partial_b [b F_0(c/(4b))] = F_0(u) - u F_0'(u) \ge F_0(0) = 1 > 0$ (by concavity of $F_0$), so replacing $b$ by $B \ge b$ yields $s \le B F_0(c/(4B)) = \tfrac12\sqrt{Bc}\,\coth\sqrt{c/(4B)}$. Finally, $x \coth x = x + 2x/(e^{2x} - 1) \le x + 1$ for $x \ge 0$ gives the linear upper bound $B + \tfrac12\sqrt{Bc}$.
\end{proof}

For translation-invariant couplings $J_{xy} = J(y-x)$, zero field $A = K$, and $\beta > 0$, let $k \in (2\pi/L)\Z^d \bmod 2\pi$ range over the allowed torus momenta and define
\[
  \gamma_J(k) = \kappa^{-1} \sum_z J(z)\cos(k \cdot z), \qquad
  \lambda_J(k) = \kappa\big(1 - \gamma_J(k)\big), \qquad
  \gamma_d(k) = d^{-1} \sum_{\nu=1}^d \cos k_\nu.
\]
Choose a real orthonormal eigenbasis $\{f_k\}$ of $L_J$ on $\Lambda_L$ by assigning $\sqrt{2/N}\cos(k\cdot i)$ and $\sqrt{2/N}\sin(k\cdot i)$ to each two-element pair $\{k,-k\}$ and $N^{-1/2} e^{ik\cdot i}$ whenever $k = -k$. Then $L_J f_k = \lambda_J(k) f_k$ and $\sum_i f_k(i) f_k(i+z) = \cos(k\cdot z)$. Define
\[
  Q_k = \sum_{i \in \Lambda_L} f_k(i) X_i, \qquad (s_k, b_k, c_k) = (s_K, b_K, c_K)(Q_k), \qquad
  g_z = \langle X_0 X_z \rangle_{\beta,0}, \qquad G = \kappa^{-1} \sum_z J(z) g_z.
\]
By spin isotropy and $s_k = \sum_z g_z \cos(k\cdot z)$, we have $\langle K \rangle_{\beta,0} = \tfrac32 \beta N \kappa G$ and $s_0 = N\rho_N$. In the unit nearest-neighbor case, cubic symmetry gives $g_{e_\nu} = g = G$, $\kappa = 2d$, and the negative physical energy per bond is $e = 3g$.

\begin{proposition}[Exact double commutator and infrared estimate]\label{prop:double-comm}
In the translation-invariant zero-field setting above, every allowed torus momentum $k$ satisfies
\[
  c_k = 2\beta \sum_z J(z) g_z \big(1 + \cos(k\cdot z)\big) \le 4\beta \kappa G,
\]
and $c_k = 4d\beta g(1 + \gamma_d(k))$ for unit nearest-neighbor exchange. For every nonzero momentum $k \ne 0$,
\[
  b_k \le B_k := \frac{1}{\beta\kappa\big(1 - \gamma_J(k)\big)}, \qquad
  s_k \le \tfrac12\sqrt{B_k c_k}\,\coth\sqrt{c_k/(4B_k)} \le B_k + \tfrac12\sqrt{B_k c_k}.
\]
In the unit nearest-neighbor case, the middle expression equals
\[
  \sqrt{g/2}\, F\big(\gamma_d(k)\big)\, \coth\!\left(\beta d \sqrt{2g\big(1 - \gamma_d(k)^2\big)}\right), \qquad
  F(x) = \sqrt{\frac{1+x}{1-x}},
\]
understood as its continuous limit $B_k$ whenever $c_k = 0$.
\end{proposition}

\begin{proof}
For $Q = \sum_i f_i X_i$, the term $T_X$ commutes with $Q$. On each opposite-sublattice bond $\{i,j\}$ ($\eta_i \eta_j = -1$), we have $W_i W_j = -S_i^3 S_j^3$, $[X_i, Y_i] = i S_i^3$, and $[X_i, S_i^3] = -i Y_i$. Applying $[Q, \cdot]$ twice gives
\begin{align*}
  [Q, [Q, Y_i Y_j]] &= (f_i^2 + f_j^2) Y_i Y_j - 2 f_i f_j S_i^3 S_j^3 = (f_i^2 + f_j^2) Y_i Y_j + 2 f_i f_j W_i W_j, \\
  [Q, [Q, W_i W_j]] &= -(f_i^2 + f_j^2) S_i^3 S_j^3 + 2 f_i f_j Y_i Y_j = (f_i^2 + f_j^2) W_i W_j + 2 f_i f_j Y_i Y_j.
\end{align*}
Summing the two lines yields $[Q, [Q, Y_i Y_j + W_i W_j]] = (f_i + f_j)^2(Y_i Y_j + W_i W_j)$. Since $\langle Y_i Y_j \rangle_{\beta,0} = \langle W_i W_j \rangle_{\beta,0} = g_{j-i}$ by physical spin isotropy, each unordered bond $\{i,j\}$ contributes $2\beta J_{ij} g_{j-i}(f_i + f_j)^2$ to $c_K(Q)$. Summing over oriented pairs with a factor $\tfrac12$ and using $\sum_i (f_k(i) + f_k(i+z))^2 = 2 + 2\cos(k\cdot z)$ gives the formula for $c_k$; the upper bound $c_k \le 4\beta\kappa G$ follows since $g_z \ge 0$ by Proposition~\ref{prop:rp-geom}(d). Substituting the $2d$ equal nearest-neighbor terms gives $c_k = 4d\beta g(1 + \gamma_d(k))$. For $k \ne 0$,~\eqref{eq:duhamel-dom} with $L_J f_k = \lambda_J(k) f_k$ yields $b_k \le B_k$, and Lemma~\ref{lem:falk-bruch} yields the bounds on $s_k$ together with the unit nearest-neighbor expression.
\end{proof}

Returning to the general (possibly $\Gamma$-periodic, position-dependent) bond-plane reflection-positive class~\eqref{eq:rp-cond}, we next record the correlation-matrix and $O(R^{2-d})$ block-variance bounds needed in Section~\ref{sec:continuity}.

\begin{lemma}[Correlation matrices, Fourier shell bound, and block variance]\label{lem:corr-blocks}
Assume~\eqref{eq:rp-cond} on $\Lambda_L = (\Z/L\Z)^d$ ($d \ge 3$, $L \ge 4$ even), and take $A$ of the form~\eqref{eq:gauss-dom-A} with $H = (h, 0, 0)$ along $X$ (allowing $h = 0$) and parameters in a compact subset of $\{g_\alpha \ge g_{\min} > 0,\ h \in \R,\ \gamma \in \R\}$. For each $b \in \{X, Y, W\}$ and $0 \le \tau \le 1$, define the $N \times N$ matrix $C_b(\tau)$ and scalars $d_b, \chi_b$ by
\[
  C_b(\tau)_{xy} = Z_A^{-1}\Tr\big(e^{(1-\tau)A} b_x e^{\tau A} b_y\big), \qquad
  d_b = N^{-1}\langle M_b^2 \rangle_A, \qquad
  \chi_b = N^{-1}\int_0^1 \one^{\mathsf T} C_b(\tau) \one\, d\tau,
\]
and let $\Pi = I - N^{-1}\one\one^{\mathsf T}$ be the orthogonal projection onto $\one^\perp$. Then there exists a constant $C < \infty$, depending only on the interaction, $S$, $d$, and the compact parameter range (independent of $L$), such that
\begin{equation}\label{eq:corr-matrix-bounds}
\begin{gathered}
  0 \preceq C_b(\tau) \preceq C_b(0), \qquad C_b(0)\one = d_b\one, \qquad 0 \le d_b - \chi_b \le C, \\
  \Pi C_b(0)\Pi \preceq \Pi\big(g_b^{-1} L_J^{-1} + 2 C_3 I\big)\Pi \preceq C\,\Pi\big(I + L_0^{-1}\big)\Pi.
\end{gathered}
\end{equation}
Moreover, for every cube $B_R = \{0, \dots, R-1\}^d$ with $1 \le R \le L$ and block average $\bar b_{x+B_R} = R^{-d}\sum_{i \in x+B_R} b_i$, uniformly in $x \in \Lambda_L$ and $1 \le R \le L$,
\begin{equation}\label{eq:block-variance}
  \langle \bar b_{x+B_R}^2 \rangle_A \le \frac{d_b}{N} + C R^{2-d}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Proof strategy.} Symmetry and convexity in $\tau$ follow in the $S^3$-diagonal basis where $A$ is real symmetric, while transitivity of the bond-plane reflection group gives constant row sums. The projected operator bound and constant-mode difference $d_b - \chi_b$ follow from Proposition~\ref{prop:gauss-dom} and Lemma~\ref{lem:transfer}, and splitting the discrete Fourier Parseval sum at radius $1/R$ yields the $O(R^{2-d})$ block-variance estimate for $d \ge 3$.

In the standard on-site $S^3$-diagonal basis of Proposition~\ref{prop:rp-geom}(d), the operators $X_i$ and $W_i$ are real symmetric while $Y_i$ is purely imaginary and skew-symmetric ($Y_i^{\mathsf T} = \overline{Y_i} = -Y_i$). Because $T_Y = \sum_{\{i,j\}} J_{ij} Y_i Y_j$ is real symmetric and $H$ lies along $X$, the exponent $A$ is real symmetric. For each fixed $b \in \{X,Y,W\}$, transposing or conjugating inside the trace multiplies $b_x$ and $b_y$ by the same sign, so cyclicity implies that $C_b(\tau)$ is real symmetric. Testing $v^{\mathsf T} C_b(\tau) v$ on a real vector $v \in \R^{\Lambda_L}$ in an orthonormal eigenbasis $\{|\psi_n\rangle\}$ of $A$ with eigenvalues $E_n$ gives
\[
  v^{\mathsf T} C_b(\tau) v
  = Z_A^{-1} \sum_{m,n} e^{(1-\tau)E_m + \tau E_n} |\langle \psi_m | (v \cdot b) | \psi_n \rangle|^2,
\]
a sum of exponentials of affine functions of $\tau$ with nonnegative weights that is symmetric under $\tau \mapsto 1 - \tau$ (swapping $m$ and $n$). Convexity on $[0,1]$ therefore yields $0 \preceq C_b(\tau) \preceq C_b(0)$.

Spatial bond-plane reflections act as site permutations in this local basis, preserving $X_i, Y_i, S_i^3$ (hence preserving $A$, since $W_i W_j = -S_i^3 S_j^3$ and $W_i^2 = (S_i^3)^2$) while reversing the signs of $W_x$ and $W_y$ simultaneously. Thus $C_b(\tau)$ is invariant under a transitive group of coordinate permutations, so all row sums of $C_b(0)$ are equal; summing over all $x, y \in \Lambda_L$ gives $C_b(0)\one = d_b\one$.

The projected operator bound in~\eqref{eq:corr-matrix-bounds} follows directly from the third inequality of~\eqref{eq:duhamel-dom} combined with $L_J^{-1} \preceq j_0^{-1} L_0^{-1}$ on $\one^\perp$ from Proposition~\ref{prop:rp-geom}(b). For the constant-mode difference, $C_b(\tau) \preceq C_b(0)$ gives $\chi_b \le d_b$. Comparing $\phi_1(z) = \log\Tr(e^A e^{z M_b}) - \log Z_A$ with $\phi_2(z) = \log Z_{A + z M_b} - \log Z_A$ via Lemma~\ref{lem:transfer} (Appendix~\ref{app:transfer}) with $D = z M_b$ ($|z| S \le 1$) gives $\phi_1(z) - \phi_2(z) \le C' z^2 N$. Since $\phi_1$ and $\phi_2$ agree in value and first derivative at $z = 0$, comparing second derivatives at $z = 0$ yields $N(d_b - \chi_b) = (N d_b - \langle M_b \rangle_A^2) - (N \chi_b - \langle M_b \rangle_A^2) \le 2 C' N$, proving $0 \le d_b - \chi_b \le C$.

To derive~\eqref{eq:block-variance}, let $z \in \R^{\Lambda_L}$ be the normalized block indicator $z_i = R^{-d}\one_{x+B_R}(i)$, so that $\sum_i z_i = 1$, $\|z\|_2^2 = R^{-d}$, and its discrete Fourier transform $\widehat z(k) = \sum_i z_i e^{-ik\cdot i}$ satisfies $|\widehat z(k)| \le 1$ and $N^{-1}\sum_k |\widehat z(k)|^2 = R^{-d}$. On $k \in (2\pi/L)\Z^d \cap [-\pi,\pi)^d$, the symbol of $L_0$ satisfies $\lambda_0(k) = 2\sum_{\nu=1}^d (1 - \cos k_\nu) \ge (4/\pi^2)|k|^2$. For any $0 < \epsilon \le 1$, each integer shell $j \le |Lk/(2\pi)| < j + 1$ ($j \ge 1$) contains at most $C_d j^{d-1}$ lattice points (by surrounding them with disjoint unit cubes), so for $d \ge 3$,
\[
  \frac{1}{N} \sum_{0 < |k| \le \epsilon} \big(1 + \lambda_0(k)^{-1}\big)
  \le C_d' L^{2-d} \sum_{1 \le j \le L\epsilon/(2\pi)} j^{d-3} + C_d' \epsilon^d
  \le C_d'' \epsilon^{d-2}.
\]
Decomposing $\langle \bar b_{x+B_R}^2 \rangle_A = (z, C_b(0) z) = d_b/N + (z, \Pi C_b(0) \Pi z)$ using $C_b(0)\one = d_b\one$ and applying~\eqref{eq:corr-matrix-bounds} together with Parseval's identity gives
\[
  \langle \bar b_{x+B_R}^2 \rangle_A
  \le \frac{d_b}{N} + \frac{C}{N} \sum_{k \ne 0} \big(1 + \lambda_0(k)^{-1}\big)|\widehat z(k)|^2.
\]
Splitting the momentum sum at $|k| \le 1/R$ (where $|\widehat z(k)| \le 1$ and the shell estimate with $\epsilon = 1/R$ yields $O(R^{2-d})$) and $|k| > 1/R$ (where $1 + \lambda_0(k)^{-1} \le C' R^2$ and Parseval yields $C' R^2 \cdot R^{-d} = C' R^{2-d}$) establishes~\eqref{eq:block-variance}.
\end{proof}

\subsection{Existence of positive-temperature N\'eel order}

Combining the high-temperature word expansion with the infrared estimates of Proposition~\ref{prop:double-comm} and Corollary~\ref{cor:equal-time-op} yields the existence of a finite positive ordering threshold across all dimensions $d \ge 3$ and all finite spins $S \ge \tfrac12$, establishing Theorem~\ref{thm:B}(i).

\begin{theorem}[Existence of a finite positive ordering threshold]\label{thm:existence}
For every $d \ge 3$ and every finite spin $S \in \{\tfrac12, 1, \tfrac32, \dots\}$, the unit nearest-neighbor quantum Heisenberg antiferromagnet on $\Z^d$ satisfies
\[
  0 < \beta_N := \inf\{\beta > 0 : a(\beta) > 0\} < \infty,
\]
with $a(\beta) = 0$ for all sufficiently small $\beta > 0$ and $a(\beta) > 0$ for all sufficiently large finite $\beta$. The same conclusion holds for every translation-invariant, finite-range, connected bipartite antiferromagnet with nonnegative couplings, full cubic symmetry, and bond-plane reflection positivity~\eqref{eq:rp-cond}. In particular, for unit nearest-neighbor exchange at $d = 3$ and $S = \tfrac12$,
\[
  \log\!\left(\frac{37}{36}\right) \le \beta_N < 400.
\]
\end{theorem}

The complete, self-contained proof of Theorem~\ref{thm:existence} is given in Appendix~\ref{app:existence}. There, a uniform high-temperature ordered word expansion establishes $a(\beta) = 0$ for $0 \le \beta < \beta_0$ (Proposition~\ref{prop:high-T}), while low-temperature ordering combines Proposition~\ref{prop:double-comm} and Corollary~\ref{cor:equal-time-op} with the unweighted Dyson--Lieb--Simon sum rule (Proposition~\ref{prop:unweighted-dls}, covering all $(d,S) \ne (3,\tfrac12)$) and the Kennedy--Lieb--Shastry energy-weighted sum rule (Proposition~\ref{prop:kls-weighted}), supported by exact rational walk-count certificates $A_3 < 0.398756$ (Proposition~\ref{prop:rat-bounds}) and $C_3 < 0.28315$ for multi-orbit cubically symmetric couplings (Proposition~\ref{prop:cubic-orbits} and Lemma~\ref{lem:multi-orbit-rat}).

\section{Ordered quantum $SU(2)$ Lee--Yang theory and correlation bounds}\label{sec:leeyang}

This section establishes Theorem~\ref{thm:A} in full generality. While the general round Lorentz-cone Lee--Yang framework for classical $O(N)$ and quantum spin-$S$ XY ferromagnets is developed in Companion Paper~I~\cite{PaperI}, we give here a self-contained proof tailored to the non-Abelian $SU(2)$ antiferromagnetic setting. Specifically, our analysis resolves four features essential to the quantum Heisenberg antiferromagnet: (i) ordered zero-freeness directly on the sharp operator-norm boundary $(+1,+1,-1)$ in the presence of arbitrary closed-cone instantaneous pulses, optional one-site quadratic terms $-c_x W_x^2$, and separate static exponents across time gaps, together with highest-weight Duhamel asymptotics that accommodate non-Hermitian generators (Theorem~\ref{thm:LY-cone}); (ii) the charged four-point Lee--Yang Rayleigh inequality for all real fields $h \in \R$, covering coincident times, repeated sites, and overlapping edges (Theorem~\ref{thm:rayleigh}); (iii) arbitrary-order multi-letter and single-letter correlation bounds derived via real stability and real M\"obius centering (Theorem~\ref{thm:multi-order}); and (iv) their extension to individual spin-$\frac12$ insertions with in-place symmetric projections (Corollary~\ref{cor:qubit-lift}), which supplies the finite-volume correlation engine invoked directly in Sections~\ref{sec:continuity} and~\ref{sec:uniqueness}.

Throughout this section, $\|\cdot\|$ denotes the operator norm induced by the Euclidean inner product on the relevant finite-dimensional Hilbert space, $\one$ denotes the identity operator on that space, and holomorphic means locally representable by a convergent complex power series.

\subsection{Ordered Lee--Yang zero-freeness in the round Lorentz cone}

Extending the classical circle theorem~\cite{LY52} and the ferromagnetic spin frameworks of~\cite{SF71,LS81,PaperI} to non-Abelian antiferromagnetic interactions on the sharp operator-norm boundary, we establish ordered zero-freeness on arbitrary finite graphs in the presence of closed-cone instantaneous pulses. Let $\Lambda$ be a nonempty finite set of $N$ sites and $E$ a set of unordered pairs of distinct sites in $\Lambda$. At each site $x \in \Lambda$ attach an irreducible spin-$S$ representation with $S \in \{\frac12, 1, \frac32, \dots\}$ (setting $\hbar = 1$), so that operators at distinct sites act on distinct tensor factors of $\Hilb_\Lambda = \bigotimes_{x \in \Lambda} \C^{2S+1}$. Write $\mathbf{R}_x = (X_x, Y_x, W_x)$ for the spin-$S$ operators at $x$ in a real orthonormal frame of either orientation (that is, $[X_x, Y_x] = i \varepsilon_x W_x$ and cyclic permutations for a site-dependent sign $\varepsilon_x \in \{+1,-1\}$). Fix an ordering $(b, b_2, b_3)$ of $\{X, Y, W\}$ with $R_x^b$ designated as longitudinal, and for $h = (h_X, h_Y, h_W) \in \C^3$ write $h_{b^\perp} = (h_{b_2}, h_{b_3}) \in \C^2$ and $h \cdot \mathbf{R}_x = \sum_{\alpha \in \{X,Y,W\}} h_\alpha R_x^\alpha$ for the complex bilinear pairing. Define the open and closed round Lorentz cones
\begin{equation}\label{eq:cone-def}
\Cone_b = \bigl\{ h \in \C^3 : \Re h_b > \|\Im h_{b^\perp}\|_2 \bigr\},
\qquad
\overline{\Cone_b} = \bigl\{ h \in \C^3 : \Re h_b \ge \|\Im h_{b^\perp}\|_2 \bigr\},
\end{equation}
where $\|\Im h_{b^\perp}\|_2 = \bigl((\Im h_{b_2})^2 + (\Im h_{b_3})^2\bigr)^{1/2}$.

Consider a static exponent of the form
\begin{equation}\label{eq:ly-exponent}
A = \sum_{\{x,y\} \in E} \sum_{\alpha \in \{X,Y,W\}} J_{xy}^\alpha R_x^\alpha R_y^\alpha
    + \sum_{x \in \Lambda} h_x \cdot \mathbf{R}_x
    - \sum_{x \in \Lambda} c_x W_x^2,
\end{equation}
where all three bond coefficients at every edge are real and satisfy longitudinal dominance:
\begin{equation}\label{eq:bond-dominance}
J_{xy}^\alpha \in \R \quad (\alpha \in \{X,Y,W\}),
\qquad
J_{xy}^b \ge \max\bigl\{ |J_{xy}^{b_2}|, |J_{xy}^{b_3}| \bigr\} \quad (\{x,y\} \in E).
\end{equation}
When $b = X$, arbitrary real $c_x \ge 0$ are permitted; when $b \in \{Y, W\}$, we set $c_x = 0$. On a time circle of length one, place finitely many instantaneous single-site pulses $V_j = \exp(h'_j \cdot \mathbf{R}_{i_j})$ ($1 \le j \le m$, $i_j \in \Lambda$) in a prescribed cyclic order, and form the unnormalized ordered trace
\begin{equation}\label{eq:ordered-trace}
\mathcal{Z} = \Tr \prod_{j=1}^m \bigl( e^{v_j A} V_j \bigr),
\qquad v_j \ge 0, \qquad \sum_{j=1}^m v_j = 1.
\end{equation}
Here products run from left to right in the displayed order, a zero gap $v_j = 0$ preserves the specified ordering of adjacent factors even at a repeated site, and the empty pulse list corresponds to $m = 1$, $v_1 = 1$, $V_1 = \one$.

\begin{theorem}[Ordered quantum $SU(2)$ Lee--Yang theorem for the round Lorentz cone]\label{thm:LY-cone}
Fix a finite spin $S \in \{\frac12, 1, \frac32, \dots\}$ and a longitudinal axis $b \in \{X, Y, W\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Strict static cone with arbitrary closed-cone pulses.)} In the setting of~\eqref{eq:cone-def}--\eqref{eq:ordered-trace}, if $h_x \in \Cone_b$ for every $x \in \Lambda$ and $h'_j \in \overline{\Cone_b}$ for every $1 \le j \le m$, then $\mathcal{Z} \ne 0$.

\item \textup{(Closed-cone dichotomy and separate gap exponents.)} Let $\Omega \subset \C^k$ be a connected open domain. For each $1 \le j \le m$, fix $v_j \ge 0$ and a static exponent $A_j(\zeta)$ of the form~\eqref{eq:ly-exponent} with the same longitudinal axis $b$, fixed real bond couplings $J_{j,xy}^\alpha$ obeying~\eqref{eq:bond-dominance}, fixed $c_{j,x} \ge 0$ (with $c_{j,x} = 0$ if $b \ne X$), and static sources $h_{j,x}(\zeta)$ varying holomorphically on $\Omega$ inside $\overline{\Cone_b}$. Let the pulse sources $h'_j(\zeta)$ likewise vary holomorphically on $\Omega$ inside $\overline{\Cone_b}$. Then
\[
\zeta \longmapsto \Tr \prod_{j=1}^m \bigl( e^{v_j A_j(\zeta)} \exp(h'_j(\zeta) \cdot \mathbf{R}_{i_j}) \bigr)
\]
is either nowhere vanishing on $\Omega$ or identically zero on $\Omega$.

\item \textup{(Holomorphic pressure and order of limits.)} Let $d \ge 1$ and let $J_{xy} \ge 0$ be symmetric, finite-range, $\Gamma$-periodic bipartite couplings on $\Z^d$ (in particular, unit nearest-neighbor couplings) with $\ell_\infty$-range $R_J$ and $\kappa_{\max} = \max_x \sum_y J_{xy}$. On even tori $\Lambda_L = (\Z/L\Z)^d$ with $L > 2 R_J$ ($N = L^d$), work in the staggered frame~\eqref{eq:staggered-frame} with $T = T_X + T_Y + T_W$ from~\eqref{eq:T-def}. For every $\beta \ge 0$, the partition function $Z_L(\beta, h) = \Tr e^{\beta T + h M_X}$ is zero-free on $\{\Re h > 0\}$, so $p_L(\beta, h) = N^{-1} \log Z_L(\beta, h)$ extends holomorphically to $\{\Re h > 0\}$ with real values on $(0, \infty)$. Along even $L \to \infty$, the real limit $p(\beta, h) = \lim_{L \to \infty} p_L(\beta, h)$ exists on $\R$, and $p_L(\beta, \cdot)$ converges locally uniformly on $\{\Re h > 0\}$, together with all $h$-derivatives, to a holomorphic extension $p(\beta, \cdot)$. Consequently,
\begin{equation}\label{eq:pressure-limit-deriv}
a(\beta) := \partial_h^+ p(\beta, 0) = \lim_{h \downarrow 0} \lim_{L \to \infty} m_L(\beta, h),
\qquad
m_L(\beta, h) = \frac{\Tr(M_X e^{\beta T + h M_X})}{N \Tr e^{\beta T + h M_X}}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
We lift each spin-$S$ site to the symmetric subspace of $r = 2S$ spin-$\frac12$ factors and, after extracting the scalar shift from the optional on-site term $-c_x W_x^2$ (for $b = X$, using $-c_x W_x^2 = c_x(X_x^2 + Y_x^2) - c_x S(S+1)\one$ and collective squares), decompose every resulting two-qubit bond and intra-site pair generator into a nonnegative linear combination of the four extreme two-qubit boundary generators $(1, \pm 1, \pm 1)$, while enforcing symmetry by an exponential swap limit. Closed-cone single-qubit gates obey the indefinite congruence $U^* \sigma_z U \succeq \sigma_z$, while each extreme two-qubit gate satisfies the exact boundary identity $A - |B| = |D| + |E|$ and has multiaffine polynomial zero-free on $\D^4$, enabling Asano contraction, complex Lie--Trotter approximation, and Hurwitz's theorem to yield the closed-cone dichotomy~\textup{(ii)}. To exclude identical vanishing under open-cone static fields in~\textup{(i)}, we add a large real longitudinal field $H M_b$ and pass to the highest-weight projector via a norm-convergent Duhamel expansion valid for arbitrary non-Hermitian static exponents; part~\textup{(iii)} then follows from Borel--Carath\'eodory and Montel.

\paragraph*{Step 1: $2S$-qubit symmetric realization and local frame alignment.}
Set $r = 2S \in \Z_{\ge 1}$ and denote the standard Pauli matrices by
\[
\sigma_x = \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix},
\qquad
\sigma_y = \begin{pmatrix} 0 & -i \\ i & 0 \end{pmatrix},
\qquad
\sigma_z = \begin{pmatrix} 1 & 0 \\ 0 & -1 \end{pmatrix}.
\]
On $(\C^2)^{\otimes r}$, define the collective spin operators $L_\alpha = \frac12 \sum_{p=1}^r \sigma_\alpha^{(p)}$ ($\alpha \in \{x,y,z\}$), where $\sigma_\alpha^{(p)}$ acts on the $p$-th tensor factor. These operators commute with all permutations of the $r$ factors and preserve the symmetric subspace $\mathrm{Sym}^r(\C^2)$. For $0 \le k \le r$, let $|m\rangle$ ($m = k - S$) be the normalized uniform superposition of all computational basis strings containing exactly $k$ up spins. Because a symmetric vector has constant coefficients on each permutation orbit, $\{|m\rangle : m = -S, -S+1, \dots, S\}$ is an orthonormal basis of $\mathrm{Sym}^r(\C^2)$ satisfying
\begin{equation}\label{eq:spin-ladder}
L_z |m\rangle = m |m\rangle,
\qquad
(L_x + i L_y)|m\rangle = \sqrt{(S - m)(S + m + 1)}\,|m+1\rangle,
\end{equation}
with the right-hand side interpreted as $0$ at $m = S$. Indeed, the raising operator $\frac12 \sum_{p=1}^r (\sigma_x^{(p)} + i \sigma_y^{(p)})$ flips one down spin to an up spin, so each string of weight $k+1$ arises from $k+1$ predecessors, producing the coefficient $(k+1)\sqrt{\binom{r}{k+1}/\binom{r}{k}} = \sqrt{(r-k)(k+1)}$. Taking the adjoint gives the lowering action, and the two ladder products yield $L_x^2 + L_y^2 = S(S+1)\one - L_z^2$ on $\mathrm{Sym}^r(\C^2)$. The highest-weight vector $|S\rangle$ is the product of $r$ up spins.

Since $[L_x, L_y] = i L_z$ and cyclic permutations hold, $SO(3)$ rotations generated by $\exp(-i t L_\alpha)$ align any chosen unit vector in $\R^3$ with the third coordinate axis and any orthogonal unit vector with the first. Absorbing any orientation reversal at site $x$ into signs $s_x, t_x \in \{+1, -1\}$, we realize $(R_x^b, R_x^{b_2}, R_x^{b_3})$ on $\mathrm{Sym}^r(\C^2)$ by $(L_z, s_x L_x, t_x L_y)$. Each spin component has norm $S$. In this aligned frame, every longitudinal bond coefficient $J_{xy}^b$ and longitudinal source $h_{x,b}$ is unchanged, while transverse bond coefficients and transverse sources acquire at most factors of $\pm 1$, leaving both~\eqref{eq:cone-def} and~\eqref{eq:bond-dominance} invariant.

\paragraph*{Step 2: One-qubit gates and indefinite congruence.}
For a one-qubit matrix $U \in M_2(\C)$, associate the multiaffine polynomial $(1, u) U (1, v)^{\mathsf{T}}$ in independent output and input variables $u, v \in \C$. For a single-qubit source generator $D = \frac12(h_b \sigma_z + s h_{b_2} \sigma_x + t h_{b_3} \sigma_y)$ with $s, t \in \{+1,-1\}$ and $h \in \overline{\Cone_b}$, direct calculation gives
\[
D^* \sigma_z + \sigma_z D
= (\Re h_b)\one - s(\Im h_{b_2})\sigma_y + t(\Im h_{b_3})\sigma_x.
\]
The last two terms are Hermitian and anticommute, so their sum squares to $\|\Im h_{b^\perp}\|_2^2 \one$. Consequently $D^* \sigma_z + \sigma_z D \succeq 0$ throughout $\overline{\Cone_b}$. Since $\frac{d}{d\tau}(e^{\tau D^*} \sigma_z e^{\tau D}) = e^{\tau D^*}(D^* \sigma_z + \sigma_z D)e^{\tau D} \succeq 0$, integrating from $\tau = 0$ to $\tau = 1$ yields the indefinite congruence
\begin{equation}\label{eq:one-qubit-cone}
U^* \sigma_z U \succeq \sigma_z \qquad (U = e^D,\ h \in \overline{\Cone_b}).
\end{equation}
Thus every such gate $U$ satisfies $|(Uw)_1|^2 - |(Uw)_2|^2 \ge |w_1|^2 - |w_2|^2$ for all $w = (w_1, w_2)^{\mathsf{T}} \in \C^2$, and the same inequality persists for any ordered product of such gates (including $\one$). Two immediate consequences follow:
\begin{itemize}[leftmargin=1.5em]
\item For $w = (1, v)^{\mathsf{T}}$ with $v \in \D := \{z \in \C : |z| < 1\}$, we have $|(Uw)_1| > |(Uw)_2|$, whence $(1, u) U (1, v)^{\mathsf{T}} = (Uw)_1 + u(Uw)_2 \ne 0$ for all $(u, v) \in \D^2$.
\item Taking $w = (1, 0)^{\mathsf{T}}$ shows $|U_{11}|^2 \ge 1 + |U_{21}|^2 \ge 1$, so $|U_{11}| \ge 1$ for every ordered product $U$ of closed-cone one-qubit gates.
\end{itemize}

\paragraph*{Step 3: Two-qubit sharp-boundary gates.}
Abbreviate $zz = \sigma_z \otimes \sigma_z$, $xx = \sigma_x \otimes \sigma_x$, and $yy = \sigma_y \otimes \sigma_y$. For any real triple $(a, d, e)$ with $a \ge \max\{|d|, |e|\}$, either $a = 0$ (giving the zero triple) or $a > 0$, in which case
\[
(a, d, e) = \sum_{\rho, \tau \in \{+1,-1\}} \frac{a}{4}\Bigl(1 + \rho\frac{d}{a}\Bigr)\Bigl(1 + \tau\frac{e}{a}\Bigr)(1, \rho, \tau)
\]
expresses $(a, d, e)$ as a nonnegative linear combination of the four extreme triples $(1, \rho, \tau)$.

Consider therefore the two-qubit gate $G = \exp\bigl(c(zz + \rho xx + \tau yy)\bigr)$ with $c \ge 0$ and $\rho, \tau \in \{+1, -1\}$. On the even-parity subspace $\mathrm{span}\{|00\rangle, |11\rangle\}$, the generator $zz + \rho xx + \tau yy$ acts as $\one + (\rho - \tau)\sigma_x$; on the odd-parity subspace $\mathrm{span}\{|01\rangle, |10\rangle\}$, it acts as $-\one + (\rho + \tau)\sigma_x$. Evaluating the polynomial $P(x, y, u, v) = \bigl((1, x) \otimes (1, y)\bigr) G \bigl((1, u)^{\mathsf{T}} \otimes (1, v)^{\mathsf{T}}\bigr)$ therefore gives
\begin{equation}\label{eq:two-qubit-poly}
P(x, y, u, v) = A(1 + x y u v) + B(x y + u v) + D(x u + y v) + E(x v + y u),
\end{equation}
where the four real coefficients are given by
\[
(A, B, D, E) =
\begin{cases}
\bigl(e^c,\, 0,\, e^{-c}\cosh(2c),\, \rho e^{-c}\sinh(2c)\bigr), & \tau = \rho, \\
\bigl(e^c\cosh(2c),\, \rho e^c\sinh(2c),\, e^{-c},\, 0\bigr), & \tau = -\rho.
\end{cases}
\]
In both sign cases we have $A > |B|$ and the sharp boundary identity
\[
A - |B| = |D| + |E|.
\]
Fix $u \in \D$ and write $P = P_0 + v P_1$, where $P_0 = \alpha + \gamma u$ with $\alpha = A + B x y$ and $\gamma = D x + E y$. On the closed bidisk $\overline{\D}^2$ in $(x, y)$,
\[
|P_0| \ge A - |B| - (|D| + |E|)|u| = (A - |B|)(1 - |u|) > 0.
\]
On the distinguished boundary $\T^2 = \{|x| = |y| = 1\}$, reality of $A, B, D, E$ gives $P_1 = x y (\bar\gamma + \bar\alpha u)$ and $|\alpha| \ge A - |B| = |D| + |E| \ge |\gamma|$. Expanding the squared moduli shows that the cross terms cancel identically:
\[
|P_0|^2 - |P_1|^2
= |\alpha + \gamma u|^2 - |\bar\gamma + \bar\alpha u|^2
= (|\alpha|^2 - |\gamma|^2)(1 - |u|^2) \ge 0 \qquad ((x, y) \in \T^2).
\]
Since $P_1 / P_0$ is holomorphic on a neighborhood of $\overline{\D}^2$, applying the one-variable maximum modulus principle first in $x$ and then in $y$ yields $|P_1 / P_0| \le 1$ throughout $\overline{\D}^2$. Hence $P = P_0(1 + v P_1/P_0) \ne 0$ whenever $(x, y, u, v) \in \D^4$.

\paragraph*{Step 4: Asano contraction and closing a trace.}
Every gate polynomial established above (one-qubit, two-qubit, or identity) is multiaffine and zero-free on the open polydisk ($\D^2$ or $\D^4$). Given a product $G_1 \cdots G_s$ of gate layers on the $rN$ qubits, form the product of all layer polynomials using disjoint variables for every input and output wire (placing identity gates on idle wires); this product is multiaffine and nonvanishing when all variables lie in $\D$.

To wire the input of $G_j$ on a qubit to the output of $G_{j+1}$ on that qubit (cyclically, with $G_{s+1} = G_1$), apply the Asano contraction to the corresponding pair of variables $(u, v)$:
\begin{equation}\label{eq:asano-step}
a + b u + c v + d u v \longmapsto a + d q,
\end{equation}
where $q$ is a fresh variable. With all remaining variables fixed in $\D$, setting $u = v = 0$ shows $a \ne 0$. If $d \ne 0$, setting $u = v = w$ produces a quadratic $a + (b+c)w + d w^2$ having both roots outside $\D$, so their product $a/d$ satisfies $|a/d| \ge 1$, i.e., $|d| \le |a|$ (trivially true when $d = 0$). Hence $a + d q \ne 0$ for every $q \in \D$, preserving multiaffinity and zero-freeness on the open polydisk. Iterating~\eqref{eq:asano-step} over all wire connections, including the cyclic closure from $G_s$ to $G_1$, produces a multiaffine polynomial in the connection variables that is zero-free when all connection variables lie in $\D$. At $q = 1$, the map~\eqref{eq:asano-step} sums over matching binary indices and discards unequal ones; thus evaluating every connection variable at $1$ yields $\Tr(G_1 \cdots G_s)$.

\paragraph*{Step 5: Symmetric lift, optional $-c_x W_x^2$ term, and swap projection.}
Lift each static exponent $A_j$ and pulse $V_j$ to the $rN$-qubit space $(\C^2)^{\otimes rN}$ by replacing each spin $\mathbf{R}_x$ with its collective operator in the aligned frame $(L_z, s_x L_x, t_x L_y)$, and denote the lifted static exponent by $\widehat A_j$. Each bond $\{x,y\} \in E$ becomes $r^2$ inter-site qubit pairs with coefficients $(\frac14 J_{xy}^b, \frac14 s_x s_y J_{xy}^{b_2}, \frac14 t_x t_y J_{xy}^{b_3})$, each obeying longitudinal dominance and hence decomposing into the four extreme triples of Step~3. Because distinct copies commute, each pulse $V_j$ lifts to the $r$-fold tensor power of its closed-cone one-qubit gate. When $b = X$ and $c_x \ge 0$, on the symmetric subspace of site $x$ we use Step~1 to rewrite
\[
-c_x W_x^2 = c_x(X_x^2 + Y_x^2) - c_x S(S+1)\one.
\]
Extending the right-hand side by collective spin operators gives, via $(\frac12 \sum_{p=1}^r \sigma_\alpha^{(p)})^2 = \frac{r}{4}\one + \frac12 \sum_{p<q} \sigma_\alpha^{(p)}\sigma_\alpha^{(q)}$, a scalar shift plus intra-site qubit-pair interactions with coefficients $(c_x/2, c_x/2, 0)$ in $(X, Y, W)$ order, which obey longitudinal $X$-dominance. Scalar terms contribute only nonvanishing scalar exponential factors.

Let $\Pi = \bigotimes_{x \in \Lambda} \Pi_x$ denote the orthogonal projection onto $\bigotimes_{x \in \Lambda} \mathrm{Sym}^r(\C^2)$, and define
\begin{equation}\label{eq:swap-proj}
Q_{\mathrm{sym}} = \sum_{x \in \Lambda} \sum_{1 \le p < q \le r} (\operatorname{Swap}_{x,pq} - \one),
\qquad
\operatorname{Swap}_{x,pq} = \tfrac12(\one + xx + yy + zz).
\end{equation}
Each summand $\operatorname{Swap}_{x,pq} - \one$ is self-adjoint with eigenvalues $\{0, -2\}$. Any vector in $\ker Q_{\mathrm{sym}}$ is therefore annihilated by every summand and fixed by every transposition, so $\ker Q_{\mathrm{sym}} = \bigotimes_{x \in \Lambda} \mathrm{Sym}^r(\C^2)$ and $\Pi = \lim_{u \to +\infty} e^{u Q_{\mathrm{sym}}}$ in operator norm (trivially also for $r = 1$, where $Q_{\mathrm{sym}} = 0$). Since every lifted collective operator commutes with $Q_{\mathrm{sym}}$, inserting $\Pi$ into the $rN$-qubit trace recovers the exact physical spin-$S$ trace. Moreover, for any $u \ge 0$, the pair terms of $u Q_{\mathrm{sym}}$ have equal nonnegative coefficients $(u/2, u/2, u/2)$ and thus satisfy longitudinal dominance.

\paragraph*{Step 6: Complex Lie--Trotter approximation and the Hurwitz dichotomy.}
For any finite collection of operators $B_1, \dots, B_K$ with $\sum_{\ell=1}^K \|B_\ell\| \le C$, the complex Lie--Trotter formula
\[
e^{\sum_{\ell=1}^K B_\ell} = \lim_{n \to \infty} \biggl( \prod_{\ell=1}^K e^{B_\ell / n} \biggr)^n
\]
converges in operator norm with error at most $2 n e^C(e^{C/n} - 1 - C/n)$, which tends to $0$ uniformly on sets where $C$ is bounded (by comparing exponential series through first order and telescoping the $n$-th powers).

Now consider the holomorphic family in part~\textup{(ii)}. Absorbing each nonnegative factor $v_j \ge 0$ into $A_j(\zeta)$ preserves~\eqref{eq:bond-dominance}, $c_{j,x} \ge 0$, and membership of all static sources in $\overline{\Cone_b}$. On every compact subset $\mathcal{K} \subset \Omega$, all lifted factors are uniformly norm-bounded: as $u \to +\infty$, replacing $\Pi$ by $e^{u Q_{\mathrm{sym}}}$ converges uniformly on $\mathcal{K}$ to the physical trace; at fixed $u \ge 0$, applying Lie--Trotter to each lifted gap exponent $v_j \widehat A_j(\zeta)$ and to $u Q_{\mathrm{sym}}$ converges uniformly on $\mathcal{K}$ as $n \to \infty$; and at fixed $u, n$, setting all Asano connection variables equal to $q \in (0, 1)$ yields a holomorphic function zero-free on $\Omega$ that converges uniformly on $\mathcal{K}$ as $q \uparrow 1$. Exhausting $\Omega$ by an increasing sequence of compact sets whose interiors cover $\Omega$ and selecting $(u_\nu, n_\nu, q_\nu)$ diagonally produces a sequence of zero-free holomorphic functions converging locally uniformly on $\Omega$ to the ordered trace. By Hurwitz's theorem on connected open subsets of $\C^k$ (applied on complex lines through a putative zero and a nearby nonvanishing point inside a small ball, using the identity theorem), the limit is either nowhere zero or identically zero on $\Omega$. This proves~\textup{(ii)}.

\paragraph*{Step 7: Highest-weight Duhamel asymptotics and nonvanishing in~\textup{(i)}.}
Let $A_0$ be the static exponent~\eqref{eq:ly-exponent} with $h_x \in \Cone_b$ for all $x \in \Lambda$, and set
\[
\mu := \min_{x \in \Lambda} \bigl(\Re h_{x,b} - \|\Im h_{x,b^\perp}\|_2\bigr) > 0,
\qquad
M_b := \sum_{x \in \Lambda} R_x^b.
\]
Then $A_0 + z M_b$ keeps every static source in $\Cone_b$ on the connected half-plane $\{\Re z > -\mu\}$, which contains $0$. Since $\sum_{j=1}^m v_j = 1$, at least one gap is strictly positive. Using cyclicity of the trace, cut the time circle inside a positive gap and merge each maximal block of pulses separated by zero gaps into a single ordered matrix product $\widetilde V_j$ (combining the two pieces of the split positive gap by cyclicity). Relabeling gives
\[
Z(z) := \Tr \prod_{j=1}^{\tilde m} \bigl( e^{\tilde v_j(A_0 + z M_b)} \widetilde V_j \bigr),
\qquad \tilde v_j > 0, \qquad \sum_{j=1}^{\tilde m} \tilde v_j = 1.
\]

On $\Hilb_\Lambda$, the Hermitian operator $B_0 := N S \one - M_b$ is positive semidefinite with one-dimensional kernel spanned by the all-up longitudinal highest-weight vector $\Omega_\uparrow = \bigotimes_{x \in \Lambda} |S\rangle_x$, by~\eqref{eq:spin-ladder}. Put $P_\uparrow = |\Omega_\uparrow\rangle\langle \Omega_\uparrow|$ and $\alpha = \langle \Omega_\uparrow, A_0 \Omega_\uparrow \rangle \in \C$. We claim that for every fixed $v > 0$, even when $A_0$ is non-Hermitian,
\begin{equation}\label{eq:duhamel-limit}
\lim_{H \to +\infty} e^{v(A_0 - H B_0)} = e^{v \alpha} P_\uparrow \qquad \text{in operator norm.}
\end{equation}
Indeed, set $E_H(t) = e^{-t H B_0}$ and $F_H(t) = e^{t(A_0 - H B_0)}$ for real $H \ge 0$. Integrating $\frac{d}{dt}[E_H(v-t) F_H(t)] = E_H(v-t) A_0 F_H(t)$ over $[0, v]$ and iterating gives the norm-convergent Duhamel series
\[
F_H(v) = E_H(v) + \sum_{k=1}^\infty \int_{0 < t_1 < \cdots < t_k < v}
E_H(v - t_k) \prod_{\ell=k}^{1} \bigl( A_0 E_H(t_\ell - t_{\ell-1}) \bigr)\, dt_1 \cdots dt_k,
\]
with $t_0 = 0$ and the product ordered left-to-right in decreasing $\ell$. Because $\|E_H(t)\| \le 1$ for all $t \ge 0$ and the simplex has volume $v^k / k!$, the $k$-th term has norm at most $v^k \|A_0\|^k / k!$ (uniformly in $H \ge 0$), and at fixed $H$ the $k$-th remainder is bounded by $(v^k \|A_0\|^k / k!) \sup_{0 \le t \le v} \|F_H(t)\| \to 0$. For each fixed $k \ge 1$ and $\delta > 0$, diagonalizing $B_0$ shows $E_H(t) \to P_\uparrow$ in norm uniformly on $t \ge \delta$, while the subset of the simplex where some gap $t_\ell - t_{\ell-1}$ or $v - t_k$ is less than $\delta$ has volume tending to $0$ as $\delta \downarrow 0$ and integrand norm bounded by $\|A_0\|^k$. Using $P_\uparrow A_0 P_\uparrow = \alpha P_\uparrow$, the $k$-th term converges in norm to $(v^k \alpha^k / k!) P_\uparrow$ as $H \to +\infty$. Summability of $v^k \|A_0\|^k / k!$ justifies passing to the limit term by term and proves~\eqref{eq:duhamel-limit}.

Because pulses at distinct sites commute, each merged block $\widetilde V_j$ is a tensor product over $x \in \Lambda$ of the $r$-th symmetric power of an ordered product $U_{jx}$ of closed-cone one-qubit gates (with empty product $\one$). By Step~2, $|(U_{jx})_{11}| \ge 1$ for every $j, x$. Applying~\eqref{eq:duhamel-limit} together with $\sum_{j=1}^{\tilde m} \tilde v_j = 1$ yields
\[
\lim_{H \to +\infty} e^{-H N S} Z(H)
= e^\alpha \Tr \prod_{j=1}^{\tilde m} (P_\uparrow \widetilde V_j)
= e^\alpha \prod_{j=1}^{\tilde m} \langle \Omega_\uparrow, \widetilde V_j \Omega_\uparrow \rangle
= e^\alpha \prod_{j=1}^{\tilde m} \prod_{x \in \Lambda} (U_{jx})_{11}^{\,2S} \ne 0.
\]
Hence $Z$ does not vanish identically on $\{\Re z > -\mu\}$, so part~\textup{(ii)} forces $\mathcal{Z} = Z(0) \ne 0$, proving~\textup{(i)}.

\paragraph*{Step 8: Real pressure, holomorphic extension, and~\eqref{eq:pressure-limit-deriv}.}
For Hermitian $A, B$, standard Duhamel differentiation gives
\[
\frac{d}{dt}\log \Tr e^{A + t B}\Big|_{t=0} = \frac{\Tr(B e^A)}{\Tr e^A},
\qquad
\frac{d^2}{dt^2}\log \Tr e^{A + t B}\Big|_{t=0}
= \frac{\int_0^1 \Tr(e^{(1-s)A} B^\circ e^{sA} B^\circ)\,ds}{\Tr e^A} \ge 0,
\]
where $B^\circ = B - \frac{\Tr(B e^A)}{\Tr e^A}\one$. Thus $p_L(\beta, \cdot)$ is convex and $S$-Lipschitz on $\R$ with derivative $m_L(\beta, \cdot)$, and perturbing a Hermitian exponent by $B$ changes $\log \Tr e^A$ by at most $\|B\|$.

To establish the real thermodynamic limit along even $L > 2 R_J$, fix an even $\ell > 2 R_J$, pack $q^d$ disjoint cubes of side $\ell$ ($q = \lfloor L/\ell \rfloor$) into $\Lambda_L$, and let $D$ be the set of remaining sites. Delete every bond $\{x,y\}$ whose endpoints do not lie in the same cube, retaining all fields. Every deleted bond has at least one endpoint either in $D$ or within $\ell_\infty$-distance $R_J$ of the boundary of one of the $q^d$ cubes, a set of cardinality at most $2 d R_J q^d \ell^{d-1} + |D|$. Since $\|R_x^\alpha R_y^\alpha\| \le S^2$, the deleted interaction has norm at most $3\beta \kappa_{\max} S^2(2 d R_J q^d \ell^{d-1} + |D|)$. Because $\ell$ is even and the couplings are $\Gamma$-periodic, all $q^d$ open cubes share the same pressure per site $p_\ell^{\mathrm{free}}(\beta, h)$, while each isolated site in $D$ has pressure $p_1(h) = \log \Tr e^{h S^1}$. Therefore
\[
\biggl| p_L(\beta, h) - \frac{q^d \ell^d}{N} p_\ell^{\mathrm{free}}(\beta, h) - \frac{|D|}{N} p_1(h) \biggr|
\le 3\beta \kappa_{\max} S^2 \biggl( \frac{2 d R_J}{\ell} + \frac{|D|}{N} \biggr).
\]
At fixed $\ell$, $|D|/N \to 0$ as $L \to \infty$, so $\limsup_L p_L - \liminf_L p_L \le 12 d R_J \beta \kappa_{\max} S^2 / \ell$. Letting $\ell \to \infty$ proves existence of the convex, $S$-Lipschitz real limit $p(\beta, h)$.

For $\Re h > 0$, part~\textup{(i)} with $b = X$ and no pulses gives $Z_L(\beta, h) \ne 0$. Since $\{\Re h > 0\}$ is convex, $p_L(\beta, h)$ admits a unique holomorphic branch real on $(0, \infty)$. Because $\sum_{\{x,y\}} J_{xy} \le \frac12 \kappa_{\max} N$, the norm bound $|Z_L(\beta, h)| \le (2S+1)^N e^{\|\beta T + h M_X\|}$ yields
\[
\Re p_L(\beta, h) \le \log(2S+1) + \tfrac32 \beta \kappa_{\max} S^2 + S|h|
\qquad (\Re h > 0),
\]
while at the real anchor $h = 1$ we have the uniform bound $|p_L(\beta, 1) - \log(2S+1)| \le \frac32 \beta \kappa_{\max} S^2 + S$. Pulling back to $\D$ via $h = (1+w)/(1-w)$ and setting $f_L(w) = p_L(\beta, h)$, the functions $g_L = f_L - f_L(0)$ vanish at $0$ and satisfy $\Re g_L \le M_R$ uniformly in $L$ on each disk $|w| \le R < 1$. By the Borel--Carath\'eodory inequality, $\sup_{|w| \le r} |g_L(w)| \le \frac{2r}{R-r} M_R$ for all $0 < r < R < 1$, so $\{f_L\}$ is locally uniformly bounded on $\D$. By Montel's theorem and the identity theorem, every subsequential limit agrees with $p(\beta, (1+w)/(1-w))$ on $(-1, 1)$ and hence on all of $\D$. Thus $p_L(\beta, \cdot)$ and all its derivatives converge locally uniformly on $\{\Re h > 0\}$ to the holomorphic extension $p(\beta, \cdot)$, giving $\lim_{L\to\infty} m_L(\beta, h) = \partial_h p(\beta, h)$ for every $h > 0$. Finally, convexity of $p(\beta, \cdot)$ on $[0, \infty)$ yields for every $h > 0$
\[
\frac{p(\beta, h) - p(\beta, 0)}{h}
\le \partial_h p(\beta, h)
\le \frac{p(\beta, 2h) - p(\beta, h)}{h}
= 2\,\frac{p(\beta, 2h) - p(\beta, 0)}{2h} - \frac{p(\beta, h) - p(\beta, 0)}{h}.
\]
Both outer quotients converge to $\partial_h^+ p(\beta, 0) = a(\beta)$ as $h \downarrow 0$, establishing~\eqref{eq:pressure-limit-deriv}.
\end{proof}

\subsection{Charged four-point Lee--Yang Rayleigh inequality}

We next upgrade Theorem~\ref{thm:LY-cone} into a square-root four-point inequality via real stability~\cite{Bra07,BB09} and extract the overlapping-edge connected covariance bound used in Section~\ref{sec:continuity}.

\begin{theorem}[Charged four-point Lee--Yang Rayleigh inequality]\label{thm:rayleigh}
Let $(\Lambda, E)$ be a finite bipartite graph with bipartition $\eta_x \in \{+1,-1\}$ ($\eta_x \eta_y = -1$ on every edge $\{x,y\} \in E$) and real nonnegative weights $J_{xy} \ge 0$. At each site $x \in \Lambda$ attach spin $S \in \{\frac12, 1, \frac32, \dots\}$ with staggered coordinates $\mathbf{R}_x = (X_x, Y_x, W_x) = (S_x^1, S_x^2, \eta_x S_x^3)$ as in~\eqref{eq:staggered-frame}, and set $T_\alpha = \sum_{\{x,y\} \in E} J_{xy} R_x^\alpha R_y^\alpha$, $T = T_X + T_Y + T_W$, and $M_X = \sum_{x \in \Lambda} X_x$. For any $0 \le \lambda < \beta$ and any real $h \in \R$, put
\[
K_\lambda = \beta T + h M_X + \lambda(T_W - T_Y),
\qquad
U_x^\sigma = W_x + \sigma i Y_x \quad (\sigma \in \{+1, -1\}).
\]
Assign four labeled slots $1, 2, 3, 4$ to arbitrary sites $i_1, i_2, i_3, i_4 \in \Lambda$ and arbitrary positions on the unit time circle (with a fixed ordering among ties), and choose independent charges $\sigma_j \in \{+1,-1\}$ to form $U_j = U_{i_j}^{\sigma_j}$. For $D \subseteq \{1,2,3,4\}$, let $\langle \mathcal{T} U_D \rangle = \langle \mathcal{T} U_D \rangle_{K_\lambda}$ denote the ordered trace~\eqref{eq:ordered-trace} with static exponent $K_\lambda$, placing $U_j$ at slots $j \in D$ and $\one$ at the others, divided by $\Tr e^{K_\lambda}$ (retaining the prescribed cyclic order regardless of label names). Put
\[
a_{ij} = \langle \mathcal{T} U_{\{i,j\}} \rangle \quad (1 \le i < j \le 4),
\qquad
A_4 = \langle \mathcal{T} U_{\{1,2,3,4\}} \rangle.
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item All expectations $a_{ij}$ and $A_4$ are real and nonnegative, and they obey
\begin{equation}\label{eq:charged-rayleigh}
\bigl| \sqrt{A_4} - \sqrt{a_{12} a_{34}} \bigr|
\le \sqrt{a_{13} a_{24}} + \sqrt{a_{14} a_{23}}.
\end{equation}
Consequently, setting $L_* = \sqrt{a_{13} a_{24}} + \sqrt{a_{14} a_{23}}$, one has
\[
|A_4 - a_{12} a_{34}| \le 2\sqrt{a_{12} a_{34}}\,L_* + L_*^2.
\]
This holds for every pairing of $\{1,2,3,4\}$, including four occurrences of a single site at a single time as well as endpoints of two edges sharing one or both vertices.

\item \textup{(Overlapping-edge connected covariance bound.)} For any two edges $e = \{x, y\}$ and $f = \{u, v\}$ in $E$ (possibly sharing one vertex or coinciding, $e = f$), define
\[
D_e = W_x W_y - Y_x Y_y = \tfrac12 \sum_{\sigma \in \{+1,-1\}} U_x^\sigma U_y^\sigma,
\qquad
q_e = \langle D_e \rangle_{K_\lambda},
\qquad
C_{ij}(\tau) = \frac{\Tr(e^{(1-\tau)K_\lambda} W_i e^{\tau K_\lambda} W_j)}{\Tr e^{K_\lambda}}
\]
for $0 \le \tau \le 1$, where $\langle B \rangle_H = \Tr(e^H B)/\Tr e^H$. Then $q_e \ge 0$, $C_{ij}(\tau) \ge 0$, and
\begin{equation}\label{eq:edge-cov-bound}
\biggl| \left.\frac{\partial}{\partial s}\langle D_e \rangle_{K_\lambda + s D_f}\right|_{s=0} \biggr|
\le \int_0^1 \biggl( 2\sqrt{q_e q_f} \sum_{i \in e,\, j \in f} C_{ij}(\tau)
+ 4 \sum_{i \in e,\, j \in f} C_{ij}(\tau)^2 \biggr) d\tau.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
In an $X$-diagonal eigenbasis, every charged operator $U_x^\sigma$ is nilpotent and entrywise nonnegative, and the evolution $e^{v K_\lambda}$ ($v \ge 0$) is entrywise nonnegative, making all ordered moments nonnegative while parity removes odd moments. Inserting independent pulse exponentials $e^{z_j U_j}$ at the four slots produces a polynomial that is right-half-plane stable by Theorem~\ref{thm:LY-cone} with longitudinal axis $W$; truncating to multiaffine degree preserves stability and, after substituting $z_j = -i x_j$, yields a real stable quartic polynomial whose bivariate Rayleigh difference optimizes directly to~\eqref{eq:charged-rayleigh}. Averaging over independent edge signs then yields~\eqref{eq:edge-cov-bound}.

\paragraph*{Step 1: Entrywise nonnegativity and parity.}
At each site $x$, choose an $X_x$-diagonal eigenbasis in which $W_x$ is real with nonnegative adjacent-weight entries (using the aligned frame of Theorem~\ref{thm:LY-cone} with $X_x$ along the diagonal axis and $W_x$ as the first transverse axis). Because $[X_x, W_x] = -i \eta_x Y_x$, the two operators $W_x \mp i \eta_x Y_x = W_x \pm [X_x, W_x]$ are the $X_x$-raising and $X_x$-lowering matrices with nonnegative entries. Hence $U_x^\sigma = W_x + \sigma i Y_x$ is entrywise nonnegative and nilpotent of order at most $2S + 1$ for either sign $\sigma \in \{+1,-1\}$, with the raising and lowering labels interchanged between the two sublattices.

On each bond $\{x,y\} \in E$, expanding the right-hand side gives the identity
\[
(\beta + \lambda) W_x W_y + (\beta - \lambda) Y_x Y_y
= \tfrac14 \sum_{\sigma, \tau \in \{+1,-1\}} \bigl[ (\beta + \lambda) - (\beta - \lambda)\sigma\tau \bigr] U_x^\sigma U_y^\tau.
\]
Since $0 \le \lambda < \beta$, every coefficient in brackets is nonnegative, while the remaining terms $\beta T_X + h M_X$ of $K_\lambda$ are diagonal in the $X$-basis (for every real $h \in \R$). Adding a sufficiently large scalar multiple $c\one$ makes $K_\lambda + c\one$ entrywise nonnegative; exponentiating via the power series and factoring out $e^{-vc} > 0$ proves that $e^{v K_\lambda}$ is entrywise nonnegative for all $v \ge 0$, with strictly positive diagonal and $\Tr e^{K_\lambda} > 0$. Consequently every ordered moment of the $U_j$ (and hence also $q_e$ and $C_{ij}(\tau)$, since $W_x = \frac12(U_x^+ + U_x^-)$) is real and nonnegative. Moreover, global conjugation by $\exp(i \pi M_X)$ preserves $K_\lambda$ and negates every $U_j$, so cyclicity of the trace forces all odd ordered moments to vanish.

\paragraph*{Step 2: Independent pulse variables and multiaffine truncation.}
Insert $\exp(z_j U_j)$ at each of the four ordered slots and divide by $\Tr e^{K_\lambda}$ to define $F(\mathbf{z})$ ($\mathbf{z} = (z_1, z_2, z_3, z_4) \in \C^4$). For instance, when two insertions within each pair are simultaneous and separated by a gap $\tau \in [0, 1]$,
\begin{equation}\label{eq:four-slot-poly}
F(\mathbf{z}) = \frac{\Tr\bigl(e^{(1-\tau)K_\lambda} e^{z_1 U_1} e^{z_2 U_2} e^{\tau K_\lambda} e^{z_3 U_3} e^{z_4 U_4}\bigr)}{\Tr e^{K_\lambda}}.
\end{equation}
Keeping separate exponentials rather than combining exponents at zero gaps preserves the exact non-commuting ordered moments at coincident times. By nilpotence of each $U_j$, $F$ is a polynomial with $F(0) = 1$, and the coefficient of $\prod_{j \in D} z_j$ equals $\langle \mathcal{T} U_D \rangle$.

Apply Theorem~\ref{thm:LY-cone}\textup{(ii)} with longitudinal axis $b = W$. On every edge $\{x,y\} \in E$, the bond coefficients in $(W, X, Y)$ order are $J_{xy}(\beta + \lambda, \beta, \beta - \lambda)$, which are real and obey longitudinal $W$-dominance since $0 \le \lambda < \beta$. The static real transverse field $h e_X$ lies in $\overline{\Cone_W}$ for every $h \in \R$, and for $\Re z_j > 0$ the pulse source $z_j(e_W + \sigma_j i e_Y)$ satisfies $\Re z_j = |\Im(\sigma_j i z_j)|$, so it likewise lies in $\overline{\Cone_W}$. Since $F(0) = 1$, Theorem~\ref{thm:LY-cone}\textup{(ii)} implies that $F$ is \emph{right-half-plane stable}, meaning zero-free on $\{\Re z_j > 0\}^4$.

We now recall a general stability-preserving truncation fact that will also be used in Theorem~\ref{thm:multi-order}: \emph{if a polynomial $F(\mathbf{z})$ with $F(0) = 1$ is right-half-plane stable, then its multiaffine truncation (retaining only terms of degree at most $1$ in each variable) is also right-half-plane stable.} Indeed, fix one variable $z$ and expand $F = \sum_{k \ge 0} c_k z^k$, where $c_k$ are polynomials in the remaining variables. Sending $z \downarrow 0$ along $(0, \infty)$ and applying Hurwitz's theorem (with $c_0(0) = F(0) = 1$) shows that $c_0$ is right-half-plane stable. With the remaining variables fixed in $\{\Re > 0\}$, every complex root $r_\ell$ of $z \mapsto F$ is nonzero and satisfies $\Re r_\ell \le 0$. Factoring $F = c_0 \prod_\ell(1 - z/r_\ell)$ yields
\begin{equation}\label{eq:multiaffine-trunc}
\frac{c_1}{c_0} = -\sum_\ell \frac{1}{r_\ell},
\qquad
\Re\Bigl(\frac{c_1}{c_0}\Bigr) = -\sum_\ell \frac{\Re r_\ell}{|r_\ell|^2} \ge 0.
\end{equation}
Thus $c_0 + c_1 z \ne 0$ whenever $\Re z > 0$ (trivially if $c_1 = 0$, and with root $-c_0/c_1$ in $\{\Re \le 0\}$ if $c_1 \ne 0$). Iterating one variable at a time preserves $F(0) = 1$ and proves the claim. (Substituting $z_j = i w_j$ transfers the same truncation property immediately to upper-half-plane stable polynomials.)

Applying multiaffine truncation to $F$ and substituting $z_j = -i x_j$ (which maps $\{\Im x_j > 0\}$ onto $\{\Re z_j > 0\}$) removes all odd-degree terms by Step~1 and yields the \emph{real stable} multiaffine polynomial (real coefficients, zero-free on $\{\Im x_j > 0\}^4$)
\[
p(\mathbf{x}) = 1 - \sum_{1 \le i < j \le 4} a_{ij} x_i x_j + A_4 x_1 x_2 x_3 x_4.
\]

\paragraph*{Step 3: Rayleigh difference inequality and exact optimization.}
For any real stable multiaffine polynomial $p$ and any distinct indices $i, j$, the Br\"and\'en Rayleigh difference~\cite{Bra07} satisfies
\begin{equation}\label{eq:rayleigh-diff}
\Delta_{ij} p := (\partial_i p)(\partial_j p) - p\,\partial_i \partial_j p \ge 0
\end{equation}
at every real specialization of the remaining variables. Indeed, perturbing the remaining real variables by $+i\delta$ ($\delta \downarrow 0$) and applying Hurwitz's theorem yields a bivariate real multiaffine polynomial $a + b z + c w + d z w$ that is either upper-half-plane stable or identically zero. Its Rayleigh difference is the constant $bc - ad$. If $c = d = 0$ then $bc - ad = 0$. Otherwise $c + dz$ cannot vanish for $\Im z > 0$ (as $c, d \in \R$), and the unique root in $w$ satisfies
\[
w = -\frac{a + b z}{c + d z},
\qquad
\Im w = \frac{(ad - bc)\Im z}{|c + dz|^2}.
\]
Upper-half-plane stability forbids $\Im w > 0$, forcing $bc - ad \ge 0$ and proving~\eqref{eq:rayleigh-diff}.

Evaluating $\Delta_{12} p \ge 0$ for our quartic $p$ at $x_3 = x > 0$, $x_4 = y > 0$ gives $a = 1 - a_{34}xy$, $b = -a_{13}x - a_{14}y$, $c = -a_{23}x - a_{24}y$, and $d = -a_{12} + A_4 xy$, so
\[
0 \le (a_{13}x + a_{14}y)(a_{23}x + a_{24}y) + (1 - a_{34}xy)(a_{12} - A_4 xy).
\]
As $x, y$ range over $(0, \infty)$, the variables $u = xy$ and $v = x/y$ range independently over $(0, \infty)$. Dividing by $u$ yields
\[
0 \le \Bigl(\frac{a_{12}}{u} + A_4 a_{34} u - a_{12} a_{34} - A_4\Bigr)
    + \Bigl(a_{13} a_{23} v + \frac{a_{14} a_{24}}{v} + a_{13} a_{24} + a_{14} a_{23}\Bigr).
\]
For any $r, s \ge 0$, we have $\inf_{t > 0}(r t + s/t) = 2\sqrt{rs}$ (attained at $t = \sqrt{s/r}$ when $rs > 0$, and approached as $t \to \infty$ or $t \to 0$ when $r = 0$ or $s = 0$). Taking the two independent infima over $u > 0$ and $v > 0$ gives
\[
0 \le \bigl(\sqrt{a_{13} a_{24}} + \sqrt{a_{14} a_{23}}\bigr)^2 - \bigl(\sqrt{A_4} - \sqrt{a_{12} a_{34}}\bigr)^2,
\]
which proves~\eqref{eq:charged-rayleigh} without dividing by any moment. Factoring $|A_4 - a_{12}a_{34}| = |\sqrt{A_4} - \sqrt{a_{12}a_{34}}|(\sqrt{A_4} + \sqrt{a_{12}a_{34}})$ and using $\sqrt{A_4} \le \sqrt{a_{12}a_{34}} + L_*$ immediately gives $|A_4 - a_{12}a_{34}| \le 2\sqrt{a_{12}a_{34}}\,L_* + L_*^2$.

\paragraph*{Step 4: Overlapping-edge connected covariance bound~\textup{(ii)}.}
For edges $e = \{x,y\}$ and $f = \{u,v\}$ (possibly sharing one or both vertices), place slots $1, 2$ at sites $x, y$ (simultaneous) and slots $3, 4$ at sites $u, v$ (simultaneous, separated by gap $\tau \in [0, 1]$ as in~\eqref{eq:four-slot-poly}). Choose equal charges $\sigma_1 = \sigma_2 = \sigma$ on $e$ and equal charges $\sigma_3 = \sigma_4 = \tau'$ on $f$, where $\sigma, \tau' \in \{+1, -1\}$ are independent uniform random signs with expectation $\E$. By Duhamel differentiation, trace cyclicity, and $\tau \mapsto 1 - \tau$,
\[
\left.\frac{\partial}{\partial s}\langle D_e \rangle_{K_\lambda + s D_f}\right|_{s=0}
= \int_0^1 \E\bigl[A_4 - a_{12} a_{34}\bigr]\,d\tau,
\]
since $\E[U_x^\sigma U_y^\sigma] = D_e$, $\E[a_{12}] = q_e$, $\E[a_{34}] = q_f$, and independence of $\sigma, \tau'$ gives $\E[a_{12} a_{34}] = q_e q_f$ (even when $e = f$). Set $\mathcal{P} = \{1,2\} \times \{3,4\}$. For $(k, \ell) \in \mathcal{P}$, independence of $\sigma, \tau'$ and $\E[U_x^\sigma] = W_x$ give $\E[a_{k\ell}] = C_{i_k i_\ell}(\tau)$. By nonnegativity of all four sign configurations, $a_{12} \le 2 q_e$, $a_{34} \le 2 q_f$, and $a_{k\ell} \le 4 C_{i_k i_\ell}(\tau)$ on $\mathcal{P}$. Moreover, the arithmetic--geometric mean inequality yields
\[
L_* \le \tfrac12 \sum_{(k,\ell) \in \mathcal{P}} a_{k\ell},
\qquad
L_*^2 \le 2(a_{13} a_{24} + a_{14} a_{23}) \le \sum_{(k,\ell) \in \mathcal{P}} a_{k\ell}^2.
\]
Consequently,
\[
\E|A_4 - a_{12} a_{34}|
\le \E\biggl[2\sqrt{q_e q_f}\sum_{\mathcal{P}} a_{k\ell} + \sum_{\mathcal{P}} a_{k\ell}^2\biggr]
\le 2\sqrt{q_e q_f} \sum_{i \in e,\, j \in f} C_{ij}(\tau) + 4 \sum_{i \in e,\, j \in f} C_{ij}(\tau)^2,
\]
where the last step uses $\E[a_{k\ell}^2] \le 4 C_{i_k i_\ell}(\tau)\,\E[a_{k\ell}]$. Integrating over $\tau \in [0, 1]$ proves~\eqref{eq:edge-cov-bound}.

\paragraph*{Equality at coincident positions.}
Inequality~\eqref{eq:charged-rayleigh} is sharp even at a single site and coincident time. Take one spin $S = \frac12$ with $K_\lambda = h X$, let $R = |+\rangle\langle -|$ and $L = |-\rangle\langle +|$ in the $X$-eigenbasis (the two allowed charges), and set $p_\pm = e^{\pm h/2}/(e^{h/2} + e^{-h/2})$. For the simultaneous word $L R R L$, nilpotence $R^2 = L^2 = 0$ gives $A_4 = a_{14} = a_{23} = 0$, while deleting the complementary slots gives $a_{12} = a_{13} = p_-$ (from $L R$) and $a_{34} = a_{24} = p_+$ (from $R L$). Both sides of~\eqref{eq:charged-rayleigh} equal $\sqrt{p_- p_+}$. Setting $z_2 = z_4 = 0$ in this example also distinguishes the open stability domain from its boundary: the generating polynomial $1 + p_- z_1 z_3$ vanishes on the imaginary boundary at $z_1 = z_3 = i/\sqrt{p_-}$.
\end{proof}

\subsection{Arbitrary-order correlation bounds and the $2S$-qubit compression lift}

To control correlations of arbitrary order in Section~\ref{sec:uniqueness}, we take the $Y$-axis of the staggered frame as longitudinal. We fix once and for all the right-handed local frame
\begin{equation}\label{eq:loc-frame-33}
(X_x^{\mathrm{loc}}, B_x, Z_x^{\mathrm{loc}}) := (X_x, \eta_x Y_x, W_x) = (\eta_x \widetilde S_x^1, \widetilde S_x^2, \eta_x \widetilde S_x^3),
\qquad
Q_x := -i Y_x = -i \eta_x B_x.
\end{equation}
This frame is obtained from the physical spins $\widetilde{\mathbf{S}}_x$ by a $\pi$-rotation about the second axis on the odd sublattice, so $[X_x^{\mathrm{loc}}, B_x] = i Z_x^{\mathrm{loc}}$ and cyclic permutations hold at every site $x$. On any bipartite graph $(\Lambda, E)$ ($\eta_x \eta_y = -1$ on edges) with real nonnegative weights $J_{xy} \ge 0$, the staggered interaction takes the identical form
\begin{equation}\label{eq:T-loc-form}
T = \sum_{\{x,y\} \in E} J_{xy}\bigl(X_x^{\mathrm{loc}} X_y^{\mathrm{loc}} + Z_x^{\mathrm{loc}} Z_y^{\mathrm{loc}} - B_x B_y\bigr)
  = \sum_{\{x,y\} \in E} J_{xy}(X_x X_y + W_x W_y + Y_x Y_y).
\end{equation}
Moreover, the skew-adjoint operator $Q_x$ obeys the algebraic identities
\begin{equation}\label{eq:Q-commutators}
[\eta_x X_x^{\mathrm{loc}}, Z_x^{\mathrm{loc}}] = Q_x,
\quad
[\eta_x X_x^{\mathrm{loc}}, Q_x] = Z_x^{\mathrm{loc}},
\quad
[Z_x^{\mathrm{loc}}, Q_x] = -\eta_x X_x^{\mathrm{loc}},
\quad
[Z_x^{\mathrm{loc}}, [Z_x^{\mathrm{loc}}, Q_x]] = Q_x,
\end{equation}
and the physical rotation generator $\mathcal{X} := \sum_{x \in \Lambda} \eta_x X_x^{\mathrm{loc}} = \sum_{x \in \Lambda} \widetilde S_x^1$ commutes with $T$. In the $X^{\mathrm{loc}}$-diagonal eigenbasis with phases chosen so that $Z_x^{\mathrm{loc}}$ is real symmetric with positive adjacent-weight entries, $B_x = i[X_x^{\mathrm{loc}}, Z_x^{\mathrm{loc}}]$ is purely imaginary and $Q_x = \eta_x[X_x^{\mathrm{loc}}, Z_x^{\mathrm{loc}}]$ is real skew-symmetric.

Consider a real ordered background consisting of finitely many exponential factors
\begin{equation}\label{eq:real-background}
\exp\Bigl( s_\ell T + \sum_{x \in \Lambda} (u_{\ell,x} X_x + v_{\ell,x} W_x) \Bigr),
\qquad s_\ell \ge 0, \quad u_{\ell,x}, v_{\ell,x} \in \R,
\end{equation}
in a prescribed cyclic order, assuming that the unperturbed background trace $Z_0$ is nonzero. This includes fixed real single-site $X, W$ pulses ($s_\ell = 0$) as well as any \emph{static Gibbs background} $e^K$ with $K = \beta T + \sum_{x \in \Lambda} (u_x X_x + v_x W_x)$, $\beta \ge 0$, $u_x, v_x \in \R$ (for which $Z_0 = \Tr e^K > 0$ automatically). Fix finitely many distinct labeled insertion slots interspersed among the background factors (possibly splitting evolution intervals or sharing a space-time point, while keeping a fixed relative order). For a subset $D$ of labels and letters $U_j$ ($j \in D$), denote by $\langle U_D \rangle = \langle \mathcal{T} U_D \rangle$ the trace with $U_j$ placed at slot $j \in D$ and $\one$ at all other slots, divided by $Z_0$ (with $\langle U_\varnothing \rangle = 1$). Abbreviate an operator at the site $i_j$ of slot $j$ by the slot index $j$. For disjoint label sets $I, J$, define the bilinear covariance and control kernel
\[
\langle U_I, V_J \rangle := \langle \mathcal{T}(U_I V_J) \rangle - \langle \mathcal{T} U_I \rangle \langle \mathcal{T} V_J \rangle,
\qquad
T_{ij} := -\langle Q_i, Q_j \rangle = \langle Y_i, Y_j \rangle,
\qquad
t(I, J) := \sum_{i \in I,\, j \in J} T_{ij},
\]
retaining the inherited cyclic order in all three moments even when $I$ and $J$ interlace. At each slot $j$, choose a transverse direction $D_j \in \{X_{i_j}, W_{i_j}\}$ and sign $\sigma_j \in \{+1, -1\}$ independently to form the charged letter
\begin{equation}\label{eq:charged-letter}
C_j = Q_{i_j} + \sigma_j D_j.
\end{equation}

\begin{theorem}[Arbitrary-order multi-letter and single-letter correlation bounds]\label{thm:multi-order}
In the setting of~\eqref{eq:loc-frame-33}--\eqref{eq:charged-letter}, define recursively $C_{2, B_0} = 4$ and, for $n \ge 3$ and $B_0 \ge 1$,
\begin{equation}\label{eq:CnB-def}
q = 2^{n-2}, \qquad r_0 = (2 q B_0)^{-1}, \qquad C_{n, B_0} = 8 q^2 B_0^2 r_0^{-(n-2)} C_{n-1, B_0}.
\end{equation}
Then for all distinct labels $i, j$ and all nonempty disjoint finite label sets $I, J$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Two-point domination.)} For all component letters $U, V \in \{X, W, Q\}$ and all charged letters $C_i, C_j$,
\begin{equation}\label{eq:two-pt-dom}
T_{ij} \ge 0, \qquad |\langle U_i, V_j \rangle| \le T_{ij}, \qquad |\langle C_i, C_j \rangle| \le 4 T_{ij}.
\end{equation}

\item \textup{(Explicit static four-point bound.)} In any static Gibbs background $e^K$, there is an explicit constant $C_S$ depending only on $S$ such that for any four letters $U_1, U_2, V_3, V_4 \in \{X, W, Q\}$ (or charged letters),
\[
|\langle U_1 U_2, V_3 V_4 \rangle| \le C_S\, t(\{1,2\}, \{3,4\}).
\]

\item \textup{(Multi-letter bound of arbitrary order.)} Put $n = |I| + |J|$ and fix $B_0 \ge 1$. For charged words $(C_I, C_J)$, assume $|\langle C_D \rangle| \le B_0$ for all $D \subseteq I \cup J$ (including mixed subwords). For component words $(U_I, V_J)$ with letters in $\{X, W, Q\}$ (or mixtures of component and charged letters), impose this bound on every charged choice appearing in the linear expansion $Q_j = \frac12(C_j^+ + C_j^-)$, $D_j = \frac12(C_j^+ - C_j^-)$. Then
\begin{equation}\label{eq:multi-letter-bound}
|\langle C_I, C_J \rangle| \le C_{n, B_0}\,t(I, J),
\qquad
|\langle U_I, V_J \rangle| \le C_{n, B_0}\,t(I, J).
\end{equation}
A uniform bound $B_0$ on all component submoments on $I \cup J$ also suffices upon replacing $B_0$ by $2^n B_0$.

\item \textup{(Single-letter refinement.)} When $J = \{b\}$ is a singleton, it suffices to assume $|\langle C_D \rangle| \le B_0$ for $D \subseteq I$ alone (for component letters on $I$, only for the charged choices on $I$ in their expansion), with no bound required on the mean $\langle C_b \rangle$ or on any mixed moment. Under this one-sided hypothesis,
\begin{equation}\label{eq:single-letter-bound}
|\langle C_I, C_b \rangle| \le C_{|I|+1, B_0} \sum_{i \in I} T_{ib},
\qquad
|\langle U_I, V_b \rangle| \le C_{|I|+1, B_0} \sum_{i \in I} T_{ib}.
\end{equation}
\end{enumerate}
All constants $C_S$ and $C_{n, B_0}$ are independent of the sites, gaps, ordering, and volume. In any static Gibbs background, the Schatten--H\"older inequality guarantees the moment hypothesis with $B_0 = \max(1, 2S)^n$ uniformly in the volume, gaps, and parameters. Multiplication by phases permits replacing $Q_j$ by $Y_j = i Q_j$ with identical constants.
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
Taking $Y$ as the longitudinal Lorentz-cone axis places the source vector of every charged insertion $e^{z_j C_j}$ in $\overline{\Cone_Y}$ for $\Im z_j > 0$, so Theorem~\ref{thm:LY-cone} and multiaffine truncation produce a real stable generating polynomial $F(\mathbf{z})$ of the ordered moments. Applying the Rayleigh inequality~\eqref{eq:rayleigh-diff} at the origin gives two-point domination~\textup{(i)}; comparing $F$ against its factorized product $F(\mathbf{z}_I, 0) F(0, \mathbf{z}_J)$ on a small real sign cube yields the multi-letter induction~\textup{(iii)}. In the single-letter case~\textup{(iv)}, centering the lone slot $b$ by a real M\"obius transformation preserves real stability without bounding $\langle C_b \rangle$ and eliminates all mixed moments from the induction.

\paragraph*{Step 1: Real stable generating polynomial.}
In the $X^{\mathrm{loc}}$-diagonal basis introduced after~\eqref{eq:Q-commutators}, every factor in~\eqref{eq:real-background} and every charged letter $C_j$ has real matrix entries, so all normalized ordered moments $m_D = \langle C_D \rangle$ are real (even when the background product is not self-adjoint). Moreover, on each edge,
\[
Z_x^{\mathrm{loc}} Z_y^{\mathrm{loc}} - B_x B_y
= \tfrac12 \sum_{\rho \in \{+1,-1\}} (Z_x^{\mathrm{loc}} + \rho i B_x)(Z_y^{\mathrm{loc}} + \rho i B_y)
\]
is entrywise nonnegative (as $Z_x^{\mathrm{loc}} \pm i B_x$ are the $X_x^{\mathrm{loc}}$-ladder operators), so $e^{s T}$ is entrywise nonnegative with strictly positive diagonal for $s \ge 0$.

Apply Theorem~\ref{thm:LY-cone}\textup{(ii)} with longitudinal axis $b = Y$ in the orthonormal frame $(Y_x, X_x, W_x) = (\eta_x B_x, X_x^{\mathrm{loc}}, Z_x^{\mathrm{loc}})$. By~\eqref{eq:T-loc-form}, all three bond coefficients on $\{x,y\} \in E$ equal $J_{xy} \ge 0$, and every real background field $u_{\ell,x} X_x + v_{\ell,x} W_x$ lies in $\overline{\Cone_Y}$. Inserting $\exp(z_j C_j) = \exp\bigl((-i z_j) Y_{i_j} + (\sigma_j z_j) D_j\bigr)$ at each slot $j$ introduces a longitudinal source $-i z_j$ and one transverse source $\sigma_j z_j$. Whenever $\Im z_j > 0$,
\begin{equation}\label{eq:upper-hp-cone}
\Re(-i z_j) = \Im z_j = |\Im(\sigma_j z_j)|,
\end{equation}
so every pulse source lies in $\overline{\Cone_Y}$. Rescaling each gap exponent in~\eqref{eq:real-background} by its gap length (and allowing zero gaps between adjacent slots) places the normalized generating trace within Theorem~\ref{thm:LY-cone}\textup{(ii)}.

On a single qubit, $C_j$ is a linear combination of two anticommuting Pauli matrices with coefficients whose squares are $-\frac14$ and $+\frac14$, hence $C_j^2 = 0$. On $2S$ copies, distinct copies commute, so any $(2S+1)$-fold product repeats a qubit and vanishes; restricting to $\mathrm{Sym}^{2S}(\C^2)$ proves $C_j^{2S+1} = 0$. The normalized trace is therefore a real polynomial equal to $1$ at $\mathbf{z} = 0$, which rules out identical vanishing in Theorem~\ref{thm:LY-cone}\textup{(ii)} and proves upper-half-plane stability. Applying the upper-half-plane multiaffine truncation from~\eqref{eq:multiaffine-trunc} produces the real stable multiaffine polynomial on the label set $L$:
\begin{equation}\label{eq:gen-poly-33}
F(\mathbf{z}) = \sum_{D \subseteq L} m_D z_D,
\qquad m_D = \langle C_D \rangle, \qquad z_D = \prod_{j \in D} z_j, \qquad m_\varnothing = 1.
\end{equation}
Setting any subset of variables to $0$ preserves real stability by Hurwitz's theorem and $F(0) = 1$.

\paragraph*{Step 2: Two-point domination~\textup{(i)} and real M\"obius centering.}
Evaluating the Rayleigh inequality~\eqref{eq:rayleigh-diff} at $\mathbf{z} = 0$ gives $m_i m_j - m_{ij} \ge 0$, so for fixed transverse choices $D_i, D_j$,
\[
\Gamma_{\sigma\tau} := \langle Q_i + \sigma D_i, Q_j + \tau D_j \rangle \le 0
\qquad (\sigma, \tau \in \{+1, -1\}).
\]
Averaging $\Gamma_{\sigma\tau}$ uniformly over $(\sigma, \tau) \in \{+1,-1\}^2$ gives $\langle Q_i, Q_j \rangle = -T_{ij}$, whence $T_{ij} = \frac14 \sum_{\sigma,\tau} |\Gamma_{\sigma\tau}| \ge 0$. Averaging with weights $\sigma$, $\tau$, and $\sigma\tau$ produces $\langle D_i, Q_j \rangle$, $\langle Q_i, D_j \rangle$, and $\langle D_i, D_j \rangle$ respectively, each bounded in modulus by $\frac14 \sum_{\sigma,\tau} |\Gamma_{\sigma\tau}| = T_{ij}$, while each individual $|\Gamma_{\sigma\tau}|$ is bounded by $\sum_{\sigma',\tau'} |\Gamma_{\sigma'\tau'}| = 4 T_{ij}$. Varying $D_i, D_j$ proves~\eqref{eq:two-pt-dom}.

Next, for any subset $H \subseteq L$, centering the letters $C_j \mapsto C_j - m_j \one$ ($j \in H$) replaces the factor $\one + z_j C_j$ by $(1 - m_j z_j)\bigl(\one + \frac{z_j}{1 - m_j z_j} C_j\bigr)$ and transforms~\eqref{eq:gen-poly-33} into
\begin{equation}\label{eq:mobius-center}
F^{\mathrm{c}}(\mathbf{z}) = \biggl(\prod_{j \in H} (1 - m_j z_j)\biggr) F(\mathbf{w}),
\qquad
w_j =
\begin{cases}
\dfrac{z_j}{1 - m_j z_j}, & j \in H, \\[6pt]
z_j, & j \notin H.
\end{cases}
\end{equation}
Because every $m_j$ is real, for $\Im z_j > 0$ we have $1 - m_j z_j \ne 0$ and $\Im w_j = \Im z_j / |1 - m_j z_j|^2 > 0$. Thus $F^{\mathrm{c}}$ is real stable, multiaffine, and satisfies $F^{\mathrm{c}}(0) = 1$, with no bound required on the scalars $m_j$.

\paragraph*{Step 3: Static Schatten--H\"older bound and explicit four-point estimate~\textup{(ii)}.}
In a static Gibbs background $e^K$ with Hermitian $K$ and nonnegative gaps summing to $1$, for any operators $B_j$ the noncommutative H\"older inequality for Schatten norms (assigning exponent $1/v_j$ to each factor $e^{v_j K}$ with $v_j > 0$, so $\|e^{v_j K}\|_{1/v_j} = (\Tr e^K)^{v_j}$, and operator norm to each $B_j$) gives
\begin{equation}\label{eq:schatten-holder}
\biggl| \Tr \prod_j (e^{v_j K} B_j) \biggr| \le (\Tr e^K) \prod_j \|B_j\|.
\end{equation}
Since $\|C_j\| \le \|Q_{i_j}\| + \|D_j\| = 2S$,~\eqref{eq:schatten-holder} yields $|m_D| \le (2S)^{|D|} \le \max(1, 2S)^n$ for all $|D| \le n$.

To prove~\textup{(ii)}, work first with charged letters, center all four slots by~\eqref{eq:mobius-center}, and set $M_0 = 4S$, $I = \{1,2\}$, $J = \{3,4\}$, and $t = t(I, J)$. Each centered letter has norm at most $M_0$, so its centered moments $c_D = \langle \mathcal{T} \prod_{j \in D}(C_j - m_j \one) \rangle$ obey $|c_D| \le M_0^{|D|}$, with $c_i = 0$ and $c_{ij} = \langle C_i, C_j \rangle$. For any triple $\{i, j, k\} \subset \{1,2,3,4\}$ meeting both $I$ and $J$, pick $i, j$ on opposite sides and evaluate $\Delta_{ij} F^{\mathrm{c}} \ge 0$ at $z_k = u \in \R$ and all other variables equal to $0$:
\[
-c_{ij} - c_{ijk} u + c_{ik} c_{jk} u^2 \ge 0 \qquad (u \in \R).
\]
Testing $u = \pm 1$ gives $|c_{ijk}| \le |c_{ij}| + |c_{ik} c_{jk}|$. Since $\{i,j\}$ and at least one of $\{i,k\}, \{j,k\}$ cross the partition $I \mid J$, combining~\eqref{eq:two-pt-dom} and~\eqref{eq:schatten-holder} gives
\[
|c_{ijk}| \le L_0 t, \qquad L_0 := 4(1 + M_0^2).
\]
Next, in $\Delta_{13} F^{\mathrm{c}} \ge 0$ set $z_1 = z_3 = 0$, $z_2 = u$, $z_4 = v$, obtaining the nonnegative polynomial
\[
\Phi(u, v) = (c_{12} u + c_{14} v + c_{124} u v)(c_{23} u + c_{34} v + c_{234} u v)
           - (1 + c_{24} u v)(c_{13} + c_{123} u + c_{134} v + c_{1234} u v).
\]
Averaging uniformly over independent $u, v \in \{+1,-1\}$ (denoted $\E$), only the $uv$-monomial has both exponents odd, so nonnegativity yields $|[uv]\Phi| = |\E[uv \Phi]| \le \E[\Phi]$, where
\begin{align*}
[uv]\Phi &= c_{12} c_{34} + c_{14} c_{23} - c_{1234} - c_{13} c_{24}, \\
\E[\Phi] &= -c_{13} + c_{12} c_{23} + c_{14} c_{34} + c_{124} c_{234} - c_{24} c_{1234}.
\end{align*}
Bounding the five terms of $\E[\Phi]$ respectively by $4t$, $4 M_0^2 t$, $4 M_0^2 t$, $L_0 M_0^3 t$, and $4 M_0^4 t$, and each of $|c_{14} c_{23}|, |c_{13} c_{24}|$ by $4 M_0^2 t$, yields $|c_{1234} - c_{12} c_{34}| \le (4 + 16 M_0^2 + L_0 M_0^3 + 4 M_0^4) t$. Writing $C_j = (C_j - m_j \one) + m_j \one$ and denoting by $k'$ the partner of $k$ within its side, the within-side terms cancel against $\langle C_1 C_2 \rangle \langle C_3 C_4 \rangle$, leaving
\[
\langle C_1 C_2, C_3 C_4 \rangle
= c_{1234} - c_{12} c_{34}
  + \sum_{k=1}^4 m_k c_{\{1,2,3,4\} \setminus \{k\}}
  + \sum_{i \in I,\, j \in J} m_{i'} m_{j'} c_{ij}.
\]
Using $|m_k| \le 2S \le M_0$, the two sums are bounded by $4 M_0 L_0 t$ and $4 M_0^2 t$ respectively, proving~\textup{(ii)} for charged letters with $C_S = 4 + 20 M_0^2 + L_0 M_0^3 + 4 M_0^4 + 4 M_0 L_0$. Writing $C_j^\pm = Q_{i_j} \pm D_j$ gives the linear expansion
\begin{equation}\label{eq:comp-to-charged}
Q_{i_j} = \tfrac12(C_j^+ + C_j^-), \qquad D_j = \tfrac12(C_j^+ - C_j^-),
\end{equation}
whose absolute coefficients sum to $1$ at every slot; multilinearity of the covariance transfers the bound to all component words with the same constant $C_S$.

\paragraph*{Step 4: Multi-letter induction~\textup{(iii)}.}
Return to the general background~\eqref{eq:real-background}, let $L = I \cup J$, $n = |L|$, $t = t(I, J)$, and assume $|m_D| \le B_0$ for all $D \subseteq L$ ($B_0 \ge 1$). Define the factorized comparison polynomial
\[
F^0(\mathbf{z}) := F(\mathbf{z}_I, 0)\,F(0, \mathbf{z}_J),
\qquad
d_D := [z_D](F - F^0) = m_D - m_{D \cap I}\,m_{D \cap J}.
\]
Then $d_D = 0$ whenever $D \subseteq I$ or $D \subseteq J$, and $\Delta_{ab} F^0 \equiv 0$ for every $a \in I$, $b \in J$ by factorization. We prove $|d_L| \le C_{n, B_0} t$ by induction on $n \ge 2$, the base case $n = 2$ being~\eqref{eq:two-pt-dom}.

Assume $n \ge 3$ and that the claim holds for all smaller lengths. Note from~\eqref{eq:CnB-def} that $C_{n, B_0}$ is increasing in $n$. For any proper subset $D \subsetneq L$, either $D$ lies on one side (so $d_D = 0$) or restricting $F$ to the variables in $D$ gives $|d_D| \le C_{n-1, B_0}\,t(D \cap I, D \cap J) \le C_{n-1, B_0} t$ because $T_{ij} \ge 0$. Fix $a \in I$, $b \in J$, set $K = L \setminus \{a, b\}$ (nonempty since $n \ge 3$), and expand in $z_a, z_b$:
\[
F = P_0 + z_a P_a + z_b P_b + z_a z_b P_{ab},
\qquad
F^0 = P_0^0 + z_a P_a^0 + z_b P_b^0 + z_a z_b P_{ab}^0,
\]
with coefficients polynomial in $\mathbf{z}_K$. Write $D_* := d_L = \langle C_I, C_J \rangle$ and split $P_{ab} - P_{ab}^0 = H_{\mathrm{low}} + D_* z_K$, so $H_{\mathrm{low}}$ collects only proper-subset differences $d_{K' \cup \{a,b\}}$ with $K' \subsetneq K$. Setting $z_a = z_b = 0$ in~\eqref{eq:rayleigh-diff} and subtracting $\Delta_{ab} F^0 = 0$ gives
\begin{equation}\label{eq:multi-rayleigh-split}
0 \le \Delta_{ab} F = E_{\mathrm{rem}} - P_0 D_* z_K,
\qquad
E_{\mathrm{rem}} = (P_a - P_a^0) P_b + P_a^0(P_b - P_b^0) - (P_0 - P_0^0) P_{ab}^0 - P_0 H_{\mathrm{low}}.
\end{equation}
Each of the eight polynomials in $\mathbf{z}_K$ has at most $q = 2^{n-2}$ monomials, with coefficients bounded by $B_0$ for $F$ and $B_0^2$ for $F^0$; thus on $|z_k| \le 1$, each of $|P_b|, |P_a^0|, |P_{ab}^0|, |P_0|$ is at most $q B_0^2$, while each of the four difference factors in $E_{\mathrm{rem}}$ has modulus at most $q C_{n-1, B_0} t$ by the induction hypothesis. Hence $|E_{\mathrm{rem}}| \le 4 q^2 B_0^2 C_{n-1, B_0} t$. On the real sign cube $z_k = \pm r_0$ ($k \in K$) with $r_0 = (2 q B_0)^{-1} \le 1$, the constant term of $P_0$ is $1$ and $|P_0 - 1| \le (q - 1) B_0 r_0 < \frac12$, so $P_0 \ge \frac12$. Choosing the signs of $z_k$ so that $D_* z_K = |D_*| r_0^{n-2}$ in~\eqref{eq:multi-rayleigh-split} yields
\[
\tfrac12 |D_*| r_0^{n-2} \le |E_{\mathrm{rem}}| \le 4 q^2 B_0^2 C_{n-1, B_0} t,
\]
which rearranges to $|D_*| \le C_{n, B_0} t$, closing the induction for charged words in~\eqref{eq:multi-letter-bound}.

\paragraph*{Step 5: Single-letter refinement~\textup{(iv)}.}
Let $J = \{b\}$ and run a separate induction on $n = |I| + 1 \ge 2$ with the same constants~\eqref{eq:CnB-def}. The base case $n = 2$ is~\eqref{eq:two-pt-dom}, requiring no moment bounds. For $n \ge 3$, assume only $|m_D| \le B_0$ for all $D \subseteq I$. Center solely slot $b$ via~\eqref{eq:mobius-center} (without bounding $m_b \in \R$), obtaining the real stable multiaffine polynomial
\[
F^{\mathrm{c}}(\mathbf{z}_I, z_b) = F_I(\mathbf{z}_I) + z_b G(\mathbf{z}_I),
\qquad
F_I = \sum_{D \subseteq I} m_D z_D,
\qquad
G = \sum_{D \subseteq I} g_D z_D,
\]
where $g_D = m_{D \cup \{b\}} - m_D m_b = \langle C_D, C_b \rangle$ and $g_\varnothing = 0$. For every proper subset $D \subsetneq I$, the single-letter induction hypothesis applies to $(D, \{b\})$ using only submoments inside $I$, giving $|g_D| \le C_{n-1, B_0} t$ where $t = t(I, \{b\})$.

Pick $a \in I$, set $K = I \setminus \{a\}$ (so $|K| = n - 2 \ge 1$), and write
\[
F_I = P_0 + z_a P_a, \qquad G = R_0 + z_a (H_{\mathrm{low}} + g_I z_K),
\]
where $R_0 = \sum_{D \subseteq K} g_D z_D$ and $H_{\mathrm{low}} = \sum_{D \subsetneq K} g_{D \cup \{a\}} z_D$. Evaluating $\Delta_{ab} F^{\mathrm{c}} \ge 0$ at $z_a = z_b = 0$ gives
\[
0 \le \Delta_{ab} F^{\mathrm{c}} = P_a R_0 - P_0 H_{\mathrm{low}} - P_0 g_I z_K.
\]
On the real sign cube $z_k = \pm r_0$ ($k \in K$), using only the moments on $I$ and the lower-order covariances, we have $P_0 \ge \frac12$, $|P_0|, |P_a| \le q B_0$, and $|R_0|, |H_{\mathrm{low}}| \le q C_{n-1, B_0} t$, whence $|P_a R_0 - P_0 H_{\mathrm{low}}| \le 2 q^2 B_0 C_{n-1, B_0} t$. Choosing signs so that $g_I z_K = |g_I| r_0^{n-2}$ gives
\[
|g_I| \le 4 q^2 B_0 r_0^{-(n-2)} C_{n-1, B_0} t \le C_{n, B_0} t,
\]
closing the induction without using $|m_b|$ or any raw mixed moment.

Finally, substituting~\eqref{eq:comp-to-charged} into every component slot transfers both~\eqref{eq:multi-letter-bound} and~\eqref{eq:single-letter-bound} to component words with the identical constant $C_{n, B_0}$, because $T_{ij}$ is independent of the transverse directions and signs. Conversely, expanding each $C_j = Q_{i_j} + \sigma_j D_j$ converts a uniform bound $B_0$ on component submoments into a bound $2^n B_0$ on charged submoments (or $2^{|I|} B_0$ on $I$ alone in~\textup{(iv)}).
\end{proof}

In Section~\ref{sec:uniqueness}, we apply Theorem~\ref{thm:multi-order} inside the $2S$-qubit symmetric compression of spin~$S$, where single-qubit pulses act separately on individual spin-$\frac12$ factors and symmetric projections sit at prescribed positions without being commuted past those pulses. We record this lift as a direct corollary.

\begin{corollary}[$2S$-qubit symmetric compression lift with in-place projections]\label{cor:qubit-lift}
Keep the bipartite graph $(\Lambda, E)$ and local frame~\eqref{eq:loc-frame-33}, and set $r = 2S \in \Z_{\ge 1}$. On the $rN$-qubit space $\widehat{\Hilb}_\Lambda = \bigotimes_{x \in \Lambda} (\C^2)^{\otimes r}$, assign to each qubit $a = (x, p) \in \Lambda \times \{1, \dots, r\}$ the color $\eta_a = \eta_x$ of its physical site and the right-handed spin-$\frac12$ frame $(X_a^{\mathrm{loc}}, B_a, Z_a^{\mathrm{loc}})$ with $Q_a = -i \eta_a B_a$. Define the isometric embedding $V = \bigotimes_{x \in \Lambda} V_x : \Hilb_\Lambda \hookrightarrow \widehat{\Hilb}_\Lambda$ in the $X^{\mathrm{loc}}$-eigenbasis by
\begin{equation}\label{eq:sym-isometry}
V_x |m\rangle_{X^{\mathrm{loc}}}
= \binom{r}{S+m}^{-1/2}
  \sum_{\substack{\xi \in \{+1,-1\}^r \\ \#\{p : \xi_p = +1\} = S+m}} |\xi\rangle_{X^{\mathrm{loc}}}
\qquad (m \in \{-S, -S+1, \dots, S\}),
\end{equation}
where $X_{xp}^{\mathrm{loc}} |\xi\rangle_{X^{\mathrm{loc}}} = \frac12 \xi_p |\xi\rangle_{X^{\mathrm{loc}}}$ and $Z_{xp}^{\mathrm{loc}}$ is real symmetric with positive off-diagonal entry $\frac12$. Let $\widehat T = \sum_{\{x,y\} \in E} J_{xy} \sum_{p,q=1}^r (X_{xp}^{\mathrm{loc}} X_{yq}^{\mathrm{loc}} + Z_{xp}^{\mathrm{loc}} Z_{yq}^{\mathrm{loc}} - B_{xp} B_{yq})$ and $\widehat M_W = \sum_{x,p} Z_{xp}^{\mathrm{loc}}$ denote the lifted collective operators, and let $\mathsf{P} = V V^*$ be the symmetric projection:
\begin{equation}\label{eq:sym-proj-P}
\mathsf{P} = V V^*
= \lim_{c \to +\infty} \exp\biggl[ c \sum_{x \in \Lambda} \sum_{1 \le p < q \le r} (\operatorname{Swap}_{x,pq} - \one) \biggr],
\qquad
\operatorname{Swap}_{x,pq} = \tfrac12 \one + 2(X_{xp}^{\mathrm{loc}} X_{xq}^{\mathrm{loc}} + B_{xp} B_{xq} + Z_{xp}^{\mathrm{loc}} Z_{xq}^{\mathrm{loc}}).
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every site $x$, the isometry $V_x$ intertwines the physical spin-$S$ frame with the site-collective sums: $V_x^* \bigl(\sum_{p=1}^r (X_{xp}^{\mathrm{loc}}, B_{xp}, Z_{xp}^{\mathrm{loc}})\bigr) V_x = (X_x^{\mathrm{loc}}, B_x, Z_x^{\mathrm{loc}})$; the projection $\mathsf{P}$ commutes with all site-collective operators (in particular with $\widehat T$, $\widehat M_W$, and $\widehat{\mathcal{X}} = \sum_{x,p} \eta_x X_{xp}^{\mathrm{loc}}$); and in the product $X^{\mathrm{loc}}$-eigenbasis the matrices $V$, $\mathsf{P}$, $e^{s \widehat T}$ ($s \ge 0$), $e^{u X_a^{\mathrm{loc}}}$ ($u \in \R$), and $e^{v Z_a^{\mathrm{loc}}}$ ($v \ge 0$) are entrywise nonnegative with strictly positive diagonal (for the last four).

\item Consider any ordered trace on $\widehat{\Hilb}_\Lambda$ whose unperturbed background trace $Z_0$ is real and nonzero, composed in a fixed cyclic order of finitely many factors chosen from:
\begin{itemize}[leftmargin=1.5em]
\item collective exchange evolutions $\exp\bigl(s_\ell \widehat T + \sum_{a}(u_{\ell,a} X_a^{\mathrm{loc}} + v_{\ell,a} Z_a^{\mathrm{loc}})\bigr)$ with $s_\ell \ge 0$ and real individual-qubit fields $u_{\ell,a}, v_{\ell,a} \in \R$ (in particular static evolutions $e^{v(\beta \widehat T + h \widehat M_W)}$ and individual-qubit real pulses $e^{x_a X_a^{\mathrm{loc}}}$, $e^{z_a Z_a^{\mathrm{loc}}}$);
\item any finite number of insertions of $\mathsf{P} = V V^*$ at prescribed positions (kept in place without commuting $\mathsf{P}$ past individual-qubit pulses).
\end{itemize}
Inserting $\one + z_j C_j = e^{z_j C_j}$ at finitely many individual-qubit slots $j$ (where $C_j = Q_{a_j} + \sigma_j D_j$, $D_j \in \{X_{a_j}^{\mathrm{loc}}, Z_{a_j}^{\mathrm{loc}}\}$, $\sigma_j \in \{+1,-1\}$) and normalizing by $Z_0$ produces a real stable multiaffine polynomial $F(\mathbf{z})$ with $F(0) = 1$.

\item Consequently, the two-point domination~\eqref{eq:two-pt-dom}, multi-letter bound~\eqref{eq:multi-letter-bound}, and single-letter refinement~\eqref{eq:single-letter-bound} (requiring moment bounds on $I$ alone, with no bound on the input mean or mixed moments) hold verbatim for individual-qubit insertions in any such trace, with the identical constants $C_{n, B_0}$ of~\eqref{eq:CnB-def} and control kernel $T_{ab} = -\langle Q_a, Q_b \rangle \ge 0$.
\end{enumerate}
\end{corollary}

\begin{proof}
\emph{Proof strategy.}
We verify that both the inter-site antiferromagnetic couplings in $\widehat T$ and the pair parts of the intra-site ferromagnetic swap generators in~\eqref{eq:sym-proj-P} (up to scalar shifts) share the same longitudinal cone dominance in the staggered qubit frame $(Y_a, X_a^{\mathrm{loc}}, Z_a^{\mathrm{loc}})$. Replacing each occurrence of $\mathsf{P}$ in place by its finite-$c$ swap exponential invokes Theorem~\ref{thm:LY-cone}\textup{(ii)} on the $rN$-qubit system without commuting projections past individual-qubit pulses; sending $c \to +\infty$ via Hurwitz's theorem yields a real stable multiaffine generating polynomial to which the algebraic bounds of Theorem~\ref{thm:multi-order} apply verbatim.

Part~\textup{(i)} follows directly from Step~1 and Step~5 of Theorem~\ref{thm:LY-cone}: in the $X^{\mathrm{loc}}$-eigenbasis, the spin-$\frac12$ operators $(X_a^{\mathrm{loc}}, B_a, Z_a^{\mathrm{loc}}) = (\frac12 \sigma_z, -\frac12 \sigma_y, \frac12 \sigma_x)$ form a right-handed triple with $Z_a^{\mathrm{loc}} - i B_a$ acting as the $X_a^{\mathrm{loc}}$-raising operator of entry $+1$. Applying $\sum_{p=1}^r (Z_{xp}^{\mathrm{loc}} - i B_{xp})$ to~\eqref{eq:sym-isometry} produces the exact spin-$S$ raising factor $\sqrt{(S-m)(S+m+1)}$ (matching~\eqref{eq:spin-ladder}), establishing the intertwining property for $Z^{\mathrm{loc}}$ and hence $B = i[X^{\mathrm{loc}}, Z^{\mathrm{loc}}]$. The swap formula~\eqref{eq:sym-proj-P} and norm convergence of $\exp(c Q_{\mathrm{sym}}) \to \mathsf{P}$ follow from~\eqref{eq:swap-proj}, and every site-collective operator commutes with $\mathsf{P}$. In the product $X^{\mathrm{loc}}$-basis, $V$ and $\mathsf{P} = V V^*$ have nonnegative entries (with diagonal entries $\prod_x \binom{r}{k_x}^{-1} > 0$ on $\mathsf{P}$); $e^{s\widehat T}$ ($s \ge 0$) is entrywise nonnegative with positive diagonal by the ladder identity of Step~1 in Theorem~\ref{thm:multi-order}; $e^{u X_a^{\mathrm{loc}}}$ is diagonal with positive entries; and $e^{v Z_a^{\mathrm{loc}}} = \cosh(\frac{v}{2})\one + \sinh(\frac{v}{2})\sigma_x^{(a)}$ has nonnegative entries and positive diagonal for $v \ge 0$.

For~\textup{(ii)}, work on the $rN$-qubit spin-$\frac12$ system in the orthonormal frame $(Y_a, X_a^{\mathrm{loc}}, Z_a^{\mathrm{loc}})$ with $Y_a := \eta_a B_a$ longitudinal. Because $\eta_x \eta_y = -1$ on inter-site edges $\{x,y\} \in E$, we have $Y_{xp} Y_{yq} = -B_{xp} B_{yq}$, so every inter-site pair in $\widehat T$ has equal nonnegative coefficients $J_{xy}(1, 1, 1)$ in $(Y, X^{\mathrm{loc}}, Z^{\mathrm{loc}})$ order. Conversely, for two qubits $p < q$ at the \emph{same} site $x$, we have $\eta_{xp} \eta_{xq} = \eta_x^2 = +1$, so $Y_{xp} Y_{xq} = +B_{xp} B_{xq}$ and
\[
\operatorname{Swap}_{x,pq} - \one = -\tfrac12 \one + 2\bigl(Y_{xp} Y_{xq} + X_{xp}^{\mathrm{loc}} X_{xq}^{\mathrm{loc}} + Z_{xp}^{\mathrm{loc}} Z_{xq}^{\mathrm{loc}}\bigr)
\]
likewise has equal positive pair coefficients $(2, 2, 2)$ up to a scalar. Every real individual-qubit field $u_a X_a^{\mathrm{loc}} + v_a Z_a^{\mathrm{loc}}$ lies in $\overline{\Cone_Y}$, and every charged insertion $\one + z_j C_j = \exp(z_j C_j)$ (exact by $C_j^2 = 0$) satisfies~\eqref{eq:upper-hp-cone} and hence lies in $\overline{\Cone_Y}$ for $\Im z_j > 0$.

Replace each insertion of $\mathsf{P}$ in the trace \emph{in place} by $e^{c Q_{\mathrm{sym}}}$ ($c > 0$), where $Q_{\mathrm{sym}} = \sum_{x \in \Lambda} \sum_{1 \le p < q \le r} (\operatorname{Swap}_{x,pq} - \one)$ as in~\eqref{eq:swap-proj}, without moving any projection past any individual-qubit factor, and denote the resulting unnormalized multiaffine polynomial by $P_c(\mathbf{z})$. By~\eqref{eq:sym-proj-P}, each coefficient of $P_c(\mathbf{z})$ converges as $c \to +\infty$ to the corresponding coefficient of the unnormalized limit trace; in particular $P_c(0) \to Z_0 \ne 0$, so $P_c(0) \ne 0$ for all sufficiently large $c \ge c_0$. For each $c \ge c_0$, Theorem~\ref{thm:LY-cone}\textup{(ii)} (with separate static exponents in the evolution and projection gaps, all sharing longitudinal axis $Y$) implies that $P_c(\mathbf{z})$ is zero-free on $\{\Im z_j > 0\}^m$. Thus $P_c(\mathbf{z}) / P_c(0)$ converges locally uniformly on $\C^m$ to the normalized multiaffine polynomial $F(\mathbf{z})$ with $F(0) = 1$, which is upper-half-plane stable by Hurwitz's theorem. Since every background factor and every $C_j$ is real in the product $X^{\mathrm{loc}}$-eigenbasis, $F(\mathbf{z})$ has real coefficients and is therefore real stable.

Finally,~\textup{(iii)} follows immediately because Steps~2, 4, and~5 of the proof of Theorem~\ref{thm:multi-order} use solely the fact that the ordered moments of the charged letters are the coefficients of a real stable multiaffine polynomial $F(\mathbf{z})$ with $F(0) = 1$.
\end{proof}

\section{Critical continuity for all finite spins}\label{sec:continuity}

We now prove Parts~(i) and~(ii) of Theorem~\ref{thm:B}. Throughout this section we fix a dimension $d \ge 3$, a finite spin $S \in \{\frac12, 1, \frac32, \dots\}$, and a connected finite-range bipartite bond-plane reflection-positive interaction $J = (J_{ij})$ on $\Z^d$ as defined in Section~\ref{sec:prelim}. Recall that $\Gamma = 2\Z^d$, that $\Eq_\beta$ denotes the compact convex face of $\Gamma$-invariant zero-field equilibrium states of $K = \beta T$, and that $\Eq_{\beta,e}$ denotes its set of extreme points, the $\Gamma$-ergodic zero-field equilibrium states. For each $\omega \in \Eq_\beta$, $m(\omega) \in \R^3$ is the cell-averaged staggered magnetization vector and $a(\beta) = \partial_h^+ p(\beta,0)$ is the spontaneous N\'eel magnetization.

\begin{theorem}[Coexistence exclusion and critical continuity]\label{thm:continuity}
Let $d \ge 3$ and $S \in \{\frac12, 1, \frac32, \dots\}$, and let $J$ belong to the connected finite-range bipartite bond-plane reflection-positive class.
\begin{enumerate}
\item[(i)] For every $\beta \in (0,\infty)$, coexistence between a zero-magnetization $\Gamma$-ergodic equilibrium state and nonzero spontaneous staggered magnetization is impossible:
\begin{equation}\label{eq:s4-coexistence}
\bigl[\exists\,\omega \in \Eq_{\beta,e} \text{ with } m(\omega) = 0\bigr]
\quad\Longrightarrow\quad
a(\beta) = 0.
\end{equation}
\item[(ii)] At every finite positive accumulation point $\beta_* \in (0,\infty)$ of the disordered set $\{\beta > 0 : a(\beta) = 0\}$, the spontaneous staggered magnetization vanishes and is two-sided continuous:
\begin{equation}\label{eq:s4-continuity}
a(\beta_*) = 0, \qquad
\lim_{\beta \to \beta_*^-} a(\beta) = \lim_{\beta \to \beta_*^+} a(\beta) = 0.
\end{equation}
In particular, whenever the ordering threshold $\beta_N = \inf\{\beta > 0 : a(\beta) > 0\}$ is finite, it satisfies $0 < \beta_N < \infty$ and
\[
a(\beta_N) = \lim_{\beta \to \beta_N^-} a(\beta) = \lim_{\beta \to \beta_N^+} a(\beta) = 0.
\]
By Theorem~\ref{thm:existence}, this holds unconditionally for the unit nearest-neighbor antiferromagnet and for every translation-invariant cubic-symmetric interaction in the bond-plane reflection-positive class.
\end{enumerate}
\end{theorem}

The heart of Theorem~\ref{thm:continuity} is the fixed-temperature coexistence exclusion~\eqref{eq:s4-coexistence}. Its proof combines five ingredients that replace traditional monotonicity arguments: (1)~simultaneous scaling of a longitudinal field and a transverse bond anisotropy, controlled by a weighted rotational Ward identity, Theorem~\ref{thm:rayleigh}, and Gr\"onwall's inequality (Proposition~\ref{prop:ward-gronwall}); (2)~a single-slice Gaussian random field yielding a holomorphic auxiliary pressure on the domain $\mathcal{D} = \{\Re s > |\Im v|\}$ whose two-sided variational bounds are proved via Theorem~\ref{thm:LY-cone} and the Gaussian I-MMSE identity (Proposition~\ref{prop:gaussian-slice}); (3)~a first analytic continuation identifying the bond tensor of every $\Gamma$-ergodic equilibrium state as uniaxial along its magnetization axis (Proposition~\ref{prop:uniaxial}); (4)~fixed-occupation slot-graph irreducibility and all-spin charge-$2$ reachability proving strict positivity of the bond-tensor anisotropy $q(s) > 0$ and strict slope bound $0 < r(s) < a$ (Lemma~\ref{lem:support-lines} and Proposition~\ref{prop:strict-pos}); and (5)~a second analytic continuation along a rotated field inside $\mathcal{D}$ leading to an endpoint contradiction as $s \to \infty$ (Lemma~\ref{lem:rotated-local} and Proposition~\ref{prop:endpoint-contra}). Finally, uniform $O(R^{2-d})$ block-variance bounds pass from the disordered side to any finite positive accumulation point $\beta_*$ to produce a zero-magnetization ergodic state and yield two-sided continuity.

\subsection{Setup, invariant tensors, and infrared preliminaries}\label{subsec:s4-setup}

To avoid any notational collision with the graph Laplacians $L_J, L_0$ and ladder operators $L_i^\pm$ used below, we denote the side length of our even periodic tori throughout this section by $\ell$, setting $\Lambda = \Lambda_\ell = (\Z/\ell\Z)^d$ and $N = \ell^d$, with $\ell$ larger than four times the interaction range. We write $\Lambda_0 = \{0,1\}^d$ for the fundamental cell of $\Gamma = 2\Z^d$, so $|\Lambda_0| = 2^d$.

By Proposition~\ref{prop:rp-geom}, the interaction weights $J_{ij} = J_{ji} \ge 0$ (supported on opposite-sublattice pairs $\eta_i \eta_j = -1$) are $\Gamma$-periodic, satisfy constant total site weight $\kappa = \sum_j J_{ij} > 0$, obey $J_{x, x+e_\nu} \ge j_0 > 0$ on every nearest-neighbor edge for a uniform constant $j_0 > 0$, and pass the bond-plane reflection-positivity condition to every sufficiently large even torus $\Lambda_\ell$. Each unordered positive edge $e = \{i,j\}$ is counted once, so $\sum_e J_e = N\kappa/2$. Define the weighted discrete Laplacian $(L_J z)_i = \sum_j J_{ij}(z_i - z_j)$ and the unit nearest-neighbor Laplacian $L_0$. With respect to the counting inner product $(u,v) = \sum_{i\in\Lambda} \overline{u_i} v_i$, the lower bound $J_{x,x+e_\nu} \ge j_0$ and the inequality $|z_i - z_j|^2 \le 2(|z_i|^2 + |z_j|^2)$ immediately yield the operator comparisons
\begin{equation}\label{eq:s4-laplacian-comp}
(z, L_J z) = \sum_e J_e |z_i - z_j|^2, \qquad
j_0 L_0 \preceq L_J \preceq 2\kappa I, \qquad
L_J^{-1} \preceq j_0^{-1} L_0^{-1} \quad \text{on } \one^\perp.
\end{equation}

In the staggered coordinates~\eqref{eq:staggered-frame} and exchange decomposition~\eqref{eq:T-def},
\[
\mathbf{R}_i = (X_i, Y_i, W_i) = (S_i^1, S_i^2, \eta_i S_i^3), \qquad
M_{\mathbf{R}} = \sum_{i\in\Lambda} \mathbf{R}_i, \qquad
M_b = \sum_{i\in\Lambda} b_i \quad (b \in \{X,Y,W\}),
\]
\[
T_b = \sum_e J_e b_i b_j, \qquad
T = T_X + T_Y + T_W, \qquad
K = \beta T.
\]
Every proper $SO(3)$ rotation acting simultaneously on the vectors $\mathbf{R}_i$ is implemented by a sitewise unitary (conjugating by $\operatorname{diag}(1,1,\eta_i)$ yields a proper physical spin rotation on every site), commutes with $\Gamma$-translations on local observables, and fixes $K$.

For an extensive $\Gamma$-periodic finite-range sum $D$ of self-adjoint local terms, we denote by $\omega(D)_{\mathrm{dens}}$ its expectation per site in a $\Gamma$-invariant state $\omega$, averaged over the fundamental cell $\Lambda_0$ (assigning half of each edge term to each endpoint). Define the staggered magnetization vector $m = m(\omega) \in \R^3$ and the real symmetric $3 \times 3$ bond tensor $B = B(\omega)$ by
\begin{equation}\label{eq:s4-m-B-def}
m = \omega(M_{\mathbf{R}})_{\mathrm{dens}}, \qquad
n^{\mathsf T} B n = \omega\!\left(\sum_{\{i,j\}} J_{ij} (n \cdot \mathbf{R}_i)(n \cdot \mathbf{R}_j)\right)_{\!\mathrm{dens}}
\quad (n \in \R^3), \qquad
b_\alpha = B_{\alpha\alpha}
\end{equation}
for $\alpha \in \{X,Y,W\}$. Under common $SO(3)$ rotations of $\mathbf{R}_i$, $m$ transforms as a vector and $B$ as a symmetric tensor; since $\|n \cdot \mathbf{R}_i\| = S|n|$, we have $|m| \le S$. For any self-adjoint extensive exponent $A$ on $\Lambda_\ell$ we write $Z_A = \Tr e^A$, $\langle O \rangle_A = \Tr(e^A O)/Z_A$, and $p(A) = \lim_{\ell\to\infty} N^{-1} \log Z_A$, with $p(\beta,h) = p(K + h M_X)$.

We summarize the standard thermodynamic and infrared facts established in Section~\ref{sec:prelim} (see also~\cite{BR97, Sim93}) that we invoke repeatedly below:
\begin{itemize}
\item \emph{Variational principle and ergodic decomposition.} The entropy density $\mathfrak{s}(\omega) = \inf_{\ell\text{ even}} \ell^{-d} S_{\mathrm{vN}}(\omega|_{\{0,\dots,\ell-1\}^d})$ is affine and upper semicontinuous on the compact metrizable space $\mathcal{S}_\Gamma$ of $\Gamma$-invariant states, and $p(A) = \max_{\omega \in \mathcal{S}_\Gamma}\{\mathfrak{s}(\omega) + \omega(A)_{\mathrm{dens}}\}$. For any self-adjoint $\Gamma$-periodic finite-range $D$,
\begin{equation}\label{eq:s4-var-select}
\left.\partial_t^+ p(K + tD)\right|_{t=0}
= \max_{\omega \in \Eq_\beta} \omega(D)_{\mathrm{dens}}
= \max_{\omega \in \Eq_{\beta,e}} \omega(D)_{\mathrm{dens}}, \qquad
a(\beta) = \max_{\omega \in \Eq_\beta} |m(\omega)|,
\end{equation}
and every subsequential local limit of the periodic Gibbs states $\langle \cdot \rangle_{K + tD}$ (first $\ell \to \infty$ at fixed $t > 0$, then $t \downarrow 0$) belongs to the maximizing face in~\eqref{eq:s4-var-select}. Every $\omega \in \Eq_\beta$ is the barycenter of a unique probability measure on $\Eq_{\beta,e}$. In every $\omega \in \Eq_{\beta,e}$, spatial averages of any $\Gamma$-periodic local observable converge in mean square to its cell-averaged expectation (applying $L^2$-ergodicity on each coset of $\Gamma$ and averaging over $\Lambda_0$).
\item \emph{Weighted Gaussian domination, single-slice transfer, and block bounds.} Consider exponents of the form
\begin{equation}\label{eq:s4-general-A}
A = \sum_{b \in \{X,Y,W\}} g_b T_b + H \cdot M_{\mathbf{R}} - \gamma \sum_{i\in\Lambda} W_i^2, \qquad
\min_b g_b \ge g_{\min} > 0,
\end{equation}
with real parameters $(g_X, g_Y, g_W, H, \gamma)$ confined to a compact set (and $\beta$ in a compact subinterval of $(0,\infty)$ whenever uniformity in $\beta$ is required). In the rotated local basis of Proposition~\ref{prop:gauss-dom}, the antilinear bond-plane reflection $\Theta$ maps $R_i^\alpha \mapsto R_{\theta i}^\alpha$ for every $\alpha \in \{X,Y,W\}$, so the single-site terms $H \cdot \mathbf{R}_i - \gamma W_i^2$ satisfy its reflection-invariance hypothesis. Proposition~\ref{prop:gauss-dom} therefore gives $\log Z_{A + f\cdot b} - \log Z_A \le (f, L_J^{-1} f)/(2g_b)$ for every $b \in \{X,Y,W\}$ and every real $f \perp \one$ (where $f \cdot b = \sum_i f_i b_i$). Combining this with the unified single-slice transfer bound of Lemma~\ref{lem:transfer} (Appendix~\ref{app:transfer}) applied to the commuting one-site operators $d_i = f_i b_i$ yields a uniform constant $C_3 > 0$ such that
\begin{equation}\label{eq:s4-single-slice-dls}
\log \langle e^{f \cdot b} \rangle_A
\le \frac{(f, L_J^{-1} f)}{2g_b} + C_3 \|f\|_2^2
\qquad (f \perp \one,\ \|f\|_\infty \le 1).
\end{equation}
Moreover, when $H$ is aligned along $X$ (including $H = 0$), Lemma~\ref{lem:corr-blocks} applies to the correlation matrices $C_b(\tau)_{xy} = Z_A^{-1}\Tr(e^{(1-\tau)A} b_x e^{\tau A} b_y)$, $d_b = N^{-1}\langle M_b^2 \rangle_A$, $\chi_b = N^{-1}\int_0^1 \one^{\mathsf T} C_b(\tau) \one\,d\tau$, and $\Pi = I - \one\one^{\mathsf T}/N$, giving uniformly in $\ell$ and $1 \le R \le \ell$:
\begin{equation}\label{eq:s4-corr-summary}
\begin{gathered}
0 \preceq C_b(\tau) \preceq C_b(0), \qquad C_b(0)\one = d_b \one, \qquad 0 \le d_b - \chi_b \le C,\\
\Pi C_b(0)\Pi \preceq \Pi\bigl(g_b^{-1} L_J^{-1} + 2 C_3 I\bigr)\Pi \preceq C \Pi(I + L_0^{-1})\Pi,\\
\langle \bar{b}_{x+B_R}^2 \rangle_A \le \frac{d_b}{N} + C R^{2-d},
\end{gathered}
\end{equation}
where $B_R = \{0, \dots, R-1\}^d$ and $\bar{b}_{x+B_R} = R^{-d}\sum_{i \in x+B_R} b_i$, together with the Fourier shell bound $N^{-1}\sum_{0 < |k| \le \epsilon} (1 + \lambda_0(k)^{-1}) \le C_d \epsilon^{d-2}$ for $0 < \epsilon \le 1$, where $\lambda_0(k) = 2\sum_{\nu=1}^d (1 - \cos k_\nu)$ is the symbol of $L_0$ on $(2\pi/\ell)\Z^d \cap [-\pi,\pi)^d$.
\end{itemize}

Throughout Sections~\ref{subsec:s4-ward-gronwall}--\ref{subsec:s4-rotated}, we fix $\beta \in (0,\infty)$ and abbreviate $\Eq = \Eq_\beta$, $\Eq_e = \Eq_{\beta,e}$, and $a = a(\beta)$.

\subsection{Simultaneous field and anisotropy scaling}\label{subsec:s4-ward-gronwall}

Recall from Theorem~\ref{thm:rayleigh} the transverse bond difference and its perturbed exponent:
\[
D_e = W_i W_j - Y_i Y_j, \qquad
D = \sum_e J_e D_e = T_W - T_Y, \qquad
K_\lambda = K + h M_X + \lambda D \quad (0 \le \lambda < \beta).
\]
For $0 < t < \min(1, \beta/2)$, we scale the longitudinal field $h = st$ and anisotropy $0 \le \lambda \le t$ simultaneously at a fixed ratio $s > \kappa S$.

\begin{proposition}[Simultaneous field and anisotropy scaling]\label{prop:ward-gronwall}
Fix $s > \kappa S$ and take $0 < t < \min(1, \beta/2)$, $h = st$, and $0 \le \lambda \le t$. Writing $q_e(\lambda) = \langle D_e \rangle_{K_\lambda}$ and $q_*(\lambda) = \max_{J_e > 0} q_e(\lambda)$, one has
\begin{equation}\label{eq:s4-ward-gronwall-conc}
\lim_{t \downarrow 0} \limsup_{\ell \to \infty} \sup_{0 \le \lambda \le t} q_*(\lambda) = 0,
\qquad
\max_{\omega \in \Eq} \{ s m_X + b_W - b_Y \} = s a.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Proof strategy.}
At $\lambda = 0$, rotation symmetry about the $X$-axis forces $q_e(0) = 0$. As $\lambda$ increases from $0$ to $t$, the derivative $q_e'(\lambda)$ is a sum of four-point covariances controlled by the charged four-point Rayleigh inequality of Theorem~\ref{thm:rayleigh} in terms of the susceptibility $\chi$ and squared-correlation sum $I_2$ of $W$. A weighted rotational Ward identity yields $(h - \kappa S\lambda)\chi \le S$, so choosing $s > \kappa S$ keeps $\chi = O(t^{-1})$ uniformly in $\lambda \in [0,t]$; the infrared comparison~\eqref{eq:s4-corr-summary} then drives $t I_2 \to 0$ in $d \ge 3$, and Gr\"onwall's inequality closes the differential bound on $q_*(\lambda)$.

Write $U_i^\pm = W_i \pm i Y_i$, so that $D_e = \frac12(U_i^+ U_j^+ + U_i^- U_j^-)$ and $W_i = \frac12(U_i^+ + U_i^-)$. In the $X$-diagonal basis of Theorem~\ref{thm:rayleigh}, $U_i^\pm$ and $e^{v K_\lambda}$ ($v \ge 0$) are entrywise nonnegative; hence $q_e(\lambda) \ge 0$ and the correlation matrix $C(\tau) = C_W(\tau)$ for $K_\lambda$ has nonnegative entries for all $0 \le \tau \le 1$. Moreover, a simultaneous $\pi/2$-rotation about the $X$-axis leaves $K + h M_X$ invariant and sends $D_e \mapsto -D_e$, so $q_e(0) = 0$ for every edge $e$. By transitivity of the bond-plane reflection group (which fixes $K_\lambda$ and flips the signs of both $W$-insertions simultaneously), the row sums
\[
\chi = \sum_{y \in \Lambda} \int_0^1 C(\tau)_{xy}\,d\tau, \qquad
I_2 = \sum_{y \in \Lambda} \int_0^1 C(\tau)_{xy}^2\,d\tau
\]
are independent of $x \in \Lambda$.

\emph{Weighted Ward identity.}
Consider the proper $SO(3)$ rotation in the $(X,W)$-plane given by $X_i(u) = X_i \cos u + W_i \sin u$, $W_i(u) = W_i \cos u - X_i \sin u$, $Y_i(u) = Y_i$, which leaves $K$ and $T_Y$ invariant. By unitary invariance, the unnormalized trace $\Tr\bigl(e^{K_\lambda(u)} W_x(u)\bigr)$ is independent of $u$. At $u = 0$, the derivative of the insertion is $-X_x$, while the derivative of the exponent is $h M_W - \lambda \sum_{\{i,j\}} J_{ij}(X_i W_j + W_i X_j)$. Differentiating via Duhamel's formula and dividing by $Z_{K_\lambda}$ yields the weighted Ward identity
\begin{equation}\label{eq:ward-simultaneous}
h \chi = \langle X_x \rangle_{K_\lambda}
+ \lambda \sum_{\{i,j\}} J_{ij} \int_0^1
  \langle \mathcal{T}\, W_x(0) (X_i W_j + W_i X_j)(\tau) \rangle_{K_\lambda}\,d\tau,
\end{equation}
where time-ordered expectations follow the convention of Theorem~\ref{thm:rayleigh}. In the $X$-diagonal basis, $X_i$ is real diagonal with entries in $[-S, S]$ while all other factors in each trace are entrywise nonnegative. Hence the absolute value of each summand $\langle \mathcal{T}\, W_x(0)(X_i W_j)(\tau)\rangle_{K_\lambda}$ is bounded above by $S C(\tau)_{xj}$, and likewise for $W_i X_j$. Summing over unordered edges $\{i,j\}$ with weights $J_{ij}$ attaches the total site weight $\kappa$ to every $y \in \Lambda$, so the second term in~\eqref{eq:ward-simultaneous} has modulus at most $\lambda \kappa S \chi$. Since $\langle X_x \rangle_{K_\lambda} \le S$, we obtain $(h - \kappa S\lambda)\chi \le S$. Because $h = st$, $0 \le \lambda \le t$, and $s > \kappa S$, we have $h - \kappa S\lambda \ge (s - \kappa S)t > 0$, so dividing gives
\begin{equation}\label{eq:s4-chi-dw-bound}
\chi \le \frac{S}{h - \kappa S\lambda} \le \frac{S}{(s - \kappa S)t}, \qquad
d_W \le \chi + C \le \frac{C_s}{t},
\end{equation}
where the second inequality uses~\eqref{eq:s4-corr-summary} (valid uniformly for $0 \le \lambda \le t < \min(1, \beta/2)$, since the smallest static coupling is $\beta - \lambda \ge \beta/2 > 0$ and $h \in [0,s]$).

\emph{Spectral bound on $I_2$.}
Because $C(0)$ is real symmetric with nonnegative entries and constant row sum $C(0)\one = d_W \one$, its operator norm satisfies $\|C(0)\| \le d_W$. Averaging $I_2$ over $x \in \Lambda$ gives $I_2 = N^{-1}\int_0^1 \Tr_{\mathrm{sites}} C(\tau)^2\,d\tau$. By~\eqref{eq:s4-corr-summary}, $0 \preceq C(\tau) \preceq C(0)$, so the Courant--Fischer min--max principle places each ordered eigenvalue of $C(\tau)$ between $0$ and the corresponding eigenvalue of $C(0)$, yielding
\begin{equation}\label{eq:s4-I2-trace}
I_2 = \frac{1}{N} \int_0^1 \Tr_{\mathrm{sites}} C(\tau)^2\,d\tau
\le \frac{1}{N} \Tr_{\mathrm{sites}} C(0)^2.
\end{equation}
On $\one^\perp$, list the eigenvalues $\mu_k$ of $\Pi C(0)\Pi$ in the same decreasing order as the eigenvalues $C(1 + \lambda_0(k)^{-1})$ ($k \in (2\pi/\ell)\Z^d \cap [-\pi,\pi)^d \setminus \{0\}$) of $C \Pi(I + L_0^{-1})\Pi$. By~\eqref{eq:s4-corr-summary} and the min--max principle, $0 \le \mu_k \le C(1 + \lambda_0(k)^{-1})$ (this indexing uses only the ordered spectra and does not require Fourier characters to diagonalize $C(0)$), while also $\mu_k \le \|C(0)\| \le d_W \le C_s/t$ and $\sum_{k \ne 0} \mu_k \le \Tr_{\mathrm{sites}} C(0) = \sum_x \langle W_x^2 \rangle_{K_\lambda} \le N S^2$. For any $0 < \epsilon \le 1$, split the sum over $k \ne 0$ at $|k| = \epsilon$: on $0 < |k| \le \epsilon$, bound one factor $t\mu_k \le C_s$ and sum the other using the Fourier shell bound $N^{-1}\sum_{0 < |k| \le \epsilon}(1 + \lambda_0(k)^{-1}) \le C_d \epsilon^{d-2}$; on $|k| > \epsilon$, use $\lambda_0(k) \ge c_d |k|^2 \ge c_d \epsilon^2$ on one factor and the trace bound $\sum_{k\ne 0}\mu_k \le N S^2$ on the other. Including the constant-mode eigenvalue $d_W$ yields
\begin{equation}\label{eq:s4-tI2-decay}
\sup_{0 \le \lambda \le t} t I_2
\le \frac{C_s^2}{N t} + C_s' \epsilon^{d-2} + C' t(1 + \epsilon^{-2}) S^2.
\end{equation}
Taking $\ell \to \infty$ first, then $t \downarrow 0$, and finally $\epsilon \downarrow 0$ (using $d \ge 3$) gives
\begin{equation}\label{eq:s4-tI2-limit}
\lim_{t \downarrow 0} \limsup_{\ell \to \infty} \sup_{0 \le \lambda \le t} t I_2 = 0.
\end{equation}

\emph{Differential inequality and Gr\"onwall closure.}
Differentiating $q_e(\lambda) = \langle D_e \rangle_{K_\lambda}$ at fixed $h = st$ via Duhamel's formula gives
\[
q_e'(\lambda) = \sum_f J_f \int_0^1
\Bigl(\langle \mathcal{T}\, D_e(0) D_f(\tau) \rangle_{K_\lambda} - q_e(\lambda) q_f(\lambda)\Bigr)\,d\tau.
\]
For every pair of edges $e, f$ (including overlapping edges and $e = f$) and every $\tau \in [0,1]$, Theorem~\ref{thm:rayleigh} in the form~\eqref{eq:charged-rayleigh}--\eqref{eq:edge-cov-bound} bounds the absolute integrand by
\[
\bigl|\langle \mathcal{T}\, D_e(0) D_f(\tau) \rangle_{K_\lambda} - q_e(\lambda) q_f(\lambda)\bigr|
\le 2\sqrt{q_e(\lambda) q_f(\lambda)} \sum_{x \in e,\, y \in f} C(\tau)_{xy}
+ 4 \sum_{x \in e,\, y \in f} C(\tau)_{xy}^2.
\]
Counting incident weights for each of the two endpoints $x \in e$ gives
\[
\sum_f J_f \int_0^1 \sum_{x \in e,\, y \in f} C(\tau)_{xy}\,d\tau = 2\kappa \chi,
\qquad
\sum_f J_f \int_0^1 \sum_{x \in e,\, y \in f} C(\tau)_{xy}^2\,d\tau = 2\kappa I_2,
\]
and therefore $|q_e'(\lambda)| \le 4\kappa q_*(\lambda)\chi(\lambda) + 8\kappa I_2(\lambda)$ uniformly in $e$. Integrating from $0$ to $\lambda \in [0,t]$ using $q_e(0) = 0$ and~\eqref{eq:s4-chi-dw-bound}, then taking the maximum over all positive edges $e$ on the left, gives
\[
q_*(\lambda) \le 8\kappa t \sup_{0 \le \nu \le t} I_2(\nu)
+ \frac{A_s}{t} \int_0^\lambda q_*(\nu)\,d\nu,
\qquad
A_s := \frac{4\kappa S}{s - \kappa S}.
\]
Since $q_*$ is continuous on $[0,t]$, Gr\"onwall's inequality yields
\[
\sup_{0 \le \lambda \le t} q_*(\lambda)
\le 8\kappa e^{A_s} t \sup_{0 \le \nu \le t} I_2(\nu),
\]
which establishes the first assertion of~\eqref{eq:s4-ward-gronwall-conc} by~\eqref{eq:s4-tI2-limit}.

Finally, $N^{-1} \partial_\lambda \log Z_{K_\lambda} = N^{-1} \sum_e J_e q_e(\lambda)$ lies in $\bigl[0, \frac{\kappa}{2} q_*(\lambda)\bigr]$. Integrating $\lambda$ from $0$ to $t$ yields
\[
0 \le \frac{1}{N} \log Z_{K + t(s M_X + D)} - \frac{1}{N} \log Z_{K + t s M_X}
\le \frac{\kappa t}{2} \sup_{0 \le \lambda \le t} q_*(\lambda).
\]
Taking $\ell \to \infty$, dividing by $t$, and letting $t \downarrow 0$ shows that the right derivatives at $t = 0$ of $p(K + t(s M_X + D))$ and $p(K + t s M_X)$ coincide. Applying~\eqref{eq:s4-var-select} yields the second assertion of~\eqref{eq:s4-ward-gronwall-conc}.
\end{proof}

\subsection{Single-slice Gaussian channel and analytic pressure bounds}\label{subsec:s4-gaussian-slice}

Let $e_X, e_Y, e_W$ be the standard unit basis vectors in $\R^3$. Write $H = s e_X + v e_W$ (with the bilinear pairing $H \cdot M_{\mathbf{R}} = s M_X + v M_W$ for complex $s, v \in \C$) and take $0 < t < \min(1, \beta/2)$. Define the mutually commuting edge operators $C_e$ and two choices of auxiliary perturbation $(V_1, \mathcal{J}_1)$ and $(V_2, \mathcal{J}_2)$ by
\begin{equation}\label{eq:s4-C-V-def}
\begin{aligned}
C_e &= \sqrt{J_e}(W_i + W_j), &
D_W &= \tfrac12 \sum_e C_e^2 = T_W + \tfrac{\kappa}{2} \sum_{i\in\Lambda} W_i^2,\\
V_1 &= -T_Y - \tfrac{\kappa}{2}\sum_{i\in\Lambda} W_i^2, &
\mathcal{J}_1 &= V_1 + D_W = T_W - T_Y,\\
V_2 &= -\tfrac13 T - \tfrac{\kappa}{2}\sum_{i\in\Lambda} W_i^2, &
\mathcal{J}_2 &= V_2 + D_W = T_W - \tfrac13 T.
\end{aligned}
\end{equation}
For either choice we suppress the index, put $j = j(\omega) = \omega(\mathcal{J})_{\mathrm{dens}}$, $F = H \cdot M_{\mathbf{R}} + V$, and $A = K + tF$, and let $g = (g_e)_e$ be i.i.d.\ standard real Gaussian random variables (with law $\gamma_0$ on edge space $\R^{|E|}$). Define the quenched single-slice partition function and scaled pressure by
\begin{equation}\label{eq:s4-scaled-pressure}
Z_g(H) = \Tr\!\left[e^A \exp\!\left(\sqrt{t}\sum_e g_e C_e\right)\right],
\qquad
P_{\ell,t}(H) = \frac{\E_g \log Z_g(H) - \log Z_K}{tN}.
\end{equation}

\begin{proposition}[Single-slice Gaussian channel and analytic pressure bounds]\label{prop:gaussian-slice}
For each choice $(V_1, \mathcal{J}_1)$ or $(V_2, \mathcal{J}_2)$ and each $0 < t < \min(1, \beta/2)$, the logarithm in~\eqref{eq:s4-scaled-pressure} admits a holomorphic branch real at all real $(s,v)$ with $s > 0$, and $P_{\ell,t}$ is holomorphic on the convex domain
\begin{equation}\label{eq:s4-D-domain}
\mathcal{D} = \{(s,v) \in \C^2 : \Re s > |\Im v|\}.
\end{equation}
There exist common subsequences, first in $\ell \to \infty$ (at each fixed $t_k$) and then along $t_k \downarrow 0$, along which $P_{\ell,t}$ converges locally uniformly on $\mathcal{D}$ to a holomorphic limit $P$ (denoted $P_1, P_2$ for the two choices). Every such limit satisfies, for all real $s > 0$ and $v \in \R$,
\begin{equation}\label{eq:s4-P-bounds}
\begin{aligned}
P(H) &\le \max_{\omega \in \Eq} \{ H \cdot m + j - 2\kappa w m_W + \kappa w^2 \} && \text{for every } w \in \R,\\
P(H) &\ge H \cdot m + j - \kappa m_W^2 && \text{for every } \omega \in \Eq_e.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
\emph{Proof strategy.}
Zero-freeness of $Z_g(H)$ on $\mathcal{D}$ follows directly from Theorem~\ref{thm:LY-cone} with longitudinal axis $X$, and path-modulus dominance combined with Borel--Carath\'eodory and Montel's theorem yields locally uniform holomorphic limits fixed once and for all before testing any state. The upper bound in~\eqref{eq:s4-P-bounds} follows from Jensen's inequality after recentering $C_e$ by $2\sqrt{J_e}\,w I$ and applying the single-slice transfer estimate Lemma~\ref{lem:transfer}. For the lower bound, the key observation is that all $W_i$ commute on the single time slice, so the trace reduces to an exact classical Gaussian channel driven by the diagonal measurement law $p(\mathbf{w}) = \langle \mathbf{w} | \sigma | \mathbf{w} \rangle$; conditioning on a typical ergodic event controlled by quantum relative entropy and Golden--Thompson, we bound the channel divergence via the Guo--Shamai--Verd\'u I-MMSE identity~\cite{GSV05}, the single-slice Gaussian domination bound~\eqref{eq:s4-single-slice-dls}, the discrete cube-Laplacian gap $\lambda_R \ge 4/R^2$, and Gaussian concentration, taking limits in the exact order $\ell \to \infty$, $t \downarrow 0$, $R \to \infty$, $\epsilon \downarrow 0$.

\emph{Part 1: Holomorphy, compactness, and the upper bound.}
Take $b = X$ as longitudinal axis in Theorem~\ref{thm:LY-cone}. After factoring out $J_e$, the static bond couplings of $A = K + tF$ in $(X, Y, W)$ order are $(\beta, \beta - t, \beta)$ for $V_1$ and $(\beta - t/3, \beta - t/3, \beta - t/3)$ for $V_2$. Since $0 < t < \min(1, \beta/2)$, all three edge couplings are real and positive, and the longitudinal $X$-coupling dominates the absolute values of the two transverse couplings. The one-site quadratic term is $-c_i W_i^2$ with $c_i = t\kappa/2 \ge 0$, which is admissible for $b = X$. For $(s,v) \in \mathcal{D}$, each static field $h_x = (ts, 0, tv)$ satisfies $\Re(ts) > t|\Im v| = \|\Im h_{x, X^\perp}\|_2$ and hence lies in the open Lorentz cone $\Cone_X$ of~\eqref{eq:cone-def}. Finally, the instantaneous pulse factors as $\prod_{i\in\Lambda} \exp(\sqrt{t}\,\gamma_i W_i)$ with real $\gamma_i = \sum_j g_{\{i,j\}}\sqrt{J_{ij}}$, so every pulse source $(0, 0, \sqrt{t}\,\gamma_i)$ lies in the closed cone $\overline{\Cone}_X$. Theorem~\ref{thm:LY-cone} therefore yields $Z_g(H) \ne 0$ for every $H \in \mathcal{D}$ and every realization $g$. At real $H$ with $s > 0$, $Z_g(H) > 0$ as the trace of a product of two positive definite matrices. Because $\mathcal{D}$ is convex (hence simply connected), $\log Z_g(H)$ has a unique holomorphic branch on $\mathcal{D}$ that is real at the anchor $(1,0)$ and hence real on the entire connected real slice $\{s > 0,\, v \in \R\}$.

To obtain integrability and normal-family bounds, work in the local $S^3$-diagonal basis of Section~\ref{sec:prelim}, where $W_i = \eta_i S_i^3$ is diagonal and $L_i^\pm = X_i \pm i Y_i$ are entrywise nonnegative. On each edge $e = \{i,j\}$,
\[
g_X X_i X_j + g_Y Y_i Y_j
= \frac{g_X - g_Y}{4}(L_i^+ L_j^+ + L_i^- L_j^-)
+ \frac{g_X + g_Y}{4}(L_i^+ L_j^- + L_i^- L_j^+),
\]
with both coefficients nonnegative (since $g_X \ge g_Y > 0$ for both $V_1$ and $V_2$), while the single-spin off-diagonal term is $t s X_i = \frac{ts}{2}(L_i^+ + L_i^-)$. Expanding $e^A$ by the Duhamel series about its diagonal part and inserting basis configurations between factors, taking termwise absolute values replaces the diagonal field $v$ by $\Re v$ and the single-spin transition weight $ts/2$ by $t|s|/2$, while preserving the positive diagonal pulse. Hence we obtain the path-modulus dominance
\begin{equation}\label{eq:s4-path-modulus}
|Z_g(s,v)| \le Z_g(|s|, \Re v) \qquad ((s,v) \in \mathcal{D}).
\end{equation}
On any compact subset of $\mathcal{D}$,~\eqref{eq:s4-path-modulus} gives $\Re \log Z_g(H) \le C N + 2S\sqrt{t}\sum_e \sqrt{J_e}\,|g_e|$, and the same $L^1(\gamma_0)$ envelope bounds $|\log Z_g(1,0)|$ at the real anchor (using the minimum eigenvalue of the pulse). By standard Borel--Carath\'eodory estimates along overlapping balls connecting $(1,0)$ to any compact $K_0 \subset \mathcal{D}$ inside the convex domain $\mathcal{D}$, $|\log Z_g(H)|$ is dominated by an integrable function of $g$ uniformly on $K_0$; measurability of the branch follows by integrating $Z_g'/Z_g$ along the line segment from $(1,0)$ to $H$, and Cauchy's integral formula together with Fubini's theorem establishes holomorphy of $P_{\ell,t}$ on $\mathcal{D}$.

For bounds uniform in $\ell$ and $t$, set $M_H := S(|s| + |v|) + \kappa S^2$. From~\eqref{eq:s4-C-V-def} we have $\|F(|s|,\Re v)\| \le N M_H$ and $\|D_W\| \le N\kappa S^2$. Applying~\eqref{eq:s4-path-modulus}, Jensen's inequality, and the commuting Gaussian integral $\E_g \exp(\sqrt{t}\sum_e g_e C_e) = \exp(t D_W)$ gives
\begin{equation}\label{eq:s4-Re-P-bound}
\E_g \log |Z_g(H)|
\le \log \Tr\bigl(e^{A(|s|,\Re v)} e^{t D_W}\bigr)
\le \log Z_K + tN(M_H + \kappa S^2),
\end{equation}
where the second step uses $e^{t D_W} \preceq e^{t\|D_W\|} I$ and $|\log Z_{A(|s|,\Re v)} - \log Z_K| \le tN M_H$. Thus $\Re P_{\ell,t}(H) \le M_H + \kappa S^2$ uniformly in $\ell$ and $t$. At real $H$ (in particular at the anchor $(1,0)$), the joint spectral law of $(C_e)_e$ under $e^A/Z_A$ gives by Jensen's inequality $\log Z_g(H) \ge \log Z_A + \sqrt{t}\sum_e g_e \langle C_e \rangle_A$; taking $\E_g$ gives $\E_g \log Z_g(H) \ge \log Z_A \ge \log Z_K - tN M_H$, so $|P_{\ell,t}(1,0)| \le M_{(1,0)} + \kappa S^2$. Applying Borel--Carath\'eodory on overlapping balls inside $\mathcal{D}$ yields local uniform modulus bounds on $P_{\ell,t}$ independent of $\ell$ and $t$. By Montel's theorem, for any sequence $t_k \downarrow 0$ we extract a common subsequence in $\ell \to \infty$ (simultaneously for $V_1$ and $V_2$) at each $t_k$, and then a further subsequence of $t_k \downarrow 0$, along which $P_{\ell,t}$ converges locally uniformly on $\mathcal{D}$ to a holomorphic limit $P$. Note that these subsequences are fixed prior to choosing $\omega \in \Eq_e$, $R$, or $\epsilon$ in Part~2 below.

To prove the upper bound in~\eqref{eq:s4-P-bounds}, take real $H = (s,v)$ ($s > 0$) and any $w \in \R$. Replacing $C_e$ by $C_e - 2\sqrt{J_e}\,wI$ shifts $\log Z_g(H)$ by the centered scalar Gaussian $-2\sqrt{t}\,w\sum_e \sqrt{J_e}\,g_e$, leaving $\E_g \log Z_g(H)$ unchanged. Using $\sum_e \sqrt{J_e}\,C_e = \kappa M_W$ and $\sum_e J_e = N\kappa/2$, we compute
\begin{equation}\label{eq:s4-recenter-Dw}
D(w) := \frac12 \sum_e \bigl(C_e - 2\sqrt{J_e}\,wI\bigr)^2
= D_W - 2\kappa w M_W + \kappa w^2 N I.
\end{equation}
By Jensen's inequality, the commuting Gaussian integral, and Lemma~\ref{lem:transfer} (applied to the commuting local terms $d_e = \frac{t}{2}(C_e - 2\sqrt{J_e}\,wI)^2$, which have support size $2$, bounded overlap, and local norms $O_w(t)$),
\[
\E_g \log Z_g(H)
\le \log \Tr\bigl(e^A e^{t D(w)}\bigr)
\le \log Z_{K + t(F + D(w))} + C_w t^2 N.
\]
Subtracting $\log Z_K$, dividing by $tN$, letting $\ell \to \infty$ and then $t \downarrow 0$, and invoking~\eqref{eq:s4-var-select} (with $F + D(w) = H \cdot M_{\mathbf{R}} + \mathcal{J} - 2\kappa w M_W + \kappa w^2 N I$) establishes the first line of~\eqref{eq:s4-P-bounds}.

\emph{Part 2: Lower bound via the single-slice Gaussian channel.}
Fix any $\omega \in \Eq_e$ and any real $H = (s,v)$ with $s > 0$. Let $\rho$ be the restriction of $\omega$ to $\{0,\dots,\ell-1\}^d$, identified with the torus Hilbert space $\Hilb_\Lambda$, and put
\[
\sigma = \frac{e^A}{Z_A}, \qquad \sigma_0 = \frac{e^K}{Z_K}, \qquad
\Delta_\ell = \frac{\log Z_A - \log Z_K}{N}, \qquad
l = \omega(F)_{\mathrm{dens}} = H \cdot m + \omega(V)_{\mathrm{dens}}, \qquad
d_\omega = \omega(D_W)_{\mathrm{dens}}.
\]
Let $\{|\mathbf{w}\rangle : \mathbf{w} \in \Omega_\Lambda\}$ ($\Omega_\Lambda = \{-S, -S+1, \dots, S\}^\Lambda$) be the simultaneous product eigenbasis of all mutually commuting operators $\{W_i\}_{i \in \Lambda}$, with $W_i |\mathbf{w}\rangle = w_i |\mathbf{w}\rangle$, and define the classical diagonal measurement probability law on $\Omega_\Lambda$ by
\[
p(\mathbf{w}) = \langle \mathbf{w} | \sigma | \mathbf{w} \rangle \qquad (\mathbf{w} \in \Omega_\Lambda).
\]
We use the same symbols for diagonal operators in the $W$-basis and their classical values on $\Omega_\Lambda$.

\emph{Step 1: Typical joint measurement event.}
For an integer $R \ge 2$ and $\epsilon > 0$, set
\begin{equation}\label{eq:s4-typical-event}
\begin{aligned}
\delta_R &= |\Lambda_0|^{-1} \sum_{z \in \Lambda_0} \omega\bigl((\bar{W}_{z+B_R} - m_W)^2\bigr),\\
E &= \left\{\mathbf{w} \in \Omega_\Lambda :
\left|\frac{D_W}{N} - d_\omega\right| \le \epsilon,\quad
|\bar{W}_\Lambda - m_W| \le \epsilon,\quad
\frac{1}{N}\sum_{x\in\Lambda} (\bar{W}_{x+B_R} - m_W)^2 \le \delta_R + \epsilon
\right\},
\end{aligned}
\end{equation}
where $\bar{W}_\Lambda = M_W/N$, $\delta_R$ uses infinite-lattice blocks $z + B_R$, and $E$ uses periodic blocks $x + B_R$ on $\Lambda_\ell$. By mean-square $\Gamma$-ergodicity of $\omega \in \Eq_e$, $\delta_R \to 0$ as $R \to \infty$ (even when individual $\Gamma$-cosets have different one-site means, since $z + B_R$ averages over all $2^d$ cosets with weights tending to $2^{-d}$). For fixed $R$, the three commuting observables in~\eqref{eq:s4-typical-event} agree up to seam norm errors $O_R(\ell^{-1})$ with spatial averages of $\Gamma$-periodic local densities whose cell-averaged expectations are $d_\omega, m_W, \delta_R$, respectively; hence they converge in $L^2(\omega)$ to $d_\omega, m_W, \delta_R$. Letting $P_E = \sum_{\mathbf{w} \in E} |\mathbf{w}\rangle\langle\mathbf{w}|$, Chebyshev's inequality and a union bound give $z_\ell := \rho(P_E) \to 1$ as $\ell \to \infty$ (this requires no diagonality of $\rho$ in the $W$-basis).

\emph{Step 2: Quantum relative entropy and seam estimate.}
Let $D(\rho\|\sigma) = \Tr \rho(\log\rho - \log\sigma)$ and $p_E = p(E) = \Tr(\sigma P_E)$. Since $\sigma > 0$ is faithful and $z_\ell > 0$ for large $\ell$, we have $p_E > 0$. We claim that
\begin{equation}\label{eq:s4-binary-dp}
z_\ell(-\log p_E) \le D(\rho\|\sigma) + \log 2.
\end{equation}
Indeed, for every $y \in \R$, the Gibbs variational inequality applied to $\log\sigma + y P_E$ together with the Golden--Thompson inequality gives
\[
D(\rho\|\sigma)
\ge y \Tr(\rho P_E) - \log \Tr e^{\log\sigma + y P_E}
\ge y z_\ell - \log \Tr(\sigma e^{y P_E})
= y z_\ell - \log(1 - p_E + p_E e^y).
\]
If $p_E = 1$,~\eqref{eq:s4-binary-dp} is trivial; if $0 < p_E < 1$ and $z_\ell = 1$, sending $y \to +\infty$ gives $D(\rho\|\sigma) \ge -\log p_E$; and if $0 < p_E, z_\ell < 1$, optimizing at $e^y = \frac{z_\ell(1-p_E)}{(1-z_\ell)p_E}$ yields the binary relative entropy $z_\ell \log(z_\ell/p_E) + (1-z_\ell)\log((1-z_\ell)/(1-p_E)) \ge z_\ell(-\log p_E) - \log 2$.

Next define the finite boundary weight
\[
B_J^\partial := \frac12 \sum_{z \ne 0} |z|_1 \max_{i \in \Lambda_0} J_{i, i+z}.
\]
For each nonzero displacement $z$, counting coordinate slabs shows that at most $N |z|_1/\ell$ sites $i \in \{0,\dots,\ell-1\}^d$ have $i + z$ wrapping around the torus boundary; dividing by $2$ to account for both orientations of each unordered edge, the total weight of wrapped edges is at most $N B_J^\partial/\ell$. Every edge term of $K$ has norm at most $3\beta S^2$ per unit weight, and every edge term of $F$ has norm at most $S^2$ per unit weight (while one-site terms have no wrapping and average exactly over $\Lambda_0$). Replacing each wrapped edge term by its unwrapped counterpart therefore costs at most twice its norm, giving
\[
\bigl|\rho(K)/N - \omega(K)_{\mathrm{dens}}\bigr| \le \frac{6 B_J^\partial \beta S^2}{\ell},
\qquad
\bigl|\rho(F)/N - l\bigr| \le \frac{2 B_J^\partial S^2}{\ell}.
\]
Tiling a torus of side $n\ell$ with $n^d$ independent periodic copies of $\Lambda_\ell$ and replacing wrapped edges by the large-torus edges alters the log partition function per site by at most $6 B_J^\partial \beta S^2/\ell$ by the same count; letting $n \to \infty$ gives $|N^{-1}\log Z_K - p(K)| \le 6 B_J^\partial \beta S^2/\ell$. By subadditivity of von Neumann entropy, $S_{\mathrm{vN}}(\rho)/N \ge \mathfrak{s}(\omega)$, and since $\omega \in \Eq$ we have $p(K) = \mathfrak{s}(\omega) + \omega(K)_{\mathrm{dens}}$. Consequently,
\[
0 \le \frac{D(\rho\|\sigma_0)}{N}
= -\frac{S_{\mathrm{vN}}(\rho)}{N} - \frac{\rho(K)}{N} + \frac{\log Z_K}{N}
\le \frac{12 B_J^\partial \beta S^2}{\ell}.
\]
Expanding $D(\rho\|\sigma) - D(\rho\|\sigma_0) = \log Z_A - \log Z_K - t\rho(F)$ yields
\begin{equation}\label{eq:s4-seam-err}
\frac{D(\rho\|\sigma)}{N} = \Delta_\ell - t l + \frac{D(\rho\|\sigma_0)}{N} - t\left(\frac{\rho(F)}{N} - l\right),
\qquad
\left|\frac{D(\rho\|\sigma)}{N} - \Delta_\ell + t l\right|
\le \frac{(12\beta + 2t) B_J^\partial S^2}{\ell}.
\end{equation}
At fixed $t, R, \epsilon$, using $z_\ell \to 1$, $|\Delta_\ell| \le t M_H$, and $|l| \le M_H$ in~\eqref{eq:s4-binary-dp}--\eqref{eq:s4-seam-err} eliminates the seam error as $\ell \to \infty$ and gives
\begin{equation}\label{eq:s4-pE-asympt}
\limsup_{\ell \to \infty} \frac{-\log p_E}{N} \le 2 M_H t,
\qquad
\liminf_{\ell \to \infty} \left(\Delta_\ell + \frac{\log p_E}{N}\right) \ge t l.
\end{equation}

\emph{Step 3: The classical Gaussian channel and I-MMSE.}
Recenter the Gaussian pulse as in~\eqref{eq:s4-recenter-Dw} with $w = m_W$, let $p_* = p(\,\cdot \mid E)$ denote the classical law $p$ conditioned on $E$, and define the edge vector $\mathbf{b} = (b_e)_e$ and log-moment function $\Phi$ by
\[
b_e(\mathbf{w}) = \sqrt{J_e}(w_i + w_j - 2m_W),
\qquad
\Phi(o) = \log \E_{p_*} \exp(\sqrt{t}\, o \cdot \mathbf{b}) \quad (o \in \R^{|E|}).
\]
Because the $W_i$ are diagonal on the single time slice, $Z_g(H) \exp(-2\sqrt{t}\,m_W \sum_e \sqrt{J_e}\,g_e) / Z_A = \E_p \exp(\sqrt{t}\,g \cdot \mathbf{b}) \ge p_E e^{\Phi(g)}$. Taking logarithms, averaging over $g \sim \gamma_0$, adding $N\Delta_\ell$, and dividing by $N$ gives
\begin{equation}\label{eq:s4-P-lower-Phi}
t P_{\ell,t}(H) \ge \Delta_\ell + \frac{\log p_E}{N} + \frac{1}{N} \E_{\gamma_0} \Phi.
\end{equation}

Now sample a configuration $\mathbf{W} \sim p_*$ independently of $G \sim \gamma_0$. For $0 \le u \le t$, consider the additive Gaussian channel output $O_u = G + \sqrt{u}\,\mathbf{b}(\mathbf{W})$, its distribution $Q_u = \operatorname{law}(O_u)$, its relative entropy $D_u = D(Q_u \| \gamma_0)$, and the posterior law $\pi_o = \operatorname{law}(\mathbf{W} \mid O_u = o)$ of the full spin configuration given $O_u = o$. The Radon--Nikodym derivative of $Q_u$ with respect to $\gamma_0$, the chain rule for the joint law of $(\mathbf{W}, O_u)$ relative to $p_* \otimes \gamma_0$, and the identity $p = p_E p_*$ on $E$ give
\begin{equation}\label{eq:s4-channel-chain}
\begin{aligned}
\rho_u(o) = \frac{dQ_u}{d\gamma_0}(o)
&= \E_{p_*} \exp\!\left(\sqrt{u}\, o \cdot \mathbf{b} - \frac{u}{2}\|\mathbf{b}\|^2\right),\\
D_u + \E_{Q_u} D(\pi_o \| p_*) &= \frac{u}{2} \E_{p_*} \|\mathbf{b}\|^2, \qquad
D(\pi_o \| p) = D(\pi_o \| p_*) - \log p_E.
\end{aligned}
\end{equation}
The relative-entropy form of the Guo--Shamai--Verd\'u I-MMSE identity~\cite{GSV05} reads
\begin{equation}\label{eq:imms-identity}
D_u' = \frac12 \E_{Q_u} \|\E_{\pi_o} \mathbf{b}\|^2, \qquad D_0 = 0.
\end{equation}
Indeed, at fixed volume $\mathbf{b}$ has finite bounded support, so differentiating under the expectation for $u > 0$ gives $\nabla_o \log \rho_u = \sqrt{u}\,\E_{\pi_o}\mathbf{b}$ and $2u\,\partial_u \rho_u = (o \cdot \nabla_o - \Delta_o)\rho_u$. Since $\int \partial_u \rho_u\,d\gamma_0 = 0$, Gaussian integration by parts yields
\[
2u D_u' = \int \log \rho_u\,(o \cdot \nabla_o - \Delta_o)\rho_u\,d\gamma_0
= \int \frac{\|\nabla_o \rho_u\|^2}{\rho_u}\,d\gamma_0
= u\,\E_{Q_u}\|\E_{\pi_o}\mathbf{b}\|^2,
\]
with all exchanges justified by the domination of integrands by polynomials in $\|o\|$ times $e^{C\|o\|}$. Since $\E_{Q_u}\|\E_{\pi_o}\mathbf{b}\|^2$ is bounded and continuous down to $u = 0$,~\eqref{eq:imms-identity} integrates over $[0,t]$.

\emph{Step 4: Posterior energy bound and cube-Laplacian Poincar\'e inequality.}
For each channel output $o$, put $z_i = \E_{\pi_o} W_i \in [-S, S]$. By the Donsker--Varadhan inequality for relative entropy, $D(\pi_o \| p) \ge (f, z) - \log \E_p e^{f \cdot \mathbf{W}} = (f,z) - \log \langle e^{f \cdot W} \rangle_A$ for every $f \in \R^\Lambda$. Choose $f = \alpha L_J z$ with $\alpha > 0$. Then $f \perp \one$, $\|L_J z\|_\infty \le 2\kappa S$, $\|L_J z\|_2^2 \le 2\kappa (z, L_J z)$ by~\eqref{eq:s4-laplacian-comp}, and $(f, L_J^{-1} f) = \alpha^2 (z, L_J z)$. Since $A = K + t(H\cdot M_{\mathbf{R}} + V)$ has the form~\eqref{eq:s4-general-A} with $g_W \ge \beta/2 > 0$,~\eqref{eq:s4-single-slice-dls} applies whenever $2\alpha\kappa S \le 1$ and gives
\begin{equation}\label{eq:s4-post-energy-1}
D(\pi_o \| p) \ge \left[\alpha - \alpha^2\left(\frac{1}{2g_W} + 2\kappa C_3\right)\right](z, L_J z).
\end{equation}
Fix $\alpha > 0$ (independent of $\ell, t, R, \epsilon$) small enough that $2\alpha\kappa S \le 1$ and the bracket in~\eqref{eq:s4-post-energy-1} is at least $\alpha/2$ uniformly for $g_W \ge \beta/2$. Since $|w_i + w_j - 2m_W| \le 4S$, we have $\|\mathbf{b}\|^2 \le 16 S^2 \sum_e J_e = 8\kappa S^2 N$. Combining~\eqref{eq:s4-pE-asympt},~\eqref{eq:s4-channel-chain} (dropping $D_u \ge 0$), and~\eqref{eq:s4-post-energy-1} yields
\begin{equation}\label{eq:s4-post-energy-2}
\limsup_{\ell \to \infty} \sup_{0 \le u \le t} \frac{1}{N} \E_{Q_u} (z, L_J z) \le C_0 t,
\qquad
C_0 := \frac{2}{\alpha}(4\kappa S^2 + 2 M_H).
\end{equation}

Now write $\bar{z}_x = R^{-d}\sum_{i \in x+B_R} z_i$. Counting each site in its $R^d$ translated blocks $x + B_R$ and decomposing about the block averages gives the exact identity
\begin{equation}\label{eq:s4-block-decomp}
\frac{1}{N} \sum_{i\in\Lambda} (z_i - m_W)^2
= \frac{1}{N R^d} \sum_{x\in\Lambda} \sum_{i \in x+B_R} (z_i - \bar{z}_x)^2
+ \frac{1}{N} \sum_{x\in\Lambda} (\bar{z}_x - m_W)^2.
\end{equation}
For the second term, conditional Jensen's inequality and the support $\supp \pi_o \subset E$ give $(\bar{z}_x - m_W)^2 \le \E_{\pi_o}[(\bar{W}_{x+B_R} - m_W)^2]$, so by~\eqref{eq:s4-typical-event} the average over $x \in \Lambda$ is at most $\delta_R + \epsilon$ for every output $o$. For the first term, the free nearest-neighbor Laplacian on the path $\{0,\dots,R-1\}$ has orthogonal eigenfunctions $\cos(\pi k(j + \frac12)/R)$ with eigenvalues $4\sin^2(\pi k/(2R))$ ($0 \le k < R$), so the free nearest-neighbor cube Laplacian on $B_R$ has spectral gap $\lambda_R = 4\sin^2(\pi/(2R)) \ge 4/R^2$. By the Poincar\'e inequality on each block $x + B_R$, the inner sum is at most $\lambda_R^{-1}$ times the internal nearest-neighbor energy of $z$ in $x + B_R$. For $\ell > 2R$, every geometric nearest-neighbor edge of $\Lambda_\ell$ belongs to $(R-1)R^{d-1}$ translates $x + B_R$. Using~\eqref{eq:s4-laplacian-comp}, the first term of~\eqref{eq:s4-block-decomp} is therefore bounded by
\[
\frac{(R-1) R^{d-1}}{N R^d \lambda_R} (z, L_0 z)
= \frac{R-1}{N R \lambda_R} (z, L_0 z)
\le \frac{R^2}{4 j_0 N} (z, L_J z).
\]
Together with~\eqref{eq:s4-post-energy-2}, this proves
\begin{equation}\label{eq:s4-post-var}
\limsup_{\ell \to \infty} \sup_{0 \le u \le t} \frac{1}{N} \E_{Q_u} \sum_{i\in\Lambda} (z_i - m_W)^2
\le \frac{C_0 R^2 t}{4 j_0} + \delta_R + \epsilon =: A_R(t, \epsilon).
\end{equation}
Since $\|\E_{\pi_o}\mathbf{b}\|^2 = \sum_e J_e (z_i + z_j - 2m_W)^2 \le 2\kappa \sum_{i\in\Lambda}(z_i - m_W)^2$, integrating the I-MMSE identity~\eqref{eq:imms-identity} from $0$ to $t$ and invoking~\eqref{eq:s4-post-var} yields
\begin{equation}\label{eq:s4-Dt-bound}
\limsup_{\ell \to \infty} \frac{D_t}{tN} \le \kappa A_R(t, \epsilon).
\end{equation}

\emph{Step 5: Gaussian concentration and limit order.}
Differentiating $\Phi(o) = \log \E_{p_*} \exp(\sqrt{t}\,o\cdot\mathbf{b})$ gives $\|\nabla_o \Phi(o)\| \le \sqrt{t}\max\|\mathbf{b}\| \le \sqrt{8\kappa S^2 t N} =: L_\Phi$, so $\Phi$ is $L_\Phi$-Lipschitz on $\R^{|E|}$. By standard Gaussian concentration for Lipschitz functions (Herbst's argument), $\log \E_{\gamma_0} e^{y(\Phi - \E_{\gamma_0}\Phi)} \le y^2 L_\Phi^2/2$ for every $y > 0$. Applying the Donsker--Varadhan inequality $D_t = D(Q_t \| \gamma_0) \ge y(\E_{Q_t}\Phi - \E_{\gamma_0}\Phi) - y^2 L_\Phi^2/2$ and optimizing over $y > 0$ gives
\begin{equation}\label{eq:s4-conc-shift}
\E_{\gamma_0}\Phi \ge \E_{Q_t}\Phi - L_\Phi \sqrt{2 D_t}.
\end{equation}
By Bayes' formula at $u = t$, we have $\pi_o(\mathbf{w}) = \rho_t(o)^{-1} p_*(\mathbf{w}) e^{\sqrt{t}\,o\cdot\mathbf{b} - \frac{t}{2}\|\mathbf{b}\|^2}$, so multiplying by $e^{t\|\mathbf{b}\|^2/2}$ and summing over $\mathbf{w}$ yields
\begin{equation}\label{eq:s4-bayes-Phi}
\Phi(o) = \log \rho_t(o) + \log \E_{\pi_o} e^{t\|\mathbf{b}\|^2/2},
\qquad
\E_{Q_t}\Phi \ge D_t + \frac{t}{2}\E_{p_*}\|\mathbf{b}\|^2,
\end{equation}
where the inequality uses Jensen's inequality and $\E_{Q_t}\E_{\pi_o}\|\mathbf{b}\|^2 = \E_{p_*}\|\mathbf{b}\|^2$. On the event $E$, identity~\eqref{eq:s4-recenter-Dw} with $w = m_W$ implies
\[
\frac{\|\mathbf{b}\|^2}{2N}
= \frac{D_W}{N} - 2\kappa m_W \bar{W}_\Lambda + \kappa m_W^2
\ge d_\omega - \kappa m_W^2 - (1 + 2\kappa S)\epsilon.
\]
Noting that $l + d_\omega = H \cdot m + \omega(V + D_W)_{\mathrm{dens}} = H \cdot m + j$ and that $L_\Phi \sqrt{2 D_t}/(tN) = 4S\sqrt{\kappa D_t/(tN)}$, we combine~\eqref{eq:s4-pE-asympt},~\eqref{eq:s4-P-lower-Phi}, and~\eqref{eq:s4-Dt-bound}--\eqref{eq:s4-bayes-Phi} (dropping $D_t \ge 0$ in~\eqref{eq:s4-bayes-Phi}) to obtain
\begin{equation}\label{eq:s4-P-liminf-final}
\liminf_{\ell \to \infty} P_{\ell,t}(H)
\ge H \cdot m + j - \kappa m_W^2 - (1 + 2\kappa S)\epsilon - 4\kappa S \sqrt{A_R(t, \epsilon)}.
\end{equation}
We now take limits in the exact order: first $\ell \to \infty$ (already carried out along the pre-selected volume subsequence at each $t_k$), next $t = t_k \downarrow 0$ (sending $A_R(t,\epsilon) \to \delta_R + \epsilon$), next $R \to \infty$ (sending $\delta_R \to 0$), and finally $\epsilon \downarrow 0$. Because the subsequences defining $P$ were fixed before selecting $\omega, R, \epsilon$, this proves the lower bound in~\eqref{eq:s4-P-bounds} simultaneously for every $\omega \in \Eq_e$.
\end{proof}

\subsection{First analytic continuation and uniaxiality of the bond tensor}\label{subsec:s4-uniaxial}

\begin{proposition}[First analytic continuation and uniaxiality of the bond tensor]\label{prop:uniaxial}
For every $\omega \in \Eq_e$, write $m(\omega) = r n$ with $r = |m(\omega)|$ and $n \in \mathbb{S}^2$ (choosing $n$ arbitrarily if $r = 0$). Then the symmetric bond tensor $B = B(\omega)$ is uniaxial along $n$:
\begin{equation}\label{eq:s4-uniaxial}
B = \frac{\operatorname{tr} B}{3}\,I + q\left(n n^{\mathsf T} - \frac{I}{3}\right),
\qquad
0 \le q \le \kappa r^2 \le Q := \kappa S^2.
\end{equation}
In particular, $q = 0$ whenever $r = 0$.
\end{proposition}

\begin{proof}
\emph{Proof strategy.}
On the ray $s > \kappa S$, Proposition~\ref{prop:ward-gronwall} collapses the upper bound for $P_1(s e_X)$ to $a s$, matching the lower bound from a rotated maximizer of $m_X$. Analytic continuation across $\{\Re s > 0\}$ extends $P_1(s e_X) = a s$ down to $s \downarrow 0$, forcing a quadratic $SO(3)$-covariant inequality on the diagonal differences of $B(\omega)$ that uniquely pins $B(\omega)$ to the uniaxial form~\eqref{eq:s4-uniaxial}.

For real $s > \kappa S$, taking $w = 0$ in the upper bound~\eqref{eq:s4-P-bounds} for $P_1(s e_X)$ and applying Proposition~\ref{prop:ward-gronwall} yields $P_1(s e_X) \le \max_{\Eq}\{s m_X + b_W - b_Y\} = a s$. Conversely, by~\eqref{eq:s4-var-select} choose an ergodic maximizer $\omega \in \Eq_e$ of $m_X$, which satisfies $m(\omega) = a e_X$. Applying a proper $SO(3)$ rotation about the $X$-axis by $\pi/2$ if necessary interchanges $b_Y$ and $b_W$ while keeping $m = a e_X$, so we may arrange $b_W \ge b_Y$ and $m_W = 0$. The lower bound in~\eqref{eq:s4-P-bounds} then gives $P_1(s e_X) \ge a s + (b_W - b_Y) \ge a s$. Hence $P_1(s e_X) = a s$ for all real $s > \kappa S$. Since $s \mapsto P_1(s e_X)$ is holomorphic on the connected open half-plane $\{\Re s > 0\}$ by Proposition~\ref{prop:gaussian-slice}, the identity theorem implies
\begin{equation}\label{eq:s4-P1-ident}
P_1(s e_X) = a s \qquad (\Re s > 0).
\end{equation}

Now fix any $\omega \in \Eq_e$ and any ordered pair $(u, v)$ of orthonormal vectors in $\R^3$. Since $SO(3)$ acts transitively on ordered orthonormal pairs, there is a proper rotation carrying $(u, v)$ to $(e_W, e_Y)$, yielding a rotated state $\widetilde{\omega} \in \Eq_e$ with $\widetilde{b}_W = u^{\mathsf T} B u$, $\widetilde{b}_Y = v^{\mathsf T} B v$, and $\widetilde{m}_W = u \cdot m$. Applying the lower bound in~\eqref{eq:s4-P-bounds} to $\widetilde{\omega}$ at $H = s e_X$ ($s > 0$) and letting $s \downarrow 0$ in~\eqref{eq:s4-P1-ident} yields
\begin{equation}\label{eq:s4-B-diff-ineq}
u^{\mathsf T} B u - v^{\mathsf T} B v \le \kappa (u \cdot m)^2.
\end{equation}
If $m = 0$, applying~\eqref{eq:s4-B-diff-ineq} in both orders to any two orthonormal eigenvectors of $B$ forces all three eigenvalues to be equal, giving~\eqref{eq:s4-uniaxial} with $q = 0$. If $m = r n \ne 0$, the same argument applied to an orthonormal eigenbasis of the compression of $B$ to $n^\perp$ shows that this compression is a scalar multiple $\lambda_\perp I_{n^\perp}$. For any unit vector $w \in n^\perp$, pick a unit vector $u \perp \{w, n\}$ and set $v(\theta) = w \cos\theta + n \sin\theta$; since $u \cdot m = 0$ and $u \perp v(\theta)$,~\eqref{eq:s4-B-diff-ineq} shows that $\theta \mapsto v(\theta)^{\mathsf T} B v(\theta)$ attains a global minimum at $\theta = 0$, where its derivative $2 w^{\mathsf T} B n$ must vanish. Thus $n$ is an eigenvector of $B$. Finally, applying~\eqref{eq:s4-B-diff-ineq} to the ordered pairs $(u, n)$ and $(n, u)$ for a unit $u \in n^\perp$ gives $0 \le n^{\mathsf T} B n - \lambda_\perp \le \kappa r^2$. Setting $q = n^{\mathsf T} B n - \lambda_\perp$ yields~\eqref{eq:s4-uniaxial}.
\end{proof}

\subsection{Supporting lines and all-spin strict positivity}\label{subsec:s4-strict-pos}

To prove the coexistence exclusion~\eqref{eq:s4-coexistence}, we assume for contradiction throughout Sections~\ref{subsec:s4-strict-pos} and~\ref{subsec:s4-rotated} that there exists a state $\omega_0 \in \Eq_e$ with $m(\omega_0) = 0$ and that $a = a(\beta) > 0$. By Proposition~\ref{prop:uniaxial}, every $\omega \in \Eq_e$ with parameters $(r, q)$ and unit direction $n$ has second-perturbation density $j_2(\omega) = b_W - \frac13 \operatorname{tr} B = q(n_W^2 - \frac13)$, where $n_W = e_W \cdot n$. In particular, $\omega_0$ has $r = q = 0$, so the lower bound in~\eqref{eq:s4-P-bounds} for $P_2$ yields
\begin{equation}\label{eq:s4-P2-nonneg}
P_2(H) \ge 0 \quad (s > 0,\ v \in \R),
\qquad
f(s) := \sup_{\omega \in \Eq_e} \left(s r(\omega) - \frac{q(\omega)}{3}\right).
\end{equation}

\begin{lemma}[Supporting lines]\label{lem:support-lines}
For every $s > 4Q/a$,
\begin{equation}\label{eq:s4-P2-f}
P_2(s e_X) = f(s) = \max_{\omega \in \Eq} \left\{ s m_X + b_W - \frac{\operatorname{tr} B}{3} \right\}.
\end{equation}
Moreover, every ergodic maximizer on the right-hand side of~\eqref{eq:s4-P2-f} has $n = e_X$ and the same unique parameters
\begin{equation}\label{eq:s4-r-q-formula}
r = r(s) = f'(s), \qquad
q = q(s) = 3\bigl(s r(s) - f(s)\bigr), \qquad
a - \frac{Q}{3s} \le r(s) \le a, \qquad
r(s) \uparrow a \quad (s \to \infty).
\end{equation}
\end{lemma}

\begin{proof}
Rotating any competitor $\omega \in \Eq_e$ so that $n = e_X$ (hence $m_X = r$, $m_W = 0$, $n_W = 0$) in the lower bound of~\eqref{eq:s4-P-bounds}, and setting $w = 0$ in the upper bound, sandwiches $P_2(s e_X)$ between $f(s)$ and the maximum in~\eqref{eq:s4-P2-f}. By~\eqref{eq:s4-var-select}, that maximum is attained on $\Eq_e$. Testing an ergodic state with $r = a$ gives $f(s) \ge s a - Q/3$. For any $\omega \in \Eq_e$ with $r < a/2$, the objective in~\eqref{eq:s4-P2-f} is at most $s a/2 + 2Q/3 < s a - Q/3 \le f(s)$ since $s > 4Q/a$. For $r \ge a/2$, using $n_X \le \sqrt{1 - n_W^2} \le 1 - n_W^2/2$ yields
\[
s r n_X + q\left(n_W^2 - \frac13\right)
\le s r - \frac{q}{3} + \left(q - \frac{sr}{2}\right) n_W^2
\le f(s),
\]
because $q - sr/2 \le Q - sa/4 < 0$; equality forces $n_W = 0$ and then $n_X = 1$, i.e., $n = e_X$. This proves~\eqref{eq:s4-P2-f}.

As a supremum of affine functions, $f$ is convex; on $(4Q/a, \infty)$ it agrees with the holomorphic function $s \mapsto P_2(s e_X)$ and is therefore real analytic. Any ergodic maximizer at $s$ satisfies $f(s + \delta) \ge f(s) + \delta r$ for small $\delta$ of both signs, forcing $r = f'(s)$ and hence $q = 3(sr - f(s))$. Finally, $s r(s) \ge f(s) \ge sa - Q/3$ gives $a - Q/(3s) \le r(s) \le a$, and convexity makes $r(s) = f'(s)$ nondecreasing, so $r(s) \uparrow a$ as $s \to \infty$.
\end{proof}

\begin{proposition}[All-spin strict positivity]\label{prop:strict-pos}
Under the standing assumption that $\Eq_e$ contains a zero-magnetization state and $a > 0$, one has for every $s > 4Q/a$:
\begin{equation}\label{eq:s4-strict-pos}
q(s) > 0, \qquad 0 < r(s) < a.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Proof strategy.}
Assuming $q(s) = 0$ in a limiting state $\omega_*$ selected along the maximizing direction of~\eqref{eq:s4-P2-f}, entrywise nonnegativity of $e^{v K^*}$ ($v \ge 0$) and $L_i^\pm$ in the local $S^3$-basis forces $\omega_*(L_i^+ L_j^+) = 0$ on every positive edge $\{i,j\}$. To propagate this vanishing to arbitrary distant pairs $\{k,l\}$, we isolate a finite connected subgraph $F$ containing $\{i,j,k,l\}$, prove irreducibility of the internal field-free bond exponent $K_F$ within every fixed-occupation sector via a $2S$-slot graph, and verify that reserving one vacancy at each of $i$ and $j$ permits charge-$2$ reachability across all occupations $p \le 2S|F| - 2$ (including the critical boundary $p = 2S|F| - 2$) for every spin $S \ge \frac12$. Removing the short evolutions via Schatten--H\"older then forces $\omega_*(X_k X_l - Y_k Y_l) = 0$ for all $k \ne l$, contradicting the axis-$3$ rotational Ward bound $\omega_*(\bar{Y}_{B_R}^2) \le C R^{2-d}$ against $\omega_*(\bar{X}_{B_R}^2) \ge r^2 > 0$.

Fix $s > 4Q/a$ and abbreviate $r = r(s)$, $q = q(s)$; note that $r \ge a - Q/(3s) > a/2 > 0$. Consider the static periodic Gibbs exponent aligned with the maximizing direction of~\eqref{eq:s4-P2-f}:
\begin{equation}\label{eq:s4-K-star}
K^* = \left(\beta - \frac{t}{3}\right) T + t T_W + s t M_X,
\qquad 0 < t < \min\!\left(1, \frac{\beta}{2}\right).
\end{equation}
Choose subsequential local limits of $\langle \cdot \rangle_{K^*}$, first as $\ell \to \infty$ at fixed $t$ and then as $t \downarrow 0$, obtaining a state $\omega_* \in \Eq$. By~\eqref{eq:s4-var-select}, $\omega_*$ lies in the maximizing face of~\eqref{eq:s4-P2-f}. By Choquet ergodic decomposition, almost every ergodic component of $\omega_*$ attains the maximum in~\eqref{eq:s4-P2-f} and therefore has $m_X = r$ and $b_X - b_Y = q$ by Lemma~\ref{lem:support-lines} and Proposition~\ref{prop:uniaxial} (since $n = e_X$ in~\eqref{eq:s4-uniaxial} gives $b_X - b_Y = q$). Since these are continuous affine functionals on $\Eq$, we have $m_X(\omega_*) = r$ and $b_X(\omega_*) - b_Y(\omega_*) = q$. Moreover, in the local right-handed frame $\mathbf{S}_i$, $K^* = \sum_{\{i,j\}} J_{ij}[J_\perp(S_i^1 S_j^1 + S_i^2 S_j^2) - J_3 S_i^3 S_j^3] + h\sum_i S_i^1$ (with $J_\perp = \beta - t/3$, $J_3 = \beta + 2t/3$, $h = st$), which is invariant under all site permutations generated by bond-plane reflections (as each reflection flips both $\eta_i$ and $\eta_j$ simultaneously). Transitivity of the reflection group (Proposition~\ref{prop:rp-geom}) implies that $\langle X_i \rangle_{K^*}$ is independent of $i \in \Lambda_\ell$, whence $\omega_*(X_i) = r$ at every site $i \in \Z^d$.

\emph{Axis-$3$ rotational Ward bound.}
Put $h = st$ and $g(y) = N^{-1}\log Z_{K^* + y M_Y}$. A uniform physical rotation about axis~$3$ leaves all bond terms of $K^*$ fixed and transforms $h M_X + y M_Y$ into $\sqrt{h^2 + y^2}\,M_X$. Hence $g(y)$ is a function of $\sqrt{h^2 + y^2}$, giving $g'(0) = 0$ (so $\langle M_Y \rangle_{K^*} = 0$) and
\[
\chi_Y = g''(0) = \frac{\langle M_X \rangle_{K^*}}{N h} \le \frac{S}{st}.
\]
Applying~\eqref{eq:s4-corr-summary} to $K^*$ gives $\langle \bar{Y}_{B_R}^2 \rangle_{K^*} \le (S/(st) + C)/N + C R^{2-d}$. Taking $\ell \to \infty$ first and then $t \downarrow 0$ at fixed $R$ kills the $1/N$ term, while nonnegative variance gives $\omega_*(\bar{X}_{B_R}^2) \ge \omega_*(\bar{X}_{B_R})^2 = r^2$:
\begin{equation}\label{eq:s4-transverse-fluct}
\omega_*(\bar{Y}_{B_R}^2) \le C R^{2-d}, \qquad
\omega_*(\bar{X}_{B_R}^2) \ge r^2.
\end{equation}

\emph{Entrywise positivity in the local $S^3$-basis.}
With $L_i^\pm = X_i \pm i Y_i$ entrywise nonnegative in the local $S^3$-diagonal basis,
\begin{equation}\label{eq:s4-Kstar-ladder}
K^* = \sum_{\{i,j\}} J_{ij}
\left[\frac{J_\perp}{2}(L_i^+ L_j^- + L_i^- L_j^+) - J_3 S_i^3 S_j^3\right]
+ \frac{h}{2}\sum_{i\in\Lambda}(L_i^+ + L_i^-),
\end{equation}
where bipartiteness yields the minus sign in $-J_3 S_i^3 S_j^3 = J_3 W_i W_j$. Thus $K^*$ is real symmetric with nonnegative off-diagonal entries, so $e^{v K^*}$ is real symmetric and entrywise nonnegative for all $v \ge 0$. For every $i \ne j$, $X_i$ is real symmetric and $Y_j$ is purely imaginary antisymmetric, so $X_i Y_j + Y_i X_j$ is antisymmetric under transpose; its expectation against the symmetric matrix $e^{K^*}$ vanishes. Consequently,
\begin{equation}\label{eq:s4-LpLp-pos}
\langle L_i^+ L_j^+ \rangle_{K^*} = \langle X_i X_j - Y_i Y_j \rangle_{K^*} \ge 0 \qquad (i \ne j).
\end{equation}
Suppose now for contradiction that $q = 0$. In the limit state $\omega_*$, the weighted cell average of the nonnegative quantities $\omega_*(X_i X_j - Y_i Y_j)$ equals $b_X(\omega_*) - b_Y(\omega_*) = q = 0$, so $\omega_*(L_i^+ L_j^+) = 0$ on every positive edge $\{i,j\}$. Fix one positive edge $\{i,j\}$, set $P = L_i^+ L_j^+$, and let $k \ne l$ be any two distinct sites in $\Z^d$, putting $Q' = L_k^+ L_l^+$. We show that $\omega_*(Q') = 0$.

\emph{Comparison on a finite connected set and fixed-occupation irreducibility.}
By connectivity of the positive-edge graph, choose a finite connected set $F \subset \Z^d$ of positive edges containing $\{i,j,k,l\}$, and take $\ell$ sufficiently large that $F$ and its interaction neighborhood embed in $\Lambda_\ell$ without periodic identifications. Put $A_* = K^*$, let $B_* = K_{\mathrm{out}}$ consist of all terms of $K^*$ supported wholly outside $F$, and let $K_F$ consist solely of the field-free bonds of $K^*$ internal to $F$. The remainder $A_* - (B_* + K_F)$ consists of the field on $F$ and the bonds crossing between $F$ and $\Lambda \setminus F$; its off-diagonal entries are nonnegative, and its diagonal entries are bounded below by $-C_F$, where
\[
C_F := 2\beta S^2 \sum_{i' \in F,\, j' \notin F} J_{i' j'}
\]
suffices because $J_3 = \beta + 2t/3 < 2\beta$. Writing $\ge_{\mathrm{ent}}$ for entrywise matrix inequality, pick a scalar $b_\Lambda \ge 0$ so that $A_* + (C_F + b_\Lambda)I \ge_{\mathrm{ent}} B_* + K_F + b_\Lambda I \ge_{\mathrm{ent}} 0$. Taking powers, summing the exponential series, cancelling $e^{b_\Lambda \delta}$, and using $[B_*, K_F] = 0$ yields, for every $0 < \delta < \frac12$,
\begin{equation}\label{eq:s4-ent-split}
e^{\delta A_*} \ge_{\mathrm{ent}} e^{-C_F \delta} e^{\delta B_*} e^{\delta K_F}.
\end{equation}

Label the $S^3$-eigenbasis on $F$ by site occupation numbers $a_x = S_x^3 + S \in \{0, 1, \dots, 2S\}$ ($x \in F$). The operator $K_F$ conserves the total occupation $p = \sum_{x \in F} a_x \in \{0, 1, \dots, 2S|F|\}$. Across any positive edge $\{x,y\} \subset F$, the transition transferring one unit of occupation from $y$ to $x$ has matrix element
\begin{equation}\label{eq:s4-hop-amp}
\frac{J_{xy} J_\perp}{2}\sqrt{(2S - a_x)(a_x + 1)\,a_y(2S - a_y + 1)},
\end{equation}
which is strictly positive if and only if $a_x < 2S$ and $a_y > 0$. To prove irreducibility of $K_F$ within every fixed-$p$ sector, construct the slot graph obtained by replacing each vertex $x \in F$ with $2S$ slots and joining every slot of $x$ to every slot of $y$ whenever $\{x,y\}$ is a positive edge in $F$. Because $F$ is connected and contains at least one positive edge, this slot graph is connected. In any connected graph, transpositions along edges generate the entire symmetric group (conjugating an edge swap along a path and back realizes any distant transposition). Hence any two subsets of $p$ occupied slots can be joined by a finite sequence of edge transpositions. Projecting this sequence to vertex occupation vectors $(a_x)_{x \in F}$ and omitting steps that leave $(a_x)$ unchanged produces a finite sequence of transitions with strictly positive matrix elements by~\eqref{eq:s4-hop-amp}. Thus all configurations in each fixed-$p$ sector communicate (including the trivial one-dimensional sectors $p = 0$ and $p = 2S|F|$). Shifting $K_F$ by a scalar to make it entrywise nonnegative and expanding the exponential shows that $E_F := e^{\delta K_F}$ is strictly positive entrywise within every fixed-$p$ sector for every $\delta > 0$.

\emph{All-spin charge-$2$ reachability.}
Let $(b, a)$ be any matrix entry with $Q'_{ba} = (L_k^+ L_l^+)_{ba} > 0$. Since $k \ne l$, the input configuration $a$ has total occupation $p$ and the output configuration $b$ has total occupation $p + 2$, forcing $p \le 2S|F| - 2$. Reserving one vacancy at $i$ and one vacancy at $j$ (recall $i \ne j$ in $F$) leaves total slot capacity
\[
(2S - 1) + (2S - 1) + 2S(|F| - 2) = 2S|F| - 2 \ge p.
\]
Hence there exists an occupation configuration $\xi$ of total occupation $p$ on $F$ with $\xi_i \le 2S - 1$ and $\xi_j \le 2S - 1$. Notice that this holds for every spin $S \ge \frac12$, including the boundary occupation $p = 2S|F| - 2$ (in particular $S = \frac12$ at $p = |F| - 2$, where precisely $i$ and $j$ are empty), and allows $\{i,j\}$ and $\{k,l\}$ to overlap arbitrarily. Setting $\zeta = \xi + \one_i + \one_j$ gives a valid configuration in the $(p+2)$-sector with $P_{\zeta\xi} = (L_i^+ L_j^+)_{\zeta\xi} > 0$, so sector-wise strict positivity of $E_F$ yields
\[
(E_F P E_F)_{ba} \ge (E_F)_{b\zeta}\, P_{\zeta\xi}\, (E_F)_{\xi a} > 0.
\]
For fixed $\delta \in (0, \frac12)$ and fixed $F$, $E_F$ varies continuously with $t \in [0, \min(1, \beta/2)]$ while $J_\perp \ge \beta/2 > 0$, so the minimum of $(E_F P E_F)_{ba}/Q'_{ba}$ over all positive entries of $Q'$ and all $t \in [0, \min(1,\beta/2)]$ is a strictly positive constant $c_{\delta,F} > 0$. Thus
\begin{equation}\label{eq:s4-sector-dom}
e^{\delta K_F} P e^{\delta K_F} \ge_{\mathrm{ent}} c_{\delta,F}\, Q', \qquad c_{\delta,F} > 0.
\end{equation}
Inserting~\eqref{eq:s4-ent-split} on both sides of $P$ inside $\Tr(e^{(1-2\delta)A_*} e^{\delta A_*} P e^{\delta A_*})$, using entrywise nonnegativity of all factors together with $[B_*, P] = [B_*, Q'] = [B_*, K_F] = 0$, and applying~\eqref{eq:s4-sector-dom} gives
\begin{equation}\label{eq:s4-R-delta}
\langle P \rangle_{A_*} \ge e^{-2 C_F \delta} c_{\delta,F} R_\delta \ge 0,
\qquad
R_\delta := \frac{\Tr\bigl(e^{(1-2\delta)A_*} e^{\delta B_*} Q' e^{\delta B_*}\bigr)}{Z_{A_*}}.
\end{equation}
Since $\langle P \rangle_{A_*} \to \omega_*(P) = 0$ along the chosen limits, we get $R_\delta \to 0$ for each fixed $\delta \in (0, \frac12)$.

\emph{Removing the short evolutions.}
The norm $D_* := \|A_* - B_*\|$ is bounded by a constant depending only on $F, s, \beta, J, S$ (independent of $\ell$ and $t$), since $A_* - B_*$ contains only terms meeting $F$. Set $U = e^{\delta A_*}$ and $V = e^{\delta B_*}$. By Duhamel's formula,
\[
U Q' U - V Q' V = (U - V) Q' U + V Q' (U - V),
\qquad
U - V = \int_0^\delta e^{(\delta - v)A_*} (A_* - B_*) e^{v B_*}\,dv.
\]
Tracing against $e^{(1-2\delta)A_*}$, the exponential lengths in each term sum to $1$, with total $B_*$-lengths $v$ and $\delta + v$, respectively. By the matrix Schatten--H\"older inequality (using exponent $1/w$ on each exponential factor of length $w > 0$, so $\|e^{w A_*}\|_{1/w} = Z_{A_*}^w$ and $\|e^{w B_*}\|_{1/w} = Z_{B_*}^w$, and operator norm on $Q'$ and $A_* - B_*$) together with $|\log Z_{B_*} - \log Z_{A_*}| \le D_*$, we obtain
\begin{equation}\label{eq:s4-evol-remove}
\bigl|\langle Q' \rangle_{A_*} - R_\delta\bigr|
\le \|Q'\| D_* \int_0^\delta \bigl(e^{v D_*} + e^{(\delta + v)D_*}\bigr)\,dv
= \|Q'\|\bigl(e^{2\delta D_*} - 1\bigr)
\le 2\delta \|Q'\| D_* e^{2\delta D_*}.
\end{equation}
Taking the state limits ($\ell \to \infty$, then $t \downarrow 0$) first at fixed $\delta > 0$ using $R_\delta \to 0$, and only then sending $\delta \downarrow 0$ in~\eqref{eq:s4-evol-remove} (requiring no lower bound on $c_{\delta,F}$ as $\delta \downarrow 0$), yields $\omega_*(Q') = 0$ for every distinct pair $k \ne l$.

By~\eqref{eq:s4-LpLp-pos}, all off-diagonal terms $k \ne l$ in $\omega_*(\bar{X}_{B_R}^2 - \bar{Y}_{B_R}^2)$ now vanish identically, while the $R^d$ diagonal terms are bounded in modulus by $2S^2 R^{-d}$. By~\eqref{eq:s4-transverse-fluct},
\[
r^2 \le \omega_*(\bar{X}_{B_R}^2) \le \omega_*(\bar{Y}_{B_R}^2) + 2S^2 R^{-d} \le C R^{2-d} + 2S^2 R^{-d} \xrightarrow[R \to \infty]{} 0,
\]
contradicting $r > a/2 > 0$. This proves $q(s) > 0$ for every $s > 4Q/a$.

Finally, suppose $r(s_1) = a$ for some $s_1 > 4Q/a$. Since every supporting slope $f'(s) = r(s)$ is nondecreasing and at most $a$, we obtain $f'(s) = a$ and hence $f(s) = a s - q(s_1)/3$ for all $s \ge s_1$. By~\eqref{eq:s4-P2-f} and the identity theorem on $\{\Re s > 0\}$, this forces $P_2(s e_X) = a s - q(s_1)/3$ for all $s > 0$. Taking $s \downarrow 0$ yields $-q(s_1)/3 < 0$, contradicting~\eqref{eq:s4-P2-nonneg}. Hence $0 < r(s) < a$ for every $s > 4Q/a$.
\end{proof}

\subsection{Rotated-field continuation and endpoint contradiction}\label{subsec:s4-rotated}

\begin{lemma}[Local identity along a rotated field]\label{lem:rotated-local}
Fix $s > 40 Q/a$ and put $r = r(s)$, $q = q(s)$. For real $|u| < 1$ define
\begin{equation}\label{eq:s4-rotated-H}
\begin{gathered}
n(u) = u e_W + \sqrt{1 - u^2}\,e_X, \qquad
\alpha = 1 - 3u^2, \qquad
K_s(u) = s - \left(3s - \frac{2q}{r}\right)u^2 = \alpha s + \frac{2q}{r} u^2,\\
H(u) = K_s(u) n(u) + 2u\left(\kappa r - \frac{q}{r}\right) e_W.
\end{gathered}
\end{equation}
Then for all sufficiently small $|u|$ (depending on $s$),
\begin{equation}\label{eq:s4-rotated-id}
P_2(H(u)) = \alpha f(s) + \kappa r^2 u^2.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Proof strategy.}
The curve $H(u)$ is engineered so that rotating an ergodic maximizer at $s$ to direction $n(u)$ yields the candidate lower bound $\alpha f(s) + \kappa r^2 u^2$, while evaluating the upper bound~\eqref{eq:s4-P-bounds} at $w = r u$ cancels all terms proportional to $\kappa$ identically. The remaining excess $\Delta$ of any competing ergodic state is controlled by combining a local Taylor curvature lower bound on the supporting-line deficit $D_s = f(s) - s r' + q'/3$ with the angular stiffness $-\frac12 r' K_s(u) d_0^2$ for $r' \ge a/2$ and the large deficit $D_s \ge sa/2 - Q/3$ for $r' < a/2$.

First quantify the loss of any competing supporting line. For any $\omega' \in \Eq_e$ with parameters $(r', q')$, put $D_s = f(s) - s r' + q'/3$. Clearly $0 \le D_s \le f(s) + Q/3 \le s a + Q/3$. Choose $\eta > 0$ with $[s - \eta, s + \eta] \subset (4Q/a, \infty)$; since $f$ is real analytic on $(4Q/a, \infty)$, let $M > 0$ exceed both $\sup_{[s-\eta, s+\eta]} f''$ and $a/\eta$. Setting $\delta = (r' - r)/M$ gives $|\delta| \le a/M < \eta$, so Taylor's theorem yields
\[
(s + \delta) r' - \frac{q'}{3} \le f(s + \delta) \le f(s) + r \delta + \frac{M}{2}\delta^2,
\]
whence $D_s \ge (r' - r)\delta - \frac{M}{2}\delta^2 = (r' - r)^2 / (2M)$ and $|r' - r| \le \sqrt{2M D_s}$. Since $3 f(s) = 3sr - q$, we have the algebraic identity $q' - (r'/r)q = 3 D_s + (3s - q/r)(r' - r)$, which implies
\begin{equation}\label{eq:s4-taylor-loss}
\left|q' - \frac{r'}{r} q\right| \le C_s \sqrt{D_s},
\qquad
C_s := 3\sqrt{s a + Q/3} + \left|3s - \frac{q}{r}\right|\sqrt{2M}.
\end{equation}

Restrict to $|u|$ with $\alpha = 1 - 3u^2 \ge \frac12$ (so $u^2 \le \frac16 < 1$ and $K_s(u) = \alpha s + \frac{2q}{r} u^2 \ge s/2 > 0$). Then $H_X(u) = K_s(u)\sqrt{1 - u^2} > 0$, so $H(u)$ lies in the real slice of $\mathcal{D}$. Rotating an ergodic maximizer at $s$ to $n = n(u)$ (so $m_W = r u$ and $n_W = u$) and using $H(u) \cdot n(u) = K_s(u) + 2u^2(\kappa r - q/r) = \alpha s + 2\kappa r u^2$, the lower bound in~\eqref{eq:s4-P-bounds} gives
\[
P_2(H(u))
\ge r H(u) \cdot n(u) + q\left(u^2 - \frac13\right) - \kappa r^2 u^2
= \alpha\left(sr - \frac{q}{3}\right) + \kappa r^2 u^2
= \alpha f(s) + \kappa r^2 u^2.
\]

For the matching upper bound, choose $w = r u$ in~\eqref{eq:s4-P-bounds}. At fixed $w$, the maximization is continuous and affine in $\omega \in \Eq$, so it suffices to test an arbitrary ergodic competitor $\omega' \in \Eq_e$ with parameters $(r', q')$ and direction $n'$. Put $d_0 = |n' - n(u)|$ and $v_0 = e_W \cdot (n' - n(u))$, so that $n(u) \cdot n' = 1 - d_0^2/2$ and $e_W \cdot n' = u + v_0$. Subtracting the candidate value $\alpha f(s) + \kappa r^2 u^2$ from the upper-bound expression for $\omega'$ cancels both the $\kappa r u r'(u + v_0)$ terms and the $\kappa r^2 u^2$ constant, leaving
\begin{align}
\Delta
&= r' K_s(u)\left(1 - \frac{d_0^2}{2}\right) - 2u\,\frac{r' q}{r}(u + v_0)
   + q'\left((u + v_0)^2 - \frac13\right) - \alpha f(s) \nonumber\\
&= -\alpha D_s - \frac12 r' K_s(u) d_0^2 + q' v_0^2 + 2u\left(q' - \frac{r'}{r} q\right) v_0,
\label{eq:s4-Delta-exact}
\end{align}
where the second line uses $r' K_s(u) - 2u^2(r'q/r) + q'(u^2 - \frac13) - \alpha f(s) = \alpha(s r' - q'/3 - f(s)) = -\alpha D_s$.

If $r' \ge a/2$, then $|v_0| \le d_0$, $q' \le Q$, and~\eqref{eq:s4-taylor-loss} with Young's inequality $2|u| C_s \sqrt{D_s}\, d_0 \le D_s/4 + 4 u^2 C_s^2 d_0^2$ yields
\[
\Delta \le -\frac{D_s}{4} - \left(\frac{s a}{8} - Q - 4 u^2 C_s^2\right) d_0^2 \le 0
\]
for all sufficiently small $|u|$ (since $s > 40Q/a$ makes $sa/8 - Q > 4Q > 0$). If instead $r' < a/2$ (including $r' = 0$), then $D_s \ge f(s) - s a/2 \ge s a/2 - Q/3$, while $0 \le r' < a/2 < r$ implies both $q'$ and $(r'/r)q$ lie in $[0, Q]$, so $|q' - (r'/r)q| \le Q$. Using $|v_0| \le 2$ and $|u| \le 1$, we obtain
\[
\Delta \le -\frac{s a}{4} + \frac{Q}{6} + 4Q + 4|u| Q < 0
\]
because $s a/4 > 10 Q > \frac{49}{6} Q$. Hence $\Delta \le 0$ for all $\omega' \in \Eq_e$, proving~\eqref{eq:s4-rotated-id}.
\end{proof}

\begin{proposition}[Second continuation and endpoint contradiction]\label{prop:endpoint-contra}
The coexistence exclusion~\eqref{eq:s4-coexistence} holds for every $\beta \in (0,\infty)$.
\end{proposition}

\begin{proof}
\emph{Proof strategy.}
Because the rotated field $H(u)$ maintains strictly positive $X$-component throughout the open interval $(-u_*(s), u_*(s))$, the composite function $u \mapsto P_2(H(u))$ is real analytic there and the local identity~\eqref{eq:s4-rotated-id} extends all the way up to the endpoint $u \uparrow u_*(s)$ (where $\alpha < 0$), without ever assuming a boundary value at $H_X = 0$. Testing the interior lower bound~\eqref{eq:s4-P-bounds} against a suitably rotated maximizer from a fixed reference field $s_0$ and letting first $u \uparrow u_*(s)$ and then $s \to \infty$ cancels all linear and quadratic terms in $x(s) = r(s) u_*(s)$ and leaves an impossible inequality.

Continue to assume that $\Eq_e$ contains a zero-magnetization state and that $a > 0$. For every $s > 40Q/a$ (with $r = r(s)$, $q = q(s)$), define
\begin{equation}\label{eq:rotated-domain}
u_* = u_*(s) := \sqrt{\frac{s}{3s - 2q/r}}, \qquad
x = x(s) := r u_*, \qquad
h_* = h_*(s) := 2 u_*\left(\kappa r - \frac{q}{r}\right).
\end{equation}
By Lemma~\ref{lem:support-lines} and Proposition~\ref{prop:strict-pos}, $0 < 2q/r \le 4Q/a < s$, so $\frac{1}{\sqrt{3}} < u_* < \frac{1}{\sqrt{2}}$. On the entire open interval $(-u_*, u_*)$, we have $K_s(u) = (3s - 2q/r)(u_*^2 - u^2) > 0$ and $\sqrt{1 - u^2} > 0$, whence
\[
H_X(u) = K_s(u)\sqrt{1 - u^2} > 0 \qquad \bigl(u \in (-u_*, u_*)\bigr),
\]
while $H_W(u)$ is real. At every point $u \in (-u_*, u_*)$, the square root admits a local holomorphic branch and $H(z)$ maps a complex neighborhood of $u$ into the domain $\mathcal{D}$ of~\eqref{eq:s4-D-domain}. Consequently $u \mapsto P_2(H(u))$ is real analytic on $(-u_*, u_*)$, and by the identity theorem~\eqref{eq:s4-rotated-id} holds throughout $(-u_*, u_*)$ (including where $\alpha = 1 - 3u^2 < 0$).

As $u \uparrow u_*$, $K_s(u) \to 0$ and $H(u) \to h_* e_W$. Because the right-hand side of~\eqref{eq:s4-rotated-id} equals $r H(u) \cdot n(u) + q(u^2 - \frac13) - \kappa r^2 u^2$ for all $u \in (-u_*, u_*)$ (equivalently, substituting $(1 - 3u_*^2)sr = -2q u_*^2$), taking the interior limit gives
\begin{equation}\label{eq:s4-endpoint-limit}
\lim_{u \uparrow u_*} P_2(H(u)) = h_* x - \kappa x^2 + q\left(u_*^2 - \frac13\right).
\end{equation}

By Lemma~\ref{lem:support-lines} and Proposition~\ref{prop:strict-pos}, fix $s_0 > 4Q/a$ sufficiently large that
\[
\frac{a}{\sqrt{3}} < r_0 := r(s_0) < a, \qquad q_0 := q(s_0) > 0.
\]
As $s \to \infty$, we have $r(s) \to a$, $0 < q(s) \le Q$, $u_*(s) \to 1/\sqrt{3}$, and hence $x(s) \to a/\sqrt{3} < r_0$. For each sufficiently large $s$, rotate an ergodic maximizer at $s_0$ so that its $W$-magnetization equals $m_W = x(s)$ (possible since $0 < x(s) < r_0$). Holding this rotated state $\omega^{(s)} \in \Eq_e$ fixed while letting $u \uparrow u_*(s)$ in the interior lower bound~\eqref{eq:s4-P-bounds} gives
\[
\lim_{u \uparrow u_*} P_2(H(u))
\ge \lim_{u \uparrow u_*} \left[H(u) \cdot m(\omega^{(s)}) + q_0\left(\frac{x^2}{r_0^2} - \frac13\right) - \kappa x^2\right]
= h_* x - \kappa x^2 + q_0\left(\frac{x^2}{r_0^2} - \frac13\right).
\]
Comparing with~\eqref{eq:s4-endpoint-limit} cancels $h_* x - \kappa x^2$ identically and yields
\begin{equation}\label{eq:endpoint-ineq}
q_0\left(\frac{x^2}{r_0^2} - \frac13\right)
\le q\left(u_*^2 - \frac13\right)
= \frac{2 q^2}{3(3sr - 2q)}
\xrightarrow[s \to \infty]{} 0.
\end{equation}
Yet as $s \to \infty$, the left-hand side of~\eqref{eq:endpoint-ineq} converges to $\frac{q_0}{3}(a^2/r_0^2 - 1) > 0$, a contradiction. Therefore $a(\beta) = 0$.
\end{proof}

\subsection{From the disordered phase to the critical point}\label{subsec:s4-disordered-to-crit}

We now complete the proof of Theorem~\ref{thm:continuity}, thereby establishing Parts~(i) and~(ii) of Theorem~\ref{thm:B}.

\begin{proof}[Proof of Theorem~\ref{thm:continuity}]
\emph{Proof strategy.}
Part~(i) is Proposition~\ref{prop:endpoint-contra}. To prove Part~(ii) at a finite positive accumulation point $\beta_*$ of $\{a(\beta) = 0\}$, we choose a disordered sequence $\beta_j \to \beta_*$, note that vanishing spontaneous magnetization kills the uniform mode $d_b/N \to 0$ at each $\beta_j$ so every zero-field infinite-volume limit $\omega_j$ inherits the uniform infrared block-variance bound $O(R^{2-d})$, pass to a subsequential equilibrium limit $\omega_* \in \Eq_{\beta_*}$, and invoke Choquet ergodic decomposition to extract a zero-magnetization ergodic component at $\beta_*$. Two-sided continuity then follows from the fixed-field Lipschitz continuity of $p(\beta,h)$ in $\beta$, and Proposition~\ref{prop:high-T} ensures that any finite $\beta_N$ is strictly positive.

Part~(i) has already been proved in Proposition~\ref{prop:endpoint-contra}. For Part~(ii), let $\beta_* \in (0,\infty)$ be a limit of a sequence $\beta_j > 0$ with $a(\beta_j) = 0$. Passing to a tail, all $\beta_j$ lie in a compact subinterval of $(0,\infty)$.

At each fixed $j$, consider the zero-field periodic Gibbs states $\langle \cdot \rangle_{\beta_j T}$ on $\Lambda_\ell$. By $SO(3)$ rotation invariance, every component $b \in \{X, Y, W\}$ has the same pressure $p(\beta_j T + h M_b) = p(\beta_j, h)$ and the same equal-time second moment $d_b(\beta_j, \ell)/N = \langle (M_b/N)^2 \rangle_{\beta_j T}$. For the spectral measurement of $M_b/N$ under $\langle \cdot \rangle_{\beta_j T}$ and any $\epsilon > 0$, $0 < h \le 1$, exponential Markov's inequality and Lemma~\ref{lem:transfer} (or equivalently Corollary~\ref{cor:equal-time-op}) give
\[
\limsup_{\ell \to \infty} \frac{1}{N} \log \Pr_{\beta_j}\{M_b/N \ge \epsilon\}
\le -h\epsilon + p(\beta_j, h) - p(\beta_j, 0) + C h^2,
\]
which is strictly negative for sufficiently small $h > 0$ because $\partial_h^+ p(\beta_j, 0) = a(\beta_j) = 0$. The same bound applies to $-M_b$ by a $\pi$-rotation. Since $|M_b/N| \le S$, we have $d_b(\beta_j, \ell)/N \le \epsilon^2 + S^2 \Pr_{\beta_j}\{|M_b/N| \ge \epsilon\}$; letting $\ell \to \infty$ and then $\epsilon \downarrow 0$ yields $d_b(\beta_j, \ell)/N \to 0$.

For each $j$, extract a subsequential local limit $\omega_j$ of $\langle \cdot \rangle_{\beta_j T}$ as $\ell \to \infty$. By the variational principle, $\omega_j \in \Eq_{\beta_j}$. Applying the block bound in~\eqref{eq:s4-corr-summary} at zero field and letting $\ell \to \infty$ eliminates $d_b(\beta_j, \ell)/N$ and gives
\[
\omega_j(\bar{b}_{B_R}^2) \le C R^{2-d}
\qquad (b \in \{X, Y, W\},\ R \ge 1),
\]
with a single constant $C$ uniform in $j$ and $R$ because $\{\beta_j\}$ stays in a compact subinterval of $(0,\infty)$. By compactness of $\mathcal{S}_\Gamma$, extract a subsequential local limit $\omega_*$ of $\omega_j$ as $j \to \infty$. Since $\|T\|/N \le \frac32 \kappa S^2$, the pressure $\beta \mapsto p(\beta, h)$ is $\frac32 \kappa S^2$-Lipschitz uniformly in $h$. By upper semicontinuity of $\mathfrak{s}$ and convergence of the energy density $\beta_j \omega_j(T)_{\mathrm{dens}} \to \beta_* \omega_*(T)_{\mathrm{dens}}$,
\[
\mathfrak{s}(\omega_*) + \beta_* \omega_*(T)_{\mathrm{dens}}
\ge \limsup_{j \to \infty}\bigl(\mathfrak{s}(\omega_j) + \beta_j \omega_j(T)_{\mathrm{dens}}\bigr)
= \lim_{j \to \infty} p(\beta_j, 0) = p(\beta_*, 0),
\]
so $\omega_* \in \Eq_{\beta_*}$. Moreover, for each fixed $R \ge 1$, local convergence passes the bound $\omega_*(\bar{b}_{B_R}^2) \le C R^{2-d}$ to $\omega_*$ for all $b \in \{X,Y,W\}$.

Let $\mu$ be the Choquet representing probability measure of $\omega_*$ on $\Eq_{\beta_*,e}$. For each $\nu \in \Eq_{\beta_*,e}$, mean-square $\Gamma$-ergodicity gives $\nu(\bar{b}_{B_R}^2) \to m_b(\nu)^2$ as $R \to \infty$, with uniform bound $0 \le \nu(\bar{b}_{B_R}^2) \le S^2$. By dominated convergence and $d \ge 3$,
\[
\int_{\Eq_{\beta_*,e}} |m(\nu)|^2\,d\mu(\nu)
= \lim_{R \to \infty} \sum_{b \in \{X,Y,W\}} \omega_*(\bar{b}_{B_R}^2)
\le \lim_{R \to \infty} 3 C R^{2-d} = 0.
\]
Hence $\mu$-almost every $\nu \in \Eq_{\beta_*,e}$ satisfies $m(\nu) = 0$; in particular $\Eq_{\beta_*,e}$ contains a zero-magnetization state, so Proposition~\ref{prop:endpoint-contra} implies $a(\beta_*) = 0$.

For two-sided continuity at $\beta_*$, fix any $h > 0$. By convexity and evenness of $h \mapsto p(\beta, h)$ together with the $\frac32 \kappa S^2$-Lipschitz continuity of $\beta \mapsto p(\beta, h)$ at fixed $h$,
\[
0 \le \limsup_{\beta \to \beta_*} a(\beta)
\le \lim_{\beta \to \beta_*} \frac{p(\beta, h) - p(\beta, 0)}{h}
= \frac{p(\beta_*, h) - p(\beta_*, 0)}{h}.
\]
Letting $h \downarrow 0$ sends the right-hand side to $a(\beta_*) = 0$, proving~\eqref{eq:s4-continuity}.

Finally, by Proposition~\ref{prop:high-T} (Appendix~\ref{app:existence}), there exists $\beta_0 > 0$ such that $a(\beta) = 0$ for all $0 \le \beta < \beta_0$. Thus whenever $\beta_N < \infty$, we have $\beta_N \ge \beta_0 > 0$, and every $\beta \in (0, \beta_N)$ lies in the disordered set by definition of $\beta_N$. Applying~\eqref{eq:s4-continuity} to $\beta_* = \beta_N$ establishes two-sided critical continuity at $\beta_N$. Combining this with Theorem~\ref{thm:existence} completes the proof of Theorem~\ref{thm:continuity} and of Parts~(i) and~(ii) of Theorem~\ref{thm:B}.
\end{proof}

\section{Full $SO(3)$-invariance, zero latent heat, and unique periodic critical KMS state}\label{sec:uniqueness}

At any finite positive inverse temperature $\beta_*$ where the spontaneous staggered magnetization vanishes, $a(\beta_*)=0$, the critical equilibrium theory admits a complete structural description. In this section we prove Theorem~\ref{thm:B}(iii) and Theorem~\ref{thm:C}, organized into three results:
\begin{enumerate}
\item Full physical $SO(3)$-invariance of every periodic zero-field KMS state (Theorem~\ref{thm:so3}), holding for all dimensions $d \ge 1$ and all connected $\Gamma$-periodic bipartite finite-range nonnegative exchanges, without assuming reflection positivity.
\item Uniform finite-torus curvature and cross-derivative bounds, a uniform linear energy bound across all even tori $L \ge 2$ and all $\beta, h \ge 0$, and zero latent heat $\partial_\beta^- p(\beta_*,0) = \partial_\beta^+ p(\beta_*,0)$ for the unit nearest-neighbor antiferromagnet (Theorem~\ref{thm:energy-latent}).
\item Exact uniqueness of the zero-field KMS state across all finite spatial periods simultaneously, together with full $\Z^d$-translation invariance and physical $SO(3)$-invariance (Theorem~\ref{thm:unique-kms}).
\end{enumerate}

Throughout this section all spins have the same finite size $S \in \{\frac12, 1, \frac32, \dots\}$, and $r := 2S \in \Z_{\ge 1}$. At each site $i \in \Z^d$ the local algebra is $M_{2S+1}(\C)$; the algebra of a finite region $\Lambda \subset \Z^d$ is $\Alg_\Lambda = \bigotimes_{i \in \Lambda} M_{2S+1}(\C)$, and the quasi-local $C^*$-algebra $\Alg$ is the norm completion of $\Alg_{\mathrm{loc}} = \bigcup_\Lambda \Alg_\Lambda$. Write $\tau_x$ for lattice translation by $x \in \Z^d$ and $\Gamma := 2\Z^d$. A \emph{periodic} state is invariant under a finite-index subgroup $H \le \Z^d$; since the finite quotient $\Z^d/H$ is annihilated by its order, every such subgroup contains $q\Z^d$ for some even integer $q \ge 2$.

We recall the standard periodic variational principle and KMS equivalence for quantum spin systems~\cite{BR97,Sim93}. Let $K = \sum_U k_U$ be a self-adjoint finite-range interaction exponent of period $q\Z^d$, with uniformly bounded terms and finitely many terms per cell $C_q := \{0,\dots,q-1\}^d$. Assigning each term $k_U$ to the lexicographically first site of its support, let $e_K(\nu)$ denote $q^{-d}$ times the sum of expectations in a $q\Z^d$-periodic state $\nu$ of all terms assigned to $C_q$, and let
\[
 s(\nu) := \lim_{\substack{L \to \infty \\ q \mid L}} \frac{S(\nu_{C_L})}{L^d}
        = \inf_{l \in q\Z_{\ge 1}} \frac{S(\nu_{C_l})}{l^d}
\]
denote the mean von Neumann entropy per site, where $S(\sigma) = -\Tr(\sigma\log\sigma)$. The mean entropy $s$ is affine and weak-$*$ upper semicontinuous, and the pressure satisfies
\begin{equation}\label{eq:s5-var}
 p(K) = \max_{\nu\ q\text{-periodic}} \{s(\nu) + e_K(\nu)\},
 \qquad
 \Eq_q(K) := \operatorname*{argmax}_{\nu\ q\text{-periodic}} \{s(\nu) + e_K(\nu)\}.
\end{equation}
The weak-$*$ compact convex set $\Eq_q(K)$ consists precisely of the $q\Z^d$-periodic states satisfying the KMS condition at inverse temperature $1$ for the dynamics generated by $-K$ (which, for $K = -\beta H$, is the $\beta$-KMS condition for $H$ after time rescaling)~\cite{BR97,Sim93}. Passing to a compatible coarser period $q' \in q\Z_{\ge 1}$ preserves equilibrium ($\Eq_q(K) \subseteq \Eq_{q'}(K)$), while averaging a state in $\Eq_{q'}(K)$ over $q\Z^d / q'\Z^d$ yields a state in $\Eq_q(K)$ by affinity of $s$ and $q\Z^d$-invariance of $K$. For any self-adjoint finite-range direction $D$ of period $q\Z^d$,
\begin{equation}\label{eq:s5-dir}
 \left.\partial_t^+ p(K + tD)\right|_{t=0}
 = \max_{\nu \in \Eq_q(K)} e_D(\nu),
\end{equation}
and a maximizer $\nu_* \in \Eq_q(K)$ is obtained by taking a weak-$*$ local limit of periodic torus Gibbs states for $K + tD$ ($L \to \infty$ with $q \mid L$) at each fixed $t > 0$ followed by a local limit as $t \downarrow 0$. We also use repeatedly the finite-volume Gibbs variational principle and Lipschitz estimate for self-adjoint matrices $B, B'$,
\begin{equation}\label{eq:s5-gibbs}
 \log \Tr e^B = \max_\sigma \{S(\sigma) + \Tr(\sigma B)\},
 \qquad
 |\log \Tr e^B - \log \Tr e^{B'}| \le \|B - B'\|,
\end{equation}
together with the Schatten--H\"older inequality $\|\prod_j T_j\|_p \le \prod_j \|T_j\|_{p_j}$ for $1/p = \sum_j 1/p_j \le 1$ and $|\Tr T| \le \|T\|_1$.

In the bipartite setting with coloring $\eta_i \in \{\pm 1\}$ preserved by $q\Z^d$ ($q$ even), set $\mathbf m_q(\nu) = (m_q^X(\nu), m_q^Y(\nu), m_q^W(\nu)) := q^{-d}\sum_{i \in C_q} \nu(\mathbf R_i)$ for $\nu \in \Eq_q(\beta T)$, where $\mathbf R_i = (X_i, Y_i, W_i) = \eta_i \widetilde{\mathbf S}_i$ as in~\eqref{eq:staggered-frame}. Applying~\eqref{eq:s5-dir} to staggered field directions and using the global physical $SO(3)$-invariance of the set $\Eq_q(\beta T)$ (together with averaging from $q\Z^d$ to $\Gamma$) gives
\begin{equation}\label{eq:s5-mag}
 a(\beta) = \partial_h^+ p(\beta, 0)
          = \max_{\nu \in \Eq_q(\beta T)} m_q^X(\nu)
          = \max_{\nu \in \Eq_q(\beta T)} |\mathbf m_q(\nu)|.
\end{equation}
In particular, whenever $a(\beta) = 0$, every $q\Z^d$-periodic equilibrium state $\nu \in \Eq_q(\beta T)$ satisfies $\mathbf m_q(\nu) = \mathbf 0$.

\subsection{Full physical $SO(3)$-invariance}\label{subsec:so3}

Consider a finite-range, $\Gamma$-periodic exchange $H = \sum_{\{i,j\}} J_{ij}\,\widetilde{\mathbf S}_i \cdot \widetilde{\mathbf S}_j$ on $\Z^d$ ($d \ge 1$) with nonnegative couplings $J_{ij} \ge 0$ whose positive-edge graph is connected and bipartite, with coloring $\eta_i \in \{\pm 1\}$ satisfying $\eta_i \eta_j = -1$ whenever $J_{ij} > 0$. On any connected bipartite graph, a translation preserving the couplings must either fix $\eta$ or negate it (since the color of one vertex determines all others); its square therefore fixes $\eta$. Hence $\eta$ is automatically $4\Z^d$-periodic even if not assumed $\Gamma$-periodic, and passing to periods $q$ and torus sides $L$ divisible by $4$ (noting that every $\Gamma$-periodic state is $4\Z^d$-periodic) handles this case with no change to the argument below. We write $T = -H$ as in~\eqref{eq:T-def}.

\begin{theorem}[Full physical $SO(3)$-invariance; Theorem~\ref{thm:B}\textup{(iii)}]\label{thm:so3}
Let $d \ge 1$ and $S \in \{\frac12, 1, \frac32, \dots\}$. For a finite-range, $\Gamma$-periodic nonnegative exchange $H = \sum_{\{i,j\}} J_{ij}\,\widetilde{\mathbf S}_i \cdot \widetilde{\mathbf S}_j$ whose positive-edge graph on $\Z^d$ is connected and bipartite, let $0 < \beta_* < \infty$ satisfy $a(\beta_*) = 0$. Then every $\Gamma$-periodic zero-field KMS state at $\beta_*$---and more generally every $q\Z^d$-periodic zero-field KMS state for any even $q$---is invariant under physical $SO(3)$ on the entire quasi-local algebra $\Alg$:
\[
 \omega(\mathcal R_g(A)) = \omega(A)
 \qquad \text{for all } g \in SO(3) \text{ and all } A \in \Alg.
\]
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
Vanishing staggered magnetization $a(\beta_*)=0$ rules out dipole order, but does not by itself exclude higher-multipole (for instance, spin-nematic) symmetry breaking. By Hilbert--Schmidt decomposition of physical $SO(3)$-conjugation on any finite support, every nontrivial irreducible summand has integer angular momentum $\ell \ge 1$ and contains a nonzero weight-one operator (a linear combination of weight-one matrix units $E$) whose rotation orbit spans the summand. Perturbing $K = \beta_* T$ by translates of $E + E^*$ preserves off-diagonal entrywise nonnegativity of $A_t = K + t D_B$---and hence entrywise nonnegativity of the evolution exponential $e^{v A_t}$ for all $v \ge 0$---in the $S^3$-eigenbasis, selecting a maximizer $\nu_*$ whose single-site raising expectations vanish; fixed-occupation irreducibility of the connected exchange then propagates this vanishing from a single raising operator $L_i^+$ to $E$, and third-axis rotations force $\omega(E)=0$ for every periodic equilibrium state $\omega$.

Pass if necessary to $q$ divisible by $4$ (replacing $q$ by $2q$ if $4 \nmid q$) so that $q\Z^d$ preserves both the couplings and the bipartite coloring $\eta$. Use the right-handed local frame $\mathbf S_i = (S_i^1, S_i^2, S_i^3) = (\eta_i \widetilde S_i^1, \eta_i \widetilde S_i^2, \widetilde S_i^3)$ of~\eqref{eq:staggered-frame}, so $S_i^1 = X_i$ and $S_i^2 = Y_i$. In the standard $S^3$-diagonal basis, the raising and lowering operators $L_i^\pm := S_i^1 \pm i S_i^2 = X_i \pm i Y_i$ have nonnegative real entries, and $X_i = \frac12(L_i^+ + L_i^-)$ also has nonnegative entries. Suppressing torus subscripts where clear,
\begin{equation}\label{eq:s5-K-ladder}
 K := \beta_* T
    = \beta_* \sum_{\{i,j\}} J_{ij}
      \Bigl[\tfrac12(L_i^+ L_j^- + L_i^- L_j^+) - S_i^3 S_j^3\Bigr].
\end{equation}
Physical rotations about the third axis act on any finite support by conjugation with $e^{i\theta \sum_i S_i^3}$.

Fix a finite support and a matrix unit $E = |a\rangle\langle b|$ in the product $S^3$-eigenbasis of physical weight one, meaning $\sum_i (a_i - b_i) = 1$ (equivalently, $[\sum_i S_i^3, E] = E$). Put $B := E + E^*$ and consider
\begin{equation}\label{eq:s5-At}
 D_B := \sum_{x \in q\Z^d} \tau_x(B),
 \qquad
 A_t := K + t D_B,
 \qquad
 0 < t \le 1,
\end{equation}
taking the periodic torus sum (including any overlaps) on tori $\Lambda_L$ with $q \mid L$ sufficiently large. By~\eqref{eq:s5-dir}, $\partial_t^+ p(K + t D_B)|_{t=0} = q^{-d} \max_{\nu \in \Eq_q(K)} \nu(B)$. All off-diagonal entries of $K$ and all entries of $D_B$ are nonnegative, so adding a sufficiently large positive multiple of the identity makes $A_t + cI$ entrywise nonnegative; expanding the exponential series shows that $e^{v A_t}$ is entrywise nonnegative for every $v \ge 0$. Partial traces and weak-$*$ local limits preserve real symmetry and entrywise nonnegativity of finite-volume reduced density matrices. Let $\nu_* \in \Eq_q(K)$ be a maximizer selected for this $E$ by taking torus Gibbs limits ($L \to \infty$, $q \mid L$) at fixed $t > 0$ followed by $t \downarrow 0$. Since $X_i$ is entrywise nonnegative, $\nu_*(X_i) \ge 0$ at every site $i$. On the other hand, $a(\beta_*) = 0$ and~\eqref{eq:s5-mag} force $q^{-d}\sum_{i \in C_q} \nu_*(X_i) = 0$. By $q\Z^d$-periodicity and real symmetry of $\nu_*$ (with $L_i^- = (L_i^+)^{\mathsf T}$ entrywise nonnegative and $L_i^+ + L_i^- = 2X_i$), we deduce
\begin{equation}\label{eq:s5-L-zero}
 \nu_*(L_i^+) = \nu_*(L_i^-) = \nu_*(X_i) = 0
 \qquad \text{for every } i \in \Z^d.
\end{equation}
Notice that entrywise nonnegativity is used only for the selected state $\nu_*$, not for arbitrary equilibrium states.

Choose a finite set $F \subset \Z^d$ containing $\supp E$ that is connected in the positive-edge graph of $J$, extend $E$ by identities to $F$, and fix a site $i \in F$. Let $K_F$ denote the sum of terms in~\eqref{eq:s5-K-ladder} supported wholly inside $F$, and let $A_{\mathrm{out}}$ denote the sum of terms of $A_t$ supported wholly outside $F$. Because only boundedly many interaction and perturbation terms meet $F$, there is a constant $C_F < \infty$, uniform over all sufficiently large tori ($q \mid L$) and all $t \in (0, 1]$, such that
\begin{equation}\label{eq:s5-ent-split}
 \|A_t - A_{\mathrm{out}}\| \le C_F,
 \qquad
 e^{\delta A_t} \ge_{\mathrm{ent}} e^{-C_F \delta} e^{\delta A_{\mathrm{out}}} e^{\delta K_F}
 \qquad (0 < \delta < \tfrac12),
\end{equation}
where $\ge_{\mathrm{ent}}$ denotes entrywise inequality in the product $S^3$-eigenbasis. Indeed, $A_t - A_{\mathrm{out}} - K_F$ consists of boundary bonds and translates of $tB$ meeting $F$, so it has nonnegative off-diagonal entries and diagonal bounded below by $-C_F$ (enlarging $C_F$ if necessary). Adding the same sufficiently large positive scalar to $A_t$ and $A_{\mathrm{out}} + K_F - C_F I$, comparing powers term by term in the exponential series, and using $[A_{\mathrm{out}}, K_F] = 0$ yields~\eqref{eq:s5-ent-split}.

At each site $x \in F$, interpret $n_x := S_x^3 + S \in \{0, 1, \dots, 2S\}$ as an occupation number. The operator $K_F$ preserves the total occupation $p = \sum_{x \in F} n_x \in \{0, \dots, 2S|F|\}$, and we claim that its restriction to each fixed-$p$ sector is irreducible. When $|F| = 1$, every fixed-$p$ sector is one-dimensional and the claim is immediate. When $|F| > 1$, replace each site $x \in F$ by $2S$ distinct slots and each positive edge $\{x,y\}$ inside $F$ by all $(2S)^2$ edges between the slot sets of $x$ and $y$. Connectivity of $F$ makes this slot graph connected. Every permutation of the $2S|F|$ slots is a product of edge transpositions, since the transposition of the endpoints of a path is a product of edge transpositions along the path. Representing a configuration $(n_x)_{x \in F}$ of total occupation $p$ by placing $p$ indistinguishable particles in the slots ($n_x$ occupied slots at site $x$), each edge transposition either swaps two identically labelled slots or transfers one particle across a positive edge $\{x,y\}$, projecting to a legal move with strictly positive matrix element in~\eqref{eq:s5-K-ladder}. Hence any two configurations of total occupation $p$ are connected by a finite chain of positive transitions of $K_F$. Adding a scalar shift and expanding the exponential series proves that $e^{\delta K_F}$ is strictly positive entrywise within every fixed-$p$ sector for every $\delta > 0$.

Now consider any nonzero entry of the extended matrix unit $E$ on $F$: its input basis vector has total occupation $p \le 2S|F| - 1$ and its output basis vector has total occupation $p + 1$. Since $p < 2S|F|$, there exists an occupation configuration of total occupation $p$ having $n_i < 2S$ (room to raise at site $i$). Thus $e^{\delta K_F}$ connects the input to this configuration with strictly positive entry, $L_i^+$ raises at $i$ to a configuration of total occupation $p + 1$ with strictly positive entry, and $e^{\delta K_F}$ connects the latter to the output with strictly positive entry. By finiteness of $F$, there exists a constant $c_{\delta, F, E} > 0$ such that
\begin{equation}\label{eq:s5-raise-prop}
 e^{\delta K_F} L_i^+ e^{\delta K_F} \ge_{\mathrm{ent}} c_{\delta, F, E}\, E.
\end{equation}

Write $A' := A_t$, $Z_{A'} := \Tr e^{A'}$, and $\langle O \rangle_{A'} := Z_{A'}^{-1} \Tr(e^{A'} O)$. Splitting $\langle L_i^+ \rangle_{A'} = Z_{A'}^{-1} \Tr(e^{(1-2\delta)A'} e^{\delta A'} L_i^+ e^{\delta A'})$ and applying~\eqref{eq:s5-ent-split}--\eqref{eq:s5-raise-prop} (using entrywise nonnegativity of all factors and $[A_{\mathrm{out}}, K_F] = [A_{\mathrm{out}}, L_i^+] = 0$) gives
\begin{equation}\label{eq:s5-Tdelta}
 0 \le T_\delta(E)
   := \frac{\Tr(e^{(1-2\delta)A'} e^{\delta A_{\mathrm{out}}} E e^{\delta A_{\mathrm{out}}})}{Z_{A'}}
   \le \frac{e^{2 C_F \delta}}{c_{\delta, F, E}}\, \langle L_i^+ \rangle_{A'}.
\end{equation}
We remove both outside evolutions by telescoping one factor at a time via the Duhamel identity
\[
 e^{\delta A'} - e^{\delta A_{\mathrm{out}}}
 = \int_0^\delta e^{(\delta - v) A'} (A' - A_{\mathrm{out}}) e^{v A_{\mathrm{out}}}\,dv.
\]
In each of the two resulting integrands inside the trace, the evolution lengths sum to $1$ and the total length carried by $A_{\mathrm{out}}$ is at most $2\delta$. Applying Schatten--H\"older with exponent $1/u$ to each length-$u$ evolution (so $\|e^{u G}\|_{1/u} = (\Tr e^G)^u$ for self-adjoint $G$), taking operator norms on $E$ and $A' - A_{\mathrm{out}}$, and invoking~\eqref{eq:s5-gibbs} for $\log Z_{A_{\mathrm{out}}} \le \log Z_{A'} + C_F$ gives
\begin{equation}\label{eq:s5-duhamel}
 |T_\delta(E) - \langle E \rangle_{A'}|
 \le 2\delta \|E\| C_F e^{2\delta C_F}.
\end{equation}

Fix $\delta \in (0, \frac12)$. Take first the selected volume limit ($L \to \infty$) and then $t \downarrow 0$. By~\eqref{eq:s5-L-zero}, the right-hand side of~\eqref{eq:s5-Tdelta} tends to $0$, so~\eqref{eq:s5-duhamel} gives $|\nu_*(E)| \le 2\delta \|E\| C_F e^{2\delta C_F}$. Letting $\delta \downarrow 0$ yields $\nu_*(E) = 0$ (no uniform lower bound on $c_{\delta, F, E}$ is required). By selection of $\nu_*$,
\[
 \max_{\nu \in \Eq_q(K)} 2\Re\nu(E)
 = \max_{\nu \in \Eq_q(K)} \nu(B)
 = \nu_*(B) = 2\Re\nu_*(E) = 0.
\]
For any $\omega \in \Eq_q(K)$ and any $\theta \in \R$, the third-axis rotated state $\omega_\theta(\cdot) := \omega(e^{i\theta \sum S_i^3}(\cdot) e^{-i\theta \sum S_i^3})$ also lies in $\Eq_q(K)$ and satisfies $\omega_\theta(E) = e^{i\theta}\omega(E)$. Hence $\Re(e^{i\theta}\omega(E)) \le 0$ for every $\theta \in \R$, forcing $\omega(E) = 0$. Since weight-one matrix units span the entire weight-one subspace on every finite support, $\omega$ vanishes on every weight-one local observable.

Finally, on any finite matrix algebra $\Alg_\Lambda$, physical spin conjugation is unitary in the Hilbert--Schmidt inner product and factors through $SO(3)$ (the central sign in $SU(2)$ cancels under conjugation). Decompose $\Alg_\Lambda$ orthogonally into irreducible $SO(3)$-invariant subspaces. On each irreducible copy, $2\pi$-periodicity implies that the third-axis generator has integer weights $\ell, \ell-1, \dots, -\ell$ with $\ell \in \Z_{\ge 0}$ (the standard $SU(2)$ ladder identity $J_+ J_-^k v = k(2\ell - k + 1) J_-^{k-1} v$ on a highest-weight unit vector $v$ produces the full integer string). Every nontrivial summand ($\ell \ge 1$) therefore contains a nonzero weight-one operator $O$. Because $\Eq_q(K)$ is invariant under physical rotations, $\omega(\mathcal R_g(O)) = 0$ for all $g \in SO(3)$, and by irreducibility the linear span of this orbit is the entire summand. Thus $\omega$ vanishes on every nontrivial summand and is $SO(3)$-invariant on $\Alg_\Lambda$. Norm density extends invariance to all of $\Alg$.
\end{proof}

\begin{remark}
Weight-one perturbations of the form~\eqref{eq:s5-At} do not preserve Lee--Yang zero-freeness in the open right half-plane, even on two spin-$\frac12$ sites (Proposition~\ref{prop:sharp-weight1} in Appendix~\ref{app:sharpness}). The entrywise positivity propagation in the proof of Theorem~\ref{thm:so3} bypasses complex zero-freeness altogether and requires neither reflection positivity nor $d \ge 3$.
\end{remark}

\subsection{Uniform curvature bounds, zero latent heat, and finite-torus linear energy bound}\label{subsec:energy}

For the remainder of Section~\ref{sec:uniqueness} we specialize to the unit nearest-neighbor quantum Heisenberg antiferromagnet on $\Z^d$ with parity coloring $\eta_i = (-1)^{i_1+\dots+i_d}$. On every even torus $\Lambda_L = (\Z/L\Z)^d$ ($L \ge 2$ even, $N = L^d$), we count the $d$ positive-coordinate bonds $\{i, i + e_\alpha\}$ ($\alpha = 1, \dots, d$) emanating from each site $i \in \Lambda_L$, retaining bond multiplicity at $L = 2$ (where each unordered nearest-neighbor pair appears twice, so there are always $dN$ bonds and each site has degree $2d$).

To apply the arbitrary-order correlation bounds of Section~\ref{sec:leeyang} directly, we fix once and for all the right-handed local orthogonal frame obtained by rotating $\widetilde{\mathbf S}_i$ by $\pi$ about the second axis on odd sites ($\eta_i = -1$), matching Theorem~\ref{thm:multi-order} and Corollary~\ref{cor:qubit-lift}:
\begin{equation}\label{eq:s5-loc-frame}
 (X_i^{\mathrm{loc}},\, B_i,\, Z_i^{\mathrm{loc}})
 := (\eta_i \widetilde S_i^1,\, \widetilde S_i^2,\, \eta_i \widetilde S_i^3)
  = (X_i,\, \eta_i Y_i,\, W_i),
 \qquad
 Q_i := -i \eta_i B_i = -i Y_i.
\end{equation}
Throughout Subsections~\ref{subsec:energy}--\ref{subsec:uniqueness} we abbreviate $Z_i := Z_i^{\mathrm{loc}} = W_i$ (noting $X_i^{\mathrm{loc}} = X_i$ and $i Q_i = Y_i = \eta_i B_i = R_i^2$). Then $T = -H_L = \sum_e A_e$, where on each nearest-neighbor bond $e = \{i,j\}$ ($\eta_i\eta_j = -1$),
\[
 A_e = X_i X_j + Z_i Z_j - B_i B_j = X_i X_j + Z_i Z_j + Y_i Y_j.
\]
By global physical $SO(3)$-invariance of $T$, rotating the staggered field axis from $M_X$ to $M := M_W = \sum_i Z_i$ leaves the partition function, pressure, magnetization, and energy density unchanged. Setting $K_L(\beta, h) := \beta T + h M$, we have
\[
 p_L(\beta, h) = N^{-1}\log\Tr e^{K_L(\beta, h)},
 \qquad
 m_L(\beta, h) = \partial_h p_L(\beta, h) = N^{-1}\langle M \rangle_{\beta, h},
 \qquad
 g_L(\beta, h) = d^{-1}\partial_\beta p_L(\beta, h) = \frac{\langle T \rangle_{\beta, h}}{dN},
\]
with $h$ held fixed in the $\beta$-derivative. Choose the $X$-eigenbasis with phases so that $Z_i$ is real symmetric with nonnegative adjacent entries $\frac12\sqrt{S(S+1)-m(m+1)}$ between $|m\rangle_X$ and $|m+1\rangle_X$ and zero elsewhere. Since $[X_i, Z_i] = -i B_i$, we have $B_i = i[X_i, Z_i]$, and $Q_i = \eta_i [X_i, Z_i]$ is real skew-symmetric. The spin commutators take the form
\begin{equation}\label{eq:s5-comm}
 [\eta_i X_i, Z_i] = Q_i,
 \quad
 [\eta_i X_i, Q_i] = Z_i,
 \quad
 [Z_i, Q_i] = -\eta_i X_i,
 \quad
 [Z_i, [Z_i, Q_i]] = Q_i,
 \quad
 [\mathcal X, T] = 0,
\end{equation}
where $\mathcal X := \sum_i \eta_i X_i = \sum_i \widetilde S_i^1$ generates global physical first-axis rotations. On every opposite-sublattice bond ($\eta_i\eta_j = -1$), $Q_i Q_j = B_i B_j$, and the entry of $Z_i Z_j - B_i B_j$ for adjacent steps $\Delta_i, \Delta_j \in \{\pm 1\}$ equals $(1 + \Delta_i\Delta_j)$ times the corresponding nonnegative $Z_i Z_j$ entry. Hence $e^{v T}$ is entrywise nonnegative with strictly positive diagonal for every $v \ge 0$.

We also recall from Corollary~\ref{cor:qubit-lift} the symmetric $2S$-qubit compression isometry ($r = 2S$): at each site $i$, embed $\C^{2S+1}$ onto the symmetric subspace of $r$ spin-$\frac12$ factors (qubits inheriting the parity $\eta_i$) by
\begin{equation}\label{eq:s5-V}
 V_i |m\rangle_X
 = \binom{r}{S+m}^{-1/2}
   \sum_{\substack{\xi \in \{\pm 1\}^r \\ \#\{a : \xi_a = +1\} = S+m}} |\xi\rangle_X,
 \qquad
 V := \bigotimes_i V_i,
 \qquad
 \mathsf P := V V^*,
\end{equation}
where $X_{ia}|\xi\rangle_X = \frac12 \xi_a |\xi\rangle_X$. Each physical spin component is the restriction to $\operatorname{Ran} V$ of the sum of its $r$ qubit components. Replacing each bond $e = \{i,j\}$ by the sum over all $r^2$ qubit pairs between $i$ and $j$ yields the qubit interaction $\widehat T$ and field $\widehat M = \sum_{i,a} Z_{ia}$, both commuting with $\mathsf P$. Both $V$ and $\mathsf P$ are real and entrywise nonnegative in the product $X$-basis, and $\mathsf P$ has strictly positive diagonal. In this exact local frame~\eqref{eq:s5-loc-frame}, Theorem~\ref{thm:multi-order} and Corollary~\ref{cor:qubit-lift} supply nonnegativity of the ordered control kernel $T_{ab} := -\langle Q_a, Q_b \rangle_c \ge 0$ (where $\langle U, V \rangle_c := \langle \mathcal T(U V) \rangle - \langle U \rangle \langle V \rangle$ denotes the ordered bilinear covariance) and the multi-letter and single-letter correlation bounds for ordered traces built from nonnegative-time $\widehat T$-evolutions, real one-qubit $X$- and $Z$-pulses, static evolutions $e^{v(\beta\widehat T + h\widehat M)}$ ($\beta, v \ge 0$, $h \in \R$), and symmetric projections $\mathsf P$.

\begin{theorem}[Curvature, zero latent heat, and finite-torus linear energy bound; Theorem~\ref{thm:C}, energy part]\label{thm:energy-latent}
For the unit nearest-neighbor antiferromagnet on $\Z^d$ ($d \ge 1$) of finite spin $S \in \{\frac12, 1, \frac32, \dots\}$, there exists a constant $C_{S,d} < \infty$ depending only on $S$ and $d$ such that on every even torus $\Lambda_L$ ($L \ge 2$ even, retaining bond multiplicity at $L = 2$):
\begin{enumerate}
\item[\textup{(i)}] For all $\beta \ge 0$ and $h > 0$,
\begin{equation}\label{eq:s5-curv}
 0 \le \partial_\beta^2 p_L(\beta, h) \le C_{S,d}\frac{m_L(\beta, h)}{h},
 \qquad
 |\partial_\beta m_L(\beta, h)| = d\,|\partial_h g_L(\beta, h)| \le C_{S,d}\frac{m_L(\beta, h)}{h}.
\end{equation}
\item[\textup{(ii)}] Uniformly in all even $L \ge 2$ and all $\beta, h \ge 0$,
\begin{equation}\label{eq:s5-lin-energy}
 |g_L(\beta, h) - g_L(\beta, 0)| \le C_{S,d}\, m_L(\beta, h).
\end{equation}
\item[\textup{(iii)}] At every $0 < \beta_* < \infty$ with $a(\beta_*) = 0$, the zero-field pressure has no derivative jump in $\beta$ (zero latent heat):
\begin{equation}\label{eq:s5-latent}
 \partial_\beta^- p(\beta_*, 0) = \partial_\beta^+ p(\beta_*, 0).
\end{equation}
\end{enumerate}
In particular, for every $d \ge 3$ and every finite $S \ge \frac12$, \eqref{eq:s5-latent} holds at $\beta_* = \beta_N \in (0,\infty)$ by Theorem~\ref{thm:B}.
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
Interleaving symmetric projections $\mathsf P = V V^*$ between successive physical letters in the static Gibbs trace lifts bond-bond and bond-spin covariances to bounded sums of qubit covariances with uniform charged subword bound $B_0 = 1$, so Theorem~\ref{thm:multi-order} and Corollary~\ref{cor:qubit-lift} dominate $\partial_\beta^2 p_L$ and $|\partial_\beta m_L|$ by the summed integrated kernel $N^{-1}\sum_{i,j}\int_0^1 T_{ij}(0,u)\,du$, which the first-axis rotation Ward identity evaluates as $m_L / h$. Zero latent heat then follows by comparing the zero-field symmetric second difference on a radius $r = \delta h$ against the positive-field pressure and sending $L \to \infty$, $h \downarrow 0$, and $\delta \downarrow 0$. Finally, applying Gr\"onwall's inequality to $|\partial_\beta m_L| \le C_{S,d} m_L / h$ over $\beta' \ge 0$ with $|\beta' - \beta| \le h$ combines with $\beta$-convexity---and the exact $\beta = 0$ identity $\partial_\beta p_L(0,h) = d\, m_L(0,h)^2$ when $0 \le \beta < h$---to yield the uniform finite-torus bound~\eqref{eq:s5-lin-energy}.

\medskip
\noindent\textbf{Step 1: Ordered bounds, Ward identity, and~\eqref{eq:s5-curv}.}
Fix an even torus $\Lambda_L$ ($L \ge 2$), $\beta \ge 0$, and $h > 0$, and abbreviate $K = K_L(\beta, h) = \beta T + h M$. For $0 \le u \le 1$, define the static ordered moments and control kernel
\[
 \langle B(0) C(u) \rangle := \frac{\Tr(B e^{uK} C e^{(1-u)K})}{\Tr e^K},
 \qquad
 T_{ij}(0, u) := -\langle Q_i(0), Q_j(u) \rangle_c.
\]
To invoke Theorem~\ref{thm:multi-order} and Corollary~\ref{cor:qubit-lift}, pass to the $2S$-qubit representation~\eqref{eq:s5-V} and insert $\mathsf P = V V^*$ between successive physical site letters (including between the two sites of a bond and at the cyclic join). Because $\widehat K = \beta\widehat T + h\widehat M$ and every site-total spin operator commute with $\mathsf P$, these insertions leave every physical moment unchanged. Expanding each physical letter into its $r = 2S$ qubit summands leaves every individual qubit letter sandwiched between projections $\mathsf P = V V^*$, so every qubit subword moment becomes a physical moment of compressed letters $V^*(\cdot)V$ with evolution lengths summing to $1$. On a single qubit, each charged letter $C_a = Q_a \pm X_a$ or $Q_a \pm Z_a$ satisfies $\|C_a\| = 1$ (since $C_a^* C_a = \frac12 I \pm \eta_a Z_a$ or $\frac12 I \mp \eta_a X_a$ has eigenvalues $0$ and $1$). Compression by the isometry $V$ does not increase operator norm, so Schatten--H\"older bounds every ordered charged qubit subword moment in modulus by $B_0 = 1$, uniformly in $L, \beta, h, u$.

Applying Corollary~\ref{cor:qubit-lift} (Theorem~\ref{thm:multi-order}) to each resulting qubit word and summing over the $r$ qubit indices at each physical site (noting that by linearity and commutation of site totals with the intervening $\mathsf P$, summing the nonnegative qubit kernels $T_{(ia),(jb)}(0,u)$ over $a, b \in \{1,\dots,r\}$ yields $T_{ij}(0,u) \ge 0$, because omitting unused slots merges adjacent projected evolutions) gives $T_{ij}(0,u) \ge 0$ for all $i, j$ (including $i = j$). Using $B_i B_j = Q_i Q_j$ on opposite-sublattice bonds, so that $A_e = X_i X_j + Z_i Z_j - Q_i Q_j$, the two-by-two and two-by-one bounds yield, for all nearest-neighbor bonds $e, f$ and sites $j$,
\begin{equation}\label{eq:s5-bond-cov}
 |\langle A_e(0), A_f(u) \rangle_c| \le C_S \sum_{i \in e,\, j \in f} T_{ij}(0, u),
 \qquad
 |\langle A_e(0), Z_j(u) \rangle_c| \le C_S \sum_{i \in e} T_{ij}(0, u),
\end{equation}
with a constant $C_S$ depending only on $S$.

Next we derive the Ward identity. For any matrix $O$, differentiating $v \mapsto e^{vK} O e^{-vK}$ yields $[O, e^K] = \int_0^1 e^{uK} [O, K] e^{(1-u)K}\,du$. By~\eqref{eq:s5-comm}, $[\mathcal X, K] = h \sum_j Q_j$ and $[\mathcal X, Q_i] = Z_i$. Dividing $0 = \Tr[\mathcal X, Q_i e^K] = \Tr([\mathcal X, Q_i] e^K) + \Tr(Q_i [\mathcal X, e^K])$ by $\Tr e^K$ gives
\[
 \langle Z_i \rangle + h \sum_j \int_0^1 \langle Q_i(0) Q_j(u) \rangle\,du = 0.
\]
Subtracting $\langle Q_i \rangle$ times the normalized expansion of $0 = \Tr[\mathcal X, e^K]$ yields the exact Ward identity
\begin{equation}\label{eq:s5-ward}
 h \sum_j \int_0^1 T_{ij}(0, u)\,du = \langle Z_i \rangle.
\end{equation}
Differentiating $p_L(\beta, h) = N^{-1}\log\Tr e^{\beta T + h M}$ via the same Duhamel integral gives
\begin{equation}\label{eq:s5-derivs}
 \partial_\beta^2 p_L(\beta, h) = N^{-1} \int_0^1 \langle T(0), T(u) \rangle_c\,du,
 \qquad
 \partial_\beta m_L(\beta, h) = d\,\partial_h g_L(\beta, h) = N^{-1} \int_0^1 \langle T(0), M(u) \rangle_c\,du.
\end{equation}
Convexity in~\eqref{eq:s5-gibbs} gives $\partial_\beta^2 p_L(\beta, h) \ge 0$. Since each site belongs to exactly $2d$ nearest-neighbor bonds (including on the $L = 2$ torus with bond multiplicity), summing~\eqref{eq:s5-bond-cov} over $e, f$ and applying~\eqref{eq:s5-ward} together with $N^{-1}\sum_i \langle Z_i \rangle = m_L(\beta, h)$ yields
\[
 0 \le \partial_\beta^2 p_L(\beta, h) \le 4d^2 C_S \frac{m_L(\beta, h)}{h},
 \qquad
 |\partial_\beta m_L(\beta, h)| = d\,|\partial_h g_L(\beta, h)| \le 2d C_S \frac{m_L(\beta, h)}{h}.
\]
Setting $C_1 := 4d^2 C_S$ establishes~\eqref{eq:s5-curv}.

\medskip
\noindent\textbf{Step 2: Zero latent heat~\eqref{eq:s5-latent}.}
Set $f(b) := p(b, 0)$. Convexity of $f$ bounds the jump of its one-sided derivatives at $\beta_*$ by the symmetric second difference of radius $r \in (0, \beta_*)$ divided by $r$:
\[
 0 \le f'_+(\beta_*) - f'_-(\beta_*)
   \le \frac{f(\beta_* + r) + f(\beta_* - r) - 2 f(\beta_*)}{r}.
\]
On every even torus $\Lambda_L$ and for every $h > 0$, evenness and convexity of $h \mapsto p_L(b, h)$ give $p_L(\beta_* \pm r, 0) \le p_L(\beta_* \pm r, h)$. Adding and subtracting $2 p_L(\beta_*, h)$ at the center,
\begin{align*}
 p_L(\beta_* + r, 0) + p_L(\beta_* - r, 0) - 2 p_L(\beta_*, 0)
 &\le \bigl[p_L(\beta_* + r, h) + p_L(\beta_* - r, h) - 2 p_L(\beta_*, h)\bigr] \\
 &\quad + 2\bigl[p_L(\beta_*, h) - p_L(\beta_*, 0)\bigr].
\end{align*}
The bracketed second difference equals $\int_{-r}^r (r - |v|)\,\partial_\beta^2 p_L(\beta_* + v, h)\,dv$, which by~\eqref{eq:s5-curv} and $m_L \le S$ is bounded above by $C_1 S r^2 / h$. Passing first to the thermodynamic limit $L \to \infty$ and dividing by $r$ yields
\begin{equation}\label{eq:s5-second-diff}
 0 \le f'_+(\beta_*) - f'_-(\beta_*)
   \le C_1 S \frac{r}{h} + \frac{2\,[p(\beta_*, h) - p(\beta_*, 0)]}{r}.
\end{equation}
Fix $\delta > 0$, put $r = \delta h$ (for $h < \beta_*/\delta$), and send $h \downarrow 0$. Since $a(\beta_*) = \partial_h^+ p(\beta_*, 0) = 0$, the second term in~\eqref{eq:s5-second-diff} vanishes, leaving $0 \le f'_+(\beta_*) - f'_-(\beta_*) \le C_1 S \delta$. Letting $\delta \downarrow 0$ proves~\eqref{eq:s5-latent}.

\medskip
\noindent\textbf{Step 3: Uniform finite-torus linear energy bound~\eqref{eq:s5-lin-energy}.}
Work at fixed even $L \ge 2$; at $h = 0$ both sides vanish, so take $h > 0$. Write $m(b) := m_L(b, h)$, $P(b) := p_L(b, h)$, and $f_L(b) := p_L(b, 0)$. By~\eqref{eq:s5-curv}, $|m'(b)| \le C_1 m(b)/h$ for all $b \ge 0$. Applying this differential inequality to $m(b) + \varepsilon > 0$, integrating in both directions over $|b - \beta| \le h$ ($b \ge 0$), and letting $\varepsilon \downarrow 0$ yields the Gr\"onwall bound
\begin{equation}\label{eq:s5-gronwall}
 m(b) \le e^{C_1} m(\beta) \qquad (b \ge 0,\ |b - \beta| \le h),
 \qquad
 0 \le P(\beta) - f_L(\beta) \le h\, m(\beta),
\end{equation}
where the second estimate follows from convexity and evenness of $h \mapsto p_L(\beta, h)$.

For each sign $\sigma \in \{-1, +1\}$ such that $\beta + \sigma h \ge 0$, convexity of $f_L$ and $f_L(\beta + \sigma h) \le P(\beta + \sigma h)$ give $f_L(\beta) + \sigma h f_L'(\beta) \le P(\beta + \sigma h)$. Expanding $P(\beta + \sigma h)$ to second order at $\beta$ by Taylor's theorem and invoking~\eqref{eq:s5-curv} and~\eqref{eq:s5-gronwall},
\begin{equation}\label{eq:s5-taylor}
 \sigma h \bigl[f_L'(\beta) - P'(\beta)\bigr]
 \le \bigl[P(\beta) - f_L(\beta)\bigr]
     + \tfrac12 h^2 \sup_{\substack{b \ge 0 \\ |b - \beta| \le h}} P''(b)
 \le \bigl(1 + \tfrac12 C_1 e^{C_1}\bigr) h\, m(\beta).
\end{equation}
If $\beta \ge h$, both signs $\sigma = \pm 1$ are admissible and~\eqref{eq:s5-taylor} directly bounds $|P'(\beta) - f_L'(\beta)|$. If $0 \le \beta < h$, the sign $\sigma = +1$ gives $f_L'(\beta) - P'(\beta) \le (1 + \frac12 C_1 e^{C_1}) m(\beta)$, while for the opposite direction integrating~\eqref{eq:s5-curv} from $0$ to $\beta$ using~\eqref{eq:s5-gronwall} gives
\begin{equation}\label{eq:s5-small-beta}
 P'(\beta)
 \le P'(0) + C_1 e^{C_1} \frac{\beta}{h} m(\beta)
 = d\, m(0)^2 + C_1 e^{C_1} \frac{\beta}{h} m(\beta)
 \le (d S + C_1) e^{C_1} m(\beta).
\end{equation}
Here the middle equality uses that at $b = 0$ the Gibbs density $\bigotimes_i e^{h Z_i} / (\Tr e^{h Z})^N$ is a product of identical single-site states with $\langle X_i \rangle_{0,h} = \langle B_i \rangle_{0,h} = 0$ and $\langle Z_i \rangle_{0,h} = m(0)$, so every nearest-neighbor bond (which connects two distinct sites also at $L = 2$) has $\langle A_e \rangle_{0,h} = m(0)^2$; the final step uses $m(0) \le S$, $m(0) \le e^{C_1} m(\beta)$ (since $|0 - \beta| = \beta < h$), and $\beta/h < 1$. Because $f_L$ is convex and $f_L'(0) = N^{-1}\Tr(T)/(2S+1)^N = 0$, we have $f_L'(\beta) \ge 0$ and hence $P'(\beta) - f_L'(\beta) \le P'(\beta) \le (dS + C_1)e^{C_1} m(\beta)$. Dividing both cases by $d$ and setting $C_{S,d} := \max\{C_1, d^{-1}(1 + \frac12 C_1 e^{C_1}), d^{-1}(dS + C_1) e^{C_1}\}$ proves~\eqref{eq:s5-lin-energy}.
\end{proof}

\begin{remark}
On general bipartite graphs, the linear scaling in~\eqref{eq:s5-lin-energy} cannot be sharpened to a universal $C = 2$ quadratic energy bound: Proposition~\ref{prop:sharp-star} in Appendix~\ref{app:sharpness} constructs an explicit refutation on the star graph $K_{1,49}$.
\end{remark}

\subsection{Uniqueness of the zero-field critical KMS state across all finite periods}\label{subsec:uniqueness}

We now establish the uniqueness portion of Theorem~\ref{thm:C}.

\begin{theorem}[Uniqueness across all finite spatial periods; Theorem~\ref{thm:C}, uniqueness part]\label{thm:unique-kms}
For the unit nearest-neighbor quantum Heisenberg antiferromagnet on $\Z^d$ ($d \ge 1$) of finite spin $S \in \{\frac12, 1, \frac32, \dots\}$, let $0 < \beta_* < \infty$ satisfy $a(\beta_*) = 0$. Then the zero-field $\Gamma$-periodic KMS state at $\beta_*$ exists and is unique, and every zero-field KMS state invariant under any finite-index subgroup of $\Z^d$ equals this same state $\rho$. Moreover, $\rho$ is invariant under all lattice translations in $\Z^d$ and under the full physical rotation group $SO(3)$. In particular, for every $d \ge 3$ and every finite $S \ge \frac12$, these conclusions hold at $\beta_* = \beta_N \in (0,\infty)$ by Theorem~\ref{thm:B}.
\end{theorem}

The remainder of this subsection carries out the proof of Theorem~\ref{thm:unique-kms} in four modular steps: empty-block influence bounds for one slice of local pulses (Proposition~\ref{prop:pulse-influence}), averaged pulse comparison (Lemma~\ref{lem:pulse-avg}), zero-field variational comparison and equilibrium of single-slice limits (Proposition~\ref{prop:var-compare} and Lemma~\ref{lem:slice-eq}), and determination of all real symmetric and purely imaginary local expectations (Proposition~\ref{prop:real-sym} and Lemma~\ref{lem:ergodic-T}). Throughout, we fix $\beta = \beta_* \in (0, \infty)$ with $a(\beta_*) = 0$ and write $K_0 := \beta T$.

\subsubsection*{One slice of local pulses and stopping-time influence bounds}

Choose a finite block $D \subset \Z^d$ and an even integer $q$ large enough that the translates $D' = D + x$ ($x \in q\Z^d$) are pairwise disjoint and each lies inside its own translate of a fixed $q$-cell. On an even torus $\Lambda_L$ with $q \mid L$, let $n := N / q^d$ be the number of translates $D'$. For $0 < h \le 1$, define the single-slice physical reference density and state by
\begin{equation}\label{eq:s5-ref-state}
 R_{L, h} := \frac{e^{hM/2} e^{\beta T} e^{hM/2}}{\mathcal Z(\varnothing)},
 \qquad
 \mathcal Z(\varnothing) := \Tr(e^{\beta T} e^{hM}),
 \qquad
 \rho_{L, h}(B) := \Tr(R_{L, h} B).
\end{equation}
For any physical density $R$, its $2S$-qubit embedding is $V R V^*$, and we write $\widehat\rho(B) := \rho(V^* B V)$ for qubit observables $B$.

A labelled configuration $\mathcal D$ selects $k = |\mathcal D|$ of the $n$ blocks $D'$ and assigns to each chosen block a label from a fixed finite list of qubit pulse products
\begin{equation}\label{eq:s5-pulse}
 P_{D'} = \bigotimes_{a \in D' \times \{1,\dots,r\}} P_a,
 \qquad
 P_a = e^{x_a X_a} e^{z_a Z_a} e^{y_a X_a},
 \qquad
 x_a, y_a \in \R,\quad z_a > 0.
\end{equation}
Note that $P_a^{\mathsf T} = e^{y_a X_a} e^{z_a Z_a} e^{x_a X_a}$ is of the same form, so transposes may be included in the fixed list. Define the unnormalized configuration trace
\begin{equation}\label{eq:s5-ZD}
 \mathcal Z(\mathcal D)
 := \Tr\Bigl[\mathsf P e^{\beta \widehat T} e^{h \widehat M/2}
    \Bigl(\prod_{D' \in \mathcal D} P_{D'}\Bigr) e^{h \widehat M/2}\Bigr]
  = \mathcal Z(\varnothing)\,\widehat\rho_{L, h}\Bigl(\prod_{D' \in \mathcal D} P_{D'}\Bigr),
\end{equation}
where the notation $D' \in \mathcal D$ suppresses the block label. Notice that there is only a single symmetric projection $\mathsf P$ adjacent to $e^{\beta \widehat T}$: because the blocks are disjoint and $V = \bigotimes_i V_i$, each occupied block is compressed as a whole to $V_{D'}^* P_{D'} V_{D'}$ (inserting $\mathsf P$ between separate factors of~\eqref{eq:s5-pulse} would in general alter the trace). In the product $X$-eigenbasis, $\mathsf P$, $e^{\beta \widehat T}$, $e^{h \widehat M/2}$, and every $P_a$ (for all $z_a \ge 0$) have nonnegative entries and strictly positive diagonal, so $\mathcal Z(\mathcal D) > 0$.

For an empty block $D' \notin \mathcal D$ and a qubit matrix $B$ supported on $D$ (translated to $B_{D'}$ on $D'$), denote by $b_{D'}(\mathcal D; B)$ the ratio to~\eqref{eq:s5-ZD} obtained by inserting $B_{D'}$ at the center of $D'$ between the two field halves $e^{h \widehat M/2}$. A physical matrix $B$ on $D$ is tested via $V_{D'} B_{D'} V_{D'}^*$, whose reference value at $\mathcal D = \varnothing$ is $\rho_{L, h}(B_{D'})$. Although $b_{D'}(\mathcal D; \cdot)$ need not be a positive functional on general positive operators, it is nonnegative on $X$-basis matrix units and satisfies the following truncated influence bound.

\begin{proposition}[Stopping-time empty-block influence bound]\label{prop:pulse-influence}
Uniformly in $L$ ($q \mid L$), $h \in (0, 1]$, and the labelled configuration $\mathcal D$, for every qubit matrix $B$ supported on $D$,
\begin{equation}\label{eq:s5-influence}
 \sum_{D' \notin \mathcal D} \min\!\bigl(1,\, |b_{D'}(\mathcal D; B) - \widehat\rho_{L, h}(B_{D'})|\bigr)
 \le C_{B, D}\frac{|\mathcal D|}{h},
\end{equation}
where $C_{B, D} < \infty$ depends only on $B, D, S, q, \beta$, and the fixed finite pulse list.
\end{proposition}

\begin{proof}
\emph{Proof strategy.}
Starting from the empty configuration $\mathcal D = \varnothing$, we grow the occupied qubit pulses one scalar parameter at a time, always growing the positive $Z$-parameter before the two flanking $X$-parameters. Along this path, a pulse Ward identity and entrywise $ZP/PZ$ bounds control the total integrated kernel $\int T_{b, (a,\mathrm{center})}\,|du|$ on all finally empty blocks by $O(|\mathcal D|/h)$. On each empty block independently we track a spanning algebra of words up to a stopping time where any tracked moment changes by $1$; until that stopping time the single-letter correlation bound of Theorem~\ref{thm:multi-order} and Corollary~\ref{cor:qubit-lift} bounds every tracked derivative without requiring any bound on the growing qubit's mean or mixed moments.

Starting from $\mathcal D = \varnothing$, construct $\mathcal D$ by growing one qubit $a \in D' \times \{1,\dots,r\}$ at a time across the occupied blocks $D' \in \mathcal D$: first increase its $Z$-parameter linearly from $0$ to $z_a > 0$ (inserting $e^{u Z_a}$ at the center of qubit $a$), and then grow the left $X$-parameter from $0$ to $x_a$ and the right $X$-parameter from $0$ to $y_a$ on the respective outer sides of $e^{z_a Z_a}$ inside $e^{h Z_a/2}(\cdots)e^{h Z_a/2}$. Let $u$ denote the currently varying scalar parameter, and let $b$ denote the slot of its derivative insertion (for $Z$-growth, the center of $e^{u Z_a}$; for left or right $X$-growth, the outer left or right end of the growing $X$-factor, immediately adjacent to $e^{h Z_a/2}$). Write normalized ordered brackets $\langle\,\cdot\,\rangle$ for the current slice trace, which remains strictly positive throughout the path.

Because the global physical rotation generator $\widehat{\mathcal X} = \sum_{i,a} \eta_i X_{ia}$ commutes with $\mathsf P$, $e^{\beta \widehat T}$, and all $X$-factors, only the $Z$-segments $e^{\lambda Z_a}$ ($\lambda \ge 0$) currently present in the trace contribute to the commutator with $\widehat{\mathcal X}$. Let $\Pi$ denote the cyclic trace product~\eqref{eq:s5-ZD} at the current point along the growth path, and $\Pi(Q_b)$ the same product with $Q_b$ inserted at slot $b$. Using $[\widehat{\mathcal X}, e^{\lambda Z_a}] = \int_0^\lambda e^{v Z_a} Q_a e^{(\lambda - v) Z_a}\,dv$ and $[\widehat{\mathcal X}, Q_b] = Z_b$ from~\eqref{eq:s5-comm}, expanding $0 = \Tr[\widehat{\mathcal X}, \Pi(Q_b)]$ and subtracting $\langle Q_b \rangle$ times the normalized expansion of $0 = \Tr[\widehat{\mathcal X}, \Pi]$ yields the pulse Ward identity
\begin{equation}\label{eq:s5-pulse-ward}
 \langle Z_b \rangle
 = \sum_{(a, \lambda) \in \mathcal S_Z} \int_0^\lambda T_{b, (a, v)}\,dv \ge 0,
\end{equation}
where $\mathcal S_Z$ lists every current $Z$-segment with its location and length $\lambda$, the coordinate $v \in [0, \lambda]$ inserts $Q_a$ between $e^{v Z_a}$ and $e^{(\lambda - v) Z_a}$, and $T_{b, (a, v)} = -\langle Q_b, Q_{(a, v)} \rangle_c \ge 0$ by Corollary~\ref{cor:qubit-lift} (Theorem~\ref{thm:multi-order}).

On any qubit $a$ belonging to a finally empty block ($D' \notin \mathcal D$), all other slice factors (including the insertion at $b$) act on disjoint qubits, so the two field halves combine into a single segment $e^{h Z_a}$. By~\eqref{eq:s5-comm}, $\operatorname{ad}_{Z_a}^2(Q_a) = [Z_a, [Z_a, Q_a]] = Q_a$, whence $e^{w \operatorname{ad}_{Z_a}}(Q_a) = \cosh(w)\, Q_a + \sinh(w)\,[Z_a, Q_a]$. Integrating over $[-h/2, h/2]$ cancels the odd $\sinh(w)$ term and gives the exact $Z$-segment identity
\begin{equation}\label{eq:s5-z-seg}
 \int_0^h e^{v Z_a} Q_a e^{(h - v) Z_a}\,dv
 = e^{h Z_a/2} \Bigl(\int_{-h/2}^{h/2} e^{w \operatorname{ad}_{Z_a}}(Q_a)\,dw\Bigr) e^{h Z_a/2}
 = 2\sinh(h/2)\, e^{h Z_a/2} Q_a e^{h Z_a/2}.
\end{equation}
This applies to both terms of the covariance $T_{b, (a, v)}$. Retaining only the finally empty blocks in~\eqref{eq:s5-pulse-ward} and using $2\sinh(h/2) \ge h$ yields
\begin{equation}\label{eq:s5-empty-ward}
 h \sum_{a \text{ in finally empty blocks}} T_{b, (a, \mathrm{center})}
 \le \langle Z_b \rangle.
\end{equation}

We now bound the path integral of $|\langle Z_b \rangle|$. During $Z$-growth, $\frac{d}{du}\log\mathcal Z = \langle Z_b \rangle \ge 0$ with $du \ge 0$. During $X$-growth, $|\frac{d}{du}\log\mathcal Z| = |\langle X_b \rangle| \le \frac12$ because $X_b$ is diagonal with eigenvalues $\pm \frac12$ and all remaining trace entries are nonnegative. To bound $\langle Z_b \rangle$ during $X$-growth, recall that $z = z_a > 0$ has already been grown to its full positive value. In the one-qubit $X$-eigenbasis ($\sigma, \tau \in \{\pm 1\}$), the matrix $P = e^{x X} e^{z Z} e^{y X}$ has entries $e^{(x\sigma + y\tau)/2} \cosh(z/2)$ for $\sigma = \tau$ and $e^{(x\sigma + y\tau)/2} \sinh(z/2)$ for $\sigma = -\tau$. Left (resp.\ right) multiplication by $Z$ swaps rows (resp.\ columns) and multiplies by $\frac12$. Since $\tanh(z/2) \le 1 \le \coth(z/2)$ for $z > 0$, we obtain the entrywise bounds
\begin{equation}\label{eq:s5-ZP}
 Z P \le_{\mathrm{ent}} \tfrac12 e^{|x|} \coth(z/2)\, P,
 \qquad
 P Z \le_{\mathrm{ent}} \tfrac12 e^{|y|} \coth(z/2)\, P.
\end{equation}
Because the slot $b$ sits at the outer left (resp.\ right) end of the growing $X$-factor and all other factors in the trace are entrywise nonnegative, \eqref{eq:s5-ZP} gives $0 \le \langle Z_b \rangle \le C$ uniformly along the compact $X$-intervals of the fixed pulse list (this is precisely why $z_a > 0$ is grown first). At the endpoint of the path, \eqref{eq:s5-ZD} gives $\log[\mathcal Z(\mathcal D)/\mathcal Z(\varnothing)] \le k \log\max(1, \max_\ell \|P_\ell\|) \le C k$. Since the total length of all $X$-intervals is $O(k)$ and their log-derivative has modulus at most $\frac12$, subtracting the signed $X$-increments bounds the sum of all $Z$-growth integrals $\int_{Z\text{-steps}} \langle Z_b \rangle\,du$ by $C k$. Adding the bound from~\eqref{eq:s5-ZP} across all $X$-intervals gives
\begin{equation}\label{eq:s5-path-var}
 \int_{\mathrm{path}} |\langle Z_b \rangle|\, |du| \le C k,
\end{equation}
requiring no pointwise bound at the start ($u = 0$) of any $Z$-interval.

Finally, on each finally empty block $D' \notin \mathcal D$, choose a common finite list of center words in the qubit operators $\{X_a, Z_a, Q_a\}$ ($a \in D' \times \{1,\dots,r\}$) whose linear span is the full qubit matrix algebra on $D'$, closed under taking all subwords and all choices of charged letters $Q_a \pm X_a, Q_a \pm Z_a$ on the same slots (with a fixed slot ordering for repeated qubits). Such a list exists because $\frac12 I \pm X_a$ are the two $X_a$-eigenprojectors and $(\frac12 I \pm X_a)(2 Z_a)(\frac12 I \mp X_a)$ give the off-diagonal matrix units on qubit $a$. At the start of the path ($\mathcal D = \varnothing$), every listed moment $m_U^{\mathrm{initial}}$ is evaluated in $\widehat\rho_{L, h}$, hence bounded in modulus by $\|U\|$. For each empty block $D'$ independently, stop tracking $D'$ at the first path time when some listed moment $m_U$ on $D'$ reaches $|m_U - m_U^{\mathrm{initial}}| = 1$. Until that stopping time, all listed output submoments on $D'$ (including all charged subwords) are bounded by a uniform constant $B_0$ depending only on $D$ and $S$. Differentiating a tracked moment $m_U$ along the path yields $\langle U, X_b \rangle_c$ or $\langle U, Z_b \rangle_c$. Applying the single-letter bound of Theorem~\ref{thm:multi-order} and Corollary~\ref{cor:qubit-lift}---which requires only the subword bound on $D'$ and no bound on the mean at $b$ or on mixed moments---yields
\begin{equation}\label{eq:s5-deriv-track}
 \left|\frac{d}{du} m_U\right|
 \le C \sum_{a \in D' \times \{1,\dots,r\}} T_{b, (a, \mathrm{center})},
\end{equation}
since omitting other output letters collapses repeated slots on a qubit $a$ to the same center position with bounded multiplicity. Summing~\eqref{eq:s5-deriv-track} over all tracked words and all currently unstopped blocks $D' \notin \mathcal D$, and integrating over the path using~\eqref{eq:s5-empty-ward} and~\eqref{eq:s5-path-var}, shows that the sum of total variations of all tracked moments up to their per-block stopping times is at most $C' k / h$. Because each tracked moment is continuous and piecewise smooth along the path (with $\mathcal Z > 0$), every stopped block expends variation at least $1$, paying for its truncated contribution $1$, while on every unstopped block the final deviation of $m_U$ is bounded by its variation. Expanding $B$ as a fixed linear combination of the tracked words proves~\eqref{eq:s5-influence}.
\end{proof}

\subsubsection*{Averaging the pulses and one-sided matrix comparison}

Choose a real symmetric qubit matrix $\widetilde F$ and its physical compression $F$ of the form
\begin{equation}\label{eq:s5-F}
 \widetilde F = \sum_\ell c_\ell P_\ell = \widetilde F^{\mathsf T},
 \qquad c_\ell \ge 0,
 \qquad F := V_D^* \widetilde F V_D,
\end{equation}
where each $P_\ell$ is a block pulse product~\eqref{eq:s5-pulse} (in particular, a product plus its transpose is allowed). Fix this representation whenever constants depend on $F$. For $s \ge 0$ with $s\|F\| \le \frac12$, set
\begin{equation}\label{eq:s5-Us}
 U_s := \prod_{D'} (I + s F_{D'}),
 \qquad
 Q_L(h, s) := N^{-1} \log\Tr\bigl(e^{\beta T} e^{hM/2} U_s e^{hM/2}\bigr).
\end{equation}
Because $F$ is Hermitian and $s\|F\| \le \frac12$, the commuting block factors $I + s F_{D'}$ are strictly positive definite. Denote by $U_s^{(-D)} := \prod_{D' \neq D} (I + s F_{D'})$ the product omitting the target block $D$, and define the real physical states $\eta_{L, h, s}$ and $\sigma_{L, h, s}$ with densities
\begin{equation}\label{eq:s5-eta-sigma}
 \frac{(U_s^{(-D)})^{1/2} R_{L, h} (U_s^{(-D)})^{1/2}}{\rho_{L, h}(U_s^{(-D)})}
 \qquad\text{and}\qquad
 \frac{U_s^{1/2} R_{L, h} U_s^{1/2}}{\rho_{L, h}(U_s)},
\end{equation}
respectively. Both states are real in the physical $X$-basis, and $\sigma_{L, h, s}$ is $q\Z^d$-periodic.

\begin{lemma}[One-sided matrix comparison]\label{lem:pulse-avg}
For every $s \ge 0$ with $s\|F\| \le \frac12$ and every qubit $X$-basis matrix unit $E_{ab} = |a\rangle_X \langle b|$ on $D$,
\begin{equation}\label{eq:s5-one-sided}
 \widehat\eta_{L, h, s}(E_{ab}) \ge \widehat\rho_{L, h}(E_{ab}) - C_F \frac{s}{h}.
\end{equation}
The same lower bound holds for every physical $X$-basis matrix unit on $D$ (with a possibly larger constant $C_F$). In either space, the corresponding diagonal entries differ in absolute value by at most $C_F s / h$. Moreover,
\begin{equation}\label{eq:s5-Q-deriv}
 0 \le \eta_{L, h, s}(F) \le \|F\|,
 \qquad
 \partial_s Q_L(h, s) = q^{-d} \frac{\eta_{L, h, s}(F)}{1 + s\,\eta_{L, h, s}(F)}.
\end{equation}
\end{lemma}

\begin{proof}
Expand $U_s = \prod_{D'} (I + s V_{D'}^* \widetilde F_{D'} V_{D'})$ via~\eqref{eq:s5-F}. Disjointness of blocks allows separate whole-block compression, giving the nonnegative trace weights $\mathcal Z(\mathcal D) \prod_{D' \in \mathcal D} s c_{\ell(D')}$. Normalize these weights to a probability law $\mathbb P$ on labelled configurations $\mathcal D$. Summing weights over $\mathcal D$ omitting $D$ gives the trace with $U_s^{(-D)}$, and since any observable on $D$ commutes with $(U_s^{(-D)})^{1/2}$, cyclicity yields
\begin{equation}\label{eq:s5-cond-exp}
 \E[b_D(\mathcal D; B) \mid D \notin \mathcal D] = \widehat\eta_{L, h, s}(B),
 \qquad
 a_0 := \mathbb P(D \notin \mathcal D) = \frac{1}{1 + s\,\eta_{L, h, s}(F)},
\end{equation}
because restoring $(I + s F_D)$ multiplies the empty-target trace by $1 + s\,\eta_{L, h, s}(F)$. Taking $B = \widetilde F$ gives $\eta_{L, h, s}(F) = \widehat\eta_{L, h, s}(\widetilde F) \ge 0$ by entrywise nonnegativity, while $\eta_{L, h, s}(F) \le \|F\|$ since $\eta_{L, h, s}$ is a state. Differentiating $Q_L(h, s)$ one block factor at a time and using $q\Z^d$-periodicity of $R_{L, h}$ with $n/N = q^{-d}$ gives~\eqref{eq:s5-Q-deriv}. Since $s\|F\| \le \frac12$, we have $a_0 \ge \frac23$ and $\E|\mathcal D| = n(1 - a_0) \le n s \|F\|$.

For any qubit $X$-basis matrix unit $E = E_{ab}$, entrywise nonnegativity gives $b_D(\mathcal D; E) \ge 0$ and $0 \le \widehat\rho_{L, h}(E) \le 1$, so
\begin{equation}\label{eq:s5-trunc-diff}
 \widehat\rho_{L, h}(E) - b_D(\mathcal D; E)
 \le \min\!\bigl(1,\, |b_D(\mathcal D; E) - \widehat\rho_{L, h}(E)|\bigr).
\end{equation}
Summing~\eqref{eq:s5-trunc-diff} over all empty blocks $D' \notin \mathcal D$, taking the expectation under $\mathbb P$, and invoking Proposition~\ref{prop:pulse-influence}, \eqref{eq:s5-cond-exp}, and block periodicity gives
\[
 n a_0 \bigl[\widehat\rho_{L, h}(E) - \widehat\eta_{L, h, s}(E)\bigr]
 \le C_{E, D}\frac{\E|\mathcal D|}{h}
 \le C_{E, D}\|F\|\frac{ns}{h}.
\]
Dividing by $n a_0 \ge \frac23 n$ proves~\eqref{eq:s5-one-sided}. Lifting a physical $X$-basis matrix unit $E_{ij}$ via $V_D E_{ij} V_D^*$ expresses it as an entrywise nonnegative linear combination of qubit $X$-basis matrix units by~\eqref{eq:s5-V}, giving the physical lower bound. Finally, since the diagonal entries in either space sum to $1$ in both states, the deficit bound on all other diagonal entries bounds the excess of any single diagonal entry, yielding the two-sided diagonal estimate.
\end{proof}

\subsubsection*{Single-slice pressure comparison and equilibrium of slice limits}

To relate the single-slice functional $Q_L(h, s)$ to zero-field equilibrium states, we invoke the standard Golden--Thompson inequality together with the unified single-slice transfer estimate of Lemma~\ref{lem:transfer} (Appendix~\ref{app:transfer}): for $K_0 = \beta T$ on an even torus $\Lambda_L$ and any self-adjoint sum $B = \sum_j B_j$ with summands $B_j$ supported on \emph{pairwise disjoint} blocks satisfying $\sup_j \|B_j\| \le u \le 1$,
\begin{equation}\label{eq:s5-slice-transfer}
 \log \Tr e^{K_0 + B}
 \le \log \Tr(e^{K_0} e^B)
 \le \log \Tr e^{K_0 + B} + C N u^2,
\end{equation}
where $C < \infty$ depends only on $\beta, S, d$ and is \emph{strictly independent of the block size}. Indeed, because the blocks are pairwise disjoint, every nearest-neighbor bond $e = \{i,j\}$ intersects at most two blocks, so the active exponent $D_e = \sum_{k : \supp B_k \cap e \neq \varnothing} B_k$ conjugating $\beta A_e$ in Lemma~\ref{lem:transfer} satisfies $\|D_e\| \le 2u \le 2$ regardless of the size of the blocks; the symmetrized conjugation remainder per bond is at most $\frac12 e^{2u} \beta \|A_e\| (2u)^2 \le C' u^2$, and summing over all $dN$ bonds yields~\eqref{eq:s5-slice-transfer}.

\begin{proposition}[Zero-field variational pulse comparison]\label{prop:var-compare}
There exists a common sequence $(L_j, h_j)$ with $h_j \downarrow 0$, $L_j \to \infty$, and $2j! \mid L_j$ along which $\rho_{L_j, h_j}$ converges locally to a real $\Gamma$-periodic state $\rho$, such that for every finite block $D$, every $F = V_D^* \widetilde F V_D$ as in~\eqref{eq:s5-F}, every admissible even period $q$, and every $\omega \in \Eq_q(K_0)$,
\begin{equation}\label{eq:s5-var-cmp}
 \omega(F) \le \liminf_{j \to \infty} \frac{1}{t(h_j)} \int_0^{t(h_j)} \eta_{L_j, h_j, s}(F)\,ds,
 \qquad
 t(h) := \sqrt{h\bigl[p(\beta, h) - p(\beta, 0) + h^2\bigr]}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Proof strategy.}
Choosing a single volume sequence with $2j! \mid L_j$ accommodates every finite spatial period simultaneously, while the scale $t(h)$ satisfies $t(h)/h \to 0$ and $h^2 = o(t(h))$ whenever $a(\beta) = 0$. Comparing $Q_L(h, 0)$ from above by the transfer bound~\eqref{eq:s5-slice-transfer} and $Q_L(h, t)$ from below by Golden--Thompson and the variational principle tested on $\omega$ isolates $\omega(F)$ upon integrating~\eqref{eq:s5-Q-deriv}.

Put $\alpha(h) := p(\beta, h) - p(\beta, 0) + h^2$. By evenness and convexity in $h$, $\alpha(h) \ge h^2$, while $a(\beta) = 0$ gives $\alpha(h) = o(h)$ as $h \downarrow 0$. Hence
\begin{equation}\label{eq:s5-t-scale}
 \frac{t(h)}{h} = \frac{\alpha(h)}{t(h)} = \sqrt{\frac{\alpha(h)}{h}} \longrightarrow 0,
 \qquad
 h^2 = o(t(h))
 \qquad (h \downarrow 0).
\end{equation}
Fix any sequence $h_j \downarrow 0$ in $(0, 1]$. For each $j$, pick $L_j$ a multiple of $2j!$ sufficiently large that $1/L_j$, $|p_{L_j}(\beta, 0) - p(\beta, 0)|$, and $|p_{L_j}(\beta, h_j) - p(\beta, h_j)|$ are all at most $t(h_j)/j$. Every fixed even period $q$ divides $L_j$ for all $j \ge q/2$. By weak-$*$ compactness of states on $\Alg$, pass to a subsequence along which $\rho_{L_j, h_j}$ converges locally to a state $\rho$; since every $\rho_{L_j, h_j}$ is real in the physical $X$-basis and $\Gamma$-periodic, so is $\rho$. Retain this single sequence for all comparisons below.

Fix $D, F, q$, and $\omega \in \Eq_q(K_0)$, and write $h = h_j$, $L = L_j$, $t = t(h_j)$ for sufficiently large $j$ (so $q \mid L$ and $t\|F\| \le \frac12$). Applying the upper bound of~\eqref{eq:s5-slice-transfer} with $B = hM = \sum_i h Z_i$ (single-site blocks of norm $\le Sh \le 1$ for small $h$) and~\eqref{eq:s5-t-scale} gives
\begin{equation}\label{eq:s5-Q0}
 Q_L(h, 0) \le p_L(\beta, h) + C h^2 = p(\beta, 0) + o(t).
\end{equation}
At $s = t$, set $B_t := \log(e^{hM/2} U_t e^{hM/2})$, which splits over the disjoint blocks $D'$ and the leftover single sites $i \notin \bigcup D'$. On each block $D'$ with $M_{D'} := \sum_{i \in D'} Z_i$, the exponential and logarithm series near the identity yield in operator norm
\[
 \log\bigl(e^{h M_{D'}/2}(I + t F_{D'}) e^{h M_{D'}/2}\bigr)
 = h M_{D'} + t F_{D'} + O_F\bigl((h + t)^2\bigr),
\]
while each leftover site contributes $h Z_i$. Applying the Golden--Thompson lower bound in~\eqref{eq:s5-slice-transfer} (valid for every self-adjoint $B_t$) and the finite-volume Gibbs variational principle~\eqref{eq:s5-gibbs} to the restriction of $\omega$ to an aligned cube of side $L$ composed of whole $q$-cells (each containing its block $D'$ strictly inside it): the restriction has entropy per site at least $s(\omega)$, its periodic exchange expectation differs from $N e_{K_0}(\omega)$ by $O(L^{d-1})$ (only boundary bonds wrap across opposite faces), its expectation of $h M$ vanishes by~\eqref{eq:s5-mag}, and there are $N/q^d$ translates of $F$. Consequently,
\begin{equation}\label{eq:s5-Qt}
 Q_L(h, t) \ge s(\omega) + e_{K_0}(\omega) + t q^{-d} \omega(F) - C_F(h + t)^2 - O(1/L)
           = p(\beta, 0) + t q^{-d} \omega(F) - o(t),
\end{equation}
since $s(\omega) + e_{K_0}(\omega) = p(\beta, 0)$ and $(h + t)^2 + L^{-1} = o(t)$. Subtracting~\eqref{eq:s5-Q0} from~\eqref{eq:s5-Qt} and integrating~\eqref{eq:s5-Q-deriv} using $0 \le \eta(F)/(1 + s\eta(F)) \le \eta(F)$ yields
\[
 t q^{-d}\omega(F) - o(t) \le q^{-d} \int_0^t \eta_{L, h, s}(F)\,ds.
\]
Dividing by $t q^{-d}$ and taking $\liminf_{j \to \infty}$ proves~\eqref{eq:s5-var-cmp}.
\end{proof}

\begin{lemma}[Equilibrium of single-slice limits]\label{lem:slice-eq}
Every local limit of the reference state $\rho_{L, h}$ as $h \to 0$ and $L \to \infty$ (even $L$) belongs to $\Eq_\Gamma(K_0)$. More generally, for fixed $D, F, q$, every local limit of either $\eta_{L, h, s}$ or $\sigma_{L, h, s}$ as $h, s \to 0$ and $L \to \infty$ ($q \mid L$) belongs to $\Eq_q(K_0)$. In particular, this holds for arbitrary choices $0 \le s \le t(h)$ along the sequence of Proposition~\ref{prop:var-compare}.
\end{lemma}

\begin{proof}
\emph{Proof strategy.}
Because deleting one block perturbs the state by $O_F(s)$ in norm, it suffices to verify equilibrium for the $q\Z^d$-periodic full state $\sigma_{L, h, s}$. Applying Jensen's inequality to a periodic test interaction $v C_\Lambda$ on disjoint large $l$-cells and invoking the block-size-independent transfer bound~\eqref{eq:s5-slice-transfer} bounds the directional expectation $e_{D_l}(\nu)$ by the right derivative of $p(K_0 + v D_l)$ at $v = 0$; letting $l \to \infty$ and separating via compact convexity forces $\nu \in \Eq_q(K_0)$.

Restoring the deleted target factor relates $\sigma_{L, h, s}$ and $\eta_{L, h, s}$ on the full torus via
\[
 \sigma_{L, h, s}(B)
 = \frac{\eta_{L, h, s}\bigl((I + s F_D)^{1/2} B (I + s F_D)^{1/2}\bigr)}{1 + s\,\eta_{L, h, s}(F_D)}.
\]
Since $\|(I + s F_D)^{1/2} - I\| \le C_F s$ and $0 \le \eta_{L, h, s}(F_D) \le \|F\|$, the two states differ by $O_F(s)$ in norm. It therefore suffices to treat the $q\Z^d$-periodic state $\sigma_{L, h, s}$ (including $s = 0$, where $\rho_{L, h}$ corresponds to $q = 2$ and $F = 0$). Let $\nu$ be a local limit of $\sigma_{L, h, s}$; clearly $\nu$ is $q\Z^d$-periodic.

Fix a large cell side $l \in q\Z_{\ge 1}$ (a cube of whole $q$-cells, each containing its block translate). Let $C$ be a self-adjoint observable supported inside this $l$-cell, and repeat it once per $l$-cell to form an $l\Z^d$-periodic interaction $D_l$. On a torus $\Lambda_L$ ($q \mid L$, $L \ge l$), let $C_\Lambda$ be the sum of translates of $C$ over all disjoint whole $l$-cells packed into an aligned fundamental box of $\Lambda_L$, omitting a remainder of whole $q$-cells of relative volume $O_d(l/L)$ when $l \nmid L$. By $q\Z^d$-periodicity of $\sigma_{L, h, s}$, $N^{-1}\sigma_{L, h, s}(C_\Lambda) \to l^{-d}\nu(C)$. For any $v \in \R$, Jensen's inequality for the spectral distribution of $C_\Lambda$ under $\sigma_{L, h, s}$ gives
\begin{equation}\label{eq:s5-jensen}
 v\,\sigma_{L, h, s}(C_\Lambda)
 \le \log \sigma_{L, h, s}(e^{v C_\Lambda})
 = \log\Tr(e^{K_0} e^{B(v)}) - \log\Tr(e^{K_0} e^{B(0)}),
\end{equation}
where $e^{B(v)} := e^{hM/2} U_s^{1/2} e^{v C_\Lambda} U_s^{1/2} e^{hM/2}$ is positive definite and factors across the disjoint packed $l$-cells and the leftover $q$-cells. Fix $v > 0$ small enough (depending on $l, C$) that every disjoint block summand of $B(v)$ has norm $\le 1$ once $h, s$ are sufficiently small. On each packed $l$-cell, the positive definite factor equals $e^{v C}$ at $h = s = 0$, varies in norm by $O_{l, C, F}(h + s)$, and is uniformly bounded below by a positive scalar; since $\log$ is norm-Lipschitz on positive matrices bounded below by a fixed positive scalar (by the resolvent identity in the integral formula for $\log$), the block logarithm equals $v C + O_{l, C, F}(h + s)$ in norm. On each leftover $q$-cell, the block logarithm has norm $O_{q, F}(h + s)$.

In~\eqref{eq:s5-jensen}, the denominator per site is at least $p_L(\beta, 0) - O_{q, F}(h + s)$ by Golden--Thompson and~\eqref{eq:s5-gibbs}. For the numerator, apply the upper bound of~\eqref{eq:s5-slice-transfer} across the disjoint $l$-cells and leftover $q$-cells (with block norms $u = O_{l, C, F}(v + h + s) \le 1$) and then replace $B(v)$ by $v C_\Lambda$ via~\eqref{eq:s5-gibbs} at cost $O_{l, C, F}(h + s)$ per site. At fixed $l$ and $v$, cutting off the remainder of relative size $O_d(l/L)$ and wrapping the aligned cube of packed $l$-cells changes the log trace by $O_{l, C, v}(L^{d-1})$ (including missing site entropies), so $N^{-1}\log\Tr e^{K_0 + v C_\Lambda} \to p(K_0 + v D_l)$ as $L \to \infty$. Dividing~\eqref{eq:s5-jensen} by $N$ and passing to the local subsequence ($h, s \to 0$, $L \to \infty$) yields
\[
 v\, l^{-d}\nu(C) \le p(K_0 + v D_l) - p(K_0) + O_{l, C, F}(v^2).
\]
Dividing by $v > 0$ and letting $v \downarrow 0$ at fixed $l$ gives, by~\eqref{eq:s5-dir}, $e_{D_l}(\nu) \le \max_{\mu \in \Eq_l(K_0)} e_{D_l}(\mu)$.

Now take any $q\Z^d$-periodic finite-range self-adjoint direction $D_0$ (allowing overlaps). Inside each $l$-cell retain only those terms of $D_0$ wholly supported inside it, call their sum $C$, and repeat it periodically to form $D_l$. Only a boundary layer of fixed width is lost per $l$-cell, so every $l\Z^d$-periodic state $\mu$ satisfies $|e_{D_l}(\mu) - e_{D_0}(\mu)| \le C_{D_0}/l$. Moreover, $\max_{\mu \in \Eq_l(K_0)} e_{D_0}(\mu) = \max_{\mu \in \Eq_q(K_0)} e_{D_0}(\mu)$ (by inclusion in one direction and averaging over $q\Z^d / l\Z^d$ in the other). Letting $l \to \infty$ yields $e_{D_0}(\nu) \le \max_{\mu \in \Eq_q(K_0)} e_{D_0}(\mu)$. Taking $D_0 = \sum_{x \in q\Z^d} \tau_x B$ for every local self-adjoint $B$ gives $\nu(B) \le \max_{\mu \in \Eq_q(K_0)} \mu(B)$. Since $\Eq_q(K_0)$ is weak-$*$ compact and convex, finite-dimensional convex separation on local coordinates forces $\nu \in \Eq_q(K_0)$.
\end{proof}

\subsubsection*{Determination of all real symmetric local expectations}

\begin{proposition}[Real symmetric local expectations]\label{prop:real-sym}
Every periodic equilibrium state $\omega$ of $K_0$ agrees with the common reference limit $\rho$ of Proposition~\ref{prop:var-compare} on all real symmetric local matrices in the physical $X$-basis.
\end{proposition}

\begin{proof}
\emph{Proof strategy.}
On an arbitrary finite block $D$, we pin down the real symmetric part of the local density matrix in four stages. First, $Z$-regularized symmetric diagonal pulses isolate every qubit diagonal projector as $z \downarrow 0$ and $R \to \infty$, forcing equality of all physical $X$-basis diagonal probabilities (including interior weights for $S > \frac12$). Second, a physical second-axis $\pi/2$-rotation transfers diagonal equality to the entrywise strictly positive operator $G_D = \exp(\sum_{i \in D} Z_i)$. Third, equilibrium of single-slice limits (Lemma~\ref{lem:slice-eq}) pinches the one-sided deficits $d_{ij} = \eta_{L, h, s}(E_{ij}) - \rho_{L, h}(E_{ij})$ uniformly to zero against $G_D$, establishing $\omega(F) \le \rho(F)$ for every pulse sum $F$. Fourth, asymmetric $R$-scaled pulses isolate each symmetrized off-diagonal matrix unit to give $\Re\omega(E_{ij}) \le \rho(E_{ij})$, which a final pinch against $G_D$ upgrades to equality.

Fix a finite block $D \subset \Z^d$ and put $m := r |D|$ for the number of qubits in $D$. For any periodic equilibrium state $\omega$ to be compared with $\rho$, pick an even multiple $q$ of its period sufficiently large for the disjoint block construction; the single common sequence $(L_j, h_j)$ of Proposition~\ref{prop:var-compare} accommodates every such $q$ for large $j$.

\medskip
\noindent\textbf{Stage 1: Diagonal entries.}
For fixed $\mathbf x = (x_a)_{a \in D \times \{1,\dots,r\}} \in \R^m$ and $z > 0$, use~\eqref{eq:s5-F} with the single symmetric product
\[
 \widetilde F_z := e^{\sum_a x_a X_a / 2}\, e^{z \sum_a Z_a}\, e^{\sum_a x_a X_a / 2},
 \qquad
 H_{\mathbf x} := e^{\sum_a x_a X_a}.
\]
For $0 < z \le 1$, $\|\widetilde F_z - H_{\mathbf x}\| \le C_{\mathbf x, D} z$. Because $H_{\mathbf x}$ is diagonal in the qubit $X$-basis, the two-sided diagonal conclusion of Lemma~\ref{lem:pulse-avg} (applied to $F_z := V_D^* \widetilde F_z V_D$) gives at fixed $z, \mathbf x$,
\[
 \sup_{0 \le s \le t(h_j)} |\widehat\eta_{L_j, h_j, s}(H_{\mathbf x}) - \widehat\rho_{L_j, h_j}(H_{\mathbf x})|
 \le C_{z, \mathbf x, D}\frac{t(h_j)}{h_j} \longrightarrow 0
 \qquad (j \to \infty).
\]
In Proposition~\ref{prop:var-compare} for $F_z$, replacing $\widetilde F_z$ on both sides by $H_{\mathbf x}$ incurs error at most $2 C_{\mathbf x, D} z$. Passing first to $j \to \infty$ and then to $z \downarrow 0$ (no uniformity of $C_{z, \mathbf x, D}$ as $z \downarrow 0$ is needed) yields
\begin{equation}\label{eq:s5-diag-ineq}
 \omega(V_D^* H_{\mathbf x} V_D) \le \rho(V_D^* H_{\mathbf x} V_D).
\end{equation}
For any sign string $\xi \in \{\pm 1\}^m$, set $x_a = R\xi_a$ and divide by $e^{R m / 2}$. The diagonal entry on $\zeta \in \{\pm 1\}^m$ is $e^{-R\,\#\{a : \xi_a \neq \zeta_a\}}$, so $e^{-Rm/2} H_{R\xi} \to |\xi\rangle_X \langle \xi|$ in norm as $R \to \infty$. Hence~\eqref{eq:s5-diag-ineq} holds with $H_{\mathbf x}$ replaced by $|\xi\rangle_X \langle \xi|$ for every $\xi \in \{\pm 1\}^m$. Since $\sum_{\xi} V_D^* |\xi\rangle_X \langle \xi| V_D = V_D^* V_D = I$, equality must hold term by term. Summing over all strings $\xi$ with prescribed sitewise plus counts $\{S + m_i\}_{i \in D}$ recovers each physical diagonal projector by~\eqref{eq:s5-V}. Thus $\omega$ and $\rho$ agree on all physical $X$-basis diagonal probabilities, including all interior weights when $S > \frac12$.

\medskip
\noindent\textbf{Stage 2: A common strictly positive operator.}
Since $B_i = \widetilde S_i^2$ carries no sublattice sign, conjugation by $e^{i\frac{\pi}{2}\sum_i B_i}$ is a global physical rotation about the second axis, preserves $K_0$, commutes with all lattice translations, and maps $X_i \mapsto Z_i$ and $Z_i \mapsto -X_i$ (as $i[B_i, X_i] = Z_i$ and $i[B_i, Z_i] = -X_i$). Since $\rho \in \Eq_\Gamma(K_0)$ by Lemma~\ref{lem:slice-eq}, applying Stage~1 to the rotated equilibrium states shows that every two periodic equilibrium states agree on the expectation of
\begin{equation}\label{eq:s5-GD}
 G_D := \exp\!\Bigl(\sum_{i \in D} Z_i\Bigr),
 \qquad
 (G_D)_{ij} > 0 \quad \text{in the physical product } X\text{-basis}.
\end{equation}
Strict entrywise positivity holds because $Z_i$ has strictly positive adjacent entries between $|m\rangle_X$ and $|m \pm 1\rangle_X$, so each $e^{Z_i}$ is strictly positive entrywise and $G_D = \bigotimes_{i \in D} e^{Z_i}$. Here $i, j$ index physical $X$-basis configurations on $D$.

\medskip
\noindent\textbf{Stage 3: Uniform convergence of real deletion states.}
Fix any $F = V_D^* \widetilde F V_D$ as in~\eqref{eq:s5-F}. We claim that along $(L_j, h_j)$,
\begin{equation}\label{eq:s5-GD-conv}
 \sup_{0 \le s \le t(h_j)} |\eta_{L_j, h_j, s}(G_D) - \rho_{L_j, h_j}(G_D)| \longrightarrow 0
 \qquad (j \to \infty).
\end{equation}
Otherwise there exist $\varepsilon > 0$, a subsequence, and choices $s_j \in [0, t(h_j)]$ along which $|\eta_{L_j, h_j, s_j}(G_D) - \rho_{L_j, h_j}(G_D)| \ge \varepsilon$ and $\eta_{L_j, h_j, s_j}$ converges locally to a state $\nu$. By Lemma~\ref{lem:slice-eq}, $\nu \in \Eq_q(K_0)$, so Stage~2 forces $\nu(G_D) = \rho(G_D)$, a contradiction.

Set $d_{ij} := \eta_{L_j, h_j, s}(E_{ij}) - \rho_{L_j, h_j}(E_{ij})$ for physical $X$-basis matrix units $E_{ij}$ on $D$. Both states are real, and Lemma~\ref{lem:pulse-avg} yields $d_{ij} \ge -C_F t(h_j)/h_j$ uniformly for $0 \le s \le t(h_j)$. Meanwhile $\sum_{k,l} (G_D)_{kl} d_{kl} = \eta_{L_j, h_j, s}(G_D) - \rho_{L_j, h_j}(G_D) \to 0$ uniformly by~\eqref{eq:s5-GD-conv}. For each fixed pair $(i, j)$,
\[
 (G_D)_{ij} d_{ij}
 = \sum_{k, l} (G_D)_{kl} d_{kl} - \sum_{(k,l) \neq (i,j)} (G_D)_{kl} d_{kl}
 \le \left|\sum_{k, l} (G_D)_{kl} d_{kl}\right| + C_F \frac{t(h_j)}{h_j} \sum_{k, l} (G_D)_{kl}.
\]
Because $(G_D)_{ij} > 0$ and $t(h_j)/h_j \to 0$ by~\eqref{eq:s5-t-scale}, we obtain $\sup_{0 \le s \le t(h_j)} |d_{ij}| \to 0$ for every pair $(i, j)$. Consequently the right-hand side of~\eqref{eq:s5-var-cmp} equals $\rho(F)$, proving
\begin{equation}\label{eq:s5-omega-F}
 \omega(F) \le \rho(F)
 \qquad \text{for every fixed } F \text{ in~\eqref{eq:s5-F}}.
\end{equation}

\medskip
\noindent\textbf{Stage 4: Real off-diagonal entries.}
For any two physical $X$-basis configurations $i, j$ on $D$, select qubit sign strings $a, b \in \{\pm 1\}^m$ representing $i, j$, so that $V_D^* |a\rangle_X = \kappa_a |i\rangle_X$ and $V_D^* |b\rangle_X = \kappa_b |j\rangle_X$ with $\kappa_a, \kappa_b > 0$ by~\eqref{eq:s5-V}. Writing $H_a(R) := e^{R \sum_\alpha a_\alpha X_\alpha}$ (sum over the $m$ qubits in $D$), define $P_R := H_a(R)\, e^{\sum_\alpha Z_\alpha}\, H_b(R)$. For every finite $R > 0$, $\widetilde F_R := e^{-Rm}(P_R + P_R^{\mathsf T})$ is an admissible real symmetric pulse sum of the form~\eqref{eq:s5-F}. By the same diagonal isolation as in Stage~1,
\[
 e^{-Rm}(P_R + P_R^{\mathsf T})
 \longrightarrow \langle a | e^{\sum_\alpha Z_\alpha} | b \rangle_X \bigl(|a\rangle_X \langle b| + |b\rangle_X \langle a|\bigr)
 \qquad (R \to \infty)
\]
in norm, where the scalar $c_{ab} := \langle a | e^{\sum_\alpha Z_\alpha} | b \rangle_X$ is strictly positive. Compressing via $V_D^*(\cdot)V_D$ produces $c_{ab}\kappa_a\kappa_b (E_{ij} + E_{ji})$. Applying~\eqref{eq:s5-omega-F} to $F_R := V_D^* \widetilde F_R V_D$, letting $R \to \infty$, dividing by $2 c_{ab}\kappa_a\kappa_b > 0$, and using $\omega(E_{ij} + E_{ji}) = 2\Re\omega(E_{ij})$ and $\rho(E_{ij}) = \rho(E_{ji}) \in \R$ yields
\[
 \Re\omega(E_{ij}) \le \rho(E_{ij}) \qquad \text{for all } i, j.
\]
Summing these nonnegative deficits against $(G_D)_{ij} > 0$ gives
\[
 \sum_{i, j} (G_D)_{ij}\bigl[\rho(E_{ij}) - \Re\omega(E_{ij})\bigr]
 = \rho(G_D) - \Re\omega(G_D)
 = \rho(G_D) - \omega(G_D) = 0
\]
by Stage~2 (since $G_D$ is real symmetric). Strict positivity of $(G_D)_{ij}$ forces $\Re\omega(E_{ij}) = \rho(E_{ij})$ for every pair $(i, j)$. Since every real symmetric matrix on $D$ is a real linear combination of the operators $E_{ii}$ and $E_{ij} + E_{ji}$, $\omega$ and $\rho$ agree on all real symmetric local matrices.
\end{proof}

\subsubsection*{Purely imaginary observables and completion of Theorem~\ref{thm:unique-kms}}

\begin{lemma}[Vanishing ergodic second moment]\label{lem:ergodic-T}
For the reference limit $\rho$ of Proposition~\ref{prop:var-compare}, the equal-slice kernel $T_{ij} := \rho(Y_i Y_j)$ (where $Y_i = \eta_i B_i = i Q_i = R_i^2$) satisfies
\begin{equation}\label{eq:s5-ergodic-T}
 T_{ij} = \rho(Y_i Y_j) \ge 0 \quad (i, j \in \Z^d),
 \qquad
 \lim_{R \to \infty} \frac{1}{|B_R|^2} \sum_{i, j \in B_R} T_{ij} = 0
\end{equation}
along cubes $B_R = \{0, \dots, R-1\}^d$ of even side $R$ (unions of whole $2$-cells).
\end{lemma}

\begin{proof}
\emph{Proof strategy.}
Pointwise nonnegativity $T_{ij} \ge 0$ follows directly from Corollary~\ref{cor:qubit-lift} at the center of the unperturbed reference slice. To show that the box-averaged second moment vanishes, we project the $\Gamma$-averages of the cell magnetization $Y_0^{\mathrm{cell}}$ onto $\Gamma$-invariant vectors in the GNS Hilbert space of $\rho$ and decompose $\rho = \frac12(\nu_+ + \nu_-)$ into two $\Gamma$-periodic equilibrium states whose $Y_0^{\mathrm{cell}}$-expectations both vanish by $a(\beta_*) = 0$.

In the center of the unperturbed reference slice~\eqref{eq:s5-ref-state}, real symmetry of $R_{L, h}$ and skew-symmetry of $Q_i$ give $\rho_{L, h}(Q_i) = 0$. Applying Corollary~\ref{cor:qubit-lift} (Theorem~\ref{thm:multi-order}) at the center of~\eqref{eq:s5-ZD} with $\mathcal D = \varnothing$ (where only the single projection $\mathsf P$ is present and all unperturbed moments are bounded by operator norms in $\widehat\rho_{L, h}$) yields $-\widehat\rho_{L, h}(Q_{ia} Q_{jb}) = -\langle Q_{ia}, Q_{jb} \rangle_c \ge 0$ for distinct qubit slots (at a repeated site $i = j$, positivity of $Y_i^2$ also gives $\rho_{L, h}(Y_i^2) \ge 0$ directly). Summing over the $r$ qubits at sites $i$ and $j$ and passing to the local limit $\rho$ establishes $T_{ij} = -\rho(Q_i Q_j) = \rho(Y_i Y_j) \ge 0$ for all $i, j \in \Z^d$.

Put $C_2 = \{0, 1\}^d$, $Y_0^{\mathrm{cell}} := 2^{-d} \sum_{i \in C_2} Y_i$, and $Y_R^{\mathrm{av}} := |B_R|^{-1}\sum_{i \in B_R} Y_i$. Since $Y_i = R_i^2$ and $a(\beta_*) = 0$, \eqref{eq:s5-mag} implies that every $\Gamma$-periodic equilibrium state has zero $Y_0^{\mathrm{cell}}$-expectation; in particular $\rho(Y_R^{\mathrm{av}}) = 0$. Form the GNS Hilbert space $\Hilb_\rho$ by completing $\Alg_{\mathrm{loc}}$ modulo null vectors for the inner product $\langle B, C \rangle_\rho := \rho(B^* C)$. Since $\rho$ is $\Gamma$-periodic, translations $\tau_x$ ($x \in \Gamma$) act by unitaries $U_x$ on $\Hilb_\rho$. The cell averages $A_R = (R/2)^{-d}\sum_{x \in \Gamma \cap B_R} U_x$ are contractions, fix every $\Gamma$-invariant vector, and satisfy $\|A_R(v - U_y v)\|_\rho \to 0$ on every coboundary $v - U_y v$ (by the vanishing relative symmetric difference of $B_R$ and $B_R + y$); since the span of coboundaries is dense in the orthogonal complement of the $\Gamma$-invariant subspace, $Y_R^{\mathrm{av}} = A_R(Y_0^{\mathrm{cell}}) \to P Y_0^{\mathrm{cell}}$ strongly in $\Hilb_\rho$, where $P$ is the orthogonal projection onto $\Gamma$-invariant vectors. Hence
\begin{equation}\label{eq:s5-gns}
 \lim_{R \to \infty} \rho\bigl((Y_R^{\mathrm{av}})^2\bigr)
 = \|P Y_0^{\mathrm{cell}}\|_\rho^2
 = \lim_{R \to \infty} \rho(Y_R^{\mathrm{av}} Y_0^{\mathrm{cell}}).
\end{equation}

Fix $c > S$ and define two linear functionals on $\Alg_{\mathrm{loc}}$ by
\begin{equation}\label{eq:s5-nupm}
 \nu_\pm(B) := \lim_{R \to \infty} \rho\bigl((I \pm c^{-1} Y_R^{\mathrm{av}}) B\bigr).
\end{equation}
These limits exist by strong convergence of $Y_R^{\mathrm{av}}$ in $\Hilb_\rho$. Because $\|Y_R^{\mathrm{av}}\| \le S < c$ and $\rho(Y_R^{\mathrm{av}}) = 0$, the functionals $\nu_\pm$ are uniformly bounded and normalized ($\nu_\pm(I) = 1$). For any local $B$, the commutator $\|[Y_R^{\mathrm{av}}, B^*]\| \le 2S |\supp B|\,\|B\| / |B_R| \to 0$ as $R \to \infty$, so $\nu_\pm(B^* B) = \lim_R \rho\bigl(B^*(I \pm c^{-1} Y_R^{\mathrm{av}}) B\bigr) \ge 0$; thus $\nu_\pm$ extend to states on $\Alg$. Shifting $B_R$ by any $x \in \Gamma$ alters $Y_R^{\mathrm{av}}$ by $O(1/R)$ in norm, so $\nu_\pm$ are $\Gamma$-periodic. Since $\rho = \frac12(\nu_+ + \nu_-)$ lies in the extremal face $\Eq_\Gamma(K_0)$ (by Lemma~\ref{lem:slice-eq} and affinity of the mean entropy in~\eqref{eq:s5-var}), both $\nu_+$ and $\nu_-$ belong to $\Eq_\Gamma(K_0)$. Consequently $\nu_+(Y_0^{\mathrm{cell}}) = \nu_-(Y_0^{\mathrm{cell}}) = 0$ by~\eqref{eq:s5-mag}. Subtracting the two identities in~\eqref{eq:s5-nupm} at $B = Y_0^{\mathrm{cell}}$ yields $\lim_R \rho(Y_R^{\mathrm{av}} Y_0^{\mathrm{cell}}) = 0$. By~\eqref{eq:s5-gns}, expanding $(Y_R^{\mathrm{av}})^2$ proves~\eqref{eq:s5-ergodic-T}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unique-kms}]
\emph{Proof strategy.}
Existence of the $\Gamma$-periodic equilibrium state $\rho$ is supplied by Lemma~\ref{lem:slice-eq}, and Proposition~\ref{prop:real-sym} identifies every finite-period KMS state $\omega$ with $\rho$ on all real symmetric local matrices. For any purely imaginary Hermitian local matrix $O$, the two-word correlation bound of Theorem~\ref{thm:multi-order} and Lemma~\ref{lem:ergodic-T} force the second moment $\rho(\bar O_R^2)$ of sparse periodic averages $\bar O_R$ to vanish as $R \to \infty$; because $\bar O_R^2$ is real symmetric, Proposition~\ref{prop:real-sym} transfers this vanishing to $\omega(\bar O_R^2)$, killing $\omega(O)$ by Cauchy--Schwarz. Uniqueness then immediately upgrades $\Gamma$-periodicity of $\rho$ to full $\Z^d$-translation invariance.

By Lemma~\ref{lem:slice-eq} and the KMS--variational equivalence~\eqref{eq:s5-var}, the common reference limit $\rho$ of Proposition~\ref{prop:var-compare} is a $\Gamma$-periodic zero-field KMS state at $\beta_*$. Let $\omega$ be any zero-field KMS state invariant under a finite-index subgroup $H \le \Z^d$; then $\omega \in \Eq_q(K_0)$ for every even integer $q$ with $q\Z^d \le H$.

Every Hermitian local observable decomposes into its real symmetric part and its purely imaginary Hermitian part in the physical $X$-basis. By Proposition~\ref{prop:real-sym}, $\omega$ agrees with $\rho$ on all real symmetric local observables. It therefore remains to show that $\omega(O) = 0$ for every purely imaginary Hermitian local matrix $O$ (supported on a finite block $D$). Note that $\rho(O) = 0$ automatically, since $\rho$ is real in the physical $X$-basis and $O^{\mathsf T} = -O$.

For any two even translates $O_x = \tau_x O$ and $O_y = \tau_y O$ ($x, y \in \Gamma$) with disjoint support translates $D_x = D + x$ and $D_y = D + y$, we claim that
\begin{equation}\label{eq:s5-imag-cov}
 |\rho(O_x O_y)| \le C_O \sum_{i \in D_x,\, j \in D_y} T_{ij},
\end{equation}
with $C_O < \infty$ independent of $x$ and $y$. Indeed, lift $O_x$ and $O_y$ to the $2S$-qubit space as $V_{D_x} O_x V_{D_x}^*$ and $V_{D_y} O_y V_{D_y}^*$. Because $i V_{D_x} O_x V_{D_x}^*$ is real, each lifted matrix is $-i$ times a fixed real linear combination of qubit words in $\{X_a, Z_a, Q_a\}$ on $D_x$ and $D_y$ respectively (as in the proof of Proposition~\ref{prop:pulse-influence}). Because $D_x$ and $D_y$ are disjoint, compressing both blocks simultaneously against the single symmetric projection $\mathsf P$ in the unperturbed reference slice $\widehat\rho_{L, h}$ recovers $\rho_{L, h}(O_x O_y)$, while $\rho_{L, h}(O_x) = \rho_{L, h}(O_y) = 0$ by real symmetry and $O^{\mathsf T} = -O$. In the embedded reference state $\widehat\rho_{L, h}$, every qubit subword moment is uniformly bounded by its operator norm, independently of $x, y, L, h$. Applying the two-word correlation bound of Theorem~\ref{thm:multi-order} and Corollary~\ref{cor:qubit-lift}, summing the nonnegative qubit kernels over the $r$ qubits per site, and passing to the local limit $\rho$ establishes~\eqref{eq:s5-imag-cov}.

Choose an even integer $q$ with $q\Z^d \le H$ sufficiently large that the $q\Z^d$-translates of $D$ are pairwise disjoint. For even cube sides $R$, set $I_R := \{x \in q\Z^d : D + x \subset B_R\}$, $n_R := |I_R|$, and
\[
 \bar O_R := \frac{1}{n_R} \sum_{x \in I_R} O_x.
\]
Then $n_R / |B_R| \to q^{-d} > 0$ as $R \to \infty$. In the expansion of $\rho(\bar O_R^2)$, the $n_R$ diagonal terms ($x = y$) contribute at most $\|O\|^2 / n_R \to 0$. By disjointness of $\{D + x : x \in I_R\}$, nonnegativity of $T_{ij}$, and~\eqref{eq:s5-imag-cov}, the off-diagonal terms ($x \neq y$) contribute in absolute value at most
\[
 \frac{C_O}{n_R^2} \sum_{\substack{x, y \in I_R \\ x \neq y}} \sum_{i \in D_x,\, j \in D_y} T_{ij}
 \le \frac{C_O}{n_R^2} \sum_{i, j \in B_R} T_{ij} \longrightarrow 0
 \qquad (R \to \infty),
\]
by Lemma~\ref{lem:ergodic-T}. Thus $\rho(\bar O_R^2) \to 0$ as $R \to \infty$.

Because $\bar O_R$ is purely imaginary and Hermitian in the physical $X$-basis ($\bar O_R^* = \bar O_R$ and $\bar O_R^{\mathsf T} = -\bar O_R$), its square $\bar O_R^2$ is real symmetric on its finite support. Applying Proposition~\ref{prop:real-sym} to $\bar O_R^2$ for each fixed $R$, $q\Z^d$-periodicity of $\omega$ and the Cauchy--Schwarz inequality yield
\[
 |\omega(O)|^2 = |\omega(\bar O_R)|^2 \le \omega(\bar O_R^2) = \rho(\bar O_R^2) \longrightarrow 0
 \qquad (R \to \infty).
\]
Hence $\omega(O) = 0 = \rho(O)$. Combining the real symmetric and purely imaginary Hermitian parts shows that $\omega$ and $\rho$ agree on all Hermitian local matrices, then by complex linearity on $\Alg_{\mathrm{loc}}$, and by norm continuity on $\Alg$. This proves uniqueness simultaneously across all finite spatial periods.

Moreover, since the nearest-neighbor Hamiltonian is invariant under all lattice translations, every unit coordinate translate $\rho \circ \tau_{e_\alpha}$ ($\alpha = 1, \dots, d$) is again a $\Gamma$-periodic zero-field KMS state at $\beta_*$ and therefore equals $\rho$ by uniqueness, establishing full $\Z^d$-translation invariance alongside full physical $SO(3)$-invariance (Theorem~\ref{thm:so3}).
\end{proof}

\appendix

\section{Positive-temperature N\'eel order and rational integral certificates}
\label{app:existence}

This appendix provides the self-contained proof of Theorem~\ref{thm:existence}, establishing a finite positive N\'eel ordering threshold $0 < \beta_N < \infty$ for the unit nearest-neighbor isotropic quantum Heisenberg antiferromagnet on $\Z^d$ for every $d \ge 3$ and every finite spin $S \in \{\frac12, 1, \frac32, \dots\}$, as well as for all translation-invariant, finite-range, connected, bipartite, cubic-symmetric models in the bond-plane reflection-positive class, together with the explicit bounds $\log(37/36) \le \beta_N < 400$ at $d = 3, S = \frac12$.

We recall the notation of Sections~\ref{sec:intro} and~\ref{sec:prelim}. On an even torus $\Lambda_L = (\Z/L\Z)^d$ of volume $N = L^d$ with sublattice parity $\eta_i = (-1)^{i_1+\dots+i_d}$, local Hilbert-space dimension $q = 2S+1$, and spin Casimir $v = S(S+1)$, we work in the right-handed locally rotated spin frame $\mathbf{S}_i = (S_i^1, S_i^2, S_i^3) = (\eta_i \widetilde{S}_i^1, \eta_i \widetilde{S}_i^2, \widetilde{S}_i^3)$ in the orthonormal single-site basis $\{|m\rangle : m = -S, -S+1, \dots, S\}$ diagonalizing $S_i^3$:
\begin{equation}
\label{eq:appA-spin-basis}
\begin{gathered}
 S_i^3 |m\rangle = m |m\rangle, \qquad
 S_i^{\pm} |m\rangle = \sqrt{v - m(m\pm 1)}\, |m\pm 1\rangle, \\
 X_i = S_i^1 = \frac{S_i^+ + S_i^-}{2}, \qquad
 Y_i = S_i^2 = \frac{S_i^+ - S_i^-}{2i},
\end{gathered}
\end{equation}
with out-of-range states interpreted as zero. The staggered spin coordinates are $\mathbf{R}_i = (X_i, Y_i, W_i) = (S_i^1, S_i^2, \eta_i S_i^3)$, and the zero-field Gibbs exponent is $K_L = \beta T = -\beta H_L = \beta \sum_{\{i,j\}} J_{ij} \mathbf{R}_i \cdot \mathbf{R}_j$. By Proposition~\ref{prop:rp-geom}, every positive bond $e = \{i,j\}$ connects opposite sublattices ($\eta_i \eta_j = -1$), so in the basis~\eqref{eq:appA-spin-basis} the shifted bond operators
\begin{equation}
\label{eq:appA-De}
 D_e = D_{ij} := \mathbf{R}_i \cdot \mathbf{R}_j + S^2 \one
  = \frac{1}{2}\big(S_i^+ S_j^- + S_i^- S_j^+\big) + S^2 \one - S_i^3 S_j^3,
 \qquad \|D_e\| \le 4S^2,
\end{equation}
and the single-site operators $X_i$ are entrywise nonnegative. Consequently $e^{s K_L}$ is entrywise nonnegative for all $s \ge 0$, whence the zero-field expectations $\langle \cdot \rangle_0$ satisfy $0 \le \langle X_i X_j \rangle_0 \le S^2$. Throughout this appendix, for translation-invariant couplings with total site weight $\kappa = \sum_z J(z)$, we denote the single-component two-point correlations and weighted bond average at zero field by
\begin{equation}
\label{eq:appA-gG}
 g_z := \langle X_0 X_z \rangle_0, \qquad
 G := \frac{1}{\kappa} \sum_z J(z) g_z, \qquad
 \rho_N := \left\langle \left(\frac{M_X}{N}\right)^2 \right\rangle_0.
\end{equation}
By physical $SO(3)$ invariance, $\langle X_i^2 \rangle_0 = v/3$ and $\langle K_L \rangle_0 = \frac{3}{2}\beta N \kappa G$. In the unit nearest-neighbor case ($\kappa = 2d$), cubic symmetry yields $g := g_{e_1} = G$, and the negative physical energy per bond is $e := g_L(\beta, 0) = (dN)^{-1} \langle T \rangle_0 = 3g$.

\subsection{The high-temperature endpoint}

\begin{proposition}[Uniform high-temperature small-field bound]
\label{prop:high-T}
Let $\Delta$ denote the maximum number of positive bonds incident to a single site and put $U := 4 S^2 \max_{i,j} J_{ij}$. Then
\begin{equation}
\label{eq:appA-highT}
 a(\beta) = 0 \qquad \text{whenever } 0 \le \beta < \beta_0 := U^{-1} \log(1 + \Delta^{-2}).
\end{equation}
\end{proposition}

\begin{proof}
\emph{Proof strategy.} Shifting each bond interaction to the entrywise nonnegative operator $D_e$ turns both the partition function and the staggered magnetization numerator into absolutely convergent sums of nonnegative word traces. Grouping numerator words by the connected bond cluster containing a given site factors out the complementary partition function (which is bounded above by the full partition function), while a $\pi$-rotation on the cluster forces at least one field insertion, yielding a geometric cluster bound linear in $h$ for small $\beta$.

Work in the basis~\eqref{eq:appA-spin-basis}, set $K' := \beta \sum_e J_e D_e$ with $D_e$ from~\eqref{eq:appA-De}, and let $\tau$ denote the normalized trace on $\Lambda_L$. The scalar shift between $K_L$ and $K'$ cancels in expectations. Put $\mathcal{T}_{\Lambda_L} := \tau(e^{K' + h M_X})$, and use the same notation $\mathcal{T}_W$ on any subset $W \subset \Lambda_L$, retaining only bonds and field terms supported inside $W$. For $h \ge 0$, expand $\mathcal{T}_{\Lambda_L}$ and $\tau(X_x e^{K' + h M_X})$ as sums of normalized traces of ordered words in the letters $\beta J_e D_e$ and $h X_i$, where words of length $n$ carry coefficient $1/n!$. Every word trace is nonnegative by entrywise nonnegativity of $X_i$ and $D_e$, and summing products of operator norms gives absolute convergence.

For each word in the numerator expansion of $\tau(X_x e^{K' + h M_X})$, mark all distinct bond letters occurring in the word. Let $E$ be the edge set of the connected component of $x$ in the resulting graph, with vertex set $V$ (taking $E = \varnothing$ and $V = \{x\}$ if $x$ is isolated), and group words according to $E$. Every letter whose support meets $V$ is supported wholly within $V$; each edge of $E$ appears at least once, no other edge meeting $V$ appears, and the remaining letters are unrestricted inside $\Lambda_L \setminus V$. For fixed internal and external subwords of lengths $a$ and $b$, there are $\binom{a+b}{a}$ interlacings preserving their internal orders. Because the supports of the internal and external subwords are disjoint, the normalized trace factors and the weight becomes $\binom{a+b}{a}/(a+b)! = 1/(a!b!)$. Summing over all external subwords therefore yields exactly $\mathcal{T}_{\Lambda_L \setminus V}$. Dropping words that touch $V$ from the nonnegative expansion of $\mathcal{T}_{\Lambda_L}$ gives $\mathcal{T}_{\Lambda_L \setminus V} \le \mathcal{T}_{\Lambda_L}$.

The internal trace begins with the factor $X_x$. A simultaneous $\pi$-rotation about the local $S^3$ axis on $V$ preserves every $D_e$ ($e \in E$) and negates every $X_i$ ($i \in V$). Consequently, any internal word with nonvanishing trace contains an odd number of field letters $h X_i$, and in particular at least one. Bound each internal trace by the product of operator norms. For prescribed multiplicities of the internal letters, the number of orderings is the multinomial coefficient, which cancels $a!$ apart from the individual multiplicity factorials. Summing each bond multiplicity over $\Z_{\ge 1}$ and all field multiplicities over $\Z_{\ge 0}$ with the all-zero field case removed, the contribution of a fixed edge set $E$, divided by $\mathcal{T}_{\Lambda_L}$, is at most
\begin{equation}
\label{eq:appA-cluster-E}
 S \prod_{e \in E} \big(e^{\beta \|J_e D_e\|} - 1\big)\,\big(e^{|V| h S} - 1\big).
\end{equation}

If $|E| = m$, connectivity implies $|V| \le m+1$. Moreover, there are at most $\Delta^{2m}$ possibilities for $E$. To see this, double each edge of $E$ and trace a walk starting at $x$, following unused edge copies until unable to continue; even vertex degrees force the walk to return to $x$. If unused edge copies remain, connectivity ensures that some visited vertex is incident to one, so we may splice in a closed walk from that vertex and repeat until all $2m$ directed copies are exhausted. The resulting closed walk of length $2m$ rooted at $x$ recovers $E$ from its traversed edges (with the empty walk covering $m = 0$).

Set $r := \Delta^2 (e^{\beta U} - 1)$. Since $\|J_e D_e\| \le U$, whenever $r e^{hS} < 1$ summing the geometric series over $m \ge 0$ gives
\begin{equation}
\label{eq:appA-highT-geom}
 0 \le \langle X_x \rangle_h
 \le S \sum_{m \ge 0} r^m \big(e^{(m+1)hS} - 1\big)
 = \frac{S (e^{hS} - 1)}{(1 - r)(1 - r e^{hS})}.
\end{equation}
For $0 \le \beta < \beta_0$ we have $r < 1$, so we may choose $h_0 > 0$ with $r e^{h_0 S} < 1$. Then $0 \le \langle X_x \rangle_h \le c h$ for all $0 \le h \le h_0$, uniformly in $x$ and $N$. Differentiating the exponential series and using trace cyclicity yields $\partial_h p_L(\beta, h) = N^{-1} \sum_{x \in \Lambda_L} \langle X_x \rangle_h$. Integrating over $[0, h]$ before taking $L \to \infty$ yields $0 \le p(\beta, h) - p(\beta, 0) \le \frac{c}{2} h^2$ for all $0 \le h \le h_0$. Hence $a(\beta) = \partial_h^+ p(\beta, 0) = 0$.
\end{proof}

\subsection{Two sum rules and the order of limits}

Let $d\nu_d(k) = d^d k / (2\pi)^d$ denote normalized Lebesgue measure on $\T^d = [-\pi, \pi]^d$, suppressing the subscript $d$ when unambiguous. For a function $H$ on the nonzero torus momenta $k \in (2\pi/L)\Z^d \bmod 2\pi \setminus \{0\}$, write $\int_L^* H := N^{-1} \sum_{k \ne 0} H(k)$. Recall from Section~\ref{sec:prelim} the Fourier symbols
\begin{equation}
\label{eq:appA-symbols}
 \gamma_J(k) = \frac{1}{\kappa} \sum_z J(z) \cos(k \cdot z), \qquad
 \lambda_J(k) = \kappa \big(1 - \gamma_J(k)\big), \qquad
 \gamma(k) = \gamma_d(k) = \frac{1}{d} \sum_{j=1}^d \cos k_j,
\end{equation}
together with the real orthonormal modes $f_k$ ($L_J f_k = \lambda_J(k) f_k$) and structure factor $s_k = \langle Q_k^2 \rangle_0$ ($Q_k = \sum_i f_k(i) X_i$, $s_0 = N \rho_N$).

At fixed $\beta > 0$, the only possible infrared singularity of the Fourier integrands below is at $k = 0$. Indeed, Proposition~\ref{prop:rp-geom} provides $j_0 > 0$ with $J(e_j) \ge j_0$ for all coordinate directions $j = 1, \dots, d$, so on $[-\pi, \pi]^d$,
\begin{equation}
\label{eq:appA-lambda-bounds}
 \lambda_J(k) \ge 2 \sum_{j=1}^d J(e_j)(1 - \cos k_j) \ge \frac{4 j_0}{\pi^2} |k|^2,
 \qquad
 \lambda_J(k) \le \frac{1}{2} \sum_z J(z) |z|^2 |k|^2,
\end{equation}
where the lower bound uses $\sin t \ge 2t/\pi$ on $[0, \pi/2]$ (by concavity) and the upper bound uses $1 - \cos t \le t^2/2$. For $p \in \{1, 2\}$ and $d > p$ (in particular for all $d \ge 3$), the contribution of the small punctured ball $0 < |k| \le \delta$ to $\int_L^* |k|^{-p}$ is bounded by
\begin{equation}
\label{eq:appA-small-ball}
 \frac{1}{N} \sum_{0 < |k| \le \delta} |k|^{-p}
 \le c L^{p-d} \sum_{1 \le m \le c' \delta L} m^{d-1-p}
 \le c'' \delta^{d-p} \qquad (d > p).
\end{equation}
To verify~\eqref{eq:appA-small-ball}, group the integer momentum representatives in $[-L/2, L/2]^d \setminus \{0\}$ by their maximum absolute coordinate $m \ge 1$: shell $m$ contains at most $(2m+1)^d - (2m-1)^d$ points, each satisfying $|k| \ge 2\pi m/L$. The continuous integral $\int_{|k| \le \delta} |k|^{-p}\, d\nu_d(k)$ obeys the same $O(\delta^{d-p})$ bound by radial integration. Therefore, for any function continuous on $[-\pi, \pi]^d \setminus \{0\}$ and dominated by a constant multiple of $|k|^{-p}$ ($p \in \{1, 2\}$), one may pass from $\int_L^*$ to $\int_{\T^d} (\cdot)\, d\nu_d$ by taking $L \to \infty$ outside $|k| \le \delta$ and then letting $\delta \downarrow 0$. In particular, this applies to all bounds below, including where $F(x) := \sqrt{(1+x)/(1-x)}$ is evaluated at $x = -1$ via its continuous extension $F(-1) = 0$.

\begin{proposition}[Unweighted Dyson--Lieb--Simon sum rule]
\label{prop:unweighted-dls}
For unit nearest-neighbor exchange on $\Z^d$ ($d \ge 3$), define
\begin{equation}
\label{eq:appA-dls-defs}
 I_d := \int_{\T^d} F(\gamma)\, d\nu_d
      = \int_{\T^d} \frac{d\nu_d}{\sqrt{1 - \gamma^2}}, \qquad
 W_d := \int_{\T^d} \frac{d\nu_d}{2d(1 - \gamma)}, \qquad
 E_{\mathrm{star}} := S^2 + \frac{S}{2d}.
\end{equation}
Then $e \le E_{\mathrm{star}}$ uniformly in $L$ and $\beta > 0$, and
\begin{equation}
\label{eq:appA-dls-rho}
 \liminf_{L \to \infty} \rho_N
 \ge \frac{S(S+1)}{3} - \sqrt{\frac{E_{\mathrm{star}}}{6}}\, I_d - \frac{W_d}{\beta}.
\end{equation}
The resulting strict low-temperature ordering criterion is
\begin{equation}
\label{eq:appA-dls-crit}
 I_d^2 < \frac{2 S (S+1)^2}{3\big(S + \frac{1}{2d}\big)}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Proof strategy.} Summing the real Fourier structure factors $s_k$ over all modes yields the Casimir identity $v/3$, while Proposition~\ref{prop:double-comm} bounds every nonzero mode $k \ne 0$ in terms of the negative bond energy $e$. To control $e$ uniformly in temperature and volume, we decompose the physical Hamiltonian into stars centered at each site and compute the exact ground-state energy of a single central spin coupled to its $2d$ neighbors by angular momentum addition.

The measure-preserving torus translation $k \mapsto k + (\pi, \dots, \pi)$ negates $\gamma(k)$. Averaging $F(\gamma) = (1 + \gamma)/\sqrt{1 - \gamma^2}$ with its reflected value yields the second integral representation of $I_d$ in~\eqref{eq:appA-dls-defs}, and integrability of $I_d$ and $W_d$ follows from~\eqref{eq:appA-lambda-bounds} and this symmetry. By completeness of the orthonormal modes $f_k$,
\begin{equation}
\label{eq:appA-completeness}
 \frac{1}{N} \sum_k s_k = \frac{1}{N} \sum_{i \in \Lambda_L} \langle X_i^2 \rangle_0 = \frac{v}{3}.
\end{equation}
Isolating the zero mode $s_0/N = \rho_N$ and applying the infrared bound $s_k \le B_k + \frac{1}{2}\sqrt{B_k c_k}$ of Proposition~\ref{prop:double-comm} on all $k \ne 0$ (where $B_k = [2d\beta(1-\gamma)]^{-1}$ and $\frac{1}{2}\sqrt{B_k c_k} = \sqrt{g/2}\, F(\gamma) = \sqrt{e/6}\, F(\gamma)$), the sum over $k \ne 0$ is bounded above by $\int_L^* \big[(2d\beta(1-\gamma))^{-1} + \sqrt{e/6}\, F(\gamma)\big]$.

We now establish $e \le E_{\mathrm{star}}$ in physical coordinates via spin addition. For the total physical spin vector $\boldsymbol{T} = (T_1, T_2, T_3)$ on any finite set of sites, summing the sitewise commutation relations gives the single-spin relations. Setting $T_\pm := T_1 \pm i T_2$, direct multiplication gives
\begin{equation}
\label{eq:appA-spin-alg}
 [T_3, T_\pm] = \pm T_\pm, \qquad
 [T_+, T_-] = 2 T_3, \qquad
 \boldsymbol{T}^2 = T_- T_+ + T_3(T_3 + 1),
\end{equation}
so $\boldsymbol{T}^2$ commutes with $T_3, T_\pm$. Let $\psi$ be a unit eigenvector of $T_3$ of maximal eigenvalue $j$ on a nonzero invariant subspace; then $T_+ \psi = 0$ and $\boldsymbol{T}^2 \psi = j(j+1)\psi$. Repeated lowering preserves the eigenvalue of $\boldsymbol{T}^2$, and on a unit weight-$m$ vector so produced the squared norm of $T_- \phi$ is $(j+m)(j-m+1)$ by~\eqref{eq:appA-spin-alg}. The first lowering forces $2j \ge 0$, and finite-dimensionality forces termination at $m = -j$. The resulting spin-$j$ string is invariant under $T_+$ as well because $T_+ T_- = \boldsymbol{T}^2 - T_3(T_3 - 1)$, and its orthogonal complement is invariant by taking adjoints. Iterating decomposes the Hilbert space into orthogonal spin strings with weights $-j, -j+1, \dots, j$.

For the tensor product of two strings of spins $j$ and $S$, set $a := \max(j, S)$ and $b := \min(j, S)$. The multiplicity of weight $m \in [0, a+b]$ in the weight lattice is the number of pairs of weights summing to $m$, namely the number of unit-step points in $[-b, b] \cap [m-a, m+a]$, which equals $2b+1$ for $m \le a-b$ and $a+b-m+1$ for $m \ge a-b$. Taking the difference between multiplicities at $m$ and $m+1$ counts the coupled strings of top weight $m$; thus the total coupled spin runs from $|j-S|$ to $j+S$ in unit steps, each with multiplicity one.

For a fixed site $i \in \Lambda_L$, its $2d$ nearest neighbors have total spin $j \le 2dS$ (since $T_3 \le 2dS$). Coupling them to the central spin $\widetilde{\mathbf{S}}_i$ gives the star operator $\widetilde{\mathbf{S}}_i \cdot \boldsymbol{T} = \frac12 [(\widetilde{\mathbf{S}}_i + \boldsymbol{T})^2 - \boldsymbol{T}^2 - v]$, whose minimum eigenvalue in the sector of neighbor spin $j$ is
\begin{equation}
\label{eq:appA-star-min}
 \frac{1}{2}\big[|j-S|(|j-S|+1) - j(j+1) - v\big]
 = -\min(j, S)\big(\max(j, S) + 1\big)
 \ge -S(2dS + 1).
\end{equation}
Equality on a single star is attained because the all-up neighbor vector has total spin $j = 2dS$ and the coupled string of spin $2dS - S$ occurs. Summing~\eqref{eq:appA-star-min} over all $N$ centers $i \in \Lambda_L$ counts each bond twice, yielding $H_L \ge -\frac12 N S(2dS + 1)$ and hence
\[
 e = -\frac{\langle H_L \rangle_{\mathrm{phys}}}{dN} \le S^2 + \frac{S}{2d} = E_{\mathrm{star}}.
\]
Inserting this bound into the omitted-zero sum following~\eqref{eq:appA-completeness} and passing to the $L \to \infty$ limit via~\eqref{eq:appA-small-ball} proves~\eqref{eq:appA-dls-rho}. Squaring the strict comparison $\frac{S(S+1)}{3} > \sqrt{E_{\mathrm{star}}/6}\, I_d$ between the two temperature-independent terms gives~\eqref{eq:appA-dls-crit}.
\end{proof}

\begin{proposition}[Kennedy--Lieb--Shastry energy-weighted sum rule]
\label{prop:kls-weighted}
Define
\begin{equation}
\label{eq:appA-kls-defs}
\begin{aligned}
 A_d &:= \int_{\T^d} \gamma_+ F(\gamma)\, d\nu_d, &
 B_d &:= \int_{\T^d} \frac{\gamma_+}{2d(1 - \gamma)}\, d\nu_d, \\
 C_J &:= \int_{\T^d} \frac{(\gamma_J)_+}{\sqrt{1 - \gamma_J}}\, d\nu_d, &
 B_J &:= \int_{\T^d} \frac{(\gamma_J)_+}{\kappa(1 - \gamma_J)}\, d\nu_d,
\end{aligned}
\end{equation}
where $x_+ := \max(x, 0)$ and the first row pertains to unit nearest-neighbor exchange. Along any common volume subsequence with limiting correlations and zero mode denoted by the same symbols, at every fixed $\beta > 0$,
\begin{equation}
\label{eq:appA-kls-subseq}
 g \le \rho + \frac{B_d}{\beta} + \sqrt{\frac{g}{2}}\, A_d, \qquad
 G \le \rho + \frac{B_J}{\beta} + C_J \sqrt{G}
\end{equation}
in the unit nearest-neighbor and general translation-invariant bond-plane reflection-positive cases, respectively; in finite volume the corresponding inequalities hold with the integrals replaced by $\int_L^*$. In particular, for unit nearest neighbors,
\begin{equation}
\label{eq:appA-kls-nn}
 \liminf_{L \to \infty} \rho_N
 \ge \frac{1}{2}\left(\frac{S^2}{3} - \frac{A_d^2}{2}\right)
   - \frac{B_d + \frac{\log(2S+1)}{6d}}{\beta},
\end{equation}
and for general translation-invariant bond-plane reflection-positive weights,
\begin{equation}
\label{eq:appA-kls-gen}
 \liminf_{L \to \infty} \rho_N
 \ge \frac{1}{2}\left(\frac{S^2}{3} - C_J^2\right)
   - \frac{B_J + \frac{\log q}{3\kappa}}{\beta}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Proof strategy.} Weighting the Fourier structure factors by the exchange symbol $\gamma_J(k)$ replaces the Casimir constant $v/3$ on the left-hand side by the bond correlation $G$, matching the energy factor inside the quantum fluctuation square root on the right-hand side. Applying Young's inequality in finite volume and bounding $G$ below via the classical N\'eel product state in the Gibbs variational principle eliminates the need for any subsequence limit of the energy density.

The normalized bond matrix $P_{ij} := J_{ij}/\kappa$ has orthonormal eigenvectors $f_k$ with eigenvalues $\gamma_J(k)$. Its spectral decomposition gives
\begin{equation}
\label{eq:appA-kls-spec}
 G = \frac{1}{N} \sum_{i,j} P_{ij} \langle X_i X_j \rangle_0
   = \frac{1}{N} \sum_k \gamma_J(k) s_k
   \le \rho_N + \frac{1}{N} \sum_{k \ne 0} (\gamma_J(k))_+ s_k,
\end{equation}
where we used $\gamma_J(0) = 1$ and discarded modes with $\gamma_J(k) < 0$ using $s_k \ge 0$. Every retained weight is nonnegative. By Proposition~\ref{prop:double-comm}, in the unit nearest-neighbor case $\frac{1}{2}\sqrt{B_k c_k} = \sqrt{g/2}\, F(\gamma)$, whereas in the general case $c_k \le 4\beta\kappa G$ yields $\frac{1}{2}\sqrt{B_k c_k} \le \sqrt{G}/\sqrt{1 - \gamma_J}$ (allowing distinct displacement orbits to carry distinct values of $g_z$). Inserting $s_k \le B_k + \frac{1}{2}\sqrt{B_k c_k}$ into~\eqref{eq:appA-kls-spec} produces the two finite-volume inequalities, and~\eqref{eq:appA-small-ball} gives~\eqref{eq:appA-kls-subseq} in the limit.

For the lower bound on $G$, consider the physical classical N\'eel product vector with third spin component $\eta_i S$ at each site $i \in \Lambda_L$. Its transverse one-point expectations vanish, and every positive bond (connecting opposite sublattices by Proposition~\ref{prop:rp-geom}) has expectation $-S^2$ for $\widetilde{\mathbf{S}}_i \cdot \widetilde{\mathbf{S}}_j$. Testing the finite-volume Gibbs variational principle $\log \Tr e^{K_L} = \max_\sigma \{\Tr(\sigma K_L) - \Tr(\sigma \log \sigma)\}$ \cite{BR97,Sim93} on the corresponding rotated pure state and bounding the von Neumann entropy of the Gibbs state above by $N \log q$ yields
\begin{equation}
\label{eq:appA-neel-trial}
\begin{gathered}
 \frac{\beta N \kappa S^2}{2} \le \log \Tr e^{K_L}
 \le \frac{3\beta N \kappa G}{2} + N \log q, \\
 3 G \ge S^2 - \frac{2\log q}{\beta \kappa}, \qquad
 3 g \ge S^2 - \frac{\log(2S+1)}{\beta d},
\end{gathered}
\end{equation}
the final inequality specializing to unit nearest neighbors ($\kappa = 2d$, $q = 2S+1$).

Put $D_L := A_{d,L}/\sqrt{2}$ (nearest-neighbor case) or $C_{J,L}$ (general case), and $B_L := B_{d,L}$ or $B_{J,L}$ for the corresponding omitted-zero finite-volume averages $\int_L^*$. Expanding $(\sqrt{G} - D_L)^2 \ge 0$ yields Young's inequality $D_L \sqrt{G} \le \frac{1}{2}(G + D_L^2)$. Applying this in finite volume before passing to any limit gives
\begin{equation}
\label{eq:appA-young}
 \rho_N \ge \frac{1}{2}\big(G - D_L^2\big) - \frac{B_L}{\beta}
        \ge \frac{1}{2}\left(\frac{S^2}{3} - D_L^2\right)
            - \frac{B_L + \frac{\log q}{3\kappa}}{\beta}.
\end{equation}
Passing to the $L \to \infty$ limit via~\eqref{eq:appA-small-ball} establishes~\eqref{eq:appA-kls-nn} and~\eqref{eq:appA-kls-gen} without assuming convergence of the energy densities.
\end{proof}

\subsection{Rational bounds for the nearest-neighbor integrals}

\begin{lemma}[Integral symmetry and dimension monotonicity]
\label{lem:int-sym}
Set $L_d := \int_{\T^d} \sqrt{1 - \gamma_d^2}\, d\nu_d$. Then
\begin{equation}
\label{eq:appA-int-sym}
 2 A_d \le \sqrt{I_d (I_d - L_d)} + I_d - L_d, \qquad
 A_{d+1} \le A_d, \qquad
 I_{d+1} \le I_d.
\end{equation}
\end{lemma}

\begin{proof}
Regard $x = \gamma_d(k)$ as a real random variable under $\nu_d$. Its law is symmetric under sign change by the translation $k \mapsto k + (\pi, \dots, \pi)$. Writing $w := (1 - x^2)^{-1/2}$ (the endpoints $x = \pm 1$ have measure zero),
\begin{equation}
\label{eq:appA-sym-cs}
\begin{aligned}
 2 A_d &= \E\big[x_+ F(x) + (-x)_+ F(-x)\big] = \E\big[(|x| + x^2) w\big], \\
 \E[x^2 w] &= \E[w] - \E[(1 - x^2) w] = I_d - L_d, \\
 \E[|x| w] &\le \sqrt{\E[w]\, \E[x^2 w]},
\end{aligned}
\end{equation}
by Cauchy--Schwarz applied to $\sqrt{w}$ and $|x|\sqrt{w}$. This proves the first inequality in~\eqref{eq:appA-int-sym}.

On $(0, 1)$, direct differentiation gives $F'(x) = F(x)/(1 - x^2)$ and $F''(x) = (1 + 2x) F(x)/(1 - x^2)^2$. Hence $x_+ F(x)$ has strictly positive second derivative $2 F'(x) + x F''(x)$ on $(0, 1)$, vanishes on $(-1, 0]$, and has left and right derivatives $0$ and $1$ at $x = 0$, so it is convex on $(-1, 1)$. Likewise $w(x) = (1 - x^2)^{-1/2}$ is convex because $w''(x) = (1 + 2x^2)(1 - x^2)^{-5/2} > 0$. For $d+1$ independent uniform angles on $\T$, form the $d+1$ averages of $d$ cosines obtained by omitting one angle at a time. Their arithmetic mean equals the $(d+1)$-angle average $\gamma_{d+1}$, and each partial average has the law of $\gamma_d$. Applying Jensen's inequality pointwise and integrating establishes $A_{d+1} \le A_d$ and $I_{d+1} \le I_d$.
\end{proof}

\begin{lemma}[Closed walk counts and certified Gaussian tails]
\label{lem:walks}
Let $P_d(n)$ denote the number of closed walks of $2n$ unit coordinate steps on $\Z^d$ starting and ending at the origin. Then
\begin{equation}
\label{eq:appA-walks-rec}
\begin{aligned}
 P_1(n) &= \binom{2n}{n}, &
 P_d(n) &= \sum_{j=0}^n \binom{2n}{2j}\binom{2j}{j} P_{d-1}(n - j), \\
 \alpha_n &= 4^{-n} \binom{2n}{n}, &
 \mu_n &= \int_{\T^d} \gamma_d^{2n}\, d\nu_d = \frac{P_d(n)}{(2d)^{2n}}, \\
 t_n &= \alpha_n \mu_n = \frac{\binom{2n}{n} P_d(n)}{(16 d^2)^n}, \\
 I_d &= \sum_{n \ge 0} t_n, &
 L_d &= 1 - \sum_{n \ge 1} \frac{t_n}{2n - 1}.
\end{aligned}
\end{equation}
Moreover, for every $n \ge 1$,
\begin{equation}
\label{eq:appA-tail-bounds}
 t_n \le \frac{53}{100}\, n^{-2} \quad (d = 3), \qquad
 t_n \le \frac{72}{100}\, n^{-5/2} \quad (d = 4).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Proof strategy.} Expanding $(1 - \gamma_d^2)^{\pm 1/2}$ in binomial power series converts $I_d$ and $1 - L_d$ into nonnegative series weighted by the closed-walk return probabilities $\mu_n = P_d(n)/(2d)^{2n}$. Explicit rational tail constants follow by bounding $\alpha_n$ inductively, dominating $\mu_n$ by a Gaussian integral via $1 - \cos t \ge 2t^2/\pi^2$, and using $\pi < 22/7$.

Expanding $\gamma_d(k) = (2d)^{-1} \sum_{j=1}^d (e^{i k_j} + e^{-i k_j})$ to power $2n$, only terms of zero total displacement survive integration against $d\nu_d$, proving $\mu_n = P_d(n)/(2d)^{2n}$. Allocating $2j$ steps to the $d$-th coordinate axis requires choosing their $\binom{2n}{2j}$ positions and $\binom{2j}{j}$ positive signs, while the remaining $2n - 2j$ steps form a closed walk in $\Z^{d-1}$. This yields the recurrence for $P_d(n)$, including $P_d(0) = 1$.

The ratio $\alpha_{n+1}/\alpha_n = (2n+1)/(2n+2)$ shows that $f(y) := \sum_{n \ge 0} \alpha_n y^n$ converges on $|y| < 1$ and solves $2(1-y) f'(y) = f(y)$ with $f(0) = 1$, whence $f(y) = (1-y)^{-1/2}$. Subtracting $(1-y) f(y)$ from $1$ gives
\begin{equation}
\label{eq:appA-sqrt-series}
 1 - \sqrt{1 - y} = \sum_{n \ge 1} \frac{\alpha_n}{2n - 1}\, y^n.
\end{equation}
Substituting $y = \gamma_d^2$ and integrating both nonnegative series term by term via monotone convergence establishes the series for $I_d$ and $L_d$ in~\eqref{eq:appA-walks-rec}.

The identity
\begin{equation}
\label{eq:appA-alpha-id}
 (2n + 2)^2 (3n + 1) - (2n + 1)^2 (3n + 4) = n
\end{equation}
combined with $\alpha_{n+1}/\alpha_n = (2n+1)/(2n+2)$ gives $\alpha_n \le (3n + 1)^{-1/2}$ by induction from $n = 0$. By sign symmetry of $\gamma_d$, the inequality $\log u \le u - 1$ for $u > 0$ (with the first bound holding trivially where $\gamma_d = 0$), and $1 - \cos t \ge 2t^2/\pi^2$ on $[-\pi, \pi]$,
\begin{equation}
\label{eq:appA-gauss-tail}
\begin{aligned}
 \mu_n
 &= 2 \int_{\gamma_d \ge 0} \gamma_d^{2n}\, d\nu_d
  \le 2 \int_{\gamma_d \ge 0} e^{-2n(1 - \gamma_d)}\, d\nu_d \\
 &\le 2 \int_{[-\pi, \pi]^d} \exp\!\left(-\frac{4n}{d\pi^2} |k|^2\right) d\nu_d
  \le 2 \left(\frac{\sqrt{\pi d}}{4\sqrt{n}}\right)^d.
\end{aligned}
\end{equation}
Note that the domain of integration is extended to $\R^d$ only after the quadratic comparison, using $(\int_{\R} e^{-a x^2}\, dx)^2 = 2\pi \int_0^\infty e^{-a r^2} r\, dr = \pi/a$ for each coordinate factor. Combining this with $\alpha_n \le (3n)^{-1/2}$ yields
\begin{equation}
\label{eq:appA-tn-bound}
 t_n \le \frac{2}{\sqrt{3}} \left(\frac{\sqrt{\pi d}}{4}\right)^d n^{-(d+1)/2}.
\end{equation}
Polynomial division and $\int_0^1 (1 + x^2)^{-1}\, dx = \pi/4$ give $22/7 - \pi = \int_0^1 x^4 (1 - x)^4 (1 + x^2)^{-1}\, dx > 0$, so $\pi < 22/7$. At $d = 3$ the prefactor in~\eqref{eq:appA-tn-bound} equals $3\pi^{3/2}/32$, and at $d = 4$ it equals $2\pi^2/(16\sqrt{3})$. The exact rational squared margins
\begin{equation}
\label{eq:appA-tail-margins}
\begin{aligned}
 \left(\frac{53}{100}\right)^2 - \frac{9}{1024}\left(\frac{22}{7}\right)^3
 &= \frac{221021}{27440000} > 0, \\
 \left(\frac{72}{100}\right)^2 - \frac{4}{3}\left(\frac{22}{28}\right)^4
 &= \frac{184463}{18007500} > 0
\end{aligned}
\end{equation}
therefore establish~\eqref{eq:appA-tail-bounds}.
\end{proof}

\begin{proposition}[Strict rational bounds for $I_3$, $L_3$, $I_4$, and $A_3$]
\label{prop:rat-bounds}
The estimates of Lemmas~\ref{lem:int-sym} and~\ref{lem:walks} imply
\begin{equation}
\label{eq:appA-rat-summary}
\begin{gathered}
 1.1565050756 < I_3 < 1.1573530757, \qquad
 0.9028414022 < L_3 < 0.9028420802, \\
 1.0944069766 < I_4 < 1.0944376967, \qquad
 A_d \le A_3 < 0.398756, \\
 \frac{A_3^2}{2} < 0.079503173768 < 0.08 < \frac{1}{12} \le \frac{S^2}{3}.
\end{gathered}
\end{equation}
\end{proposition}

\begin{proof}
\emph{Proof strategy.} Truncating the nonnegative series~\eqref{eq:appA-walks-rec} at $M = 625 = 25^2$ reduces the partial sums $I^{(M)}$ and $L^{(M)}$ to exact integer recurrences with a single power denominator, while integral comparison with~\eqref{eq:appA-tail-bounds} gives explicit rational remainders. Outward rounding at scale $10^{15}$ converts Lemma~\ref{lem:int-sym} into a single exact integer inequality certifying $A_3 < 0.398756$.

Every terminating decimal below represents an exact rational number. Let $I^{(M)}$ and $L^{(M)}$ denote the partial sums in~\eqref{eq:appA-walks-rec} up to and including $n = M$. Writing $a_3 = 53/100$ and $a_4 = 72/100$, monotonicity of $n^{-(d+1)/2}$ and integration from $M$ to $\infty$ yield
\begin{equation}
\label{eq:appA-tail-trunc}
 T_M := \frac{2 a_d}{d - 1} M^{-(d-1)/2}, \qquad
 0 \le I_d - I^{(M)} \le T_M, \qquad
 0 \le L^{(M)} - L_d \le \frac{T_M}{2M + 1},
\end{equation}
since the first omitted denominator in $L_d$ is $2(M+1) - 1 = 2M + 1$. Set $M = 625 = 25^2$, giving $T_M = 53/62500$ for $d = 3$ and $T_M = 144/(300 \cdot 25^3)$ for $d = 4$, and put $U := I^{(M)} + T_M$ and $V := L^{(M)} - T_M/1251$.

The entire finite rational evaluation is specified by the following exact integer recurrences. Set $b_0 = 1$ and $b_n = 2(2n - 1) b_{n-1}/n = \binom{2n}{n}$, and initialize the one-dimensional list $P_1(n) = b_n$ for $0 \le n \le M$. To pass from dimension $d - 1$ to $d$, for each $0 \le n \le M$ initialize $w = 1$ and $p = P_{d-1}(n)$, and for $j = 1, \dots, n$ sequentially perform
\begin{equation}
\label{eq:appA-int-rec}
 r = 2(n - j + 1), \qquad
 w \leftarrow \frac{w\, r(r - 1)}{j^2}, \qquad
 p \leftarrow p + w P_{d-1}(n - j),
\end{equation}
storing $P_d(n) = p$. The ratio of successive weights in~\eqref{eq:appA-walks-rec} is $r(r - 1)/j^2$, so every division in~\eqref{eq:appA-int-rec} is exact. As two independent combinatorial cross-checks on the resulting tables,
\begin{equation}
\label{eq:appA-checks}
 P_3(n) = b_n \sum_{j=0}^n \binom{n}{j}^2 b_j, \qquad
 P_4(n) = \sum_{j=0}^n \binom{2n}{2j} b_j^2 b_{n-j}^2.
\end{equation}
Indeed, in three dimensions let $a, b, c$ count the positive steps along the three axes; the negative step counts coincide with them and $a + b + c = n$, giving $(2n)!/(a! b! c!)^2$ walks. Grouping by $a + b = j$ factors out $b_n \binom{n}{j}^2$ and leaves $\sum_{a=0}^j \binom{j}{a}^2 = b_j$ (the coefficient of $x^j$ in $(1 + x)^j (1 + x)^j$). The same count in two dimensions yields $P_2(j) = b_j^2$, and splitting four coordinates into two orthogonal pairs while choosing the $\binom{2n}{2j}$ positions of the $2j$ steps in the first pair gives the second identity in~\eqref{eq:appA-checks}.

For each $d \in \{3, 4\}$, put $R = 16 d^2$ and initialize $u = v_0 = 1$. For $n = 1, \dots, M$ sequentially update
\begin{equation}
\label{eq:appA-horner}
 c = b_n P_d(n), \qquad
 u \leftarrow R u + c, \qquad
 v_0 \leftarrow R v_0 - \frac{c}{2n - 1}.
\end{equation}
Here $b_n/(2n - 1) = 2\binom{2n-2}{n-1}/n$ is integral because the Catalan number $\binom{2m}{m}/(m+1) = \binom{2m}{m} - \binom{2m}{m+1}$ is an integer. At termination, $I^{(M)} = u/R^M$ and $L^{(M)} = v_0/R^M$. The table below records the exact floor values $\lfloor 10^{15} y \rfloor$, obtained by multiplying each exact numerator by $10^{15}$ and taking the integer quotient by the exact denominator:

\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
$d$ & $\lfloor 10^{15} I^{(625)} \rfloor$ & $\lfloor 10^{15} L^{(625)} \rfloor$ & $\lfloor 10^{15} U \rfloor$ & $\lfloor 10^{15} V \rfloor$ \\
\midrule
$3$ & $1156505075666617$ & $902842080150864$ & $1157353075666617$ & $902841402293150$ \\
$4$ & $1094406976601266$ & $930192347833660$ & $1094437696601266$ & $930192323277305$ \\
\bottomrule
\end{tabular}
\end{center}

In particular, the stated bounds on $I_3$, $L_3$, and $I_4$ in~\eqref{eq:appA-rat-summary} follow immediately, and moreover $I_3 \le U < 1.157353075666618 =: U_0$ while $L_3 \ge V \ge 0.902841402293150 =: V_0$. Hence $0 \le I_3 - L_3 < U_0 - V_0 = 0.254511673373468$, and the exact integer difference
\begin{equation}
\label{eq:appA-int-margin}
 543^2 \cdot 10^{24} - 1157353075666618 \cdot 254511673373468
 = 289132028159124105025508776 > 0
\end{equation}
establishes $U_0 (U_0 - V_0) < (543/1000)^2$. By Lemma~\ref{lem:int-sym},
\begin{equation}
\label{eq:appA-A3-bound}
 A_3 < \frac{1}{2}\big(0.543 + U_0 - V_0\big) = 0.398755836686734 < 0.398756.
\end{equation}
Finally, $0.398756^2/2 = 0.079503173768 < 0.08 < 1/12 \le S^2/3$ for all $S \ge \frac12$, and Lemma~\ref{lem:int-sym} gives $A_d \le A_3$ for every $d \ge 3$.
\end{proof}

\begin{corollary}[Range of the unweighted criterion]
\label{cor:unweighted-range}
The unweighted ordering criterion~\eqref{eq:appA-dls-crit} of Proposition~\ref{prop:unweighted-dls} holds for all $d \ge 3, S \ge 1$ and for all $d \ge 4, S = \frac12$, and fails for $d = 3, S = \frac12$.
\end{corollary}

\begin{proof}
The right-hand side of~\eqref{eq:appA-dls-crit} factors as $\frac{2}{3}(S+1)^2 \cdot \frac{S}{S + 1/(2d)}$, which is strictly increasing in both $S$ and $d$, while $I_d^2$ is nonincreasing in $d$ by Lemma~\ref{lem:int-sym}. From Proposition~\ref{prop:rat-bounds}, the three boundary comparisons are
\begin{equation}
\label{eq:appA-boundary-comp}
 I_3^2 < \frac{16}{7} \quad (d = 3, S = 1), \qquad
 I_4^2 < \frac{6}{5} \quad (d = 4, S = \tfrac12), \qquad
 I_3^2 > \frac{9}{8} \quad (d = 3, S = \tfrac12),
\end{equation}
which are precisely the thresholds in~\eqref{eq:appA-dls-crit} at the three boundary pairs. The first two give strictly positive lower bounds in~\eqref{eq:appA-dls-rho} for all sufficiently large finite $\beta$.
\end{proof}

\begin{remark}[Sharpness of the unweighted criterion at $d = 3, S = \frac12$]
\label{rem:appA-trial}
One can verify directly why improving the star energy bound $E_{\mathrm{star}}$ alone cannot settle $d = 3, S = \frac12$ via Proposition~\ref{prop:unweighted-dls}. Rotate the physical odd sublattice through $\pi$ about axis $2$ for this computation. Writing $(\sigma^x, \sigma^y, \sigma^z) = 2(S^1, S^2, S^3)$ in the resulting local basis, each negative bond Hamiltonian becomes $\frac{1}{4}(\sigma_a^z \sigma_b^z + \sigma_a^x \sigma_b^x - \sigma_a^y \sigma_b^y)$ with $a$ even and $b$ odd. Apply to the all-up product vector the unitary
\begin{equation}
\label{eq:appA-Utheta}
 U_\theta := \prod_{\langle ab \rangle} e^{-i \theta \sigma_a^y \sigma_b^x / 2}, \qquad
 c := \cos\theta = \frac{60}{61}, \qquad
 s := \sin\theta = \frac{11}{61}.
\end{equation}
All generators commute because any shared endpoint carries the same Pauli matrix, and each generator $P$ satisfies $P^2 = \one$. Conjugating a Pauli product $O$ by $e^{i \theta P/2} O e^{-i \theta P/2}$ leaves $O$ invariant if $P$ commutes with $O$ and yields $c O + i s P O$ if $P$ anticommutes with $O$. On a fixed bond $\langle ab \rangle$, the term $\sigma_a^z \sigma_b^z$ anticommutes with the ten incident generators other than its own, and selecting any sine factor leaves an off-diagonal Pauli matrix on a distinct outside site (since the neighbor sets of $a$ and $b$ lie on opposite sublattices), so only $c^{10}$ survives. For $\sigma_a^x \sigma_b^x$, precisely the six generators at $a$ anticommute; only the sine from the bond $\langle ab \rangle$ itself can be selected, and it is required for a nonzero diagonal expectation since $i(\sigma_a^y \sigma_b^x)(\sigma_a^x \sigma_b^x) = \sigma_a^z$, contributing $s c^5$. For $-\sigma_a^y \sigma_b^y$, the six generators at $b$ likewise contribute $s c^5$ via $i(\sigma_a^y \sigma_b^x)(-\sigma_a^y \sigma_b^y) = \sigma_b^z$. The trial negative energy per bond is therefore
\begin{equation}
\label{eq:appA-etrial}
 e_{\mathrm{trial}} = \frac{c^{10} + 2 s c^5}{4}
 > 0.29492314 > 0.280373 > \frac{3}{8 I_3^2},
\end{equation}
where the last inequality follows from $I_3 > 1.1565050756$ in~\eqref{eq:appA-rat-summary}. By the finite-volume Gibbs variational bound, $e \ge e_{\mathrm{trial}} - \log 2 / (3\beta)$ uniformly on large even tori. Consequently, for all sufficiently large $\beta$, even the factor $\sqrt{e/6}\, I_3$ in the unweighted error exceeds $1/4 = v/3$ (with $\coth$ replaced by its lower bound $1$), necessitating the energy-weighted sum rule of Proposition~\ref{prop:kls-weighted}. Further sharpness boundaries are collected in Appendix~\ref{app:sharpness}.
\end{remark}

\subsection{Cubic symmetry and several bond orbits}

\begin{proposition}[Cubic symmetry and multi-orbit reduction to three angles]
\label{prop:cubic-orbits}
Suppose the displacement distribution $J(z)/\kappa$ on $\Z^d$ ($d \ge 3$) is invariant under the full group of signed coordinate permutations. Then
\begin{equation}
\label{eq:appA-CJ-C3}
 C_J \le C_3, \qquad
 C_3 := \int_{\T^3} \frac{(\gamma_3)_+}{\sqrt{1 - \gamma_3}}\, d\nu_3.
\end{equation}
More generally, \eqref{eq:appA-CJ-C3} holds whenever the displacement distribution, up to sign flips (to which $\cos(k \cdot z)$ is insensitive), is a convex combination of uniform distributions on triples of $\R$-linearly independent integer vectors.
\end{proposition}

\begin{proof}
\emph{Proof strategy.} Averaging over the cubic symmetry group writes $\gamma_J(k)$ as a mixture of three-cosine averages over $\R$-linearly independent integer triples. Linear independence forces the induced torus homomorphism $\T^d \to \T^3$ to push normalized Haar measure $\nu_d$ forward to $\nu_3$, so pointwise Jensen's inequality for the convex integrand $x \mapsto x_+ / \sqrt{1 - x}$ collapses $C_J$ to $C_3$.

Every orbit of a nonzero vector $z \in \Z^d$ under the cubic group of signed coordinate permutations spans $\R^d$: choosing a nonzero coordinate $z_j$ and subtracting the vector with that coordinate negated yields $2 z_j e_j$ in the span, and permuting coordinates produces all standard basis vectors. Each orbit therefore contains an $\R$-linearly independent triple $(z_1, z_2, z_3)$. Select an orbit with probability equal to its total $J/\kappa$ mass, and within it apply a single uniformly random element of the cubic group to $(z_1, z_2, z_3)$, obtaining random images $(Z_1, Z_2, Z_3)$. These remain $\R$-linearly independent, and each marginal conditional on the orbit is uniform on that orbit (since composing with a group element mapping one orbit vector to another bijects the group). Hence
\begin{equation}
\label{eq:appA-gammaJ-mix}
 \gamma_J(k) = \E_{\mathrm{triples}}\!\left[\frac{1}{3} \sum_{r=1}^3 \cos(k \cdot Z_r)\right],
\end{equation}
with no probabilistic independence among $Z_1, Z_2, Z_3$ required.

For any fixed $\R$-linearly independent triple $(Z_1, Z_2, Z_3)$ in $\Z^d$, integrality ensures that $k \mapsto (k \cdot Z_1, k \cdot Z_2, k \cdot Z_3) \bmod 2\pi$ is a continuous torus homomorphism $\T^d \to \T^3$. For every $m = (m_1, m_2, m_3) \in \Z^3$, the Fourier coefficient of the pushforward of $\nu_d$ is
\begin{equation}
\label{eq:appA-pushforward}
 \int_{\T^d} e^{i k \cdot \sum_{r=1}^3 m_r Z_r}\, d\nu_d(k) = \one_{\{m = 0\}},
\end{equation}
because $\R$-linear independence ensures $\sum_{r=1}^3 m_r Z_r \ne 0$ whenever $m \ne 0$. These coincide with the Fourier coefficients of $\nu_3$. By Fourier uniqueness on $\T^3$ (e.g., via product Fej\'er-kernel approximation), the pushforward measure equals $\nu_3$; in particular, the integral over $\T^d$ equals that over $\T^3$ for every bounded continuous truncation of the nonnegative integrand below, and monotone convergence extends equality to the untruncated integrand. This continuous-torus argument operates after the volume limit and does not require $(Z_1, Z_2, Z_3)$ to generate a primitive sublattice.

The function $\phi(x) := x_+ / \sqrt{1 - x}$ is convex on $[-1, 1)$: it vanishes on $[-1, 0]$, has a slope jump from $0$ to $1$ at $x = 0$, and satisfies $\phi''(x) = (1 - x/4)/(1 - x)^{5/2} > 0$ on $(0, 1)$. For each of the finitely many triples, $\frac{1}{3}\sum_{r=1}^3 \cos(k \cdot Z_r) = 1$ only on a $\nu_d$-null set by~\eqref{eq:appA-pushforward}. Applying Jensen's inequality pointwise to~\eqref{eq:appA-gammaJ-mix} off the union of these null sets and integrating gives
\begin{equation}
\label{eq:appA-CJ-jensen}
 C_J \le \E_{\mathrm{triples}} \int_{\T^d}
         \phi\!\left(\frac{1}{3}\sum_{r=1}^3 \cos(k \cdot Z_r)\right) d\nu_d
       = C_3.
\end{equation}
Only the representation~\eqref{eq:appA-gammaJ-mix} is used once the mixture is formed.
\end{proof}

\begin{lemma}[Rational certificate for several orbits]
\label{lem:multi-orbit-rat}
One has
\begin{equation}
\label{eq:appA-C3-bound}
 C_3 < 0.2831499646 < 0.28315, \qquad
 (0.28315)^2 = 0.0801739225 < \frac{1}{12}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Proof strategy.} Expanding $x(1 - x)^{-1/2}$ ($x = |\gamma_3|$) into paired odd and even moments expresses $C_3$ as a nonnegative series whose even moments are the exact return probabilities $\mu_j = P_3(j)/36^j$. We bound the first odd moment $\E[x]$ above by truncating the negative-term expansion of $\sqrt{1 - (1 - x^2)}$ at order $80$, bound the remaining odd moments for $1 \le j < 625$ by Cauchy--Schwarz with upward-rounded integer square roots at scale $D = 10^{18}$, and absorb the tail $j \ge 625$ into the $d = 3$ estimate of Lemma~\ref{lem:walks}.

Set $x := |\gamma_3|$ and $\mu_j := \E[x^{2j}] = P_3(j)/36^j$. By sign symmetry of $\gamma_3$ and the binomial series for $(1 - x)^{-1/2}$ from Lemma~\ref{lem:walks},
\begin{equation}
\label{eq:appA-C3-series}
 C_3 = \frac{1}{2} \E\!\left[\frac{x}{\sqrt{1 - x}}\right]
     = \frac{1}{2} \sum_{j \ge 0} \big(\alpha_{2j} \E[x^{2j+1}] + \alpha_{2j+1} \mu_{j+1}\big),
\end{equation}
where pairing consecutive terms is justified by nonnegativity of all summands. For $1 \le j < M := 625$, Cauchy--Schwarz gives $\E[x^{2j+1}] = \E[x^j x^{j+1}] \le \sqrt{\mu_j \mu_{j+1}}$. For the first odd moment ($j = 0$), apply~\eqref{eq:appA-sqrt-series} at $y = 1 - x^2$ (holding at $y = 1$ by monotone convergence) and drop all terms beyond $\ell = 80$ in the subtracted series:
\begin{equation}
\label{eq:appA-H0-def}
 \E[x] \le H_0 := 1 - \sum_{\ell=1}^{80} \frac{\alpha_\ell}{2\ell - 1}
                      \sum_{i=0}^\ell (-1)^i \binom{\ell}{i} \mu_i,
\end{equation}
where each inner sum equals $\E[(1 - x^2)^\ell] \ge 0$. For $j \ge M$, both summands inside the parentheses in~\eqref{eq:appA-C3-series} are at most $\alpha_j \mu_j = t_j$ because $\alpha_n$ is decreasing and $0 \le x \le 1$. Including the factor $\frac12$ and applying~\eqref{eq:appA-tail-bounds} gives the tail bound
\begin{equation}
\label{eq:appA-C3-tail}
 \sum_{j=M}^\infty t_j \le \frac{53}{100} \int_{M-1}^\infty u^{-2}\, du = \frac{53}{62400},
\end{equation}
where $j = M = 625$ is already included in the tail.

The following finite rational calculation specifies all rounding and records intermediate checkpoints. Reuse $P_3(n)$ from~\eqref{eq:appA-int-rec} and extend the central binomial recurrence $b_n = 2(2n-1)b_{n-1}/n$ through $2M - 1 = 1249$, so $\alpha_n = b_n / 4^n$. To compute~\eqref{eq:appA-H0-def}, initialize $v_i = P_3(i)$ ($0 \le i \le 80$) and $H_0 = 1$, and for $\ell = 1, \dots, 80$ replace the list simultaneously by
\begin{equation}
\label{eq:appA-H0-rec}
 v_i^{\mathrm{new}} = 36 v_i - v_{i+1} \quad (0 \le i \le 80 - \ell), \qquad
 H_0 \leftarrow H_0 - \frac{\alpha_\ell\, v_0^{\mathrm{new}}}{(2\ell - 1)\, 36^\ell}.
\end{equation}
By induction on $\ell$, after step $\ell$ the entries equal $36^{i+\ell} \E[x^{2i}(1 - x^2)^\ell]$, justifying~\eqref{eq:appA-H0-rec}. For $j = 1, \dots, M - 1$, put $D := 10^{18}$ and define
\begin{equation}
\label{eq:appA-Hj-def}
 n_j := \left\lfloor \frac{D^2 P_3(j) P_3(j+1)}{36^{2j+1}} \right\rfloor, \qquad
 r_j := \max\{r \in \Z_{\ge 0} : r^2 \le n_j\}, \qquad
 H_j := \frac{1 + r_j}{D}.
\end{equation}
Since $(r_j + 1)^2 \ge n_j + 1 > D^2 \mu_j \mu_{j+1}$, this rounds strictly upward. The integer square root $r_j$ may be evaluated by exact integer bisection starting from lower and upper endpoints $0$ and $D + 1$, replacing the lower endpoint by the floor midpoint if its square is at most $n_j$ and otherwise replacing the upper endpoint, stopping once the endpoints differ by $1$ and returning the lower endpoint.

Initialize $R_{-1} = 0$ and for $0 \le j < M$ accumulate in exact reduced rational arithmetic
\begin{equation}
\label{eq:appA-Rj-rec}
 R_j = R_{j-1} + \frac{1}{2}\left(\frac{b_{2j} H_j}{4^{2j}}
       + \frac{b_{2j+1} P_3(j+1)}{4^{2j+1} 36^{j+1}}\right).
\end{equation}
Every step in~\eqref{eq:appA-H0-rec} and~\eqref{eq:appA-Rj-rec} retains the exact rational fraction; floors are taken solely for reporting the checkpoints below:

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity $y$ & $\lfloor 10^{15} y \rfloor$ \\
\midrule
$H_0$ & $339458912439560$ \\
$R_0$ & $211396122886446$ \\
$R_1$ & $242418605592388$ \\
$R_9$ & $273449137891353$ \\
$R_{99}$ & $281521925997030$ \\
$R_{624}$ & $282300605558094$ \\
$R_{624} + 53/62400$ & $283149964532453$ \\
\bottomrule
\end{tabular}
\end{center}

Combining~\eqref{eq:appA-C3-series}--\eqref{eq:appA-Rj-rec} yields $C_3 \le R_{624} + 53/62400 < 0.283149964532454 < 0.2831499646 < 0.28315$. Squaring $0.28315$ proves~\eqref{eq:appA-C3-bound}.
\end{proof}

\subsection{Completion of the existence proof}

\begin{proof}[Proof of Theorem~\ref{thm:existence}]
In either model class, define
\begin{equation}
\label{eq:appA-BDstar}
 (B, D_*) :=
 \begin{cases}
  (B_d, A_d/\sqrt{2}) & \text{for unit nearest-neighbor exchange}, \\
  (B_J, C_J) & \text{for cubic-symmetric finite-range weights},
 \end{cases}
\end{equation}
with $\kappa = 2d$ in the first case. By~\eqref{eq:appA-lambda-bounds} and~\eqref{eq:appA-small-ball}, $B < \infty$. Proposition~\ref{prop:rat-bounds} in the first case, and Proposition~\ref{prop:cubic-orbits} together with Lemma~\ref{lem:multi-orbit-rat} in the second, establish $D_*^2 < \frac{1}{12} \le \frac{S^2}{3}$ for every $d \ge 3$ and every $S \in \{\frac12, 1, \frac32, \dots\}$. Consequently, Proposition~\ref{prop:kls-weighted} yields
\begin{equation}
\label{eq:appA-beta-thresh}
 \liminf_{L \to \infty} \rho_N > 0
 \qquad \text{whenever } \beta > \frac{2\big(B + \frac{\log q}{3\kappa}\big)}{\frac{S^2}{3} - D_*^2}.
\end{equation}
By Corollary~\ref{cor:equal-time-op}, $a(\beta) > 0$ at every such finite $\beta$. Combined with Proposition~\ref{prop:high-T}, which yields $a(\beta) = 0$ for all $0 \le \beta < \beta_0$, this establishes $0 < \beta_N < \infty$. (The same argument establishes the sufficient condition $C_J^2 < S^2/3$ for general translation-invariant bond-plane reflection-positive weights without cubic symmetry.)

For unit nearest-neighbor exchange at $d = 3, S = \frac12$, Proposition~\ref{prop:high-T} has $U = 1$ and $\Delta = 6$, yielding $\beta_N \ge \log(37/36)$. For the upper bound, $\gamma_+ \le 1$, $\lambda_J(k) = 2d(1 - \gamma(k)) \ge \frac{4}{\pi^2}|k|^2$ on $[-\pi, \pi]^3$ from~\eqref{eq:appA-lambda-bounds}, and the inclusion $[-\pi, \pi]^3 \subset \{k \in \R^3 : |k| \le \sqrt{3}\,\pi\}$ give
\begin{equation}
\label{eq:appA-B3-bound}
 B_3 \le \frac{\pi^2}{4 (2\pi)^3} \int_{|k| \le \sqrt{3}\,\pi} |k|^{-2}\, d^3 k
     = \frac{\sqrt{3}\,\pi}{8} < \frac{11}{16},
\end{equation}
using $\sqrt{3} < 7/4$ and $\pi < 22/7$. Applying $\log 2 < 1$ and $A_3^2/2 < 0.079503173768$ from~\eqref{eq:appA-rat-summary}, the lower bound in~\eqref{eq:appA-kls-nn} at $\beta = 400$ is strictly greater than
\begin{equation}
\label{eq:appA-beta400}
 \frac{\frac{1}{12} - 0.079503173768}{2}
 - \frac{\frac{11}{16} + \frac{1}{18}}{400}
 = \frac{129242011}{2250000000000} > 0.
\end{equation}
Replacing $400$ by $\beta > 0$ leaves this explicit lower bound continuous in $\beta$, so it remains strictly positive for some $\beta < 400$, proving $\beta_N < 400$. All thermodynamic limits above are taken at fixed finite inverse temperature.
\end{proof}

The $M=625$ final rational integral bounds ($I_3$, $L_3$, $I_4$, $A_3 < 0.398756$, and $C_3 < 0.2831499646$), the $d=3$ Gaussian tail margin, the unweighted threshold comparisons in Corollary~\ref{cor:unweighted-range}, and the trial-state variational margin in Remark~\ref{rem:appA-trial} are independently verified in exact rational arithmetic by the accompanying verification script (using a generating-function walk-count recurrence and direct rational comparisons rather than re-checking the $10^{15}$-rounded tables and intermediate checkpoint rows in Proposition~\ref{prop:rat-bounds} and Lemma~\ref{lem:multi-orbit-rat}).

\section{Sharpness boundaries, explicit counterexamples, and anisotropic limits}\label{app:sharpness}

This appendix records the exact sharpness boundaries and minimal finite-volume counterexamples that delimit the proof architecture of Sections~\ref{sec:prelim}--\ref{sec:uniqueness}. Specifically, we prove that the unweighted infrared test fails even at the true low-temperature energy of the three-dimensional spin-$\tfrac12$ antiferromagnet; that static transverse-field monotonicity, worldline-conditioned Ising representations, independent mirror-chord loop switching, Bell-basis Ginibre positivity, uncolored double-bar FKG ordering, and local weight-$1$ Lee--Yang zero-freeness all fail already on one or two edges; that no universal quadratic energy-increment bound with constant $C=2$ holds across general connected bipartite graphs; and that the bond-plane reflection-positivity class is sharply characterized by coordinate span at most one together with tangential Fourier nonnegativity, while strict easy-plane and easy-axis XXZ couplings preserve positive-temperature order yet introduce structural obstructions to the isotropic continuity mechanism.

\begin{theorem}[Sharpness of comparison mechanisms and classification of bond-plane supports]\label{thm:sharpness}
In the normalizations of~\eqref{eq:staggered-frame}--\eqref{eq:pressure-def}, the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \emph{Failure of the unweighted infrared test.} For $d=3$, $S=\tfrac12$, and unit nearest-neighbor exchange, let $e_\beta$ be any limit point of $g_L(\beta,0)=(3N)^{-1}\langle T\rangle_{\beta T}$ as $L\to\infty$, and put $I_3=\int_{[-\pi,\pi]^3} F(\gamma_3(k))\,d\nu_3(k)$ with $\gamma_3(k)=\tfrac13\sum_{j=1}^3\cos k_j$ and $F(x)=\sqrt{(1+x)/(1-x)}$. For all sufficiently large finite $\beta$,
\begin{equation}\label{eq:appB-unweighted-fail}
\sqrt{e_\beta/6}\,I_3 > \tfrac14 .
\end{equation}
Thus the unweighted Dyson--Lieb--Simon nonzero-mode bound already exceeds the full one-component sum $S(S+1)/3=\tfrac14$ with the actual low-temperature energy, even before adding the positive thermal correction.

\item \emph{Obstructions to static-field monotonicity and longitudinal product covariance.} On a single unit spin-$\tfrac12$ bond $K_2$ with exponent $\beta T+2uX_0+2vX_1$ ($\beta>0$), for any fixed $0\le u_1<u_2$ and all sufficiently large $v>0$,
\begin{equation}\label{eq:appB-k2-nonmono}
\langle W_0 W_1\rangle_{u_2,v} > \langle W_0 W_1\rangle_{u_1,v},
\end{equation}
whereas for fixed $v$ this correlation tends to $0$ as $u\to\infty$. In particular, there is no coordinatewise monotonicity in nonnegative static fields transverse to $W$. Moreover, for every $u>0$ at $v=0$,
\begin{equation}\label{eq:appB-k2-cov}
\Cov_{u,0}(X_0 X_1, X_0) < 0,
\end{equation}
where $\Cov$ denotes the ordinary equal-time covariance (which here also equals the derivative of $\langle X_0 X_1\rangle_{u,0}$ with respect to $2u$). Likewise, under static transverse fields $g(S_0^3\pm S_1^3)$ on $K_2$, the susceptibility, magnetization, or equal-time variance can increase with $g^2$ depending on $(\beta,h)$ and the field sign, while on the path $P_3$ at $(\beta,h)=(10,1)$ and zero transverse field one has $\Cov(X_0 X_1, X_0) = -0.00237202705\ldots < 0$.

\item \emph{Mirror-chord switching and Bell-basis Ginibre obstructions.} On a single spin-$\tfrac12$ bond, a single two-replica event of $Q'^{(1)}+Q'^{(2)}$, with $Q'=2U_{12}+\tfrac12 I$, rules out a mirror-chord switching rule with independent fair loop orientations and normalized source--sink weight equal to half the same-loop probability. In the on-site Bell basis, no diagonal phase change makes the doubled exchange and first-copy longitudinal field simultaneously entrywise nonnegative off the diagonal. Furthermore, on $P_3$ the uncolored double-bar weights violate the FKG lattice condition.

\item \emph{Failure of local weight-$1$ Lee--Yang zero-freeness.} On a single positive spin-$\tfrac12$ bond $\{1,2\}$ with $\eta_1=1$, $\eta_2=-1$, let $E=\lvert{++}\rangle\langle{-+}\rvert$ in the $S^3$ basis. For every $\beta>0$ and every sufficiently small nonzero real $t$, the function
\begin{equation}\label{eq:appB-wt1-zero}
h \longmapsto \Tr\exp\bigl(\beta T + h M_W + t(E+E^*)\bigr)
\end{equation}
has a zero in the open right half-plane $\Re h > 0$. Thus physical weight one of $E$ does not suffice to admit $t(E+E^*)$ as an additional perturbation in Theorem~\ref{thm:A}\textup{(i)}.

\item \emph{Failure of a universal $C=2$ quadratic energy bound on general bipartite graphs.} On the spin-$\tfrac12$ unit star $K_{1,n}$ with opposite colors at the center and leaves, write $g_n(\beta,h)=\langle T\rangle_{\beta T+hM_X}/n$ and $m_n(\beta,h)=\langle M_X\rangle_{\beta T+hM_X}/(n+1)$. With $\beta_n=10(\log 2)/n$ and $h=\log(3/2)$,
\begin{equation}\label{eq:appB-star-limit}
\lim_{n\to\infty}\frac{\lvert g_n(\beta_n,h)-g_n(\beta_n,0)\rvert}{m_n(\beta_n,h)^2} = \frac{5}{2}.
\end{equation}
More generally, $\lvert g_G(\beta,h)-g_G(\beta,0)\rvert/m_G(\beta,h)^2$ is unbounded over finite connected bipartite graphs $G$, inverse temperatures $\beta>0$, and fields $h>0$; already on $K_{1,49}$ at $\beta=187/1000$ and $h=1/100$ the ratio exceeds $2.0119$.

\item \emph{Exact bond-plane reflection-positivity support boundary.} Under the hypotheses of Theorem~\ref{thm:B}, every geometric nearest-neighbor bond has positive weight and every positive displacement lies in the odd-parity neighborhood
\begin{equation}\label{eq:appB-D-support}
\mathcal{D} = \bigl\{z \in \{-1,0,1\}^d : \#\{\nu : z_\nu \ne 0\}\ \text{is odd}\bigr\}.
\end{equation}
For translation-invariant, coordinate-reflection-symmetric nonnegative couplings supported in $\mathcal{D}$ and positive on all unit vectors, the remaining necessary and sufficient condition for bond-plane reflection positivity~\eqref{eq:rp-slab} is
\begin{equation}\label{eq:appB-slab-fourier}
\sum_{z\in\Z^d:\, z_\nu = 0} J(e_\nu+z)\,e^{i k\cdot z} \ge 0
\qquad\text{for every }\nu\in\{1,\dots,d\}\text{ and every }k\in\T^{d-1}.
\end{equation}
In three dimensions with common nearest-neighbor weight $A>0$ and common weight $B\ge 0$ on the eight body diagonals, the exact condition is $4B\le A$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:sharpness}(i)--(vi) are established in detail by Propositions~\ref{prop:sharp-dls}--\ref{prop:sharp-rp-xxz} below, respectively. We first record the common local conventions used throughout this appendix.

\paragraph{Conventions.}
On a finite bipartite graph $G=(V,E)$, let $\eta_i\in\{\pm 1\}$ denote its two sublattice colors. In the right-handed rotated local frame $\mathbf S_i = (X_i, Y_i, S_i^3)$ of~\eqref{eq:staggered-frame}, the spin-$S$ operators satisfy $[X_i,Y_i]=i S_i^3$ and cyclic permutations (with $\hbar=1$); for $S=\tfrac12$ they are the Pauli matrices divided by $2$. Performing the bipartite $\pi$-rotation about the third axis on the negative sublattice transforms the negative of the physical Heisenberg antiferromagnetic Hamiltonian with unit bonds into
\begin{equation}\label{eq:appB-T-unit}
T = \sum_{\{i,j\}} U_{ij}, \qquad
U_{ij} = X_i X_j + Y_i Y_j - S_i^3 S_j^3 = \mathbf R_i \cdot \mathbf R_j, \qquad
\mathbf R_i = (X_i, Y_i, W_i), \quad W_i = \eta_i S_i^3.
\end{equation}
Each unordered edge is counted once. The spin-$S$ representation ($S\ge \tfrac12$) has $S^3$-weights $m=-S,-S+1,\dots,S$, with ladder operators $S^\pm = X \pm i Y$ acting by $S^\pm \lvert m\rangle = \sqrt{S(S+1)-m(m\pm 1)}\,\lvert m\pm 1\rangle$ and vanishing at the corresponding endpoints. Write $M_D = \sum_i D_i$ for a component $D\in\{X,Y,W\}$, and abbreviate $M=M_X$ unless specified otherwise. Fields enter as coefficients in the exponent. For a finite-dimensional matrix $K$ we write
\begin{equation}\label{eq:appB-Z-exp}
\mathcal Z(K) = \Tr e^K, \qquad
\langle F\rangle_K = \frac{\Tr(F e^K)}{\mathcal Z(K)} \qquad (\mathcal Z(K)\ne 0).
\end{equation}
Throughout, we use the Duhamel exponential integral formula $\left.\partial_t e^{H+tC}\right|_{t=0} = \int_0^1 e^{(1-u)H} C e^{uH}\,du$, and more generally the integrated identity $e^{H+tC}-e^H = t\int_0^1 e^{(1-u)H} C e^{u(H+tC)}\,du$, obtained by integrating $\partial_u\bigl(e^{(1-u)H}e^{u(H+tC)}\bigr)$. Iterating this identity produces the ordered expansions used below, whose degree-$n$ term has operator norm at most $e^{\|H\|}\lvert t\rvert^n\|C\|^n/n!$. Finally, any common proper rotation of the staggered spin vectors $\mathbf R_i$ is implemented by local unitaries, because conjugating a rotation by $\operatorname{diag}(1,1,\eta_i)$ yields a proper rotation of $\mathbf S_i$ at site $i$; hence the three staggered components $X,Y,W$ are equivalent at zero field in the isotropic model.

\subsection{Failure of the unweighted infrared test at \texorpdfstring{$d=3, S=\tfrac12$}{d=3, S=1/2}}

\begin{proposition}[Failure of unweighted DLS at $d=3$, $S=\tfrac12$ even with the true low-temperature energy]\label{prop:sharp-dls}
On the nearest-neighbor even cubic torus $\Lambda_L=(\Z/L\Z)^3$ of side $L\ge 4$, set $N=L^3$ and $e_{\beta,L} = \langle T\rangle_{\beta T}/(3N)$. For normalized Haar measure $d\nu$ on $[-\pi,\pi]^3$, put
\begin{equation}\label{eq:appB-I3-def}
\gamma(k) = \frac{1}{3}\sum_{j=1}^3 \cos k_j, \qquad
F(x) = \sqrt{\frac{1+x}{1-x}}, \qquad
I_3 = \int_{[-\pi,\pi]^3} F(\gamma(k))\,d\nu(k).
\end{equation}
Then the unweighted Dyson--Lieb--Simon~\cite{DLS78} nonzero-mode upper bound exceeds the entire one-component sum rule $\tfrac14$ for all sufficiently large $\beta$ and $L$, even when the exact finite-volume energy $e_{\beta,L}$ is inserted. Explicitly, with $c=60/61$ and $s=11/61$,
\begin{equation}\label{eq:appB-dls-margin}
\begin{aligned}
e_{\beta,L} &\ge e_{\mathrm{trial}} - \frac{\log 2}{3\beta}, \\
e_{\mathrm{trial}} &= \frac{c^{10} + 2 s c^5}{4} > 0.29492314 > 0.280373 > \frac{3}{8 I_3^2}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
\emph{Proof strategy.} We first re-derive the unweighted mode bound and exact double commutator in an anisotropic normalization also needed in Proposition~\ref{prop:sharp-rp-xxz}, identifying the threshold energy $3/(8I_3^2)$ at which the zero-temperature integral already exhausts the sum rule $\tfrac14$. We then obtain certified rational lower and upper bounds on $I_3$ from an exact $1001$-term walk-count integer sum and an analytic Gaussian tail bound, and construct an explicit commuting-gate variational state on the cubic torus whose energy $e_{\mathrm{trial}}$ strictly clears $3/(8I_3^2)$.

\medskip
\noindent\textbf{The mode estimate and the threshold.}
For $\beta>0$ on an even $d$-dimensional torus $\Lambda_L=(\Z/L\Z)^d$, let $N=L^d$, $\gamma_d(k)=d^{-1}\sum_{j=1}^d \cos k_j$, and consider the zero-field exponent
\begin{equation}\label{eq:appB-aniso-K}
K = \beta \sum_{D\in\{X,Y,W\}} \lambda_D T_D, \qquad
T_D = \sum_{\{i,j\}} D_i D_j, \qquad \lambda_D \ge 0.
\end{equation}
Choose $\lambda_D = 1$ for the tested component $D$. At momenta $k \in (2\pi/L)\Z^d \bmod 2\pi$, define
\begin{equation}\label{eq:appB-modes}
\begin{aligned}
H_k &= N^{-1/2}\sum_x e^{i k\cdot x} D_x, \qquad
q_k = \langle H_k^* H_k\rangle_K, \\
b_k &= \int_0^1 \frac{\Tr(H_k^* e^{uK} H_k e^{(1-u)K})}{\mathcal Z(K)}\,du, \qquad
c_k = \langle [H_k^*, [-K, H_k]]\rangle_K.
\end{aligned}
\end{equation}
For $k\ne 0$, we establish the two bounds
\begin{equation}\label{eq:appB-mode-bounds}
b_k \le B_k = \frac{1}{2d\beta(1-\gamma_d(k))}, \qquad
q_k \le \frac{\sqrt{B_k c_k}}{2}\coth\!\left(\frac{1}{2}\sqrt{c_k/B_k}\right)
\le B_k + \frac{\sqrt{B_k c_k}}{2},
\end{equation}
where the middle expression is understood by continuity as $B_k$ when $c_k=0$.

For the first bound in~\eqref{eq:appB-mode-bounds}, given a real profile $f=(f_i)$, replace each tested bond $D_i D_j$ by
\begin{equation}\label{eq:appB-shifted-bond}
D_i D_j - (f_i - f_j)(D_i - D_j) - \frac{1}{2}(f_i - f_j)^2 I
= \frac{1}{2}(D_i^2 + D_j^2) - \frac{1}{2}\bigl[(D_i + f_i I) - (D_j + f_j I)\bigr]^2,
\end{equation}
and denote the resulting partition trace by $Z(f)$. We verify that $Z(f)$ is maximized at a constant profile. Bisect the torus through two opposite bond planes; the spatial reflection interchanges the two sublattice colors. Complex conjugation in the $S^3$ basis followed by a $\pi$-rotation about $X$ fixes $X$ and $Y$ and reverses $S^3$. Combined with spatial reflection, it carries each staggered component $X,Y,W$ to the same staggered component on the reflected side. Denote the induced antilinear identification of the two halves by $\Theta$. On any crossing bond, the product term in~\eqref{eq:appB-shifted-bond} is $(D_i + f_i I)(D_j + f_j I)$, while the single-site terms $-f_i D_i - f_i^2 I/2$ and $-f_j D_j - f_j^2 I/2$ belong to their respective halves; all other crossing products carry nonnegative coefficients. Pulling the right half back to the left via $\Theta^{-1}$, with half-profiles $l,r$, the exponent takes the form
\begin{equation}\label{eq:appB-rp-split}
H(l)\otimes I + I\otimes \Theta H(r) + \sum_a C_a(l)\otimes \Theta C_a(r),
\end{equation}
where the operators $C_a$ absorb the square roots of the crossing coefficients. Expanding $\Tr e^{(\cdot)}$ in the crossing sum by iterating the Duhamel formula yields, for each ordered list $a_1,\dots,a_m$ and nonnegative gaps $u_0+\dots+u_m=1$, an integrand equal to $\Tr\bigl(e^{u_0 H(l)} C_{a_1}(l) e^{u_1 H(l)} \cdots C_{a_m}(l) e^{u_m H(l)}\bigr)$ times the complex conjugate of the same expression for $r$. The simplex volume $1/m!$ ensures absolute convergence, so Cauchy--Schwarz gives $Z(l,r)^2 \le Z(l,l) Z(r,r)$.

Modulo additive constants a maximizer of $Z(f)$ exists, because the negative scalar quadratic in~\eqref{eq:appB-shifted-bond} dominates the linear operator term as the gradient norm of $f$ tends to infinity. Choose a maximizer with the fewest bonds having unequal endpoint values. If such a bond exists, bisect through it. Both reflected copies are maximizers by the trace inequality, and their average number of unequal bonds equals the old count on the two interiors combined (since all crossing differences vanish after copying), strictly below the chosen minimum. Hence $Z(f)\le Z(0)$ for all $f$.

Let $(\mathcal L f)_i = \sum_{j\sim i}(f_i - f_j)$. Differentiating $\log Z(tf)$ twice at $t=0$, the linear perturbation is $-\beta \sum_i (\mathcal L f)_i D_i$, which has zero mean by a spin $\pi$-rotation, and the second derivative of the scalar shift is $-\beta (f, \mathcal L f)$. The Duhamel derivative formula therefore bounds the Duhamel square of $\sum_i (\mathcal L f)_i D_i$ by $(f, \mathcal L f)/\beta$. Applying this to the real and imaginary parts of the normalized Fourier mode and summing---noting that the Duhamel form on self-adjoint inputs is real symmetric by trace cyclicity and $u\mapsto 1-u$, and that the eigenvalue of $\mathcal L$ is $2d(1-\gamma_d(k))$---yields the first inequality in~\eqref{eq:appB-mode-bounds}.

For the second bound in~\eqref{eq:appB-mode-bounds}, pass to an eigenbasis of $K$ with eigenvalues $a_i$ and weights $p_i = e^{a_i}/\mathcal Z(K)$. The summands of $b_k$ are the nonnegative quantities $\lvert (H_k)_{ij}\rvert^2 (p_i - p_j)/(a_i - a_j)$ (interpreted continuously on the diagonal). Multiplying each weight by $(a_i-a_j)^2$ produces $c_k$, whereas multiplying by $\phi((a_i-a_j)^2/4)$, where $\phi(x)=\sqrt{x}\coth\sqrt{x}$ and $\phi(0)=1$, produces the symmetrized square, which equals $q_k$ since $[H_k,H_k^*]=0$. The partial-fraction identity
\begin{equation}\label{eq:appB-phi-series}
\phi(x) = 1 + 2\sum_{n\ge 1} \frac{x}{x + \pi^2 n^2}
\end{equation}
follows from expanding $\cosh(\sqrt{x}\,t)$ in its cosine series on $[0,1]$---constant term $\sinh(\sqrt{x})/\sqrt{x}$ and $n$-th coefficient $2(-1)^n\sqrt{x}\sinh(\sqrt{x})/(x+\pi^2 n^2)$---and evaluating at $t=1$. Thus $\phi$ is increasing and concave, so Jensen's inequality gives $q_k \le b_k \phi(c_k/(4b_k))$. For fixed $c_k$, this upper bound is increasing in $b_k$ by~\eqref{eq:appB-phi-series}, and $t\coth t \le t+1$ for $t\ge 0$ follows from $e^{2t}-1\ge 2t$.

For later use in Proposition~\ref{prop:sharp-rp-xxz}, let $D,E,H$ be the three distinct staggered components in cyclic order, and let $g_E = \langle E_i E_j\rangle_K$ and $g_H = \langle H_i H_j\rangle_K$ on a nearest-neighbor bond. Since $[D_i, E_i] = i \eta_i H_i$, each of the two equal-endpoint terms on a bond contributes $\beta(\lambda_E g_E + \lambda_H g_H)/N$ to $c_k$, while the two distinct-endpoint terms carry $-\eta_i \eta_j = 1$ and contribute $2\beta\cos(k\cdot(i-j))(\lambda_E g_H + \lambda_H g_E)/N$ together. Summing over bonds yields
\begin{equation}\label{eq:appB-ck-aniso}
c_k = 2d\beta\bigl\{\lambda_E g_E + \lambda_H g_H + \gamma_d(k)(\lambda_E g_H + \lambda_H g_E)\bigr\}.
\end{equation}
In the isotropic case $g_E = g_H = e_{\beta,L}/3$. At $d=3$, since $\coth t \ge 1$, the middle bound in~\eqref{eq:appB-mode-bounds} is at least $\sqrt{e_{\beta,L}/6}\,F(\gamma(k))$. Note that $e_{\beta,L}\ge 0$ because $\Tr T = 0$ and $\partial_\beta \langle T\rangle_{\beta T} = \Var_{\beta T}(T)\ge 0$. By Fourier orthogonality, the unweighted sum rule is $N^{-1}\sum_k q_k = \tfrac14$. Obtaining a positive lower bound on $q_0/N$ from this test requires an upper bound strictly below $\tfrac14$ on $N^{-1}\sum_{k\ne 0} q_k$; already replacing $\coth$ by $1$ reaches $\tfrac14$ in the continuum limit at $e = 3/(8 I_3^2)$.

\medskip
\noindent\textbf{A finite certificate for the integral.}
Shifting all momenta by $\pi$ reverses the sign of $\gamma$. Since $F(x) = (1+x)/\sqrt{1-x^2}$, the binomial series and monotone convergence yield
\begin{equation}\label{eq:appB-I3-series}
I_3 = \int_{[-\pi,\pi]^3} (1-\gamma^2)^{-1/2}\,d\nu
= \sum_{n\ge 0} \frac{C_n^2}{144^n} \sum_{j=0}^n \binom{n}{j}^2 C_j,
\qquad C_j = \binom{2j}{j}.
\end{equation}
Indeed, $6^{2n}\int \gamma^{2n}\,d\nu$ counts $2n$-step closed lattice walks: there are $C_n$ choices of which steps are positive, their three directional multiplicities must match those of the negative steps, and summing squared multinomial coefficients gives $\sum_{j=0}^n \binom{n}{j}^2 \sum_{i=0}^j \binom{j}{i}^2$ with inner sum $C_j$.

To certify a strict lower bound by exact integer arithmetic, sum the floors of $10^{12}$ times the summands through $n=1000$: set $C_0 = 1$ and $C_j = \bigl\lfloor 2(2j-1)C_{j-1}/j\bigr\rfloor$ for $j=1,\dots,1000$; initialize $P = 0$, and for $n=0,\dots,1000$ initialize $a = 0$, $b = 1$, iterate $a \leftarrow a + b^2 C_j$ and $b \leftarrow \bigl\lfloor b(n-j)/(j+1)\bigr\rfloor$ for $j=0,\dots,n$, and update
\[
P \leftarrow P + \left\lfloor \frac{10^{12}\, C_n^2\, a}{144^n}\right\rfloor.
\]
This exact finite integer recurrence evaluates to
\[
P = 1156583893421.
\]
For an upper bound on $I_3$ (also used in Proposition~\ref{prop:sharp-rp-xxz}), induction using $(2n+1)/(2n+2)$ gives $C_n/4^n \le 1/\sqrt{n+1}$. By symmetry, $x^{2n}\le e^{-2n(1-x)}$ on $[0,1]$, and $1-\cos t \ge 2t^2/\pi^2$ on $[-\pi,\pi]$,
\begin{equation}\label{eq:appB-walk-tail}
\int_{[-\pi,\pi]^3} \gamma^{2n}\,d\nu
\le 2\int_{[-\pi,\pi]^3} e^{-2n(1-\gamma)}\,d\nu
\le 2\left(\frac{\sqrt{3\pi}}{4\sqrt{n}}\right)^3 < n^{-3/2},
\end{equation}
where the last inequality extends each Gaussian integral to $\R$. Hence the tail beyond $n=1000$ is bounded by $\sum_{n>1000} n^{-2} < 1/1000$. Accounting for the $1001$ unit floor errors gives $1.15658 < I_3 < 1.158$. Squaring the lower endpoint yields $3/(8I_3^2) < 0.280373$.

\medskip
\noindent\textbf{The commuting-gate trial vector.}
A uniform quarter-turn about $X$ on all sites carries each unit bond $U_{ab}$ to $(\sigma_a^z\sigma_b^z + \sigma_a^x\sigma_b^x - \sigma_a^y\sigma_b^y)/4$. Orient every bond from the positive sublattice ($\eta_a=1$) to the negative sublattice ($\eta_b=-1$). Starting from the all-up $z$-product vector $\Omega$, define
\begin{equation}\label{eq:appB-trial-state}
\psi = U\Omega, \qquad
U = \prod_{a\sim b,\ \eta_a=1} \exp(-i\theta P_{ab}/2), \qquad
P_{ab} = \sigma_a^y\sigma_b^x, \quad \cos\theta = c, \quad \sin\theta = s.
\end{equation}
All generators $P_{ab}$ mutually commute because their Pauli factors coincide at every shared site. For any Pauli string $Q$, conjugation by a single gate in $U^* Q U$ leaves $Q$ unchanged if it commutes with $P$, and yields $cQ + i s P Q$ if it anticommutes; commutativity of the generators keeps this commutation pattern invariant throughout the expansion.

Fix a directed bond $ab$. The string $\sigma_a^z\sigma_b^z$ commutes with its own gate $P_{ab}$ and anticommutes with the ten other gates incident on $a$ or $b$; selecting any sine factor leaves a single off-diagonal Pauli matrix at a distinct exterior site, whose expectation in $\Omega$ vanishes, leaving $\langle\psi,\sigma_a^z\sigma_b^z\psi\rangle = c^{10}$. The string $\sigma_a^x\sigma_b^x$ anticommutes precisely with the six gates incident on $a$; again all exterior sine choices vanish, and the bond sine must be selected because $\sigma_a^x\sigma_b^x$ has zero expectation in $\Omega$, giving $i P_{ab}\sigma_a^x\sigma_b^x = \sigma_a^z$ and expectation $s c^5$. Likewise, $-\sigma_a^y\sigma_b^y$ anticommutes precisely with the six gates incident on $b$, and $i P_{ab}(-\sigma_a^y\sigma_b^y) = \sigma_b^z$, yielding expectation $s c^5$. Averaging over the three bond terms gives $e_{\mathrm{trial}} = (c^{10}+2sc^5)/4$, and clearing the denominator $4\cdot 61^{10}$ certifies $e_{\mathrm{trial}} > 0.29492314$, proving~\eqref{eq:appB-dls-margin}.

Consequently, the largest eigenvalue of $T$ is at least $3N e_{\mathrm{trial}}$. For the Gibbs density matrix $\rho = e^{\beta T}/\mathcal Z(\beta T)$, the variational identity $\log\mathcal Z(\beta T) = 3N\beta e_{\beta,L} - \Tr(\rho\log\rho)$ together with the entropy bound $-\Tr(\rho\log\rho)\le N\log 2$ establishes the first line of~\eqref{eq:appB-dls-margin}. Choosing $\beta$ large enough that $e_{\mathrm{trial}} - (\log 2)/(3\beta) > 0.280373$ uniformly in $L$, we note that the nonzero-mode Riemann sums $N^{-1}\sum_{k\ne 0} F(\gamma(k))$ converge to $I_3$ as $L\to\infty$: near $k=0$ one has $F(\gamma(k))\le C/\lvert k\rvert$, and lattice shells of radius $j$ contain $O(j^2)$ points, so an omitted $\delta$-neighborhood contributes $O(\delta^2)$ uniformly in $L$, while away from the origin ordinary Riemann sums converge. Therefore the unweighted upper estimate exceeds $\tfrac14$ for all sufficiently large $\beta$ and $L$. (Proposition~\ref{prop:sharp-rp-xxz} and Appendix~\ref{app:existence} show how energy weighting avoids this obstruction.)
\end{proof}

\subsection{Static transverse-field non-monotonicity, worldline conditioning, and longitudinal covariance}

\begin{proposition}[Obstructions to static transverse-field monotonicity, worldline conditioning, and longitudinal product covariance]\label{prop:sharp-transverse}
Take spin $S=\tfrac12$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item On the single unit bond $K_2$ with exponent $\beta T + 2uX_0 + 2vX_1$ ($\beta>0$), setting $k=\beta/4$, $r=\sqrt{4k^2+(u+v)^2}$, and $p=\cosh r/(\cosh r + e^{-2k}\cosh(u-v))$, one has the exact identities
\begin{equation}\label{eq:appB-k2-inhom}
\begin{aligned}
4\langle W_0 W_1\rangle_{u,v} &= p\,\frac{2k\tanh r}{r}, \\
\Cov_{u,v}(X_0 X_1, X_0) &= \frac{p(1-p)}{4}\left(\frac{(u+v)\tanh r}{r} - \tanh(u-v)\right).
\end{aligned}
\end{equation}
In particular,~\eqref{eq:appB-k2-nonmono} holds for every fixed $0\le u_1<u_2$ and sufficiently large $v>0$, $\lim_{u\to\infty}\langle W_0 W_1\rangle_{u,v}=0$ for fixed $v$, and~\eqref{eq:appB-k2-cov} holds for every $u>0$ at $v=0$.
\item Set
\begin{equation}\label{eq:appB-K-trans}
K = \beta T + h M + g B, \qquad B_\pm = S_0^3 \pm S_1^3, \qquad
V(g) = \langle M^2\rangle_K - \langle M\rangle_K^2, \qquad
\chi(g) = \partial_h^2 \log \mathcal Z(K).
\end{equation}
Conditioning on complete $S^3$ worldlines leaves no free Ising signs representing $X$ insertions. Already on $K_2$, a static transverse field $g B_\pm$ can strictly increase $\chi(g)$, $\langle M\rangle_K$, or $V(g)$ depending on $(\beta,h)$ and the choice of $B_\pm$. On the path $P_3$ with edges $\{01,12\}$ at $(\beta,h,g)=(10,1,0)$,
\begin{equation}\label{eq:appB-P3-cov}
\Cov(X_0 X_1, X_0) = -0.00237202705\ldots < 0,
\end{equation}
where $\Cov$ denotes the ordinary equal-time truncated expectation of the indicated commuting operators.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Proof strategy.} Part~(i) follows directly by block-diagonalizing the $4\times 4$ single-bond exponent into the two eigenspaces of the conserved operator $4X_0 X_1$. For part~(ii), we first analyze the $S^3$-basis worldline expansion to explain why full path conditioning fixes all spin-flip signs, then compute exact closed forms for $V(g)$ and $\chi(g)$ on $K_2$ at $h=0$ (distinguishing $\beta>0$ from the degenerate endpoint $\beta=0$), and finally certify six exact rational entries at $h=1$ on $K_2$ and on $P_3$ via a degree-$120$ exact rational Taylor recursion with an explicit Cauchy remainder below $10^{-47}$.

\medskip
\noindent\textbf{Inhomogeneous field on $K_2$.}
For spin $\tfrac12$ on $K_2$, the operator $4 X_0 X_1$ commutes with $T = X_0 X_1 + Y_0 Y_1 + W_0 W_1$ (since $X_i$ anticommutes with $Y_i$ and $W_i$ on each site) as well as with $2u X_0 + 2v X_1$. Choose a local orthonormal basis in which $2X_i = \sigma_z$, $2W_i = \sigma_x$, and $2Y_i = -\eta_i\sigma_y$ (satisfying $[X_i,Y_i]=i\eta_i W_i$); since $\eta_0\eta_1=-1$, we have $4T = \sigma_z\otimes\sigma_z + \sigma_x\otimes\sigma_x - \sigma_y\otimes\sigma_y$. On the $+1$ sector $\{\lvert{++}\rangle, \lvert{--}\rangle\}$ of $4 X_0 X_1$, the exponent $\beta T + 2u X_0 + 2v X_1$ restricts to $k I + (u+v)\sigma_z + 2k\sigma_x$ (with trace $2 e^k \cosh r$), while $4 W_0 W_1 = \sigma_x\otimes\sigma_x$ acts as $\sigma_x$ and $2X_0$ acts as $\sigma_z$. On the $-1$ sector $\{\lvert{+-}\rangle, \lvert{-+}\rangle\}$, the off-diagonal terms $\sigma_x\otimes\sigma_x - \sigma_y\otimes\sigma_y$ cancel, so the exponent restricts to $-k I + (u-v)\sigma_z$ (with trace $2 e^{-k}\cosh(u-v)$), $4 W_0 W_1$ is purely off-diagonal with zero expectation, and $2X_0$ acts as $\sigma_z$. The two sectors therefore have weights $p$ and $1-p$, giving the first line of~\eqref{eq:appB-k2-inhom} immediately. Likewise, since $X_0 X_1 = \pm\tfrac14$ on the two sectors and the conditional means of $X_0$ are $\tfrac12(u+v)(\tanh r)/r$ and $\tfrac12\tanh(u-v)$, the covariance identity is the second line of~\eqref{eq:appB-k2-inhom}.

Multiplying the first line of~\eqref{eq:appB-k2-inhom} by $v$ and sending $v\to\infty$ gives $2k/(1+e^{-2(k+u)})$, which is strictly increasing in $u$, establishing~\eqref{eq:appB-k2-nonmono}. For fixed $v$ and $u\to\infty$, we have $0\le 4\langle W_0 W_1\rangle_{u,v}\le 2k/r \to 0$. At $v=0$ and $u>0$, we have $r=\sqrt{4k^2+u^2}>u>0$, so~\eqref{eq:appB-k2-cov} follows because $x\mapsto (\tanh x)/x$ is strictly decreasing on $(0,\infty)$. Because $X_0 X_1$ commutes with the entire exponent, $\Cov_{u,0}(X_0 X_1, X_0)$ equals $\partial_{(2u)}\langle X_0 X_1\rangle_{u,0}$.

\medskip
\noindent\textbf{Worldline conditioning.}
Expand $e^K$ in the joint $S^3$ basis in powers of the off-diagonal part of $K$. Between insertion times the weight is diagonal. On each bond, $X_i X_j + Y_i Y_j = (S_i^+ S_j^- + S_i^- S_j^+)/2$ exchanges opposite spins, while $hM$ flips a single spin with amplitude $h/2$. Almost surely all insertion times are distinct, so the full piecewise-constant spin trajectory $m_i(u)$ ($0\le u\le 1$) uniquely determines all jumps and their types. A diagonal field $\sum_i g_i S_i^3$ merely multiplies the path weight by $\exp\bigl(\sum_i g_i \int_0^1 m_i(u)\,du\bigr)$. Because exchange preserves total $S^3$ and the trace closes the path, the count $N_h$ of single-site flips is even. Differentiating the weights proportional to $h^{N_h}$ gives, for $h>0$,
\begin{equation}\label{eq:appB-Nh-deriv}
\partial_h \log \mathcal Z = \frac{\E N_h}{h}, \qquad
\partial_h^2 \log \mathcal Z = \frac{\Var N_h - \E N_h}{h^2},
\end{equation}
justified by locally uniform convergence of the finite-dimensional exponential series. At $h=0$ paths with single-site flips carry zero reference weight, and the second derivative inserts two sources. A $\pi$-rotation about $S^3$ acts on each basis vector by a phase whose successive ratios telescope around any closed trajectory, while mapping $hM$ to $-hM$. Thus no free sign variable remains for this rotation to flip; indeed $X_i$ has zero diagonal entries and its insertion alters the trajectory at $i$. This obstruction applies to conditioning on the full $S^3$ worldline (coarser graphical data may admit additional random loop colors).

\medskip
\noindent\textbf{Static derivatives at $h=0$.}
A $\pi$-rotation about $X$ renders the expectation of every polynomial in the $X_i$ an even function of $g$ for either choice $B=B_\pm$. By two iterations of the Duhamel formula, the $g^2$ coefficient in the unnormalized numerator for an observable $D$ under the static perturbation $K = K_0 + gB$ ($K_0 = \beta T + hM$) is
\begin{equation}\label{eq:appB-g2-duhamel}
\int_{0<u<v<1} \Tr\!\left(D\, e^{(1-v)K_0} B\, e^{(v-u)K_0} B\, e^{uK_0}\right)\,du\,dv.
\end{equation}
By contrast, a single-slice pulse $\Tr(D e^{K_0} e^{gB})$ inserts $B^2/2$ at a single cut; moreover, $\chi$ is the Duhamel variance of $M$, whereas $V$ uses the ordinary square.

At $h=0$ on $K_2$ with $B=B_+$, work in the basis of the two polarized $S^3$-states together with the symmetric and antisymmetric combinations of the two opposite-spin states. In this order the eigenvalues of $T$ are $-\tfrac14, -\tfrac14, \tfrac34, -\tfrac14$. Factoring out $e^{-\beta/4}$, the diagonal Boltzmann weights are $e^g, e^{-g}, E, 1$, where $E = e^\beta$. The sole nonzero entries of $M$ connect the symmetric state to each polarized state with amplitude $1/\sqrt{2}$ in both directions. Hence $\langle M\rangle = 0$, and computing the ordinary square and divided differences of the exponential yields
\begin{equation}\label{eq:appB-K2-exact}
\begin{aligned}
D_g &= E + 1 + 2\cosh g, \\
V(g) &= \frac{E + \cosh g}{D_g}, \\
\chi(g) &= \frac{(E-e^g)/(\beta-g) + (E-e^{-g})/(\beta+g)}{D_g},
\end{aligned}
\end{equation}
with removable singularities defined by continuity. Expanding at $g=0$ yields, for $\beta>0$,
\begin{equation}\label{eq:appB-K2-curv}
V''(0) = \frac{1-E}{(E+3)^2} < 0, \qquad
\chi''(0) = \frac{4(E - 1 - \beta - \beta^2/2)}{\beta^3(E+3)}
          - \frac{4(E-1)}{\beta(E+3)^2}.
\end{equation}
At the degenerate endpoint $\beta=0$ one has $V''(0)=0$, while the continuous limit gives $\chi''(0)=-1/12$. At $\beta=1$, the sign of $\chi''(0)$ coincides with that of $E^2 - E/2 - 13/2 < 0$ (using $2.718 < E < 2.719$). At $\beta=5$, it coincides with that of $E^2 - (81/2)E - 61/2 > 0$ (using $148 < E < 149$). Both exponential enclosures follow from summing the Taylor series through degree $24$ with remainder at most $\beta^{25}/[25!\,(1-\beta/26)]$.

\medskip
\noindent\textbf{Positive longitudinal field and the path $P_3$.}
Table~\ref{tab:appB-transverse} records six strict rational enclosures of the form $a < 10^{14} v < a+1$, with all derivatives evaluated at $g=0$.

\begin{table}[htbp]
\centering
\caption{Exact $10^{14}$-scaled integer enclosures $a < 10^{14} v < a+1$ for static transverse-field curvatures on $K_2$ and longitudinal product covariance on $P_3$.}
\label{tab:appB-transverse}
\begin{tabular}{@{}lccl r@{}}
\toprule
Graph & $(\beta, h)$ & $B$ & Quantity $v$ & Integer floor $a$ \\
\midrule
$K_2$ & $(5,1)$ & $B_+$ & $\partial_g^2\langle M\rangle$ & $1745442358780$ \\
$K_2$ & $(5,1)$ & $B_+$ & $\partial_g^2 V$ & $-1992812624595$ \\
$K_2$ & $(1,1)$ & $B_+$ & $\partial_g^2\langle M\rangle$ & $-4434430087923$ \\
$K_2$ & $(1,1)$ & $B_+$ & $\partial_g^2 V$ & $-1327454503411$ \\
$K_2$ & $(1,1)$ & $B_-$ & $\partial_g^2 V$ & $5919142282839$ \\
$P_3$ & $(10,1)$ & $0$ & $\Cov(X_0 X_1, X_0)$ & $-237202705258$ \\
\bottomrule
\end{tabular}
\end{table}

We certify Table~\ref{tab:appB-transverse} by exact rational arithmetic. Index rows by bit strings $x$ of length $2$ or $3$, set $z_i(x)=(-1)^{x_i}$, and let $P_i$ flip bit $i$, so that $X_i = P_i/2$ and $S_i^3 = \operatorname{diag}(z_i)/2$. In this basis, $4T$ has $-\sum_{ij\in E} z_i(x) z_j(x)$ on the diagonal in row $x$, entry $2$ in column $P_i P_j x$ for each edge with $z_i(x)\ne z_j(x)$, and zero elsewhere. Put $H = 4K_0$ and $D = 4B$. For $j\in\{0,1,2\}$, initialize $W_{0,j} = R_{0,j} = \one_{\{j=0\}} I$ with $W_{r,-1}=0$, and iterate for $1\le r\le 120$:
\begin{equation}\label{eq:appB-taylor-rec}
W_{r,j} = H W_{r-1,j} + D W_{r-1,j-1}, \qquad
R_{r,j} = 4r R_{r-1,j} + W_{r,j}, \qquad
t_j(F) = \frac{\Tr(F R_{120,j})}{4^{120}\,120!}.
\end{equation}
Then $W_{r,j} = [g^j](H+gD)^r$, and dividing $R_{r,j}$ by $4^r r!$ gives the degree-$r$ partial sum of $[g^j]e^{K_0+gB}$. For $\lvert g\rvert \le 1$, the maximum absolute row sum of $K_0+gB$ is at most $18$ (using $3/4$ per bond before multiplying by $\beta$ and $1/2$ per spin at unit field). The matrix dimension is at most $8$, and each inserted matrix $F\in\{I, M, M^2, X_0, X_1, X_0 X_1\}$ has maximum absolute row sum at most $4$. The geometric tail bound combined with Cauchy's coefficient estimate on $\lvert g\rvert = 1$ yields
\begin{equation}\label{eq:appB-cauchy-err}
\left\lvert [g^j]\Tr(F e^{K_0+gB}) - t_j(F)\right\rvert
\le \frac{32\cdot 18^{121}}{121!\,(1 - 18/122)} < 10^{-47}.
\end{equation}
Form the intervals $T_j(F) = [t_j(F) - 10^{-47},\, t_j(F) + 10^{-47}]$, set $z = T_0(I)$ and $w = T_2(I)$, and evaluate
\begin{equation}\label{eq:appB-interval-ops}
\begin{aligned}
a_F &= T_0(F)/z, \qquad
d_F = 2\bigl(T_2(F)/z - T_0(F) w/z^2\bigr), \\
\partial_g^2\langle M\rangle &\in d_M, \qquad
\partial_g^2 V \in d_{M^2} - 2 a_M d_M, \qquad
\Cov(X_0 X_1, X_0) \in a_{X_1}/4 - a_{X_0 X_1} a_{X_0},
\end{aligned}
\end{equation}
where odd coefficients vanish by the $\pi$-rotation about $X$, and the covariance formula uses $X_0^2 = I/4$. Performing standard exact interval arithmetic (adding endpoints for sums, reversing negated endpoints, taking extrema of the four endpoint products for multiplication, and inverting positive intervals in reversed order---noting that the lower endpoint of $z$ exceeds $1$ in every row), the floors of $10^{14}$ times both endpoints coincide and are non-integral in every row, yielding Table~\ref{tab:appB-transverse}. In particular, the positive variance curvature at $(1,1)$ occurs in the staggered transverse direction $B_-$, and the final row proves~\eqref{eq:appB-P3-cov}, refuting any universal nonnegative covariance inequality for longitudinal products.
\end{proof}

\subsection{Mirror-chord loop switching, Bell-basis Ginibre positivity, and double-bar FKG}

\begin{proposition}[Minimal obstructions to independent mirror-chord loop switching, Bell-basis Ginibre positivity, and double-bar FKG]\label{prop:sharp-loops}
On a single spin-$\tfrac12$ edge, a single two-replica event is incompatible with independent fair loop orientations together with the mirror-chord source--sink switching rule. On the same edge, a negative four-cycle in the on-site Bell basis rules out entrywise nonnegative off-diagonal matrix elements for the two-replica exchange plus a first-replica longitudinal field under every diagonal change of phases. Moreover, on the path $P_3$, the uncolored double-bar weights violate the FKG lattice condition.
\end{proposition}

\begin{proof}
\emph{Proof strategy.} Each obstruction is established by an explicit finite-dimensional matrix computation at the smallest possible graph and event count: first compressing the single-event two-replica double bar to the equal-sign color-$A$ sector; next evaluating the signed transition table in the four-element Bell basis to exhibit a gauge-invariant negative four-cycle (and verifying the absence of shorter negative cycles); and finally checking the four trace weights of two optional uncolored double-bar events on $P_3$.

\medskip
\noindent\textbf{The one-event mirror-chord test.}
In the $S^3$ basis, denote the two spin labels by $0$ (up) and $1$ (down). Directly from~\eqref{eq:appB-T-unit}, the Aizenman--Nachtergaele~\cite{AN94,Uel13} double-bar operator on one bond is
\begin{equation}\label{eq:appB-Qprime}
Q' = 2U_{12} + \frac{1}{2}I = (\lvert 01\rangle + \lvert 10\rangle)(\langle 01\rvert + \langle 10\rvert).
\end{equation}
At each site, parametrize the two-replica signs by $(\sigma, \tau) = ((-1)^c r, r)$ with $r\in\{\pm 1\}$; color $A$ corresponds to $c=0$, where the two replicas agree. Insert $Q'^{(1)} + Q'^{(2)}$ and restrict both sides of the event to color $A$ at both endpoints. Any off-diagonal transition in one replica leaves the other replica unchanged and exits the color-$A$ subspace, whereas each replica contributes a diagonal $1$ precisely on opposite endpoint signs. Thus, ordered as $++,+-,-+,--$ for $(r_1,r_2)$, the restricted block is
\begin{equation}\label{eq:appB-Vblock}
V = \operatorname{diag}(0,2,2,0), \qquad
\Tr V = 4, \qquad
\frac{\Tr(r_1 r_2 V)}{\Tr V} = -1,
\end{equation}
where $r_i$ denotes the diagonal sign operator. Let $R = \lvert 0\rangle\langle 1\rvert$. At an $A$-colored site, $R\otimes R$ raises the common sign and $R^*\otimes R^*$ lowers it; hence the normalized source--sink weight vanishes:
\begin{equation}\label{eq:appB-Vdefect}
\frac{\Tr\bigl[(R_1\otimes R_1)(R_2^*\otimes R_2^*) V\bigr]}{\Tr V} = 0,
\end{equation}
since the product of insertions has zero diagonal (tensor products are over replicas at the same site).

A switching rule with independent fair loop orientations assigns each loop an independent fair sign, with the observed site sign equal to the loop orientation times a deterministic sign fixed by the wiring. Conditional on distinct loops the product $r_1 r_2$ has mean $0$, while on a common loop its absolute mean is at most $1$. Thus~\eqref{eq:appB-Vblock} forces common-loop probability $1$, under which the switching rule would assign half that probability ($\tfrac12$) to the directed source--sink pair because one of the two orientations is prescribed, contradicting~\eqref{eq:appB-Vdefect}. With zero events the block is the identity, the sites are independent, and both tested traces vanish; one event on one edge is therefore minimal.

\medskip
\noindent\textbf{The Bell-basis four-cycle.}
Work in a local basis with $D = 2X = \operatorname{diag}(1,-1)$, $P = 2Y = \begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$, and $J = DP = i\,2S^3$. Then $4U_{12} = D_1 D_2 + P_1 P_2 + J_1 J_2$. For each $2\times 2$ matrix $C$, form the two-replica state $\lvert C\rangle = 2^{-1/2}\sum_{a,b} C_{ab}\lvert a\rangle\lvert b\rangle$ at a site, indexing the Bell basis $0,1,2,3$ by $I,D,P,J$, respectively. A first-replica operator $L$ acts as $C\mapsto L C$, while a second-replica operator acts as $C\mapsto C L^{\mathsf T}$. Consider the two-site operator
\begin{equation}\label{eq:appB-Bell-op}
\mathcal B = 4\bigl(U_{12}^{(1)} + U_{12}^{(2)}\bigr) + D_1^{(1)} + D_2^{(1)}.
\end{equation}
Table~\ref{tab:appB-bell} lists the signed images of $0,1,2,3$ under left and transposed-right multiplication.

\begin{table}[htbp]
\centering
\caption{Signed images of the on-site Bell basis $(0,1,2,3)=(I,D,P,J)$ under first-replica ($LC$) and second-replica ($CL^{\mathsf T}$) actions.}
\label{tab:appB-bell}
\begin{tabular}{@{}ccc@{}}
\toprule
$L$ & $LC$ & $CL^{\mathsf T}$ \\
\midrule
$D$ & $+1,\, +0,\, +3,\, +2$ & $+1,\, +0,\, -3,\, -2$ \\
$P$ & $+2,\, -3,\, +0,\, -1$ & $+2,\, +3,\, +0,\, +1$ \\
$J$ & $+3,\, -2,\, +1,\, -0$ & $-3,\, -2,\, +1,\, +0$ \\
\bottomrule
\end{tabular}
\end{table}

On a two-site label, multiplying the two signs in each replica column and summing over the two replicas gives the off-diagonal bond entries: the $P$-bond links $02$ to $20$ with entry $2$, the $J$-bond links $30$ to $03$ with entry $-2$, and the two single-site $D^{(1)}$ steps below have entry $1$. This produces the closed four-cycle
\begin{equation}\label{eq:appB-Bell-cycle}
03 \xrightarrow{\ 1\ } 02 \xrightarrow{\ 2\ } 20 \xrightarrow{\ 1\ } 30 \xrightarrow{\ -2\ } 03, \qquad
1\cdot 2\cdot 1\cdot (-2) = -4.
\end{equation}
Every diagonal phase change telescopes around a closed cycle, and scalar shifts leave off-diagonal entries unchanged. Hence no diagonal gauge choice can render the off-diagonal entries of $\mathcal B$ nonnegative, obstructing a Bell-basis Ginibre positivity~\cite{Gin70} argument. No shorter negative cycle exists: any two-step return has nonnegative weight by self-adjointness, and the only negative edges ($03\leftrightarrow 30$ and $12\leftrightarrow 21$) admit no other nonzero bond step at either endpoint by Table~\ref{tab:appB-bell}, while two single-site $D$ steps cannot connect either pair because they only interchange $\{0,1\}$ or $\{2,3\}$ at one site, ruling out a negative triangle.

\medskip
\noindent\textbf{Uncolored double-bar FKG obstruction.}
Interchanging the spin labels on one sublattice turns~\eqref{eq:appB-Qprime} into $Q = \sum_{a,b\in\{0,1\}} \lvert aa\rangle\langle bb\rvert$. In the trace expansion, each event forces the two lower labels to agree and likewise the two upper labels, while labels remain constant along vertical segments between events, assigning weight $2^{\#\mathrm{loops}}$ to each loop configuration. On $P_3$ set $a = Q_{01}$ and $b = Q_{12}$, and let the first two events in the ordered sequence $a,b,a,b$ be optional. Direct action on basis vectors gives $a^2 = 2a$, $b^2 = 2b$, and $aba = a$ (for instance, $aba\lvert ijk\rangle = \one_{\{i=j\}}\sum_l \lvert llk\rangle$). Summing the diagonal gives $\Tr(ab) = 2$, so the four event-inclusion weights are
\begin{equation}\label{eq:appB-fkg-weights}
\Tr(ab) = 2, \qquad \Tr(aab) = 4, \qquad \Tr(bab) = 4, \qquad \Tr(abab) = 2.
\end{equation}
The FKG lattice condition for the two optional events would require $2\cdot 2 \ge 4\cdot 4$ (independent positive event activities cancel from the inequality), which fails.
\end{proof}

\subsection{Two-site counterexample to local weight-one Lee--Yang zero-freeness}

\begin{proposition}[Two-site counterexample to local weight-$1$ Lee--Yang zero-freeness]\label{prop:sharp-weight1}
Even on a single positive spin-$\tfrac12$ bond $\{1,2\}$ ($\eta_1=1$, $\eta_2=-1$), a real perturbation $t(E+E^*)$ built from a local matrix unit $E$ of physical weight one moves a simple imaginary zero of the uniform ordered-field partition function strictly into the open right half-plane $\Re h > 0$ for all sufficiently small nonzero real $t$.
\end{proposition}

\begin{proof}
\emph{Proof strategy.} For the single-bond exponent $K(h)=4g U_{12}+h M_W$ ($g=\beta J_{12}/4>0$), the unperturbed partition function admits an explicit entire expression with a simple purely imaginary zero $h_0=i\rho$. A parity sign flip forces the perturbed zero $h(t)$ to be even in $t$, and computing the second-order Duhamel trace at $h_0$ yields an explicitly positive real coefficient of $t^2$, with an explicit rational Taylor enclosure at $\beta J_{12}=1$.

Set $g = \beta J_{12}/4 > 0$. In the joint $S^3$ basis, define
\begin{equation}\label{eq:appB-wt1-setup}
a = \lvert{+-}\rangle, \quad b = \lvert{-+}\rangle, \quad
c_+ = \lvert{++}\rangle, \quad c_- = \lvert{--}\rangle, \quad
E = \lvert{++}\rangle\langle{-+}\rvert, \quad B = E + E^*.
\end{equation}
Then $[S_1^3 + S_2^3, E] = E$ (physical weight one) and also $[M_W, E] = E$, where $M_W = S_1^3 - S_2^3$; thus $E$ flips the first spin conditionally on the second spin being up. Set $K(h) = 4g U_{12} + h M_W$ and $Z(h,t) = \Tr\exp(K(h) + tB)$. On $\operatorname{span}\{a,b\}$, we have $K(h) = g I + h\sigma_z + 2g\sigma_x$, while on both $c_\pm$ it acts as $-g$. Since the traceless part of the $2\times 2$ block squares to $(h^2 + 4g^2)I$,
\begin{equation}\label{eq:appB-wt1-Z0}
Z(h,0) = 2 e^g \cosh\sqrt{h^2 + 4g^2} + 2 e^{-g},
\end{equation}
which is entire by its even power series in the square root. Put
\begin{equation}\label{eq:appB-wt1-zero0}
y = \arccos(-e^{-2g}) \in (\pi/2, \pi), \qquad
\rho = \sqrt{y^2 + 4g^2}, \qquad h_0 = i\rho.
\end{equation}
Then $Z(h_0,0) = 0$ and $\partial_h Z(h_0,0) = 2i e^g (\rho/y)\sin y \ne 0$. Reversing the sign of $c_+$ conjugates $B$ to $-B$ while fixing $K(h)$, so $Z(h,-t)=Z(h,t)$. By the analytic implicit function theorem, there is a unique local analytic zero $h(t)$ with $h(0)=h_0$, and $h(t)$ is an even function of $t$.

To evaluate $h''(0)$, apply~\eqref{eq:appB-g2-duhamel} with $D=I$ and combine the outer exponentials by trace cyclicity. For a gap $u$ between the two $B$-insertions, the interval of first insertion times has length $1-u$. Only the two transitions $b \leftrightarrow c_+$ contribute, yielding
\begin{equation}\label{eq:appB-wt1-t2}
\begin{aligned}
[t^2] Z(h_0, t) &= \int_0^1 (1-u)\bigl\{f(u) + f(1-u)\bigr\}\,du = \int_0^1 f(u)\,du, \\
f(u) &= e^{-g(1-u)}\langle b\rvert e^{u K(h_0)}\lvert b\rangle
      = e^{(2u-1)g}\left(\cos(uy) - i\frac{\rho}{y}\sin(uy)\right),
\end{aligned}
\end{equation}
using that the traceless $2\times 2$ block at $h_0$ squares to $-y^2 I$ and has $bb$ entry $-i\rho$. Dividing $-[t^2]Z(h_0,t)$ by $\partial_h Z(h_0,0)$ gives, for real $t$,
\begin{equation}\label{eq:appB-wt1-Reh}
\Re h(t) = \frac{\int_0^1 e^{(2u-1)g}\sin(uy)\,du}{2 e^g \sin y}\,t^2 + O(t^4) > 0
\qquad (0 < \lvert t\rvert\ \text{small}),
\end{equation}
where strict positivity follows from $0 < uy < \pi$ on $(0,1]$ and $\sin y > 0$, and there is no cubic term by evenness.

Evaluating the elementary integral in~\eqref{eq:appB-wt1-Reh} and substituting $\cos y = -e^{-2g}$ yields the closed form
\begin{equation}\label{eq:appB-wt1-closed}
\lim_{t\to 0,\ t\in\R} \frac{\Re h(t)}{t^2}
= \frac{2g\sin y + 2y e^{-2g}}{2(4g^2 + y^2)\sin y}
\simeq 0.37489117 \qquad\text{when }\beta J_{12} = 1.
\end{equation}
More precisely, at $g = 1/4$ ($\beta J_{12} = 1$), the limit lies strictly inside $(0.37489116993261,\, 0.37489116993263)$. For a rational certificate, verify that $\cos y + e^{-1/2}$ is positive at $y_- = 2.22248599629620$ and negative at $y_+ = 2.22248599629621$, certifying $y_- < y < y_+$: truncate the alternating sine and cosine Taylor series (indexed from $n=0$ at degrees $2n+1$ and $2n$) after $n=15$ and $n=16$ for lower and upper bounds, and truncate the alternating series for $e^{-1/2}$ at degrees $23$ and $24$. The alternating terms decrease in magnitude at these indices and $\sin$ is strictly decreasing on $[y_-, y_+]$, giving the stated enclosure by direct substitution. This counterexample shows that enlarging the source class of Theorem~\ref{thm:A}(i) to conditional local flips of weight one breaks Lee--Yang zero-freeness without affecting single-spin fields.
\end{proof}

\subsection{Failure of a universal \texorpdfstring{$C=2$}{C=2} quadratic energy bound on general bipartite graphs}

\begin{proposition}[Star-graph refutation of a universal $C=2$ quadratic energy bound]\label{prop:sharp-star}
For any finite connected bipartite graph $G=(V,E)$ with unit bonds and $\lvert E\rvert \ge 1$, define
\begin{equation}\label{eq:appB-star-defs}
m_G(\beta,h) = \frac{\langle M\rangle_{\beta T + hM}}{\lvert V(G)\rvert}, \qquad
g_G(\beta,h) = \frac{\langle T\rangle_{\beta T + hM}}{\lvert E(G)\rvert},
\end{equation}
abbreviated to $m(h)$ and $g(h)$ at fixed $\beta$. On the star graph $K_{1,49}$ with spin $S=\tfrac12$, $\beta=187/1000$, and $h=1/100$,
\begin{equation}\label{eq:appB-star-49}
\frac{g(h)-g(0)}{m(h)^2} > 2.0119.
\end{equation}
Moreover, for every $b>0$ and $h>0$,
\begin{equation}\label{eq:appB-star-asymp}
\lim_{n\to\infty} \frac{g_{K_{1,n}}(b/n,h)-g_{K_{1,n}}(b/n,0)}{m_{K_{1,n}}(b/n,h)^2}
= \frac{u(h+b u(h))}{u(h)}, \qquad u(h) = \frac{1}{2}\tanh(h/2),
\end{equation}
whose limit as $h\downarrow 0$ equals $1 + b/4$ (and which equals $5/2$ at $b=10\log 2$, $h=\log(3/2)$). In particular, $\lvert g_G(\beta,h)-g_G(\beta,0)\rvert/m_G(\beta,h)^2$ is unbounded over finite connected bipartite graphs, inverse temperatures $\beta>0$, and fields $h>0$.
\end{proposition}

\begin{proof}
\emph{Proof strategy.} By coupling the $n$ leaves of $K_{1,n}$ into irreducible total-spin sectors and applying a similarity transform to integer $2\times 2$ blocks, we evaluate $K_{1,49}$ at $(\beta,h)=(187/1000,1/100)$ via a degree-$60$ exact integer Taylor sum with norm tail below $10^{-54}$, certifying the ratio $2.011951798482\ldots > 2$. For the unboundedness statement, we expand the normalized partition function at $\beta=b/n$ in ordered powers of $b$, apply Schatten--H\"older bounds to establish locally uniform convergence in complex $b$ to $z(h+b u(h))$, and differentiate to obtain~\eqref{eq:appB-star-asymp} and the limit $1+b/4$.

\medskip
\noindent\textbf{Reduction to small integer blocks.}
On $K_{1,n}$, undo the sublattice $\pi$-rotation and align the physical quantization axis with the staggered field. Let $\mathbf s = (s^x, s^y, s^z)$ denote the center physical spin and $\mathbf J = \sum_{i=1}^n \mathbf S_i$ the total physical spin of the $n$ leaves. Then the exponent is $\beta T + hM$ with
\begin{equation}\label{eq:appB-star-ham}
T = -\mathbf s\cdot\mathbf J, \qquad M = s^z - J^z.
\end{equation}
A total leaf spin $j = n/2 - k$ ($0\le k\le \lfloor n/2\rfloor$) occurs with multiplicity $d_k = \binom{n}{k} - \binom{n}{k-1}$ (with $\binom{n}{-1}=0$): the weight subspace $J^z = j$ has dimension $\binom{n}{k}$, and every irreducible leaf multiplet of spin at least $j+1$ also contributes once to weight $j+1$.

Set $r = 2j+1$ and $q = 2(s^z + J^z)$. Total $z$-spin is conserved by both $T$ and $M$. In each two-dimensional block $q \in \{2-r, 4-r, \dots, r-2\}$, order the basis as center-up followed by center-down, with leaf weights $(q-1)/2$ and $(q+1)/2$. The diagonal entries of $4T$ are $1-q$ and $1+q$, while the off-diagonal entry is $-2\sqrt{(j-(q-1)/2)(j+(q+1)/2)} = -\sqrt{r^2-q^2}$ by the spin ladder formula. Conjugating by the diagonal similarity with second-to-first scale ratio $\sqrt{(r+q)/(r-q)}$ produces the integer matrices
\begin{equation}\label{eq:appB-star-blocks}
T_4 = 4T = \begin{pmatrix} 1-q & -(r+q) \\ -(r-q) & 1+q \end{pmatrix}, \qquad
M_2 = 2M = \operatorname{diag}(2-q,\, -2-q).
\end{equation}
The two endpoint sectors $q = \pm r$ are one-dimensional with $T_4 = 1-r$ and $M_2 = \pm(2-r)$, respectively. Similarity preserves every trace of products; operator norm bounds below are evaluated in the original orthonormal basis.

\medskip
\noindent\textbf{Exact certificate for $K_{1,49}$.}
Set $n=49$. For the two fields $h=0$ and $h=1/100$, the integer matrix $H = 4000(\beta T + hM)$ equals $187 T_4 + \ell M_2$ with $\ell = 0$ and $\ell = 20$, respectively. In each block form $R = \sum_{p=0}^{60} 4000^{60-p} (60!/p!) H^p$ by exact integer arithmetic: for each $\ell \in \{0,20\}$, initialize $(u,v,w) = (0,0,0)$; loop over $k=0,\dots,24$ with $r = 50-2k$ and $d = \binom{49}{k} - \binom{49}{k-1}$, and over $q = -r, -r+2, \dots, r$; take $T_4, M_2$ from~\eqref{eq:appB-star-blocks} (including the two one-dimensional endpoints), set $H = 187 T_4 + \ell M_2$, initialize $P = I$ and $R = I$, iterate $P \leftarrow H P$ and $R \leftarrow (4000 p) R + P$ for $p = 1,\dots,60$, and update
\[
(u,v,w) \leftarrow (u,v,w) + d\,\bigl(\Tr(R),\, \Tr(M_2 R),\, \Tr(T_4 R)\bigr).
\]
Finally set $D = 2^{50}\cdot 4000^{60}\cdot 60!$ and $(z_\ell, x_\ell, y_\ell) = \bigl(u/D,\, v/(100D),\, w/(196D)\bigr)$.

These rational numbers approximate the dimension-normalized partition trace and the traces with insertions $M/50$ and $T/49$. Since the eigenvalues of $T_4$ on the two-dimensional blocks are $1\pm r$, we have $\|T\|\le 51/4$ and $\|M\|\le 25$, whence
\begin{equation}\label{eq:appB-star-tail}
\|\beta T + hM\| \le \frac{187}{1000}\cdot\frac{51}{4} + \frac{25}{100} < 3, \qquad
\frac{2\cdot 3^{61}}{61!} < 10^{-54}.
\end{equation}
The second inequality bounds the exponential remainder using the geometric ratio $3/62$. Because all three insertions $I, M/50, T/49$ have operator norm at most $1$, $10^{-54}$ bounds the absolute error of each normalized trace separately. Enlarge each of $z_\ell, x_\ell, y_\ell$ by $\pm 10^{-54}$; both lower endpoints of $z_\ell$ exceed $1$. Dividing the $x,y$ intervals by the corresponding $z$ interval using the interval arithmetic of Proposition~\ref{prop:sharp-transverse}, the floors of both endpoints after scaling by $10^{22}$ coincide in all four rows of Table~\ref{tab:appB-star}, proving~\eqref{eq:appB-star-49} at the same inverse temperature $\beta = 187/1000$.

\begin{table}[htbp]
\centering
\caption{Exact $10^{22}$-scaled integer floors for the spin-$\tfrac12$ star $K_{1,49}$ at $\beta=187/1000$ and $h=1/100$.}
\label{tab:appB-star}
\begin{tabular}{@{}l r@{}}
\toprule
Quantity & Common floor after scaling by $10^{22}$ \\
\midrule
$m(h)$ & $29564975669320609148$ \\
$g(0)$ & $342008056577042050805$ \\
$g(h)$ & $342183918826415363383$ \\
$(g(h)-g(0))/m(h)^2$ & $20119517984823690656362$ \\
\bottomrule
\end{tabular}
\end{table}

\medskip
\noindent\textbf{Unbounded ratio as $n\to\infty$.}
Fix $b>0$, take $\beta = b/n$, and initially hold $h\in\R$ fixed. Define
\begin{equation}\label{eq:appB-star-Fn}
z(h) = 2\cosh(h/2), \qquad
u(h) = \frac{z'(h)}{z(h)} = \frac{1}{2}\tanh(h/2), \qquad
F_n(b,h) = \frac{\Tr\exp(hM - b\,\mathbf s\cdot\mathbf J/n)}{z(h)^n}.
\end{equation}
We claim that, locally uniformly in $b\in\C$ for every fixed $h\in\R$,
\begin{equation}\label{eq:appB-star-Fnlim}
F_n(b,h) \longrightarrow z\bigl(h + b\,u(h)\bigr) \qquad (n\to\infty).
\end{equation}
Expand around $H_0 = hM$ by the iterated Duhamel formula. The coefficient of $b^p$ in $F_n(b,h)$ is
\begin{equation}\label{eq:appB-star-expand}
\frac{(-1)^p}{n^p z(h)^n}
\sum_{\substack{i_1,\dots,i_p\\ \alpha_1,\dots,\alpha_p}}
\int_{\Delta_p} \Tr\!\left(e^{t_0 H_0}\prod_{a=1}^p \bigl(s^{\alpha_a} S_{i_a}^{\alpha_a} e^{t_a H_0}\bigr)\right)\,dt,
\end{equation}
where each $i_a$ ranges over the $n$ leaves, $\alpha_a\in\{x,y,z\}$, and $\Delta_p = \{t_0,\dots,t_p\ge 0 : \sum_{a=0}^p t_a = 1\}$ has volume $1/p!$ in $dt_1\cdots dt_p$. For each word, Schatten--H\"older with exponents $1/t_a$ on the exponential factors and operator norms on the insertions bounds the absolute trace divided by $z(h)^n$ by $z(h) 4^{-p}$, since $\|e^{t_a H_0}\|_{1/t_a} = (\Tr e^{H_0})^{t_a}$, $\Tr e^{H_0} = z(h)^{n+1}$, $\|s^\alpha S_i^\alpha\| = 1/4$, and zero-gap factors have norm $1$. Summing over $3^p n^p$ words yields the uniform majorant $z(h)(3\lvert b\rvert/4)^p/p!$.

At fixed $p$, the fraction of leaf tuples $(i_1,\dots,i_p)$ containing a repetition is at most $\binom{p}{2}/n$. For distinct leaves the trace factors over sites: each marked leaf carries a single insertion, whose normalized trace by cyclicity is
\begin{equation}\label{eq:appB-leaf-trace}
\frac{\Tr(S^\alpha e^{-h S^z})}{z(h)} = -\one_{\{\alpha=z\}} u(h),
\end{equation}
while unmarked leaves contribute $1$. The surviving center operators are all $s^z$, which commute with $e^{t h s^z}$. Thus the limiting degree-$p$ term is $(b u(h))^p \Tr\bigl((s^z)^p e^{h s^z}\bigr)/p!$. Dominated convergence via the summable majorant proves~\eqref{eq:appB-star-Fnlim}, and Cauchy's integral formula allows differentiation in $b$ on compact subsets.

For real $b$, the limiting trace $z(h+b u(h))$ is strictly positive, and differentiating $\log F_n(b,h)$ with respect to $b$ inserts $T/n$ by trace cyclicity; hence
\begin{equation}\label{eq:appB-star-glim}
\lim_{n\to\infty} g_{K_{1,n}}(b/n, h) = u(h)\,u\bigl(h + b\,u(h)\bigr), \qquad
\lim_{n\to\infty} g_{K_{1,n}}(b/n, 0) = 0.
\end{equation}
For the magnetization, the pressure per site $p_n(h) = (n\log z(h) + \log F_n(b,h))/(n+1)$ converges pointwise to $\log z(h)$ and is convex in $h$ (its second derivative is the nonnegative Duhamel variance of $M$ divided by $n+1$). Bounding $p_n'(h)$ between backward and forward secant slopes at fixed step size, taking $n\to\infty$, and then shrinking the step size gives $\lim_{n\to\infty} m_{K_{1,n}}(b/n, h) = u(h)$.

For $h>0$ we have $u(h)>0$, so dividing~\eqref{eq:appB-star-glim} by $u(h)^2$ establishes~\eqref{eq:appB-star-asymp}. Taking $b = 10\log 2$ and $h = \log(3/2)$ gives $u(h) = 1/10$ and $u(h+b u(h)) = u(\log 3) = 1/4$, proving~\eqref{eq:appB-star-limit}. Finally, since $u(h) = h/4 + O(h^3)$,
\begin{equation}\label{eq:appB-star-b4}
\lim_{h\downarrow 0}\lim_{n\to\infty}
\frac{g_{K_{1,n}}(b/n,h)-g_{K_{1,n}}(b/n,0)}{m_{K_{1,n}}(b/n,h)^2}
= \lim_{h\downarrow 0}\frac{u(h+b u(h))}{u(h)} = 1 + \frac{b}{4}.
\end{equation}
Choosing $b$ arbitrarily large, then $h>0$ sufficiently small, and finally $n$ sufficiently large makes the ratio arbitrarily large on finite connected bipartite graphs (with unbounded maximum degree and sublattice sizes $1$ and $n$). This complements the uniform linear energy bound of Theorem~\ref{thm:energy-latent} (Theorem~\ref{thm:C}) on bounded-degree even tori, leaving open whether a quadratic energy bound holds uniformly on even tori.
\end{proof}

\subsection{Bond-plane reflection-positivity boundary and anisotropic XXZ limits}

\begin{proposition}[Bond-plane reflection positivity, spatial anisotropy, and XXZ limits]\label{prop:sharp-rp-xxz}
For nonnegative finite-range couplings on $\Z^d$, positive semidefiniteness of the reflected crossing matrix at every coordinate bond plane forces all coordinate spans to be at most $1$. In $d=3$ with nearest-neighbor strength $A>0$ and a common body-diagonal strength $B\ge 0$ (and no other bonds), the sharp condition is
\begin{equation}\label{eq:appB-4BA}
4B \le A,
\end{equation}
while the graph remains connected and bipartite on both sides of this boundary. Furthermore, for positive nearest-neighbor XXZ couplings on $\Z^d$ ($d\ge 3$) with every finite spin $S\ge \tfrac12$, both the strict easy-plane and strict easy-axis regimes retain positive-temperature long-range order, while exhibiting distinct structural obstructions to transferring the isotropic continuity and comparison arguments.
\end{proposition}

\begin{proof}
\emph{Proof strategy.} We first prove that $G^\theta \succeq 0$ is both sufficient and (at small $\beta>0$) necessary for spin reflection positivity, deduce span $\le 1$ from $2\times 2$ principal minors, and express the boundary via tangential Fourier multipliers to obtain $4B\le A$. Next, we verify that the energy-weighted infrared test fails to be uniform under spatial anisotropy (via Fatou's lemma as transverse couplings vanish). Finally, we establish low-temperature long-range order in both strict XXZ regimes using a self-contained bound $\mathcal A_d^2 < 1/6$ ($d\ge 3$), and identify the exact Ward-identity, symmetry-orbit, cusp, and single-edge comparison obstructions separating strict XXZ models from the isotropic proof.

\medskip
\noindent\textbf{Exact spatial support and the condition $4B\le A$.}
Here $A>0$ and $B\ge 0$ denote scalar bond strengths. Let $\theta$ be reflection across a coordinate plane halfway between lattice layers, assuming coupling invariance under each reflection used. For $x,y$ on one side of the plane, the bond-plane condition~\eqref{eq:rp-slab} is
\begin{equation}\label{eq:appB-Gtheta}
G^\theta_{xy} = J_{x,\theta y}, \qquad
\sum_{x,y} \overline{v_x}\, G^\theta_{xy} v_y \ge 0
\quad\text{for every finitely supported }v.
\end{equation}
With the parity coloring and opposite-sublattice bonds, spin reflection positivity means $\langle F\,\Theta F\rangle \ge 0$ for every operator $F$ supported on one half, with $\Theta$ as in Proposition~\ref{prop:sharp-dls}. Factoring $G^\theta \succeq 0$ into a sum of outer products brings the crossing interaction into the form~\eqref{eq:appB-rp-split} for each staggered spin component with nonnegative coefficients; the Duhamel expansion of $\Tr\bigl(F(\Theta F)e^K\bigr)$ is then a sum of squared moduli, proving sufficiency. Conversely,~\eqref{eq:appB-Gtheta} is necessary for spin reflection positivity at all $\beta>0$: in a finite reflection-symmetric volume, take $F = \sum_x v_x D_x$ on the left with real $v_x$ and a positively coupled component $D$. At $\beta=0$, the normalized trace of $F\Theta F$ vanishes; in its first $\beta$-derivative only crossing bonds survive (since single spins are traceless), and the normalized single-site trace of $D E$ is $\one_{\{D=E\}} S(S+1)/3$, giving derivative $\lambda_D [S(S+1)/3]^2 v^{\mathsf T} G^\theta v$. Any real vector with $v^{\mathsf T} G^\theta v < 0$ violates reflection positivity at sufficiently small $\beta>0$.

Suppose now that the maximal span of a positive bond in coordinate $j$ is $r\ge 2$. Pick such a bond $xy$ with $y_j = x_j + r$, and reflect across the plane at coordinate $y_j - \tfrac12$. Then $x$ and $\theta y$ lie on the same side, and $G^\theta_{xx} = 0$ because $x$ and $\theta x$ differ by $2r-1 > r$ in coordinate $j$, whereas $G^\theta_{x,\theta y} = J_{xy} > 0$. This violates the $2\times 2$ principal minor inequality $\lvert G^\theta_{x,z}\rvert^2 \le G^\theta_{xx} G^\theta_{zz}$. Hence every positive bond has span at most $1$ in every coordinate. By connectivity, each bond plane carries a crossing bond and therefore a strictly positive diagonal entry of $G^\theta$, supplying a normal nearest-neighbor bond; reflections in the remaining coordinates preserve the normal coordinate and act transitively on each layer, yielding all normal nearest-neighbor bonds. In the bipartite case these nearest neighbors fix the parity coloring, forcing every positive displacement into the odd-parity set $\mathcal D$ of~\eqref{eq:appB-D-support}.

For translation-invariant, coordinate-reflection-symmetric couplings $J_{xy}=J(y-x)$ with spans at most $1$, only the adjacent layer crosses the plane, so $G^\theta$ acts as a tangential convolution with Fourier multiplier
\begin{equation}\label{eq:appB-Pj}
P_j(k) = \sum_{z\perp e_j} J(e_j + z)\,e^{i k\cdot z}.
\end{equation}
By Fourier orthogonality, $P_j(k)\ge 0$ everywhere implies~\eqref{eq:appB-Gtheta}; conversely, testing a plane wave restricted to a large tangential box and dividing by its volume recovers $P_j(k)$ in the limit (as missing boundary neighbors contribute a lower-order surface term), proving the equivalence with~\eqref{eq:appB-slab-fourier}. In three dimensions with nearest-neighbor strength $A>0$ and body-diagonal strength $B\ge 0$, the four body diagonals crossing a plane yield
\begin{equation}\label{eq:appB-Pj-3D}
P_j(k) = A + 4B\cos k_1 \cos k_2, \qquad \min_k P_j(k) = A - 4B,
\end{equation}
proving~\eqref{eq:appB-4BA} (including equality). On large even tori the two adjacent crossing layers are disjoint and the minimum is attained at the allowed tangential momentum $(0,\pi)$. Since every body diagonal reverses all three coordinate parities, it flips total parity, so bipartiteness persists even when $A-4B < 0$.

\medskip
\noindent\textbf{Spatial anisotropy and non-uniformity of the weighted test.}
Consider isotropic spin couplings on a translation-invariant bipartite lattice in $d\ge 3$ satisfying~\eqref{eq:appB-Gtheta} with all nearest-neighbor weights positive. With normalized Haar measure $d\nu$ on $[-\pi,\pi]^d$, set
\begin{equation}\label{eq:appB-weighted-defs}
\kappa = \sum_z J(z), \qquad
\gamma_J(k) = \kappa^{-1}\sum_z J(z)\cos(k\cdot z), \qquad
G = \kappa^{-1}\sum_z J(z) g_z, \qquad
g_z = \langle X_0 X_z\rangle.
\end{equation}
In the $S^3$ basis the exchange transitions are nonnegative, so adding a scalar makes the exponent---and hence its exponential---entrywise nonnegative; since $X_0 X_z$ has nonnegative entries, $g_z \ge 0$. The shifted-bond argument of Proposition~\ref{prop:sharp-dls} applies with each bond square weighted by $J_{ij}$, because the reflected crossing products factor by~\eqref{eq:appB-Gtheta} and the one-side terms share the reflection symmetry. Use only geometric nearest-neighbor bonds in counting equal endpoints, as in the counting argument immediately following the reflection-positivity Cauchy--Schwarz inequality in Proposition~\ref{prop:gauss-dom}. The weighted Laplacian has Fourier eigenvalue $\kappa(1-\gamma_J(k))$, and the same double-commutator computation as~\eqref{eq:appB-ck-aniso} gives, for $k\ne 0$,
\begin{equation}\label{eq:appB-weighted-bkck}
b_k \le \frac{1}{\beta\kappa(1-\gamma_J(k))}, \qquad
c_k = 2\beta \sum_z J(z) g_z \bigl(1 + \cos(k\cdot z)\bigr) \le 4\beta\kappa G.
\end{equation}
Fourier inversion yields $G = N^{-1}\sum_k \gamma_J(k) q_k$. Dropping negative summands, applying the last inequality of~\eqref{eq:appB-mode-bounds} with the bound on $b_k$ above, and writing $x_+ = \max(x,0)$, we see that along any sequence $L,\beta\to\infty$ with $q_0/N\to 0$ and $G\to G_*$,
\begin{equation}\label{eq:appB-CJ-test}
\frac{S^2}{3} \le G_* \le C_J\sqrt{G_*}, \qquad
C_J = \int_{[-\pi,\pi]^d} \frac{(\gamma_J)_+}{\sqrt{1-\gamma_J}}\,d\nu.
\end{equation}
Indeed, the aligned staggered product vector has energy per bond weight $S^2$, while spin isotropy gives Gibbs expectation $3G$, with entropy error per bond weight at most $2\log(2S+1)/(\beta\kappa)$. For the upper bound, positivity of all nearest-neighbor bonds implies $1-\gamma_J(k)\ge c\lvert k\rvert^2$ on $[-\pi,\pi]^d$; counting $O(j^{d-1})$ points in lattice shells of radius $j$ shows that the normalized sums of $\lvert k\rvert^{-2}$ over $k\ne 0$ are uniformly bounded in $d\ge 3$, so the $O(1/\beta)$ thermal term vanishes and the integrable $\lvert k\rvert^{-1}$ bound gives the continuum integral limit.

Thus $C_J^2 < S^2/3$ suffices for low-temperature order, yet this sufficient test is not uniform across reflection-positive weights: choosing $J(\pm e_1)=1$, $J(\pm e_j)=\epsilon>0$ for $j>1$, and all other weights zero, we have $\gamma_J(k)\to\cos k_1$ as $\epsilon\downarrow 0$, whose limiting integrand behaves as $1/\lvert k_1\rvert$ near $k_1=0$, so Fatou's lemma gives $C_J \to \infty$.

\medskip
\noindent\textbf{Low-temperature order for positive XXZ couplings.}
Return to unit nearest-neighbor weights on $\Z^d$ ($d\ge 3$) with physical couplings $J_x = J_y = J_\perp > 0$ and $J_z > 0$. After the sublattice rotation, absorb $\max(J_\perp, J_z)$ into $\beta$ in~\eqref{eq:appB-aniso-K}: the staggered coefficients $(\lambda_X, \lambda_Y, \lambda_W)$ are $(1,1,\Delta)$ with $0<\Delta=J_z/J_\perp<1$ in the strict easy plane, and $(p,p,1)$ with $0<p=J_\perp/J_z<1$ on the strict easy axis. Put $g = \langle X_i X_j\rangle = \langle Y_i Y_j\rangle$ and $w = \langle W_i W_j\rangle$ on a nearest-neighbor bond at zero field.

Let $\mathcal A_d = \int_{[-\pi,\pi]^d} (\gamma_d)_+ F(\gamma_d)\,d\nu_d$. We verify directly from $I_3 < 1.158$ (Proposition~\ref{prop:sharp-dls}) that
\begin{equation}\label{eq:appB-Ad-bound}
\mathcal A_d^2 < \frac{1}{6} \qquad (d\ge 3).
\end{equation}
The function $x_+ F(x)$ is convex on $(-1,1)$ because on $(0,1)$ we have $F' = F/(1-x^2)$ and $F'' = F(1+2x)/(1-x^2)^2 > 0$, while the slope jumps upwards at $0$. Since each mean of $d+1$ cosines is the average of the $d+1$ means obtained by omitting one cosine, Jensen's inequality gives $\mathcal A_{d+1}\le \mathcal A_d$. At $d=3$, put $t = \lvert\gamma\rvert$, $R = (1-t^2)^{-1/2}$, and $\E = \int d\nu_3$. Symmetry yields $2\mathcal A_3 = \E[(t+t^2)R]$, while the walk counts in~\eqref{eq:appB-I3-series} give $\E t^2 = 1/6$ and $\E t^4 = 5/72$. Since $R - 1 \ge t^2/2$,
\begin{equation}\label{eq:appB-A3-quick}
\begin{aligned}
\E[t R] &= \E t + I_3 - 1 - \E[(1-t)(R-1)]
         \le \frac{1}{\sqrt{6}} + I_3 - 1 - \frac{1}{2}\left(\frac{1}{6} - \sqrt{\frac{1}{6}\cdot\frac{5}{72}}\right), \\
\E[t^2 R] &= I_3 - \E\sqrt{1-t^2} \le I_3 - 1 + \frac{1}{12} + \frac{5}{144},
\end{aligned}
\end{equation}
using Cauchy--Schwarz on $t$ and on $t^3 = t\cdot t^2$ in the first line, and $\sqrt{1-x}\ge 1 - x/2 - x^2/2$ on $[0,1]$ (verified by squaring the nonnegative right-hand side) in the second. Substituting $I_3 < 1.158$ yields $\mathcal A_3 < 0.407 < 1/\sqrt{6}$, proving~\eqref{eq:appB-Ad-bound}. (Appendix~\ref{app:existence} certifies the tighter bound $\mathcal A_3 < 0.398756$.)

\emph{Easy plane ($0<\Delta<1$).} Choose a basis in which $X$ is diagonal and $Y$ has nonnegative ladder entries; then $S^3$ is purely imaginary with entrywise modulus $Y$, so $Y_i Y_j + \Delta W_i W_j$ is entrywise nonnegative and each entry of $W_i W_j$ is dominated in modulus by the corresponding entry of $Y_i Y_j$. Entrywise positivity of $e^K$ therefore yields $\lvert w\rvert \le g$. Testing with the ordered $X$ product state and the entropy bound gives
\begin{equation}\label{eq:appB-ep-energy}
(2+\Delta)g \ge 2g + \Delta w \ge S^2 - \frac{\log(2S+1)}{\beta d}.
\end{equation}
For $D=X$,~\eqref{eq:appB-ck-aniso} gives $c_k = 2d\beta[g+\Delta w + \gamma_d(w+\Delta g)] \le 2d\beta(1+\Delta)g(1+\gamma_d)$ on $\{\gamma_d>0\}$. Combining the weighted sum rule $g = N^{-1}\sum_k \gamma_d q_k$ with~\eqref{eq:appB-mode-bounds} shows that any sequence with $L,\beta\to\infty$, $q_0/N\to 0$, and $g\to g_*$ would satisfy
\begin{equation}\label{eq:appB-ep-contra}
\frac{S^2}{2+\Delta} \le g_* \le \frac{1}{2}\sqrt{(1+\Delta)g_*}\,\mathcal A_d, \qquad
g_* \le \frac{(1+\Delta)\mathcal A_d^2}{4},
\end{equation}
where the $B_k$ term vanishes by the same shell bound as in~\eqref{eq:appB-CJ-test}. For $S\ge \tfrac12$ the lower bound is at least $1/12$, strictly exceeding $(1+\Delta)\mathcal A_d^2/4 < 1/12$ by~\eqref{eq:appB-Ad-bound}.

\emph{Easy axis ($0<p<1$).} Choose $X$ diagonal with local phases making $W_i$ entrywise nonnegative; then $\lvert Y_i\rvert_{\mathrm{entry}} = W_i$ and $W_i W_j + p Y_i Y_j$ is entrywise nonnegative, giving $\lvert g\rvert \le w$, while the $S^3$ basis gives $g\ge 0$. Testing with the ordered $W$ product state gives
\begin{equation}\label{eq:appB-ea-energy}
(1+2p)w \ge w + 2pg \ge S^2 - \frac{\log(2S+1)}{\beta d}.
\end{equation}
For $D=W$,~\eqref{eq:appB-ck-aniso} gives $c_k = 4d\beta p g (1+\gamma_d) \le 4d\beta p w (1+\gamma_d)$. The weighted sum rule $w = N^{-1}\sum_k \gamma_d q_k$ along a sequence with $L,\beta\to\infty$, $q_0/N\to 0$, and $w\to w_*$ would yield
\begin{equation}\label{eq:appB-ea-contra}
\frac{S^2}{1+2p} \le w_* \le \sqrt{p w_*/2}\,\mathcal A_d, \qquad
w_* \le \frac{p \mathcal A_d^2}{2},
\end{equation}
again impossible by~\eqref{eq:appB-Ad-bound} since $S^2/(1+2p)\ge 1/12 > p\mathcal A_d^2/2$. Because bond expectations are bounded by $S^2$, convergent subsequences always exist. Hence in both regimes there exist $c>0$, $\beta_0$, and $L_0$ such that $q_0/N = \langle(M_D/N)^2\rangle_K \ge c$ for all $\beta\ge \beta_0$ and even $L\ge L_0$ (with $D=X$ in the easy plane and $D=W$ on the easy axis).

\medskip
\noindent\textbf{Obstructions to transferring the isotropic continuity argument.}
Let $U,V$ be two distinct coordinate axes in~\eqref{eq:appB-aniso-K}, and set $K_h = K + h M_U$. For self-adjoint $C,D$, let $(C,D)^c_{K_h}$ denote the Duhamel inner product $\int_0^1 \Tr(C e^{u K_h} D e^{(1-u)K_h})\,du/\mathcal Z(K_h) - \langle C\rangle_{K_h}\langle D\rangle_{K_h}$, and put $C_{UV} = \sum_{\{i,j\}}(U_i V_j + V_i U_j)$. Rotating $U\mapsto U\cos t + V\sin t$ and $V\mapsto V\cos t - U\sin t$ leaves expectations invariant when exponent and observable rotate together; differentiating the expectation of $M_V$ at $t=0$ yields the anisotropic Ward identity
\begin{equation}\label{eq:appB-aniso-ward}
\langle M_U\rangle_{K_h} = h\,(M_V, M_V)^c_{K_h} + \beta(\lambda_U - \lambda_V)\,(C_{UV}, M_V)^c_{K_h},
\end{equation}
whose second term carries a non-vanishing coefficient $\beta(\lambda_U-\lambda_V)$ as $h\downarrow 0$ whenever $\lambda_U\ne \lambda_V$.

In the \emph{strict easy plane} ($U=X$), only $V=Y$ has equal coupling; the $(X,W)$ rotation in~\eqref{eq:appB-aniso-ward} carries $\beta(1-\Delta)$, and exchanging $Y$ and $W$ is no longer a symmetry at fixed $X$-field, so the difference between $Y$ and $W$ bond expectations does not vanish by symmetry. Even within the $(X,Y)$-plane, $O(2)$ symmetry of the set of equilibrium states does not force an individual extremal state to be reflection-invariant across its magnetization: for a planar magnetization $m$ and symmetric $2\times 2$ planar bond-expectation matrix $B$, the $O(2)$-orbit
\begin{equation}\label{eq:appB-O2-orbit}
\left\{\left(R\begin{pmatrix}r\\ 0\end{pmatrix},\;
R\begin{pmatrix}b & u \\ u & b'\end{pmatrix} R^{\mathsf T}\right) : R \in O(2)\right\},
\qquad r > 0, \quad u \ne 0,
\end{equation}
is invariant as a set, yet the reflection fixing $(r,0)$ maps $u$ to $-u$. Writing $n = m/\lvert m\rvert$, a nonzero mixed entry $(n^\perp)^{\mathsf T} B n$ produces a linear term in small rotation angles in the rotated diagonal bond expectation, so eliminating it requires additional input beyond setwise symmetry.

On the \emph{strict easy axis} ($U=W$), both rotations away from $W$ carry coefficient $\beta(1-p)$ in~\eqref{eq:appB-aniso-ward}, while rotations in the $(X,Y)$-plane leave $M_W$ fixed. The two oppositely ordered axial phases are related by a discrete $\Z_2$ symmetry, which permits a cusp in the pressure at $h=0$. Zero-freeness in $\Re h > 0$ alone cannot rule out such a cusp: for instance, $2\cosh(Nh)$ has exclusively imaginary zeros, yet $N^{-1}\log(2\cosh(Nh))\to \lvert h\rvert$ for real $h$. Moreover, whereas at $p=0$ the interaction is purely diagonal, for every $p>0$ the exchange term has off-diagonal matrix element $p/2$ between opposite spin-$\tfrac12$ states in the $S^3$ basis, so the classical diagonal representation does not carry over unchanged.

\medskip
\noindent\textbf{A single-edge comparison obstruction in both regimes.}
On a single spin-$\tfrac12$ bond, choose $(U,V) = (X,Y)$ in the easy plane and $(U,V)=(W,X)$ on the easy axis. Set $D = 2U$, $P = 2V$, and $L = -i D P$ at each site; in both cases the third staggered axis is $\eta_i L/2$, producing a minus sign across the bond. Putting $\mathbf D = D\otimes D$ and $\mathbf P = P\otimes P$, the dimensionless bond exponent is
\begin{equation}\label{eq:appB-xxz-edge}
K = a\mathbf D + b\mathbf P - c\, L\otimes L = a\mathbf D + b\mathbf P + c\mathbf D\mathbf P,
\qquad a,b,c > 0,
\end{equation}
with $a=b>c$ in the easy plane and $a>b=c$ on the easy axis. Because the single-site factors anticommute twice, the involutions $\mathbf D$ and $\mathbf P$ commute, and each joint sign pair $(\pm 1,\pm 1)$ has multiplicity $1$ since $\Tr\bigl((I\pm\mathbf D)(I\pm\mathbf P)/4\bigr)=1$. Summing over the four states gives
\begin{equation}\label{eq:appB-xxz-tanh}
\langle\mathbf D\rangle_0 = \frac{\tanh a + \tanh b\,\tanh c}{1 + \tanh a\,\tanh b\,\tanh c} > \tanh a.
\end{equation}
Differentiating with respect to $\tanh b$ yields $(1-\tanh^2 a)\tanh c/(1+\tanh a\tanh b\tanh c)^2 > 0$, so $\langle\mathbf D\rangle_0$ increases strictly with $b$ at fixed $a,c>0$ (and likewise along the easy-axis line $b=c$ by symmetry in $b,c$), refuting any general rule that strengthening a transverse bond suppresses the longitudinal bond correlation.

Finally, keep $a,b,c>0$ fixed and add the single-site longitudinal field $h D\otimes I$. In each sector $\mathbf D = \sigma \in \{\pm 1\}$, the field involution anticommutes with $\mathbf P$, giving eigenvalues $a\sigma \pm \sqrt{h^2 + (b+\sigma c)^2}$ and sector weights $2 e^{a\sigma}\cosh\sqrt{h^2 + (b+\sigma c)^2}$. As $h\to +\infty$, both square roots equal $h + O(h^{-1})$, so the weight ratio tends to $e^{2a}$ and hence $\langle\mathbf D\rangle_h \to \tanh a < \langle\mathbf D\rangle_0$: already a finite positive local longitudinal field can strictly decrease the longitudinal bond expectation. Together, the verified order bounds, the extra Ward term in~\eqref{eq:appB-aniso-ward}, and these finite counterexamples delimit the isotropic methods without asserting a discontinuous transition in either strict XXZ regime.
\end{proof}

The core computational certificates of this appendix---specifically the trial-state variational margin (Proposition~\ref{prop:sharp-dls}), the $h=0$ $K_2$ derivatives at $\beta=1,5$ and $P_3$ negative covariance (Proposition~\ref{prop:sharp-transverse}), the mirror-chord, Bell-cycle, and double-bar FKG obstructions (Proposition~\ref{prop:sharp-loops}), the weight-one root shift and an exact rational right-half-plane zero certificate at $\beta J_{12}=1$ (Proposition~\ref{prop:sharp-weight1}), and the $K_{1,49}$ ratio exceeding $2$ (Proposition~\ref{prop:sharp-star})---are independently verified by the accompanying verification script; the separate $n=1000$ walk sum in Proposition~\ref{prop:sharp-dls}, the $h=1$ $K_2$ rows in Proposition~\ref{prop:sharp-transverse}, and the analytical classifications in Proposition~\ref{prop:sharp-rp-xxz} are established directly in the proofs above.

\section{Unified single-slice transfer estimate}
\label{app:transfer}

Throughout the paper, expectations of single-time measurements and single-slice local pulses are transferred to static partition functions $Z_U := \Tr e^U$ via finite-volume exponential comparison estimates. This appendix states and proves a single unified transfer lemma encompassing the pairwise-commuting local transfer bound used in Section~\ref{sec:continuity}, the general commutator-squared bound used in Section~\ref{sec:prelim}, and the disjoint-block pressure sandwich used in Section~\ref{sec:uniqueness}.

\begin{lemma}[Unified single-slice transfer estimate]
\label{lem:transfer}
Let $\Lambda$ be a finite lattice of volume $N = |\Lambda|$ with finite local Hilbert-space dimension, and write $Z_U := \Tr e^U$ for any self-adjoint operator $U$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Pairwise-commuting local perturbation with uniform cutoff.)}
Let $A = \sum_Z A_Z$ be a sum of self-adjoint local operators with uniformly bounded local norms, support sizes $|Z| \le a_0$, and number of terms meeting any single site (so that $m_A := \sup_{i \in \Lambda} \sum_{Z \ni i} \|A_Z\|$ is uniformly bounded in terms of these local bounds). Let $D = \sum_a d_a$ be a sum of pairwise commuting self-adjoint local operators with support sizes $|\supp d_a| \le a_D$, at most $\Delta_D$ terms meeting any single site, and uniform local norm cutoff
\begin{equation}
\label{eq:appC-cutoff}
 \sup_a \|d_a\| \le M_0.
\end{equation}
Then
\begin{equation}
\label{eq:appC-part1}
 \log Z_{A + D}
 \le \log \Tr(e^A e^D)
 \le \log Z_{A + D} + C \sum_a \|d_a\|^2,
\end{equation}
where $C := \frac{1}{2} e^{a_0 \Delta_D M_0}\, a_0 \Delta_D a_D m_A$ depends only on $M_0$, the local norm bound on $A$, and the support-size and overlap bounds, and is independent of $N$.

\item \textup{(Two-sided commutator-squared bound for general and one-site perturbations.)}
Let $A = \sum_U A_U$ and $D = \sum_V D_V$ be self-adjoint sums of self-adjoint local terms (not required to commute) whose supports all contain at most $a_0$ sites, with
\begin{equation}
\label{eq:appC-mAmD}
 m_A := \sup_{i \in \Lambda} \sum_{U \ni i} \|A_U\|, \qquad
 m_D := \sup_{i \in \Lambda} \sum_{V \ni i} \|D_V\|
\end{equation}
bounded independently of $N$. Then for every real $t$ satisfying $2 a_0 m_D |t| \le \frac{1}{2}$,
\begin{equation}
\label{eq:appC-part2-gen}
 \log Z_{A + tD}
 \le \log \Tr(e^A e^{tD})
 \le \log Z_{A + tD} + C t^2 N, \qquad
 C := 2 m_A (2 a_0 m_D)^2.
\end{equation}
If moreover $D = \sum_{i \in \Lambda} f_i b_i$ for real scalars $f_i$ and one-site self-adjoint operators $b_i$ with $\|b_i\| \le S$, then for every real $t$ with $|t|\|f\|_\infty \le 1$,
\begin{equation}
\label{eq:appC-part2-onesite}
 \log Z_{A + tD}
 \le \log \Tr(e^A e^{tD})
 \le \log Z_{A + tD} + 2 S^2 a_0 e^{2 S a_0} m_A\, t^2 \sum_{i \in \Lambda} f_i^2.
\end{equation}

\item \textup{(Disjoint-block single-slice pressure sandwich.)}
Let $K_0 = \beta T$ on an even torus $\Lambda_L$ of volume $N = L^d$ (more generally, any sum $K_0 = \sum_e K_e$ of self-adjoint two-site bond terms with $\sup_i \sum_{e \ni i} \|K_e\| \le m_{K_0}$), and let $B = \sum_j B_j$ be self-adjoint with summands $B_j$ supported on pairwise disjoint blocks $D_j \subset \Lambda_L$ of arbitrary block size $l$, satisfying $\|B_j\| \le u \le 1$ uniformly in $j$. Then
\begin{equation}
\label{eq:appC-part3}
 \log \Tr e^{K_0 + B}
 \le \log \Tr(e^{K_0} e^B)
 \le \log \Tr e^{K_0 + B} + C N u^2,
\end{equation}
where $C$ depends only on the fixed exchange bounds, $\beta$, $S$, and $d$ (in general only on $m_{K_0}$), and is independent of both the block size $l$ and the volume $N$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Proof strategy.} All lower bounds in~\eqref{eq:appC-part1}--\eqref{eq:appC-part3} are instances of the Golden--Thompson inequality, which we verify directly by Hadamard three-lines interpolation on Schatten norms. All upper bounds stem from a single differential norm estimate: viewing $e^{D/2}e^{A/2}$, $e^{tD}e^A$, or $e^{K_0}e^B$ as the endpoint of a linear matrix evolution $W'(v) = (H(v) + \Omega(v)) W(v)$ with Hermitian part $H$ and skew-Hermitian part $\Omega$, the unitary factors $e^{\Delta \Omega/m}$ drop out of Schatten norms, leaving an integral of $\log \Tr e^{p H(v)}$. Because $H(v)$ averages opposite conjugations, all odd-order commutators cancel and the remainder is bounded quadratically in the perturbation.

We organize the proof into four steps. Note first that for any self-adjoint finite-dimensional matrices $U, V$, the Gibbs variational formula $\log Z_U = \max_\sigma \{\Tr(\sigma U) - \Tr(\sigma \log \sigma)\}$ immediately implies
\begin{equation}
\label{eq:appC-gibbs-lip}
 |\log Z_U - \log Z_V| \le \|U - V\|.
\end{equation}
Recall also that $\|T\|_p := (\Tr |T|^p)^{1/p}$ ($|T| := (T^* T)^{1/2}$, $p \in [1, \infty)$) denotes the Schatten $p$-norm, and that $\Tr(e^A e^D) = \Tr(e^{A/2} e^D e^{A/2}) > 0$ for all self-adjoint $A, D$.

\smallskip
\noindent\emph{Step 1: Golden--Thompson lower bound.}
Let $A, D$ be finite-dimensional self-adjoint matrices, and set $X := e^{A/2}$ and $Y := e^{D/2}$. For any $\theta \in (0, 1)$, we claim that
\begin{equation}
\label{eq:appC-three-lines}
 \|X^\theta Y^\theta\|_{2/\theta} \le \|X Y\|_2^\theta.
\end{equation}
Indeed, write the singular value decomposition $X^\theta Y^\theta = U \operatorname{diag}(s_j) V^*$. Since $X$ and $Y$ are strictly positive definite, every $s_j > 0$. Define probabilities $a_j := s_j^{2/\theta} / \sum_k s_k^{2/\theta}$ ($\sum_j a_j = 1$) and consider on the strip $0 \le \Re z \le 1$ the bounded holomorphic function
\[
 \Phi(z) := \Tr\big(V \operatorname{diag}(a_j^{1 - z/2}) U^* X^z Y^z\big).
\]
On $\Re z = 0$, $X^z Y^z$ is unitary (operator norm $1$) while $V \operatorname{diag}(a_j^{1 - z/2}) U^*$ has trace norm $\sum_j a_j = 1$, so $|\Phi(z)| \le 1$. On $\Re z = 1$, $X^z Y^z$ has Hilbert--Schmidt norm $\|X Y\|_2$ (since $X^{iy}$ and $Y^{iy}$ are unitary) while $V \operatorname{diag}(a_j^{1 - z/2}) U^*$ has Hilbert--Schmidt norm $(\sum_j a_j)^{1/2} = 1$, so $|\Phi(z)| \le \|X Y\|_2$ by Cauchy--Schwarz. By the Hadamard three-lines theorem, $|\Phi(\theta)| \le \|X Y\|_2^\theta$. Direct evaluation gives
\[
 \Phi(\theta) = \sum_j a_j^{1 - \theta/2} s_j
 = \left(\sum_k s_k^{2/\theta}\right)^{-(1 - \theta/2)} \sum_j s_j^{2/\theta}
 = \|X^\theta Y^\theta\|_{2/\theta},
\]
proving~\eqref{eq:appC-three-lines}. Taking $\theta = 1/m$ ($m \in \Z_{\ge 2}$) and raising~\eqref{eq:appC-three-lines} to power $2m$ yields
\[
 \Tr\!\left[\big(e^{D/(2m)} e^{A/m} e^{D/(2m)}\big)^m\right]
 = \|X^{1/m} Y^{1/m}\|_{2m}^{2m}
 \le \|X Y\|_2^2 = \Tr(e^A e^D).
\]
Letting $m \to \infty$ via the Lie--Trotter product formula proves $\Tr e^{A + D} \le \Tr(e^A e^D)$, hence $\log Z_{A + D} \le \log \Tr(e^A e^D)$. This establishes all lower bounds in~\eqref{eq:appC-part1}--\eqref{eq:appC-part3}.

\smallskip
\noindent\emph{Step 2: Skew-Hermitian ODE norm bound.}
Let $H(v) = H(v)^*$ and $\Omega(v) = -\Omega(v)^*$ be continuous matrix-valued functions on $[0, 1]$ in finite dimension, and let $W : [0, 1] \to \mathcal{B}(\Hilb)$ solve $W(0) = \one$, $W'(v) = (H(v) + \Omega(v)) W(v)$. We show that for every $p \ge 1$ and $0 < \Delta \le 1$,
\begin{equation}
\label{eq:appC-step-schatten}
 \|e^{\Delta(H + \Omega)}\|_{p/\Delta} \le \big(\Tr e^{p H}\big)^{\Delta/p}
 \qquad (H = H^*,\ \Omega^* = -\Omega),
\end{equation}
and consequently
\begin{equation}
\label{eq:appC-ode-bound}
 \log \|W(1)\|_p^p \le \int_0^1 \log \Tr e^{p H(v)}\, dv.
\end{equation}
To prove~\eqref{eq:appC-step-schatten}, use the Lie--Trotter product formula $e^{\Delta(H + \Omega)} = \lim_{m \to \infty} (e^{\Delta H/m} e^{\Delta \Omega/m})^m$. Because $e^{\Delta \Omega/m}$ is unitary, each paired factor $e^{\Delta H/m} e^{\Delta \Omega/m}$ has the same singular values as $e^{\Delta H/m}$, hence Schatten-$(mp/\Delta)$ norm $(\Tr e^{p H})^{\Delta/(mp)}$. Applying the standard Schatten--H\"older inequality to the $m$-fold product gives $\|(e^{\Delta H/m} e^{\Delta \Omega/m})^m\|_{p/\Delta} \le (\Tr e^{p H})^{\Delta/p}$; letting $m \to \infty$ proves~\eqref{eq:appC-step-schatten}.

For~\eqref{eq:appC-ode-bound}, partition $[0, 1]$ into $n$ intervals of length $\Delta = 1/n$ with left endpoints $v_j = j/n$ ($0 \le j < n$), and let $W_n(v)$ be the piecewise exponential evolution with frozen generator $G_n(v) = G(v_j) := H(v_j) + \Omega(v_j)$ on $[v_j, v_{j+1})$, so that $W_n(1) = \prod_{j=0}^{n-1} e^{G(v_j)/n}$ (with largest $j$ on the left). Putting $M := \sup_{v \in [0, 1]} \|G(v)\|$, we have $\|W_n(v)\| \le e^M$ and $(W - W_n)' = G(W - W_n) + (G - G_n) W_n$; integrating and applying Gr\"onwall's inequality gives
\[
 \|W(1) - W_n(1)\| \le e^{2M} \sup_{v \in [0, 1]} \|G(v) - G_n(v)\| \longrightarrow 0
 \qquad (n \to \infty)
\]
by uniform continuity of $G$ on $[0, 1]$. Applying Schatten--H\"older with exponent $np$ to the $n$ factors of $W_n(1)$ and then~\eqref{eq:appC-step-schatten} at $\Delta = 1/n$ yields
\[
 \|W_n(1)\|_p
 \le \prod_{j=0}^{n-1} \|e^{G(v_j)/n}\|_{np}
 \le \prod_{j=0}^{n-1} \big(\Tr e^{p H(v_j)}\big)^{1/(np)}.
\]
Raising to power $p$, taking logarithms, and passing to $n \to \infty$ proves~\eqref{eq:appC-ode-bound}.

\smallskip
\noindent\emph{Step 3: Proof of \textup{(i)} and \textup{(ii)}.}
For~\textup{(i)}, define $Y(v) := e^{v D/2} e^{v A/2}$ on $[0, 1]$. Then $Y(0) = \one$, $\|Y(1)\|_2^2 = \Tr(Y(1)^* Y(1)) = \Tr(e^A e^D)$, and $Y'(v) = G(v) Y(v)$ with
\[
 G(v) := \frac{1}{2}\big(D + e^{v D/2} A e^{-v D/2}\big).
\]
Writing $H_1(v) := \frac{1}{2}(G(v) + G(v)^*)$ so that $2 H_1(v) = G(v) + G(v)^*$, applying~\eqref{eq:appC-ode-bound} at $p = 2$ gives
\begin{equation}
\label{eq:appC-Y-bound}
 \log \Tr(e^A e^D) = \log \|Y(1)\|_2^2
 \le \int_0^1 \log \Tr \exp\!\big(G(v) + G(v)^*\big)\, dv.
\end{equation}
For each summand $A_Z$ of $A$, pairwise commutativity of the terms $d_a$ implies that only $D_Z := \sum_{a :\, \supp d_a \cap Z \ne \varnothing} d_a$ enters its conjugation. Set
\[
 f_Z(v) := \frac{1}{2}\big(e^{v D_Z/2} A_Z e^{-v D_Z/2} + e^{-v D_Z/2} A_Z e^{v D_Z/2}\big),
\]
so that $G(v) + G(v)^* - (A + D) = \sum_Z (f_Z(v) - A_Z)$. Direct differentiation yields $f_Z(0) = A_Z$, $f_Z'(0) = 0$, and
\[
 f_Z''(v) = \frac{1}{8}\Big(e^{v D_Z/2} [D_Z, [D_Z, A_Z]] e^{-v D_Z/2}
          + e^{-v D_Z/2} [D_Z, [D_Z, A_Z]] e^{v D_Z/2}\Big).
\]
Since $\|[D_Z, [D_Z, A_Z]]\| \le 4 \|D_Z\|^2 \|A_Z\|$ and $\|e^{\pm v D_Z/2} M e^{\mp v D_Z/2}\| \le e^{v \|D_Z\|} \|M\| \le e^{\|D_Z\|} \|M\|$ for $0 \le v \le 1$, we obtain $\|f_Z''(v)\| \le e^{\|D_Z\|} \|A_Z\| \|D_Z\|^2$. Taylor's theorem with integral remainder $f_Z(v) - A_Z = \int_0^v (v - s) f_Z''(s)\, ds$ therefore yields the exact local conjugation bound
\begin{equation}
\label{eq:appC-taylor-exact}
 \|f_Z(v) - A_Z\| \le \frac{1}{2} e^{\|D_Z\|} \|A_Z\| \|D_Z\|^2
 \qquad (0 \le v \le 1).
\end{equation}
At most $a_0 \Delta_D$ terms $d_a$ have supports intersecting $Z$, so by~\eqref{eq:appC-cutoff} and Cauchy--Schwarz,
\[
 \|D_Z\| \le a_0 \Delta_D M_0, \qquad
 \|D_Z\|^2 \le a_0 \Delta_D \sum_{a :\, \supp d_a \cap Z \ne \varnothing} \|d_a\|^2.
\]
Summing~\eqref{eq:appC-taylor-exact} over $Z$ and interchanging the order of summation, using $\sum_{Z :\, Z \cap \supp d_a \ne \varnothing} \|A_Z\| \le \sum_{i \in \supp d_a} \sum_{Z \ni i} \|A_Z\| \le a_D m_A$, we obtain
\[
 \|G(v) + G(v)^* - (A + D)\|
 \le \frac{1}{2} e^{a_0 \Delta_D M_0}\, a_0 \Delta_D a_D m_A \sum_a \|d_a\|^2
 \qquad (0 \le v \le 1).
\]
Combining this estimate with~\eqref{eq:appC-gibbs-lip} and~\eqref{eq:appC-Y-bound} proves the upper bound in~\eqref{eq:appC-part1}.

For~\textup{(ii)}, define $W(s) := e^{s t D} e^{s A}$ for $0 \le s \le 1$. Then $W(0) = \one$, $W(1) = e^{tD} e^A$, and $W'(s) = B(s) W(s)$ with $B(s) := tD + e^{stD} A e^{-stD}$. Letting $H_2(s) := \frac{1}{2}(B(s) + B(s)^*)$, applying~\eqref{eq:appC-ode-bound} at $p = 1$ together with $0 < \Tr(e^A e^{tD}) = \Tr W(1) \le \|W(1)\|_1$ yields
\begin{equation}
\label{eq:appC-W-bound}
 \log \Tr(e^A e^{tD}) \le \int_0^1 \log \Tr e^{H_2(s)}\, ds.
\end{equation}
Writing $\operatorname{ad}_D(X) := [D, X]$, cancellation of odd powers between the two opposite conjugations in $H_2(s)$ gives
\begin{equation}
\label{eq:appC-ad-series}
 H_2(s) = A + tD + \sum_{\substack{r \ge 2 \\ r\text{ even}}} \frac{(st)^r}{r!}\, \operatorname{ad}_D^r(A).
\end{equation}
In any nested commutator $\operatorname{ad}_D^r(A_U)$ starting at a summand $A_U$ ($|U| \le a_0$), the $j$-th summand $D_{V_j}$ ($1 \le j \le r$) must intersect the preceding union $U \cup V_1 \cup \dots \cup V_{j-1}$, whose cardinality is at most $j a_0$. Hence the sum of norms of available terms at step $j$ is at most $j a_0 m_D$, and each commutator costs at most twice the product of norms. Multiplying over $j = 1, \dots, r$ yields $\|\operatorname{ad}_D^r(A_U)\| \le \|A_U\| (2 a_0 m_D)^r r!$. Since $\sum_U \|A_U\| \le \sum_{i \in \Lambda} \sum_{U \ni i} \|A_U\| \le N m_A$, it follows that $\|\operatorname{ad}_D^r(A)\| \le N m_A (2 a_0 m_D)^r r!$. For $2 a_0 m_D |t| \le \frac{1}{2}$ and $0 \le s \le 1$, summing~\eqref{eq:appC-ad-series} over even $r \ge 2$ gives
\[
 \|H_2(s) - (A + tD)\|
 \le N m_A \sum_{\substack{r \ge 2 \\ r\text{ even}}} (2 a_0 m_D |t|)^r
 \le \frac{4}{3} m_A (2 a_0 m_D)^2 t^2 N
 \le 2 m_A (2 a_0 m_D)^2 t^2 N.
\]
Together with~\eqref{eq:appC-gibbs-lip} and~\eqref{eq:appC-W-bound}, this establishes~\eqref{eq:appC-part2-gen}.

In the one-site specialization $D = \sum_i f_i b_i$ ($\|b_i\| \le S$, $|t|\|f\|_\infty \le 1$), only sites $i \in U$ enter any commutator starting from $A_U$. Setting $x_U := 2 S |t| \sum_{i \in U} |f_i| \le 2 S a_0$, we have $\|\operatorname{ad}_{tD}^r(A_U)\| \le \|A_U\| x_U^r$, so the even-order remainder for $A_U$ in~\eqref{eq:appC-ad-series} has norm at most
\[
 \|A_U\| \sum_{\substack{r \ge 2 \\ r\text{ even}}} \frac{x_U^r}{r!}
 \le \frac{1}{2} \|A_U\| x_U^2 e^{x_U}
 \le 2 S^2 a_0 e^{2 S a_0} t^2 \|A_U\| \sum_{i \in U} f_i^2,
\]
using $(\sum_{i \in U} |f_i|)^2 \le |U| \sum_{i \in U} f_i^2 \le a_0 \sum_{i \in U} f_i^2$. Summing over $U$ gives $\|H_2(s) - (A + tD)\| \le 2 S^2 a_0 e^{2 S a_0} m_A t^2 \sum_i f_i^2$, which combined with~\eqref{eq:appC-gibbs-lip} and~\eqref{eq:appC-W-bound} proves~\eqref{eq:appC-part2-onesite}.

\smallskip
\noindent\emph{Step 4: Proof of \textup{(iii)}.}
On the torus $\Lambda_L$, define for $0 \le v \le 1$ the evolution
\begin{equation}
\label{eq:appC-V-ode}
 V(v) := e^{-(1 - v) B} e^{v K_0} e^B, \qquad
 V(0) = \one, \qquad
 V'(v) = G_3(v) V(v),
\end{equation}
with left generator $G_3(v) := B + e^{-(1 - v) B} K_0 e^{(1 - v) B}$ and endpoint $V(1) = e^{K_0} e^B$. Its Hermitian part $H_3(v) := \frac{1}{2}(G_3(v) + G_3(v)^*)$ averages opposite conjugations of each two-site bond term $K_e$ of $K_0$, cancelling all odd commutators. Because the blocks $D_j$ are pairwise disjoint, each bond $e$ intersects at most two blocks $D_j$; writing $B_e := \sum_{j :\, D_j \cap e \ne \varnothing} B_j$, we have $\|B_e\| \le 2u$ independently of the block size $l$, and $B - B_e$ commutes with $K_e$. Consequently, for every bond $e$ and every $v \in [0, 1]$,
\[
 \left\|\frac{1}{2}\big(e^{-(1-v)B} K_e e^{(1-v)B} + e^{(1-v)B} K_e e^{-(1-v)B}\big) - K_e\right\|
 \le \|K_e\| \sum_{\substack{r \ge 2 \\ r\text{ even}}} \frac{(2 \|B_e\|)^r}{r!}
 \le \|K_e\| \big(\cosh(4u) - 1\big).
\]
Using $\cosh(x) - 1 \le \frac{1}{2} x^2 \cosh(x)$ for all $x \in \R$ and $0 \le u \le 1$, we obtain $\cosh(4u) - 1 \le 8 \cosh(4)\, u^2$. Summing over all bonds $e$ (with $\sum_e \|K_e\| \le \frac{1}{2} N m_{K_0}$) gives
\[
 \|H_3(v) - (K_0 + B)\| \le 4 \cosh(4)\, m_{K_0}\, N u^2 \qquad (0 \le v \le 1),
\]
where $C := 4 \cosh(4)\, m_{K_0}$ depends only on the fixed exchange bounds, $\beta$, $S$, and $d$, and is independent of both the block size $l$ and the volume $N$. Applying~\eqref{eq:appC-ode-bound} at $p = 1$ (which uses the skew-Hermitian bound~\eqref{eq:appC-step-schatten} at $p = 1$, namely $\|e^{\Delta(H + \Omega)}\|_{1/\Delta} \le (\Tr e^H)^\Delta$) together with $0 < \Tr(e^{K_0} e^B) = \Tr V(1) \le \|V(1)\|_1$ and~\eqref{eq:appC-gibbs-lip} yields the upper bound in~\eqref{eq:appC-part3}.
\end{proof}

\begin{remark}
\label{rem:appC-uses}
The three parts of Lemma~\ref{lem:transfer} serve distinct stages of the proof: part~\textup{(i)} transfers single-slice local perturbations (in particular, the Gaussian channel field and single-slice moment generating functions) to static pressures in Section~\ref{sec:continuity}; part~\textup{(ii)} yields both the large-deviation upper bound proving Corollary~\ref{cor:equal-time-op} and the equal-time Fourier structure-factor bound in Section~\ref{sec:prelim}; and part~\textup{(iii)} provides the uniform-in-block-size single-slice pressure comparison directly supporting Proposition~\ref{prop:var-compare} and Lemma~\ref{lem:slice-eq} in Section~\ref{sec:uniqueness}.
\end{remark}

\section*{Acknowledgments}
During the preparation of this work, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used extensively for proof exploration, drafting and revising the LaTeX manuscript, multi-instance mathematical auditing, and writing the auxiliary deterministic Python verification script. The human authors formulated the problem and objectives and have reviewed the statements of the main theorems, the overall proof architecture, the literature comparison, and the outputs of the auxiliary verification script; however, not every line-by-line technical derivation in the full manuscript has yet been independently verified by a human reader. The authors share this manuscript transparently to invite community scrutiny and independent verification.

\end{document}